\documentclass[10pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amssymb,booktabs}
\usepackage{microtype}
\DeclareMicrotypeSet[expansion]{latin}{encoding=T1,family={rm*,sf*},series={md*}}
\UseMicrotypeSet[expansion]{latin}
\usepackage[unicode,hidelinks,bookmarksnumbered,bookmarksopen,bookmarksopenlevel=0,pdfdisplaydoctitle]{hyperref}
\hypersetup{
  pdftitle={The least order of a finite group of prescribed commutator width},
  pdfauthor={Kachon Ng},
  pdfsubject={The question of Kappe and Morse on commutator width},
  pdfkeywords={commutator width, finite groups, word maps}
}
\calclayout
\makeatletter
\def\l@part{\@tocline{-1}{3pt}{0pt}{}{\bfseries}}
\AtBeginDocument{%
  \def\@evenhead{\setTrue{runhead}\normalfont\scriptsize
    \rlap{\thepage}\hfil\hyperlink{page.1}{\leftmark{}{}}\hfil}%
  \def\@oddhead{\setTrue{runhead}\normalfont\scriptsize
    \hfil\hyperlink{page.1}{\rightmark{}{}}\hfil\llap{\thepage}}}
\makeatother
\hypersetup{bookmarksdepth=2}
\allowdisplaybreaks[1]
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}
\numberwithin{equation}{section}
\newcommand{\F}{\mathbb F}
\newcommand{\Z}{\mathbb Z}
\newcommand{\C}{\mathbb C}
\newcommand{\Q}{\mathbb Q}
\newcommand{\gen}[1]{\langle #1\rangle}
\newcommand{\ord}[1]{\lvert #1\rvert}
\DeclareMathOperator{\cl}{cl}
\DeclareMathOperator{\rank}{rank}
\DeclareMathOperator{\rad}{rad}
\DeclareMathOperator{\Alt}{Alt}
\DeclareMathOperator{\Tr}{Tr}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\End}{End}
\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\Aut}{Aut}
\DeclareMathOperator{\Irr}{Irr}
\DeclareMathOperator{\GL}{GL}
\DeclareMathOperator{\SL}{SL}
\DeclareMathOperator{\im}{im}
\DeclareMathOperator{\Inn}{Inn}
\DeclareMathOperator{\Out}{Out}
\DeclareMathOperator{\codim}{codim}
\DeclareMathOperator{\diag}{diag}
\DeclareMathOperator{\Mat}{Mat}
\DeclareMathOperator{\id}{id}
\title[Commutator width and group order]{The least order of a finite group\\
  of prescribed commutator width}
\author{Kachon Ng}
\date{}
\subjclass[2020]{Primary 20D60. Secondary 20D10, 20D15, 20C15, 20J06}
\keywords{commutator width, finite groups, word maps}

\begin{document}
\begin{abstract}
We solve the problem of Kappe and Morse on the least order of a
finite group of prescribed commutator width. For \(h\ge3\) every
finite group of order less than \(2^{h^2+2h-2}\) has width at most
\(h-1\). Known nilpotent examples of width \(h\) attain this bound.
Every minimizing group has nilpotency class three. In particular,
\(8192\) is the least order at which an element of the derived subgroup
can fail to be a product of two commutators. We lift generating tuples
and use characters of proper subgroups to measure obstructions to
generation.
\end{abstract}
\maketitle
\vspace{-1.25\baselineskip}
\begingroup
\fontsize{8.5}{9.25}\selectfont
\pdfbookmark[1]{Contents}{contents}
\tableofcontents
\endgroup
\clearpage
\section{Introduction}\label{sec:intro}

How small can a finite group be if its derived subgroup contains an
element that is not a product of two commutators? The answer is
\(8192\). There is a group of this order in which just one element
of the derived subgroup has no such expression. Kappe and Morse
\cite[\S6, final paragraph]{KM} asked for the smallest group of
commutator width three and, more generally, of any prescribed width.
We determine its order in every case. Requiring the width to be at
least the prescribed value gives the same minimum.

For a finite group \(G\) put \([x,y]=xyx^{-1}y^{-1}\). The derived
subgroup \(G'\) is generated by the commutators, and the inverse of a
commutator is again a commutator. Thus every \(w\in G'\) is a value
of one of the words
\[
 W_g(x_1,y_1,\ldots,x_g,y_g)=\prod_{i=1}^g[x_i,y_i],
 \qquad W_0=1 .
\]
The least such \(g\) is the \emph{commutator length} \(\cl_G(w)\).
Following Kappe and Morse, we take the \emph{commutator width}
\(\lambda(G)\) to be the least positive integer \(g\) for which
\(W_g\) takes every value in \(G'\). One may always append pairs of
identity elements. In particular, \(\lambda(G)\) is the largest
length in \(G'\) if \(G\) is nonabelian.

\begin{theorem}\label{thm:main}
For every positive integer \(h\), the minima over all finite groups
satisfy
\begin{equation}\label{eq:answer}
 \min_{\lambda(G)=h}|G|
 =\min_{\lambda(G)\ge h}|G|
 =\begin{cases}
      1 & h=1,\\
      96 & h=2,\\
      2^{h^2+2h-2} & h\ge3.
   \end{cases}
\end{equation}
For \(h\ge3\) every group of minimum order is a \(2\)-group of
nilpotency class three. For each \(h\ge3\) there is a minimizing
group in which exactly one element has length \(h\), and this
element is a central involution.
\end{theorem}

For \(h\ge3\) the minimum among nilpotent groups and the class-three
examples were obtained in \cite[Theorem~1.2 and Proposition~3.2]{Ng}.
The unrestricted case was left open there on p.~4. Our main result
is the matching lower bound for \emph{all} finite groups. For the
groups constructed there we also determine the full image of the
word \(W_{h-1}\) (Corollary~\ref{cor:one-missed}).

At width two the restriction to nilpotent groups changes the answer.
Guralnick
\cite[Theorem~D]{Guralnick82} proved the lower bound \(96\) for an
element of \(G'\) to fail to be a single commutator. In the examples of
order \(96\) in \cite[Example~4.1]{KM}, the commutators form a set of
size \(29\) in a derived subgroup of order \(32\). A subset of more
than half a finite group meets every translate of its inverse, so two
commutators suffice.

For a nilpotent group the width is the maximum of the widths of its
Sylow subgroups, by padding with identity pairs. The least orders of
\(p\)-groups with a noncommutator in the derived group are \(2^7\)
for \(p=2\) and \(p^6\) for odd \(p\) \cite{KMp}. The example of
order \(128\) in \cite[Example~5.8]{KM} has derived group of order
\(16\), so \cite[Corollary~2.6]{Bonner} excludes width three or more.
At width one the positive-integer convention includes the trivial
group. If abelian groups are assigned width zero, the first entry
of \eqref{eq:answer} becomes \(6\), attained by \(S_3\).

The theorem also determines the largest width under a given order
bound. For \(n\ge8192\),
\begin{equation}\label{eq:envelope}
 \max_{|G|\le n}\lambda(G)
   =\left\lfloor\sqrt{\log_2 n+3}\right\rfloor-1 .
\end{equation}
Indeed \(h^2+2h-2=(h+1)^2-3\), and the groups attaining
\eqref{eq:answer} realize each successive value.

\subsection{Earlier bounds}
Commutator width can be arbitrarily large even when the derived
subgroup is cyclic, by work of Macdonald
\cite{Macdonald,KM}. At the opposite extreme every element of a
finite nonabelian simple group is a commutator, by the solution of
Ore's conjecture \cite[Theorem~1]{Ore}. Two commutators suffice for
all finite quasisimple groups \cite[Corollary~2]{OrePlus}. Neither
of these last assertions by itself provides the control over lifts
of prescribed elements that one needs in an extension.

For a finite group of width \(h\ge2\), Gallagher
\cite[Theorems~1a and~1b]{Gallagher} bounded the order of the derived
subgroup from below in terms of \(h\). Bonner
\cite[Corollaries~2.6 and~2.7]{Bonner} obtained
\[
 |G'|\ge (h+1)!(h-1)!,\qquad
 |G'|>p^{h(h-1)}\quad\text{if \(G\) is a \(p\)-group}.
\]
In the other direction, Guralnick
\cite[\S4]{Guralnick78}, \cite[\S5]{Guralnick79} constructed
class-two \(p\)-groups of width \(h\) and order \(p^{h^2+2h}\).
Their commutator maps realize spaces of alternating matrices.

Kappe and Morse reported that groups of order below \(1000\) have
width at most two \cite[\S6]{KM}. Teixeira
\cite[\S5.4, Problem~5]{Teixeira} asked for a smallest \(p\)-group
of width three. The nilpotent result of \cite{Ng} gives \(8192\)
when the prime is allowed to vary. Determining the minimum for
each fixed odd prime is a separate problem. The same result,
which arose from the detection of group cocycles on surfaces,
gives the sharp bound \(|G'|\ge 2^{h^2}\) for nilpotent groups of
width \(h\ge3\). We recall the construction in Section~\ref{sec:examples}
because it explains the role of generation in the lower bound.

\subsection{Why generation matters}
The number of generators provides a different measure of the size of
a group. Nikolov and Segal \cite[Theorem~1.7]{NS1} proved that the
width of a finite \(d\)-generator group is bounded in terms of \(d\)
alone. Here generation enters as a condition on the particular tuple
representing an element.

To see this, fix \(w\in G'\) and replace \(G\) by a subgroup of least
order whose derived subgroup contains \(w\). This can only increase
the length of \(w\). Now the entries of \emph{every} expression for
\(w\) generate the group. Hence in every quotient we must find a
tuple with two properties. Its commutators must have the prescribed
product, and its entries must generate the quotient. We call such
a tuple a \emph{generating expression}. The number of pairs \(g\)
is its \emph{genus}. This language comes from a surface of genus \(g\)
with one boundary component. With a suitable choice of orientation,
the boundary loop represents \(W_g\) in the free fundamental group.
A generating expression for \(w\) is a surjective homomorphism
sending that loop to \(w\).

Even an elementary abelian quotient of rank \(d\) illustrates the
difference. The image of \(w\) is trivial, but representing it on a
generating tuple takes at least \(\lceil d/2\rceil\) pairs. More
generally, for a finite \(p\)-group \(P\) put \(V=P/\Phi(P)\),
where \(\Phi(P)\) is the intersection of the maximal subgroups.
The commutator map \(\Lambda^2 V\to P'/[P,\Phi(P)]\) sends a sum
of wedges to the product of the corresponding commutators modulo
\([P,\Phi(P)]\). A bivector of rank \(2r\) on a \(d\)-dimensional space takes \(r\)
wedges to write down and \(d-r\) wedges if their entries must span.
This difference between the two counts underlies the argument for
nilpotent groups.

The difficulty in passing to general finite groups is that
minimality need not survive projection. An expression in a quotient
may lie in a proper subgroup even when it has the right boundary.
In that case we can look for the lost obstruction in the kernel.
For instance, suppose \(N\lhd G\) and the image of \(w\) belongs to
the derived group of \(M/N<G/N\). Then \(w\in M'N\) but \(w\notin M'\).
The nonzero class of \(w\) in \(M/M'\) lies in the image of \(N\).
A character detecting this class is therefore nontrivial on \(N\).
To obtain a sharp bound one has to count how much of the kernel
these characters detect \emph{together}, as \(M\) varies. Counting
the subgroups individually can count the same part of \(N\)
many times.

\subsection{Organization of the proof}
Section~\ref{sec:strategy} gives the reduction to the main lifting
theorems and the proof of Theorem~\ref{thm:main} from them. The rest
of Part~\ref{part:methods} develops two ways to lift a tuple, by
linear variation of its entries and by a relative character formula.
Part~\ref{part:nil} constructs the generating expression in the
largest nilpotent quotient, allowing for the loss of minimality just
described.

The lifting theorems give more than existence. With \(G\) minimal
for \(w\) as above, \(g\ge3\) and \(|G|<2^{g^2+4g+1}\), \emph{every}
generating expression of genus \(g\) for the image of \(w\) in the
largest nilpotent quotient lifts to one for \(w\) in \(G\), with the
image of each entry prescribed.

Part~\ref{part:solv} first lifts the expression to the largest
solvable quotient. The central equations are represented by affine
families of matrices. Vectors in their radicals give directions in
which generation can be lost. For quadratic forms in characteristic
two the quadratic value must also vanish. A flag puts these directions
in an order in which one can count the characters they force in
the kernel. Part~\ref{part:perfect} finishes the lift through the
perfect residual. Over a nonabelian chief factor we reserve one
pair to help generate the group and use the remaining pairs to
prescribe the boundary. In the intervening nilpotent sections
we must treat extensions by abelian modules that need not split.

With just two pairs we allow the expression in the quotient to
change. Part~\ref{part:two} handles this case directly. For readers
interested primarily in width three, Section~\ref{sec:strategy}
gives a shorter route through the paper. The proof uses the
classification of finite simple groups. Appendix~\ref{sec:calculations}
records the finite computations involving small perfect groups
and ordinary character tables.

\part{Examples and the reduction to generating tuples}\label{part:methods}
\section{A sharp example in class three}\label{sec:examples}

A rank condition will account for \(h-2\) commutators in the
example. Three copies of a dihedral group force the entries to
span two further directions. Together the two conditions will
give length \(h\). We give the construction of
\cite[Proposition~3.2]{Ng} and verify the upper bound on its width
directly.

\begin{proposition}\label{prop:construction}
For \(h\ge3\) there is a group \(E_h\) of nilpotency class three
such that
\[
  |E_h|=2^{h^2+2h-2},\qquad |E_h'|=2^{h^2},\qquad
  \lambda(E_h)=h .
\]
A central involution \(z\in E_h'\) has length \(h\).
\end{proposition}

\begin{proof}
Put \(k=h-2\) and work over \(\F_2\). Take
\[
 U=\gen{p_1,\ldots,p_k,q_1,\ldots,q_k},\qquad
 V=U\oplus\gen{x,y},
\]
where the displayed vectors form a basis. We regard
\(\omega\in\Lambda^2V\) as an alternating form on \(V^*\).
Its support is the image of the contraction map \(V^*\to V\).
In particular the support of a sum of wedges lies in the span
of the vectors in those wedges.

\smallskip
\noindent\emph{The rank condition.}
Use the triangular construction of Guralnick
\cite[\S4]{Guralnick78}, \cite[\S5]{Guralnick79}. Put
\[
 \Omega=\sum_{i=1}^k p_i\wedge q_i,\qquad
 S=\gen{p_i\wedge p_j,\ p_i\wedge q_j\mid 1\le i<j\le k}.
\]
Every member of \(\Omega+S\) has support \(U\). In fact its
matrix on \(U^*\) has the form
\[
  \begin{pmatrix} A&I+T\\ (I+T)^{\mathsf T}&0\end{pmatrix}
\]
with \(A\) alternating and \(T\) strictly upper triangular,
so has rank \(2k\).

Let \(\pi\colon\Lambda^2V\to C=\Lambda^2V/S\) be the quotient map.
We have \(\dim C=\binom{2k+2}{2}-k(k-1)=h^2-3\).
Write \(a,b,A_1,B_1\) for the coordinate functions of \(x,y,p_1,q_1\)
on \(V\). Put
\[
 (\alpha_1,\beta_1)=(a,A_1),\qquad
 (\alpha_2,\beta_2)=(b,B_1),\qquad
 (\alpha_3,\beta_3)=(a+b,A_1).
\]
The forms \(\alpha_i\wedge\beta_i\) annihilate \(S\) and \(\Omega\).
They define a map \(\eta\colon C\to\F_2^3\) whose restriction to
\[
 L=\gen{\pi(x\wedge p_1),\pi(y\wedge q_1),\pi(y\wedge p_1)}
\]
is an isomorphism. Indeed, the images of these generators are
\((1,0,1),(0,1,0),(0,0,1)\), respectively. Thus
\begin{equation}\label{eq:ex-splitting}
 C\xrightarrow{\ \sim\ }(C/L)\oplus\F_2^3,\qquad
 c\longmapsto (c+L,\eta(c)).
\end{equation}

\smallskip
\noindent\emph{The group.}
Write \(\pi_0\) for \(\pi\) followed by projection modulo \(L\).
On \(V\times(C/L)\) define a group \(B\) by
\[
 (v,c)(v',c')=
 \left(v+v',c+c'+\sum_{i<j}v_i v'_j\pi_0(e_i\wedge e_j)\right),
\]
using the ordered basis \(e_i\) above, with \(x,y\) last.
The correction term is bilinear, so multiplication is associative
and the commutator is \((0,\pi_0(v\wedge v'))\). In
\[
 D=\gen{\rho,\sigma\mid \rho^8=\sigma^2=1,\ 
                \sigma\rho\sigma=\rho^{-1}},
 \qquad \nu(\rho^i\sigma^j)=(j,i\bmod 2),
\]
the map \(\nu\) is the abelianization. Inside \(B\times D^3\)
take the subgroup
\[
 E_h=\{(v,c,t_1,t_2,t_3)\mid
        \nu(t_i)=(\alpha_i(v),\beta_i(v))\text{ for }1\le i\le3\}.
\]
It projects onto \(V\) with abelian kernel
\(K=(C/L)\times\gen{\rho^2}^3\).
Thus \(|K|=2^{h^2-6}4^3=2^{h^2}\) and \(|E_h|=2^{2h-2}|K|\).

Use \eqref{eq:ex-splitting} to identify \(K/2K\) with \(C\), reading
\(\rho^{2j}\) as \(j\bmod2\). The commutator of any two lifts
of \(v,v'\) maps to \(\pi(v\wedge v')\). Indeed, in factor \(i\)
their rotation exponents have the form
\(\beta_i(v)+2r_i,\beta_i(v')+2r'_i\). Moving reflections to the
right shows that the exponent of \(\rho^2\) in the commutator is
\begin{equation}\label{eq:ex-rotation}
 \alpha_i(v')\bigl(\beta_i(v)+2r_i\bigr)
  -\alpha_i(v)\bigl(\beta_i(v')+2r'_i\bigr)\pmod 4 .
\end{equation}
Here the entries of \(\F_2\) are read as \(0,1\).
We can change this exponent by two whenever at least one of the
two \(\alpha_i\)-values is nonzero. The choices are independent
in the three factors.

\smallskip
\noindent\emph{The length.}
Given an element of \(K\), choose a bivector over its image in \(C\).
If its rank is \(2j\), write it as \(j\) wedges using a basis of
its support. For \(j\le k\) append \((x,0),(y,0)\) to the list
of pairs. These pairs lie in \(V\), so a zero entry may still lift
to any element of \(K\). For \(j=k+1\) the entries already span
\(V\). In both
cases at most \(k+2\) pairs suffice, and their entries project
onto a spanning set of \(\gen{x,y}\). For each \(i\) some entry
has \(\alpha_i\)-value one. Formula~\eqref{eq:ex-rotation} now
corrects the product to the given element of \(K\). This proves
\(E_h'=K\) and \(\lambda(E_h)\le h\).

Consider the central involution
\[
              z=(0,\pi_0(\Omega),\rho^4,\rho^4,\rho^4).
\]
Suppose \(z\) is a product of \(l\) commutators. The corresponding
sum of wedges belongs to \(\Omega+S\), so the span of the
projected entries contains \(U\). It maps onto \(V/U\) as well.
Otherwise one of \(a,b,a+b\) would vanish on all the entries.
The corresponding dihedral coordinates would all be rotations
and the commutator product in that factor would be trivial.

Let \(X\) be the matrix of these \(2l\) columns in \(V\), and \(J\)
the permutation matrix interchanging the two positions in each
pair. The matrix of the sum of wedges is \(XJX^{\mathsf T}\).
Since \(X\) has full row rank and \(J\) is invertible,
\[
  2k=\rank(XJX^{\mathsf T})\ge\dim V-\dim\ker X
       =2(2k+2)-2l .
\]
Thus \(l\ge k+2=h\). Finally \([E_h,K]=2K\) is nontrivial
and central. Conjugation acts by signs on the rotation factors,
and commuting \(\rho^2\) in one factor with a lift of a vector
having \(\alpha_i\)-value one in that factor gives \(\rho^4\)
there alone.
\end{proof}

\begin{corollary}\label{cor:one-missed}
For every \(h\ge3\), the image of \(W_{h-1}\) in \(E_h\) is
\(E_h'\setminus\{z\}\).
\end{corollary}

\begin{proof}
Keep the notation of the construction. Let \(t\in K\), and choose
\(\omega\in\Lambda^2 V\) representing its image in \(C\). We have
\(k+1\) pairs available. If \(\rank\omega\le2k-2\), there is room
for the two extra pairs in the preceding proof. At rank \(2k+2\)
no extra pair is needed. At rank \(2k\), if the support differs
from \(U\), its projection to \(V/U\) is nonzero. At most one more
pair \((v,0)\) makes the projections span \(V/U\). In each case
\eqref{eq:ex-rotation} then gives \(t\).

We may therefore suppose that every member of \(\omega+S\) has
support \(U\). We claim that \(\omega+S=\Omega+S\). On \(U^*\)
the matrices in the coset have the form
\[
  \begin{pmatrix}P&B+T\\(B+T)^{\mathsf T}&Q\end{pmatrix},
\]
where \(P\) runs over all alternating matrices, \(T\) over all
strictly upper triangular matrices, and \(B,Q\) are fixed.
Taking \(P=0\) shows that \(B+T\) is always invertible. For each
\(i<j\), expansion in the changed entry gives
\[
  1=\det(B+E_{ij})/\det B=1+(B^{-1})_{ji}.
\]
Thus \(B^{-1}\), and hence \(B\), is upper unitriangular, and we
can take \(B+T=I\). If \(Q_{ij}=1\), take \(P=E_{ij}+E_{ji}\).
Then \(PQe_i=e_i\), so \((Qe_i,e_i)\) is a nonzero kernel vector.
Hence \(Q=0\), proving the claim.

It follows that \(t\) differs from \(z\) by an element of \(2K\).
If \(t\ne z\), one dihedral coordinate of \(t\), say the \(i\)th,
is trivial. Use the \(k\) pairs \((p_j,q_j)\) and one pair \((v,0)\)
with \(0\ne v\in\gen{x,y}\cap\ker\alpha_i\). All entries lift to
rotations in coordinate \(i\), whereas \(\alpha_m(v)=1\) for
\(m\ne i\). Thus \eqref{eq:ex-rotation} permits both remaining
corrections. Proposition~\ref{prop:construction} excludes \(z\).
\end{proof}

\begin{example}\label{ex:8192}
For \(h=3\) one has \(S=0\) and a basis of \(C/L\) is given by the
images of \(p_1\wedge q_1,q_1\wedge x,x\wedge y\). In the resulting
coordinates on \(K=C_2^3\times C_4^3\), the involution \(z\) is
\((1,0,0,2,2,2)\). The images of \(W_1,W_2,W_3\) have sizes
\(208,511,512\), respectively, by the calculation in
Appendix~\ref{sec:calculations}. The second image is \(K\setminus\{z\}\).
\end{example}
\section{Generating expressions and the proof of the main theorem}
\label{sec:strategy}

All groups will be finite. We use \({}^x y=xyx^{-1}\), and write
\([A,B]\) for the subgroup generated by the commutators with entries
in \(A\) and \(B\), respectively. We use left actions, and write
\([H,V]\) for the subgroup of an abelian \(H\)-module \(V\) generated
by all \(hv-v\). We write \(\Phi(G)\) for the Frattini subgroup,
\(\Irr(G)\) for the irreducible complex characters, and \(S^\vee\)
for the dual of a module over its prime field. Logarithms without
a subscript are to base two. Put
\begin{equation}\label{eq:threshold}
 T(h)=2^{h^2+2h-2},\qquad T(g+1)=2^{g^2+4g+1}.
\end{equation}
We aim to represent every element of the derived subgroup by
\(g\) commutators below the second threshold, for \(g\ge2\).

\subsection{Two kinds of minimality}
For \(w\in G'\) write \(b_G(w)\) for the least genus of a generating
expression for \(w\) in \(G\). This is always finite. Extra pairs
\((x,1)\) allow us to adjoin generators. We call \((G,w)\) a
\emph{minimal pair} if
\begin{equation*}\tag{M}\label{eq:minimal}
                w\in G',\qquad w\notin M'\quad (M<G).
\end{equation*}
For such a pair, every expression for \(w\) generates \(G\), so
\(b_G(w)=\cl_G(w)\). Given \(w\in X'\), choose a subgroup \(G\le X\)
of least order with \(w\in G'\). Then \((G,w)\) is minimal and
\(\cl_X(w)\le b_G(w)\). We shall use \eqref{eq:minimal} in \(G\),
never as an automatic property of a quotient.

For genus two we choose \(G\) of least order among all counterexamples
to the bound. This also gives \eqref{eq:minimal}, and has the further
consequence that every proper quotient has width at most two.

\subsection{The residual series}
Let \(\gamma_\infty(G)\) be the stable term of the lower central
series, and \(G^{(\infty)}\) that of the derived series. The
quotients by them are the largest nilpotent and solvable quotients,
respectively. Put
\begin{equation}\label{eq:residual-series}
 R_0=G,\qquad R_{i+1}=\gamma_\infty(R_i).
\end{equation}
These terms are characteristic, with \([R_i,R_{i+1}]=R_{i+1}\).
Since \(R_{i+1}\le R_i'\), the stable term is perfect. The
quotient by it is solvable, being built from the nilpotent factors
\(R_i/R_{i+1}\). Thus the series stabilizes at \(G^{(\infty)}\).

The first bound is common to both parts of the proof.
\begin{proposition}\label{prop:nilquot}
Suppose that \((G,w)\) is minimal. Set \(Q=G/R_1\), and for each
Sylow factor \(P=Q_p\) of \(Q\) put \(\ell_p=b_P(w_p)\), where
\(w_p\) is the image of \(w\) in \(P\). Then
\[
 b_Q(wR_1)=\max_p\ell_p,\qquad
 |G|\ge
 \begin{cases}
   2^{\ell_p^2+2\ell_p-2} & p=2,\\
   p^{\ell_p^2+1} & p\text{ odd}
 \end{cases}
 \quad\text{if }\ell_p>0 .
\]
In particular, if \(g\ge2\) and \(|G|<T(g+1)\), the element
\(wR_1\) has a generating expression of genus \(g\) in \(Q\).
\end{proposition}

\begin{proof}
The length formula, with the empty maximum taken as zero, is
Proposition~\ref{prop:genlength}. The order inequalities are
proved in Propositions~\ref{prop:binary} and~\ref{prop:odd}.
For \(h\ge3\), we have \(3^{h^2+1}>T(h)\) since
\(3>2^{3/2}\) and \(3(h^2+1)/2>h^2+2h-2\).
Apply the bounds with \(h=g+1\) and append identity pairs if needed.
\end{proof}

\subsection{The two lifting theorems}
For \(g\ge3\) we retain the generating condition at every stage.
The following statements specify the two stages of the lift.

\begin{theorem}\label{thm:solvable}
Let \(g\ge3\) and let \((G,w)\) be a minimal pair with
\(|G|<T(g+1)\). Every generating expression of genus \(g\) for
\(wR_1\) in \(G/R_1\) lifts, entry by entry, to a generating
expression for the image of \(w\) in \(G/G^{(\infty)}\).
\end{theorem}

\begin{theorem}\label{thm:general}
Under the same hypotheses, every generating expression of genus
\(g\) for the image of \(w\) in \(G/G^{(\infty)}\) lifts, entry
by entry, to a generating expression for \(w\) in \(G\).
\end{theorem}

Theorem~\ref{thm:solvable} is proved in Section~\ref{sec:assembly}.
When lifting through \(R_i/R_{i+1}\), the nilpotent normal subgroup
\(R_{i-1}/R_i\) of the current quotient controls the extensions by
simple modules. Inside \(G^{(\infty)}\) this splitting argument
may fail. We prove Theorem~\ref{thm:general} in
Section~\ref{sec:perfect} by choosing between two steps, one for
perfect central extensions of nonabelian chief factors and one
for nilpotent sections.

\subsection{The special case of two pairs}

Here it matters that we can change the expression in the quotient.
We collect the results used in this case to make clear how the
small-order analysis enters the proof.

\begin{theorem}\label{thm:two}
If \(|G|<8192\), every element of \(G'\) is a product of two
commutators in \(G\).
\end{theorem}

\begin{proof}
Suppose otherwise. Choose a counterexample \(G\) of least order
and \(w\in G'\) of length greater than two. If \(w\in M'\) for
some proper \(M<G\), two commutators in \(M\) already suffice.
Hence \eqref{eq:minimal} holds.

If \(G\) is nonsolvable, \(K=G^{(\infty)}\ne1\). The image \(wK\)
has length at most two in \(G/K\) by minimality of \(|G|\).
Proposition~\ref{prop:small-perfect} lifts such an expression
when \(|K|\le1365\), using a character estimate for small perfect
groups. When \(|K|\ge1366\), the quotient has order at most
five, so \(G'=K\), and the proposition gives two commutators
inside \(K\) itself.

Now suppose \(G\) is solvable. If \(R_2=1\), then \(R_1\) is
nilpotent. Proposition~\ref{prop:nilquot} gives a generating
expression of genus two for \(wR_1\) in \(G/R_1\).
Theorem~\ref{thm:residual} gives \(\cl_G(w)\le2\).
If \(R_2\ne1\), minimality of \(|G|\) gives a two-pair expression
in \(G/R_2\). Theorem~\ref{thm:second} allows us to choose one that
generates \(G/R_2\). Proposition~\ref{prop:higher} lifts it to \(G\).
All cases contradict the choice of \(w\).
\end{proof}

The proof for two pairs uses Parts~\ref{part:methods}, \ref{part:nil}
and~\ref{part:two}, together with the common structural reduction
of Section~\ref{sec:layers} and the computation in
Appendix~\ref{app:perfect}. The order estimates for the individual
blocks in the rest of Part~\ref{part:solv} are needed only for
\(g\ge3\).

\begin{proof}[Proof of Theorem~\ref{thm:main}]
The cases \(h=1,2\) were explained in Section~\ref{sec:intro}.
For \(h\ge3\), Proposition~\ref{prop:construction} and
Corollary~\ref{cor:one-missed} give the asserted example of width
\(h\) at order \(T(h)\). For \(h=3\), the lower bound
on the order follows from Theorem~\ref{thm:two}.

Suppose \(h\ge4\), put \(g=h-1\), and let \(|X|<T(h)\). For each
\(w\in X'\) choose a minimal pair \((G,w)\) with \(G\le X\).
Proposition~\ref{prop:nilquot} and Theorems~\ref{thm:solvable}
and~\ref{thm:general}, applied in this order, give a generating
expression for \(w\) of genus \(g\) in \(G\). Thus
\(\cl_X(w)\le g\), so \(\lambda(X)<h\).

Finally, for \(h\ge3\), a group of order \(T(h)\) is a \(2\)-group.
If it has width at least \(h\), the nilpotent equality case of
\cite[Theorem~1.2]{Ng}, proved here in
Corollary~\ref{cor:nil-equality}, gives class three.
\end{proof}
\section{Variation of the boundary and generating length}\label{sec:lifting}

When lifting a generating expression from a quotient, we prescribe the
coset of each entry and ask how far the boundary can vary. For an
abelian kernel the answer depends only on the action of the entries by
conjugation. We first compute this variation and then iterate it to
determine the generating length in nilpotent quotients.

\subsection{Variation over an abelian kernel}

\begin{lemma}\label{lem:variation}
Let \(A\lhd G\) be abelian. Suppose the entries of
\(\mathbf t=(x_1,y_1,\ldots,x_g,y_g)\) generate \(G/A\) after projection.
Then the map
\[
 \begin{aligned}
 D_{\mathbf t}\colon A^{2g}&\longrightarrow [G,A],\\
 (u_i,v_i)_{i=1}^g&\longmapsto
 W_g\bigl((u_i x_i,v_i y_i)_{i=1}^g\bigr)W_g(\mathbf t)^{-1}
 \end{aligned}
\]
is a surjective homomorphism. Every value has
\(\lvert A\rvert^{2g}/\lvert [G,A]\rvert\) preimages. It suffices that
the actions of the entries on \(A\) generate the image of \(G\) in
\(\Aut(A)\).
\end{lemma}

\begin{proof}
For a single pair write \(c=[x,y]\), \(s=xyx^{-1}\) and \(t=cx^{-1}\).
In any group we have
\begin{equation}\label{eq:lift-defect}
 [ux,vy]c^{-1}=u\,{}^x v\,{}^s(u^{-1})\,{}^c(v^{-1}).
\end{equation}
Use subscripts for the successive pairs and let \(P_i=c_1\cdots c_{i-1}\).
In the full product the change in the \(i\)-th commutator is conjugated
by \(P_i\) on moving it to the left. Writing \(A\) additively and letting
group elements act by conjugation gives
\begin{equation}\label{eq:lift-variation}
 D_{\mathbf t}((u_i,v_i)_i)
 =\sum_{i=1}^g P_i\bigl((1-s_i)u_i+(1-t_i)x_i v_i\bigr).
\end{equation}
In particular the map is additive, and \eqref{eq:lift-variation} shows
that it commutes with the diagonal action of \(\End_G(A)\). Its image
is the sum of the subgroups \((1-z)A\) for
\[
 z=P_i s_i P_i^{-1},\quad P_i t_i P_i^{-1}
 \qquad (1\le i\le g).
\]
These elements generate the same subgroup as the entries of \(\mathbf t\).
Indeed \(t^{-1}s=xy\) and \(s^{-1}t^{-1}s=x\), and \(P_i\) belongs to
the subgroup generated by the earlier pairs. Now
\(1-zz'=(1-z)z'+(1-z')\) and \(1-z^{-1}=-(1-z)z^{-1}\), so the sum is
unchanged on passing to the group generated by the indicated actions.
It is therefore \([G,A]\). The fiber size follows by counting the kernel.
\end{proof}

\begin{corollary}\label{cor:variation}
Let \(L\lhd G\), and suppose that \(\mathbf t\) projects to a generating
tuple in \(G/L\). If \(w W_g(\mathbf t)^{-1}\in [G,L]\), the entries can
be changed in their \(L\)-cosets to give boundary \(w\) modulo \(L'\).
\end{corollary}

\begin{proof}
Apply Lemma~\ref{lem:variation} to \(L/L'\) in \(G/L'\).
\end{proof}

\subsection{Successive corrections}

For a normal subgroup \(F\) of \(G\), changing entries in their
\(F\)-cosets preserves the boundary modulo \([G,F]\), since \(F/[G,F]\)
is central in \(G/[G,F]\). The next criterion makes this the only
restriction. We write \(\Phi(G)\) for the intersection of the maximal
subgroups of \(G\).

\begin{lemma}\label{lem:filtered-lifts}
Suppose that \(F\le\Phi(G)\) has a series
\[
 F=F_0\ge F_1\ge\cdots\ge F_m=1
\]
of normal subgroups of \(G\) such that \(F_i'\le [G,F_{i+1}]\) for
\(0\le i<m\). Put \(N=[G,F]\). If \(\mathbf t\) projects to a generating
tuple in \(G/F\), all lifts of that projection generate \(G\), and
their boundaries fill \(N W_g(\mathbf t)\), each value occurring
\(\lvert F\rvert^{2g}/\lvert N\rvert\) times. Consequently
\[
 b_G(w)=b_{G/N}(wN)\qquad(w\in G').
\]
\end{lemma}

\begin{proof}
Every lift generates \(G\), since a maximal subgroup containing its
entries would contain \(F\) as well. Write \(N_i=[G,F_i]\) and fix
\(w\in N W_g(\mathbf t)\). A tuple modulo \(F_i\) is admissible if it
projects to the given tuple modulo \(F\) and has boundary \(w\) modulo
\(N_i\). This condition is independent of representatives by centrality
of \(F_i/N_i\) in \(G/N_i\).

Given an admissible tuple modulo \(F_i\), choose representatives in
\(G\). As these representatives generate \(G\), their images generate
\(G/F_i\). In \(G/N_{i+1}\) the subgroup \(F_i/N_{i+1}\) is abelian by
hypothesis. Lemma~\ref{lem:variation} gives a surjective variation map
onto \(N_i/N_{i+1}\). As \(F_{i+1}/N_{i+1}\) is central, this map
factors through \((F_i/F_{i+1})^{2g}\). Hence the number of admissible
refinements modulo \(F_{i+1}\) is
\[
 \frac{\lvert F_i/F_{i+1}\rvert^{2g}}{\lvert N_i/N_{i+1}\rvert}.
\]
Multiplying from \(i=0\) to \(m-1\) proves the count.

Projection to \(G/N\) gives \(b_{G/N}(wN)\le b_G(w)\). For the reverse
inequality take a generating expression for \(wN\) and project its
entries further to \(G/F\). All representatives of this last tuple
have boundary \(w\) modulo \(N\), so the count gives a generating lift
with boundary \(w\). The prescribed entries in this argument are those
in \(G/F\). The entries in \(G/N\) may change.
\end{proof}

We now extend the lifting lemma for \(p\)-groups
\cite[Lemma~2.2]{Ng} to nilpotent normal subgroups of arbitrary
finite groups.

\begin{lemma}\label{lem:nil-lift}
Let \(R\lhd G\) be nilpotent, with \(G\) arbitrary. Then
\(F=\Phi(R)\) satisfies the hypotheses of Lemma~\ref{lem:filtered-lifts}.
In particular, for any generating tuple in \(G/F\) the possible
boundaries of its lifts form one coset of \([G,F]\), and
\[
 b_G(w)=b_{G/[G,F]}(w[G,F])\qquad(w\in G').
\]
\end{lemma}

\begin{proof}
The subgroup \(F\) is characteristic in \(R\). If \(H\le G\) and
\(HF=G\), then \((H\cap R)F=R\), whence \(H\cap R=R\) and \(H=G\).
Thus \(F\le\Phi(G)\).

For each Sylow subgroup \(R_p\) of \(R\) set
\[
 L_{p,1}=R_p,\qquad L_{p,j+1}=L_{p,j}^{\,p}[R_p,L_{p,j}],
 \qquad L_j=\prod_p L_{p,j}.
\]
Here the superscript \(p\) denotes the subgroup generated by
\(p\)-th powers. All the \(L_{p,j}\) are characteristic in \(R\)
and hence normal in \(G\). We have \(L_2=F\). Indeed each
maximal subgroup of a finite \(p\)-group is normal of index \(p\), as
one sees by factoring out a central subgroup of order \(p\) if it is
contained in the maximal subgroup, and adjoining it otherwise.
Thus \(\Phi(R_p)=R_p^p R_p'\), since the quotient by the right side
is elementary abelian and its hyperplanes intersect trivially.
Every subgroup of \(\prod_p R_p\) is the product of its intersections
with the factors, as the primary components of each element are powers
of it. The formula for \(L_2\) follows. The series ends at \(1\).
For \(L_{p,j}\ne1\), choose a proper subgroup \(K<L_{p,j}\) maximal
among those normal in \(R_p\). The minimal normal subgroup \(L_{p,j}/K\)
of \(R_p/K\) meets the center nontrivially by the class equation,
so is central of order \(p\). Hence \(L_{p,j+1}\le K\).

For \(j\ge2\) we claim that
\[
 L_j'\le [R,L_{j+1}]\le [G,L_{j+1}].
\]
Work in a single Sylow factor modulo \([R_p,L_{p,j+1}]\). For fixed
\(u\in L_{p,j}\) the map \(x\mapsto[x,u]\) on \(R_p\) has central
values and is a homomorphism. Its image has exponent dividing \(p\),
since \([x,u]^p=[x,u^p]=1\) in this quotient. It kills
\(R_p^pR_p'\), which contains \(L_{p,j}\). This proves the claim
and gives the desired series starting at \(L_2\).
\end{proof}

\subsection{The rank formula}

Let \(P\) be a \(p\)-group. Write \(F=\Phi(P)\), \(N=[P,F]\),
\(V=P/F\) and \(d=\dim_{\F_p}V\). In \(P/N\) the commutator subgroup
is central and \([x,y]^p=[x^p,y]=1\). Thus commutation induces a
surjective linear map
\[
 \pi\colon\Lambda^2 V\longrightarrow P'/N,\qquad
 \bar x\wedge\bar y\longmapsto [x,y]N .
\]
For \(u\in P'\) put
\[
 \mathcal A=\pi^{-1}(uN),\qquad
 2r=\max_{\omega\in\mathcal A}\rank\omega ,
\]
where a bivector \(\omega\) is viewed as an alternating form on \(V^*\).
We recall the generating length formula of
\cite[Lemma~2.1 and Proposition~2.3]{Ng} and its consequence for
nilpotent groups.

\begin{proposition}\label{prop:genlength}
With this notation \(b_P(u)=d-r\). For a nilpotent group
\(Q=\prod_p Q_p\) with Sylow factors \(Q_p\) and \(v=(v_p)_p\in Q'\),
\[
 b_Q(v)=\max_p b_{Q_p}(v_p),
\]
where the empty maximum is zero.
\end{proposition}

\begin{proof}
Suppose \(\omega=\sum_{i=1}^g a_i\wedge b_i\) has rank \(2j\) and
the \(2g\) vectors span \(V\). Let \(X\) have columns \(a_1,b_1,\ldots,
a_g,b_g\) in a basis of \(V\). The matrix of the form on \(V^*\) is
\(X J X^{\mathsf T}\), where \(J\) is the direct sum of \(g\) copies of
\(\left(\begin{smallmatrix}0&1\\-1&0\end{smallmatrix}\right)\).
Since \(J X^{\mathsf T}\) has rank \(d\) and \(\dim\ker X=2g-d\),
\[
 2j\ge d-(2g-d),\qquad g\ge d-j.
\]
Conversely, splitting off nonsingular planes in \(V^*\) until the
remaining form is zero gives a dual basis \(e_1,\ldots,e_d\) of \(V\)
with \(\omega=\sum_{i=1}^j e_{2i-1}\wedge e_{2i}\). Appending the
pairs \((e_k,0)\) for \(k>2j\) gives a spanning decomposition with
exactly \(d-j\) pairs.

Every generating expression for \(u\) projects to a spanning
decomposition of some \(\omega\in\mathcal A\), so needs at least
\(d-r\) pairs. Choose an element of rank \(2r\) in \(\mathcal A\)
and lift a spanning decomposition of length \(d-r\) to \(P\).
The boundary is \(u\) modulo \(N\). Lemma~\ref{lem:nil-lift} with
\(R=G=P\) corrects it to \(u\) while preserving all entries modulo
\(F\), proving equality.

Projection to the Sylow factors gives the lower bound on \(b_Q(v)\).
Pad shortest generating expressions in the factors by pairs \((1,1)\)
to a common length equal to the maximum, and combine corresponding
entries. Their subgroup surjects onto every \(Q_p\), so its order is
divisible by the product of the pairwise coprime orders \(\lvert Q_p\rvert\).
Thus the tuple generates \(Q\).
\end{proof}

In particular, for \(Q=G/\gamma_\infty(G)\), the factor \(P=Q_p\)
is the largest \(p\)-group quotient of \(G\). Indeed any map to a
\(p\)-group kills \(\gamma_\infty(G)\) and then all the other Sylow
factors. Writing \(w_p\) for the image of \(w\in G'\) and
\(\ell_p=b_P(w_p)\), we obtain
\[
 \max_p \ell_p=b_Q(w\gamma_\infty(G))\le b_G(w).
\]
Under \eqref{eq:minimal} the right side is \(\cl_G(w)\). The use of
generating length in \(P\) is essential even when \(w_p=1\).
\section{Two Frattini lifting criteria}\label{sec:frattini}

\subsection{A coprime action}
For solvable \(G\), the criterion of Lemma~\ref{lem:filtered-lifts}
holds along any chief series below \(\Phi(G)\). The key point is that
a nonzero commutator pairing on one of the chief factors would give a
quotient \(J\) of \(G\) in which a proper subgroup supplements \(\Phi(J)\).
We first give the splitting argument used to find the supplement.

\begin{lemma}\label{lem:coprime-splitting}
Let \(V\) be an \(\F_p H\)-module. Suppose that \(H\) has a normal
\(p'\)-subgroup \(D\) with \(V^D=0\). Every extension of \(H\) by \(V\)
inducing this action splits, and all complements to \(V\) are conjugate
by \(V\). In particular \(H^1(H,V)=0\).
\end{lemma}

\begin{proof}
Let \(J\) be such an extension and \(Y\) the preimage of \(D\) in \(J\).
Choose a set-theoretic section \(s\colon D\to Y\) of \(Y\to D\)
and write
\(s(x)s(y)=c(x,y)s(xy)\) with \(c(x,y)\in V\). Associativity gives
\[
 c(x,y)+c(xy,z)=x c(y,z)+c(x,yz).
\]
Averaging over \(z\in D\) yields
\[
 c(x,y)=b(x)+x b(y)-b(xy),\qquad
 b(x)=\lvert D\rvert^{-1}\sum_{z\in D}c(x,z).
\]
Replacing \(s(x)\) by \((-b(x))s(x)\) therefore gives a homomorphic
section. Two homomorphic sections differ by left multiplication by
\(t(x)\in V\), where \(t(xz)=t(x)+x t(z)\). Averaging this identity
over \(z\) gives \(t(x)=u-xu\) for \(u=\lvert D\rvert^{-1}\sum_z t(z)\).
Thus the two sections are conjugate by \(u\).

Choose a complement \(D_0\) to \(V\) in \(Y\). Since \(Y\lhd J\),
each \(J\)-conjugate of \(D_0\) is a \(V\)-conjugate, and hence
\(J=V N_J(D_0)\). Any element of \(V\) normalizing \(D_0\) centralizes
it, as \(D_0\to D\) is injective. Thus
\(V\cap N_J(D_0)=V^D=0\), and \(N_J(D_0)\) is a complement in \(J\).
Conversely every complement in \(J\) normalizes its intersection with
\(Y\), which is a complement in \(Y\). It therefore equals the
normalizer of that intersection, proving conjugacy in \(J\).
In \(V\rtimes H\) the graph of a crossed homomorphism is a complement.
Conjugacy to \(H\) says that the crossed homomorphism is principal,
giving \(H^1(H,V)=0\).
\end{proof}

\subsection{The solvable case}
\begin{theorem}\label{thm:frattini}
Let \(G\) be solvable and let \(F\lhd G\) satisfy \(F\le\Phi(G)\).
For every series \(F=F_0>F_1>\cdots>F_m=1\) of normal subgroups
of \(G\) with \(F_i/F_{i+1}\) a chief factor of \(G\), one has
\[
 F_i'\le [G,F_{i+1}]\qquad(0\le i<m).
\]
Put \(N=[G,F]\). For every tuple \(\mathbf t\) generating \(G/F\)
after projection, the boundaries of the lifts from \(G/F\) fill
\(N W_g(\mathbf t)\), each value occurring
\(\lvert F\rvert^{2g}/\lvert N\rvert\) times. All these lifts
generate \(G\), and \(b_G(w)=b_{G/N}(wN)\) for \(w\in G'\).
When \(F=\Phi(G)\), one has \(\Phi(G/N)=F/N\le Z(G/N)\).
\end{theorem}

\begin{proof}
Under an epimorphism the image of the Frattini subgroup lies in the
Frattini subgroup of the target, by pulling back maximal subgroups.
Equality holds if the kernel lies in the Frattini subgroup of the
source, since then every maximal subgroup contains the kernel.

Fix \(i\) and work in \(X=G/[G,F_{i+1}]\). Denote the images of
\(F_i,F_{i+1}\) by \(A,B\), respectively. Then
\[
 B\le Z(X),\qquad A\le\Phi(X),\qquad V=A/B\simeq F_i/F_{i+1}.
\]
A minimal normal subgroup of a solvable group is abelian by considering
its derived subgroup, and elementary abelian by taking the subgroup
killed by a prime dividing its order. Thus \(V\) is an irreducible
\(\F_p X\)-module for some prime \(p\). Our goal is \(A'=1\).

Assume \(A'\ne1\). Since \(A'\le B\le Z(X)\) and \(A^p\le B\),
we have \([a,b]^p=[a^p,b]=1\) for \(a,b\in A\). Let
\(B[p]=\{z\in B:z^p=1\}\) and choose a linear functional
\(\lambda\colon B[p]\to\F_p\) nonzero on some commutator in \(A\).
The alternating form
\[
 (aB,bB)\longmapsto\lambda([a,b])
\]
on \(V\) is well defined by centrality of \(B\) and is \(X\)-invariant.
Its radical is a proper submodule, hence zero. In particular
\(\dim_{\F_p}V\ge2\), so the irreducible action of \(X\) is nontrivial.

Let \(J\) and \(K\) be the images of \(X\) on \(A\) and \(V\),
respectively, and put \(L=\ker(J\to K)\). The image of \(A\) in
\(J\) is \(\Inn(A)\). As \(A\le\Phi(X)\) and \(V\) is abelian,
\[
 \Inn(A)\le\Phi(J)\cap L .
\]
Every element of \(J\) fixes \(B\) pointwise. We have an embedding
\[
 L\longrightarrow\Hom_{\F_p}(V,B[p]),\qquad
 \sigma\longmapsto\bigl(aB\longmapsto\sigma(a)a^{-1}\bigr).
\]
Indeed the difference belongs to \(B\), is independent of the lift
\(a\), and is multiplicative in \(a\) by centrality. It factors through
\(V\), so its values have order dividing \(p\). Composition in \(L\)
adds the maps, and only the identity gives the zero map. Thus \(L\)
is elementary abelian. Conjugation by \(J\) acts on the maps by
precomposition with the inverse action on \(V\), making the embedding
\(K\)-equivariant.

Choose a minimal nontrivial normal subgroup \(D\) of \(K\).
As \(K\) is solvable, \(D\) is elementary abelian. If it were a
\(p\)-group, orbit counting on \(V\) would give \(V^D\ne0\), hence
\(V^D=V\) by normality and irreducibility. This contradicts faithfulness
of \(K\). Thus \(D\) is a \(p'\)-group and \([D,V]=V\), since the
latter commutator submodule is nonzero and \(K\)-invariant.
Every \(D\)-fixed map \(V\to B[p]\) vanishes on \([D,V]\), so \(L^D=0\).
Lemma~\ref{lem:coprime-splitting} gives \(J=L\rtimes C\) for a
complement \(C\).

Composing the embedding with \(\lambda\) on values gives a \(K\)-map
\(L\to V^\vee=\Hom_{\F_p}(V,\F_p)\), where \(K\) acts by the
contragredient representation. On \(\Inn(A)\) it sends conjugation by \(a\) to
\(bB\mapsto\lambda([a,b])\). Nondegeneracy makes this restriction
surjective. Hence the kernel \(L_0\) is proper in \(L\) and
\(L=L_0\Inn(A)\). The proper subgroup \(L_0\rtimes C\) of \(J\)
supplements \(\Inn(A)\), contradicting \(\Inn(A)\le\Phi(J)\).

We conclude that \(A'=1\) for every \(i\). This proves the inclusions,
so Lemma~\ref{lem:filtered-lifts} gives the count and the equality of
generating lengths. The final assertion follows from the Frattini
image property above and centrality of \(F/N\).
\end{proof}

\subsection{The module radical of a nilpotent normal subgroup}
Inside the perfect residual we will encounter nilpotent normal
subgroups of groups that may be nonsolvable. For the corresponding
lift it will suffice to vary the entries in a particular subgroup
of the Frattini subgroup.

\begin{lemma}\label{lem:module-radical}
Let \(R\lhd B\) be nilpotent, and let \(J\) be the intersection
of the kernels of the \(B\)-equivariant homomorphisms from \(R\)
onto simple modules over prime fields, including the trivial modules.
Every such map kills \(\Phi(R)\). Thus \(J/\Phi(R)\) is the product
of the module radicals of the primary components of \(R/\Phi(R)\),
each taken over its own prime field. Then \(J\le\Phi(B)\). For \(g\ge1\), if
\(\mathbf t\in B^{2g}\) projects to a generating tuple in \(B/J\),
all lifts of that projection generate \(B\) and their boundaries
fill the coset \([B,J]W_g(\mathbf t)\).
\end{lemma}

\begin{proof}
If a maximal subgroup \(M\) of \(B\) does not contain \(J\), then \(B=MJ\)
and \(R=(M\cap R)J\). The image of \(M\cap R\) in \(R/\Phi(R)\)
is a \(B\)-submodule, since \(M\) normalizes it and \(J\le R\)
acts trivially on this abelian quotient. A proper submodule would
lie in a maximal one, which also contains \(J/\Phi(R)\). Thus
\(M\cap R\) maps onto \(R/\Phi(R)\), forcing \(R\le M\), a
contradiction.

Take a chief series of \(B\) below \(J\). For successive terms
\(P>P_1\) we show \(P'\le [B,P_1]\). Write \(V=P/P_1\).
Since \(R\) is nilpotent, \(V\) meets the center of \(R/P_1\)
nontrivially. This intersection is normal in \(B/P_1\), so
\([R,P]\le P_1\). In particular \(V\) is a simple
\(\F_p B\)-module for some \(p\).

In \(B/[B,P_1]\) the subgroup \(C=P_1/[B,P_1]\) is central.
Commutation gives a \(B\)-equivariant homomorphism
\[
 R\longrightarrow\Hom_{\F_p}(V,C[p]),\qquad
 r\longmapsto\bigl(yP_1\longmapsto[r,y][B,P_1]\bigr),
\]
where \(C[p]\) denotes the subgroup killed by \(p\). Indeed the
commutators are central in this quotient, so the pairing is
additive in each variable and the second variable factors through
\(V\). The target is elementary abelian, so the map kills
\(\Phi(R)\). If \(P'\nleq[B,P_1]\), some linear functional on
\(C[p]\) is nonzero on a commutator from \(P\). Composing gives
a \(B\)-map \(R/\Phi(R)\to V^\vee\) nonzero on the image of \(P\).
Since \(V^\vee\) is simple, its kernel must contain
\(J/\Phi(R)\), contradicting \(P\le J\).

The series therefore satisfies Lemma~\ref{lem:filtered-lifts},
which gives the asserted boundary coset with the entries fixed
modulo \(J\).
\end{proof}
\section{A relative Frobenius formula}\label{sec:relative}

For a general normal subgroup \(N\) we count lifts of a prescribed
tuple by averaging over \(N\). In positive genus, boundary \(1\)
gives the closed surface lifting problem of Turaev
\cite[Theorem~1.1 and Corollary~1.3]{Turaev09}. For arbitrary
boundary \(w\) and genus \(k>0\), the prescribed tuple defines a map
from the free group \(F_{2k}\) to \(G/N\). In
\cite[\S5.1, formula~(16)]{Turaev10} take the pullback
\(F_{2k}\times_{G/N}G\to F_{2k}\), the identity base map and the
boundary lift \((W_k,w)\), where \(W_k\) denotes the boundary word.
The peripheral subgroup projects injectively. The count in
\cite[Lemma~5.1]{Turaev10} is \(\lvert N\rvert\) times the count
with boundary exactly \(w\), since for each choice of boundary
conjugator one can undo that conjugation on the whole lift.

We give a direct character calculation to keep track of the phase at a
specified boundary element. Generation in the quotient eliminates characters
moved by conjugation. For those that remain, appending identity pairs
in the quotient changes only the powers of the character degrees.

\begin{lemma}\label{lem:relative}
Let \(N\lhd G\) and \(w\in G\). Fix \(b\) pairs in \(G/N\) whose entries
generate \(G/N\) and whose boundary is \(wN\). For \(k\ge b\), append
\(k-b\) pairs \((1,1)\) in \(G/N\) and lift all \(2k\) entries
independently and uniformly to \(G\). Write \(W_k\) for the resulting
boundary. With \(d_\theta=\theta(1)\), we have
\begin{equation}\label{eq:relative-formula}
 \lvert N\rvert\Pr(W_k=w)
 =\sum_{\theta\in\Irr(N)^G} a_\theta d_\theta^{-2k},
 \qquad a_1=1,\quad \lvert a_\theta\rvert\le d_\theta^2 ,
\end{equation}
where the coefficients \(a_\theta\) are independent of \(k\).

More precisely, let \(\rho\) be a unitary representation affording
\(\theta\in\Irr(N)^G\), put \(d=d_\theta\), and choose unitary
intertwiners \(U_x\) satisfying
\[
 U_x\rho(n)U_x^{-1}=\rho({}^x n),\qquad
 U_1=I,\qquad U_{nx}=\rho(n)U_x \quad(n\in N,\ x\in G).
\]
For any representatives \((x_i,y_i)_{i=1}^b\) of the prescribed
pairs, set
\[
 c=\prod_{i=1}^b[x_i,y_i],\qquad
 B_\theta=\prod_{i=1}^b[U_{x_i},U_{y_i}].
\]
Then for a scalar \(\zeta_\theta\) of modulus one,
\begin{equation}\label{eq:relative-coefficient}
 a_\theta
 = d\,\tr\bigl(B_\theta^{-1}\rho(cw^{-1})\bigr)
 = \zeta_\theta d\,\overline{\tr(U_w)}.
\end{equation}
In particular, \(a_\theta\ne0\) exactly when \(\tr(U_w)\ne0\).
If \(\rho\) extends to \(G\) and \(w=1\), then \(a_\theta=d^2\).
\end{lemma}

\begin{proof}
Since \(W_k w^{-1}\in N\), the regular character of \(N\) gives
\[
 \lvert N\rvert\Pr(W_k=w)
 = \sum_{\theta\in\Irr(N)}d_\theta\,\mathbb E\,\theta(W_k w^{-1}).
\]
For each \(\theta\in\Irr(N)\) choose a unitary representation
\(\rho\) affording it, by averaging a Hermitian inner product over \(N\).
Use the specified representatives for the first \(b\) pairs and
\(x_i=y_i=1\) for \(i>b\). Write the random lifts as
\(u_i x_i,v_i y_i\) and put
\[
 c_i=[x_i,y_i],\quad s_i=x_i y_i x_i^{-1},\quad
 t_i=c_i x_i^{-1},\quad P_i=c_1\cdots c_{i-1}.
\]
From \eqref{eq:lift-defect} we obtain the ordered product
\[
 W_k w^{-1}=
 \left(\prod_{i=1}^k {}^{P_i}
  \bigl(u_i\,{}^{x_i}v_i\,{}^{s_i}(u_i^{-1})\,{}^{c_i}(v_i^{-1})\bigr)
 \right)c w^{-1}.
\]
The factors indexed by \(i\) are independent, so the expectation
of their product under \(\rho\) is the product of their matrix expectations.

For \(z\in G\) write \(\rho_z(n)=\rho({}^z n)\). In the \(i\)-th
matrix expectation, averaging over \(u_i\) with \(v_i\) fixed gives
zero unless \(\rho_{P_i}\) and \(\rho_{P_i s_i}\) are equivalent.
Indeed for irreducibles \(\sigma,\tau\) of \(N\) and any matrix \(A\)
of suitable size, the average of \(\sigma(u)A\tau(u)^{-1}\) intertwines
\(\tau\) and \(\sigma\), so vanishes for inequivalent representations.
Averaging first over \(v_i\) likewise requires
\(\rho_{P_i x_i}\simeq\rho_{P_i c_i}\). By precomposing the first
equivalence with conjugation by \(P_i^{-1}\) and the second with
conjugation by \((P_i x_i)^{-1}\), we see that \(\theta\) must be fixed
by both \(P_i s_i P_i^{-1}\) and \(P_i t_i P_i^{-1}\). As in the proof
of Lemma~\ref{lem:variation}, these elements generate the subgroup
generated by all \(x_i,y_i\). Together with \(N\) they generate \(G\),
and \(N\) fixes every character of \(N\). Thus only
\(\theta\in\Irr(N)^G\) can contribute.

For such a \(\theta\), choose unitary intertwiners on representatives
of the cosets of \(N\), taking \(U_1=I\), and extend by
\(U_{nx}=\rho(n)U_x\). Indeed \(\rho_x\simeq\rho\), and for any
intertwining isomorphism \(T\) the operator \(T^*T\) is scalar by
Schur's lemma, so \(T\) is unitary after rescaling. Again by Schur's
lemma,
\[
 U_x U_y=\alpha(xN,yN)U_{xy}
\]
for a scalar of modulus one. Indeed replacing \(x,y\) by \(nx,my\)
multiplies both sides on the left by \(\rho(n\,{}^x m)\), proving the
dependence on cosets alone. The scalar is one if either argument is
the identity coset.

Set \(B_{\mathrm{rand}}=\prod_{i=1}^k[U_{u_i x_i},U_{v_i y_i}]\).
Applying the multiplication rule, and using
\(U_x^{-1}=\alpha(xN,x^{-1}N)^{-1}U_{x^{-1}}\), gives
\[
 \rho(W_k w^{-1})=\zeta_\theta B_{\mathrm{rand}} U_w^{-1}.
\]
The scalar depends only on the cosets in the word, and appending pairs
of identity cosets leaves it unchanged. Taking all \(u_i=v_i=1\)
therefore gives
\[
 \zeta_\theta U_w^{-1}= B_\theta^{-1}\rho(cw^{-1}).
\]

It remains to average one commutator of matrices. Put
\(X=\rho(u)U_x\), \(Y=\rho(v)U_y\) for independent uniform \(u,v\in N\).
By Schur's lemma and invariance of trace,
\[
 \mathbb E_u\, X Y X^{-1}=d^{-1}\tr(Y)I.
\]
For the second average we have \(\mathbb E_v\,\tr(Y)Y^{-1}=I/d\).
Indeed \(\mathbb E_v\, Y A Y^{-1}=d^{-1}\tr(A)I\) by the same argument.
Taking matrix units for \(A\) gives the orthogonality relation
\[
 \mathbb E_v\,Y_{ij}\overline{Y_{rs}}
   =d^{-1}\delta_{ir}\delta_{js}.
\]
Sum with \(i=j\) and use unitarity of \(Y\). Thus
\(\mathbb E([X,Y])=I/d^2\), so independence yields
\(\mathbb E B_{\mathrm{rand}}=d^{-2k}I\). Taking traces and using the regular
character identity proves \eqref{eq:relative-formula} and
\eqref{eq:relative-coefficient}. The bound follows from unitarity.
For the trivial character one may take all \(U_x=1\). If \(\rho\)
extends to \(G\), we can take the extending matrices for \(U_x\).
Indeed an invariant Hermitian inner product obtained by averaging over
\(G\) is proportional to the original one by irreducibility on \(N\).
For this choice \(\zeta_\theta=1\), giving \(a_\theta=d^2\) at \(w=1\).
\end{proof}

The invariant linear characters of \(N\) are exactly the characters
of \(N/[G,N]\). If some choice of representatives has boundary \(w\)
modulo \([G,N]\), all choices do, since \(N/[G,N]\) is central in
\(G/[G,N]\). Every such linear character then contributes one to
\eqref{eq:relative-formula}. When \(N=[G,N]\) the only invariant linear
character is the trivial one.

\part{The largest nilpotent quotient}\label{part:nil}
\section{Flags in the union of radicals}\label{sec:alternating}

The fiber in Proposition~\ref{prop:genlength} is an affine family of
alternating forms on \(V^*\). A nonzero vector in the radical of one
of these forms specifies a hyperplane of \(V\) in which we can
realize the corresponding bivector. We will count such vectors along
a flag. To obtain a simultaneous realization inside several
hyperplanes, we will choose an initial segment of the flag in the
radical of a \emph{single} form.

Let \(Y\) be a finite-dimensional space over \(k=\F_q\). Write \(\Alt(Y)\) for
the space of bilinear forms \(A\) on \(Y\) with \(A(y,y)=0\) for
all \(y\). The rank is the codimension of
\(\rad A=\{y\in Y:A(y,-)=0\}\). It is even, by successively
splitting off nonsingular planes. Affine subspaces in this section
are translates of \(k\)-linear subspaces.

\subsection{The nonsingular case}

The dimension bound for nonsingular forms is due to de Seguins
Pazzis \cite[Theorem~3 of the preprint]{dSP} for \(q\ge 2r-1\)
and to Fedorov \cite[Theorem~1]{Fedorov} for all finite fields.
We give Fedorov's inverse evaluation argument in the form
of \cite[Appendix~A.1]{Ng}.

\begin{lemma}\label{lem:alt-rank}
Let \(\mathcal B\) be a nonempty affine subspace of \(\Alt(Y)\).
If \(\dim Y=2r\) and all members of \(\mathcal B\) are nonsingular,
then \(\dim\mathcal B\le r(r-1)\). In any dimension, if all members
have rank at least \(2a\), where \(a\ge0\), then
\(\codim_{\Alt(Y)}\mathcal B\ge a^2\).
\end{lemma}

\begin{proof}
In the nonsingular case we induct on \(r\), starting with the
immediate case \(r=0\). Let \(S\) be the translation space of
\(\mathcal B\). Fix \(0\ne y\in Y^*\) and put
\[
 J=\{u\in Y^*: y\wedge u\in S\},\qquad j=\dim J .
\]
For each \(A\in\mathcal B\) there is a unique \(x_A\) such that
\(A(x_A,-)=y\). We have \(y(x_A)=0\) and
\[
    (A+c\,y\wedge u)(x_A,-)=(1-cu(x_A))y
    \qquad (u\in J,\ c\in k).
\]
The left side is nonzero for every \(c\), so \(u(x_A)=0\).
Thus \(x_A\) belongs to \(J^\perp\setminus\{0\}\), a set of
strictly fewer than \(q^{2r-j}\) vectors. For some \(x\) the affine
fiber \(\mathcal B_x=\{A\in\mathcal B:A(x,-)=y\}\) has more than
\(q^{\dim\mathcal B-2r+j}\) elements. In particular,
\(\dim\mathcal B-\dim\mathcal B_x\le 2r-j-1\).

For every form in this fiber the orthogonal complement of
\(\ker y\) is \(kx\). Restriction therefore gives a nonsingular
family on \(\ker y/kx\). On the translation space of the fiber
the kernel of restriction is \(y\wedge J\). Indeed, extending a
basis of \(\ker y\) by one vector shows that every alternating
form vanishing on \(\ker y\times\ker y\) is \(y\wedge u\) for some
\(u\). Membership in \(S\) then gives \(u\in J\). Conversely,
\(x\in J^\perp\) and \(y\in J\), so every such \(y\wedge u\)
kills \(x\). This kernel has dimension \(j-1\), and induction gives
\[
 \dim\mathcal B\le(2r-j-1)+(j-1)+(r-1)(r-2)=r(r-1).
\]

For the second assertion take a form of minimum rank \(2r\) in
\(\mathcal B\) and let \(L\) be its radical. Intersect the family
with the subspace of forms killing \(L\), identified with
\(\Alt(Y/L)\). The intersection is nonempty and has codimension
in that subspace at most \(\codim_{\Alt(Y)}\mathcal B\), since the
same affine equations suffice. By minimality of the rank it consists
of nonsingular forms on \(Y/L\). Its codimension is therefore at least
\(\binom{2r}{2}-r(r-1)=r^2\ge a^2\).
\end{proof}

\subsection{Counting radical vectors}

For an integer \(n\ge0\) write \(b_q(n)=\lceil\log_q(n+1)\rceil\), the least
dimension of a \(k\)-space with at least \(n\) nonzero vectors.
For \(n>0\) this is \(1+\lfloor\log_q n\rfloor\), so
\(b_q(qn)=1+b_q(n)\). We extend the binary flag argument of
\cite[Lemma~5.2]{Ng} to arbitrary finite fields.

\begin{lemma}\label{lem:alt-flag}
Let \(\dim Y=2r+s\) with integers \(r,s\ge0\), and let \(\mathcal B\)
be a nonempty affine subspace of \(\Alt(Y)\) whose members have
rank at most \(2r\). The bound need not be attained. Put
\[
 D=\bigcup_{A\in\mathcal B}(\rad A\setminus\{0\}),\qquad
 m=\dim\gen{D}.
\]
There is a complete flag \(0=Y_0<Y_1<\cdots<Y_m=\gen{D}\)
such that \(Y_s\le\rad A\) for some \(A\in\mathcal B\), all
\(n_i=\ord{D\cap(Y_i\setminus Y_{i-1})}\) are positive, and
\begin{equation}\label{eq:alt-flag}
             \sum_{i=s+1}^{m} b_q(n_i)\ge\dim\mathcal B-r(r-1).
\end{equation}
For \(1\le i\le s\) we have \(n_i=q^i-q^{i-1}\) and \(b_q(n_i)=i\).
\end{lemma}

\begin{proof}
We induct on \(\dim Y\). Every radical has dimension at least
\(s\), so \(m\ge s\). If \(D=\varnothing\), we have \(s=0\)
and the assertion for the empty flag is Lemma~\ref{lem:alt-rank}.
This includes \(Y=0\).

For \(f\in D\) let \(\mathcal B_f\) be the affine subspace of
members killing \(f\). Passing to \(Y/kf\) preserves their ranks
and the dimension of the family. Define \(D_f,m_f\) there as
\(D,m\) above. To lift a flag in \(\gen{D_f}\), start with the line
\(kf\) and take inverse images of the successive subspaces.
All \(q\) lifts of any vector of \(D_f\) belong to the radical of
the same form in \(\mathcal B_f\). Thus the lifted flag lies in
\(\gen D\), and a layer with \(n>0\) vectors of \(D_f\) gives one
with at least \(qn\) vectors of \(D\), increasing its contribution
by at least one. Complete the flag by adjoining one vector of \(D\)
at a time. Each of the \(m-m_f-1\) new layers contributes at least
one.

Suppose \(s>0\). Choose \(f\) minimizing
\(a=\dim\mathcal B-\dim\mathcal B_f\). Counting incidences
between forms and nonzero vectors in their radicals gives
\[
 (q^s-1)\ord{\mathcal B}
 \le\sum_{u\in D}\ord{\mathcal B_u}
 \le(q^m-1)q^{-a}\ord{\mathcal B}.
\]
Hence \(q^m>q^a(q^s-1)\ge q^{a+s-1}\), which gives \(m-s\ge a\).
Apply induction to \(\mathcal B_f\) with parameters \(r,s-1\).
The distinguished \((s-1)\)-space lifts to an \(s\)-space in one
radical. Each of the \(m_f-s+1\) layers counted by induction gains
at least one, so the left side of \eqref{eq:alt-flag} is at least
\[
 \begin{aligned}
 &\dim\mathcal B_f-r(r-1)+(m_f-s+1)+(m-m_f-1)\\
 &\qquad=\dim\mathcal B-r(r-1)+m-s-a
 \ge\dim\mathcal B-r(r-1).
 \end{aligned}
\]

If \(s=0\) and \(D\ne\varnothing\), take any \(f\in D\).
Evaluation \(A\mapsto A(f,-)\) takes values in the annihilator
of \(kf\), so \(\dim\mathcal B_f\ge\dim\mathcal B-(2r-1)\).
In the odd dimension \(2r-1\) the rank is at most \(2r-2\).
Apply induction with parameters \(r-1,1\). Now all lifted layers
count, and the initial line together with just the terms counted
by induction gives at least
\[
         1+\dim\mathcal B_f-(r-1)(r-2)\ge\dim\mathcal B-r(r-1).
\]
In both cases every layer meets \(D\), and the assertion for
\(i\le s\) follows from the inclusion of \(Y_s\) in one radical.
\end{proof}
\section{Hyperplanes and the binary estimate}\label{sec:binary}

Let \((G,w)\) be a minimal pair. We seek a lower bound for
\(\ord G\) in terms of the generating length in the largest
\(p\)-group quotient \(P\) of \(G\). The image \(w_p\) of \(w\)
can lie in the derived subgroup of a maximal subgroup of \(P\).
Each such occurrence will give a factor of order prime to \(p\)
in \(\ord{G'}\). We first separate these factors for any prime
\(p\), then treat \(p=2\), where we need the sharpest estimate.

\subsection{The fiber and its hyperplanes}

Let \(\rho\colon G\to P\) be the quotient map and write
\[
 F=\Phi(P)=P^pP',\qquad N=[P,F],\qquad V=P/F,\qquad
 d=\dim_{\F_p}V.
\]
As in Proposition~\ref{prop:genlength}, let \(\pi\colon\Lambda^2 V\to P'/N\)
be induced by commutation. Put
\[
 \mathcal A=\pi^{-1}(w_pN),\qquad
 2r=\max_{\omega\in\mathcal A}\rank\omega,\qquad
 s=d-2r,\qquad \ell_p=b_P(w_p)=r+s.
\]
Since every expression for \(w\) generates \(G\), projection gives
\(\ell_p\le\cl_G(w)\). Set
\[
 t=\log_p\ord{F/P'},\qquad \Delta=\dim\mathcal A-r(r-1).
\]
The formula \(\log_p\ord{P'/N}=\binom d2-\dim\mathcal A\)
and \(d=2r+s=2\ell_p-s\) give
\begin{equation}\label{eq:nil-orders}
 \begin{aligned}
 \log_p\ord{P'}&=\ell_p^2-\Delta-\binom{s+1}{2}+\log_p\ord N,\\
 \log_p\ord P&=\log_p\ord{P'}+d+t .
 \end{aligned}
\end{equation}

For \(0\ne f\in V^*\), let \(H_f\) be the inverse image of
\(\ker f\) in \(P\) and \(M_f=\rho^{-1}(H_f)\). Define
\[
 D=\bigcup_{\omega\in\mathcal A}(\rad\omega\setminus\{0\}),
 \qquad m=\dim\gen D .
\]
For any \(U\le V^*\) we have
\(U\le\rad\omega\) precisely when \(\omega\in\Lambda^2 U^\perp\).
This follows by writing the matrix of \(\omega\) in a basis
extending a basis of \(U\). Since
\(\pi(\Lambda^2\ker f)=H_f'N/N\), we obtain
\begin{equation}\label{eq:nil-hyperplane}
                    f\in D\quad\Longleftrightarrow\quad
                    w_p\in H_f'N .
\end{equation}
The set \(D\) is a union of lines with their origins removed.
Call a line \(L=\gen f\) with \(f\in D\) \emph{external} if
\(w_p\in H_f'\), and \emph{internal} otherwise. These terms are
independent of the representative \(f\). For each external line put
\[
       U_L=(G'/M_f')_{p'},\qquad
       X_p=\prod_{L\ \mathrm{external}}\ord{U_L},
\]
where the subscript denotes the subgroup of elements of order
prime to \(p\) in the finite abelian group \(G'/M_f'\).

\subsection{Separating the external lines}

Let \(H\) be a normal subgroup of index \(p\) in a finite group
\(K\). On the additive group
\(A=H/H'\) let \(\tau\) be conjugation by a lift of a generator
of \(K/H\), and put \(\delta=\tau-1\). Then
\begin{equation}\label{eq:nil-action}
 B=K'/H'=\delta A,\qquad
 (1+\tau+\cdots+\tau^{p-1})B=0,\qquad pB\le\delta B .
\end{equation}
Indeed, commutators of the lift with \(H\) give \(\delta A\).
This image is \(\tau\)-invariant and hence normal in \(K/H'\),
and the quotient by it is abelian.
The second assertion follows from \(\tau^p=1\), and reduction
modulo \(\delta B\) gives the third.

\begin{lemma}\label{lem:nil-external}
For each external line \(L\) one has \(\ord{U_L}\ge p+1\).
Moreover, \(\ord{P'}X_p\) divides \(\ord{G'}\) and
\(\ord P X_p\) divides \(\ord G\).
\end{lemma}

\begin{proof}
For \(L=\gen f\) apply \eqref{eq:nil-action} to \(K=G\) and
\(H=M_f\). The map \(G/H'\to P/H_f'\) has kernel \(A_{p'}\).
In fact it kills \(A_{p'}\), and \((G/H')/A_{p'}\) is a
\(p\)-group. The map from \(G\) to the latter quotient therefore
factors through \(P\), where it kills \(H_f'=\rho(H')\).
On \(B\) the kernel is \(B_{p'}=U_L\). By minimality of
\((G,w)\), the image of \(w\) in \(B\) is nonzero. Externality
puts it in \(U_L\).

The action on \(U_L\) factors through \(G/H\). An element outside
\(H\) generates this cyclic quotient. Any element it fixes in
\(U_L\) is killed by \(p\) by \eqref{eq:nil-action}, hence is zero.
All nonzero orbits have size \(p\), giving \(\ord{U_L}\ge p+1\).

The maps \(G'\to G'/M_f'\to U_L\), using the primary projections,
are surjective and \(G\)-equivariant. Their joint image is a
\(G\)-invariant subgroup of \(\prod_L U_L\). Fix \(L\), and for
each other external line \(J\) take \(g_J\) in the preimage of the
hyperplane for \(J\) in \(G\) but outside the one for \(L\).
Such elements exist because the hyperplanes are distinct.
The product of the operators \(g_J-1\) annihilates all factors
except \(U_L\), on which it is invertible. Applying this product
to the joint image gives the entire \(L\)-th factor. Varying
\(L\) proves surjectivity. Thus \(X_p\) and \(\ord{P'}\)
are relatively prime divisors of \(\ord{G'}\).
Finally \(G/G'\) maps onto \(P/P'\).
\end{proof}

For an internal line \(L=\gen f\), apply \eqref{eq:nil-action}
to \(K=P\) and \(H=H_f\), using \(a\in P\) with \(f(\bar a)=1\)
as lift. Here \(B=P'/H_f'\), and
\begin{equation}\label{eq:nil-internal}
        NH_f'/H_f'=\delta(F/H_f')=\delta B\ne0 .
\end{equation}
Indeed, \(F\le H_f\) and \(P=\gen{a,H_f}\), so the image of
\([P,F]\) is \(\delta(F/H_f')\). In addition to \(\delta B\),
the generators of this image come from \(p\)-th powers.
For \(y\in H_f\) their contributions belong to \(pB\le\delta B\).
For \(y\notin H_f\), the action of \(y\) generates \(\gen\tau\)
and fixes \(y^pH_f'\), so the contribution is zero.
Nonvanishing now follows from \eqref{eq:nil-hyperplane} and
\(w_p\notin H_f'\).

\subsection{Characters from squares}

Specialize to \(p=2\), so \(F=P^2\) because a group of exponent
two is abelian. Write \(z=w_2\), identify each line with its unique
nonzero vector, and let \(X\subseteq D\) be the set of external
indices. Set \(x=\ord X\), \(D_0=D\setminus X\).

\begin{proposition}\label{prop:binary}
For a minimal pair \((G,w)\) and the largest \(2\)-group quotient
\(P\) of \(G\) we have
\[
 \begin{aligned}
 \ord{G'}&\ge\ord{P'}\,3^x
       \ge (3/2)^x\,2^{\ell_2^2},\\
 \ord G&\ge\ord P\,3^x
       \ge (3/2)^x\,2^{\ell_2^2+2\ell_2-2}.
 \end{aligned}
\]
\end{proposition}

By \eqref{eq:nil-orders} and Lemma~\ref{lem:nil-external} it suffices
to show that
\[
  \log\ord N+x\ge \Delta+\binom{s+1}{2}+\max\{0,s-2-t\}.
\]
The first two terms suffice for the derived subgroup. The last
accounts for the possible shortfall of \(d+t\) from \(2\ell_2-2\).
For internal indices we adapt the characters and tensors of
\cite[\S\S4--6]{Ng}. Each external index will contribute one new
independent vector. To obtain the last term we must also control
contractions of the tensors in a single radical.

For \(f\in D_0\) write \(B_f=P'/H_f'\). By \eqref{eq:nil-action}
the nontrivial coset of \(H_f\) acts by inversion on \(B_f\).
Thus \eqref{eq:nil-internal} and \eqref{eq:nil-hyperplane} give
\[
        0\ne zH_f'\in NH_f'/H_f'=2B_f .
\]
Choose a cyclic direct factor of \(B_f\) on which \(zH_f'\) is
nonzero, with composite projection
\[
        \chi_f\colon P'\longrightarrow B_f\longrightarrow\Z/2^{e_f}\Z .
\]
Then \(e_f\ge2\) and \(\chi_f(N)\) is the subgroup of even
residues. Fix \(a\notin H_f\) in \(P\). The homomorphism
\(u_f\colon H_f\to\Z/2^{e_f}\Z\) given by \(u_f(y)=\chi_f([a,y])\)
is onto by \eqref{eq:nil-action}. Inversion on \(B_f\) gives
\(u_f(c)=-2\chi_f(c)\) for \(c\in P'\). Moreover
\[
 u_f(y^2)=
 \begin{cases}
   2u_f(y)& y\in H_f,\\
   0& y\notin H_f,
 \end{cases}
\]
since in the second case \(y\) acts like \(a\) on \(H_f/H_f'\)
and fixes its own square.

Reduction of \(u_f\) modulo two induces a nonzero linear form
on \(H_f/F=\ker f\). Extend it to \(g_f\in V^*\), and set
\[
             Q_f=(1+f)g_f\in\operatorname{Fun}(V,\F_2)
\]
with pointwise multiplication. This is independent of the extension
because \((1+f)f=0\). The support is the nonempty set given by
\(f=0,\ g_f=1\). Its differences fill \(\ker f\cap\ker g_f\), so
it spans \(\ker f\). In particular the functions \(Q_f\) are
nonzero and pairwise distinct.

Division by two on the even residues takes values in
\(\Z/2^{e_f-1}\Z\). Since \(u_f(F)=\chi_f(N)\), it defines two
homomorphisms to \(\F_2\),
\[
 p_f(c)=u_f(c)/2\bmod 2\quad(c\in F),\qquad
 \psi_f(n)=\chi_f(n)/2\bmod 2\quad(n\in N).
\]
The square formula and the action on \(H_f/H_f'\) give
\begin{equation}\label{eq:bin-square}
      p_f(y^2)=Q_f(\bar y),\qquad
      \psi_f([a_1,y^2])=f(\bar a_1)Q_f(\bar y)
      \qquad(a_1,y\in P).
\end{equation}
For \(n\in N\), \(u_f(n)=-2\chi_f(n)\) is divisible by four,
so \(p_f(N)=0\). Polarizing by
\((a_1y)^2=a_1^2 y^2[a_1,y]^{-1}\) modulo \(N\) yields
\[
 p_f([a_1,y])=(f\wedge g_f)(\bar a_1,\bar y).
\]
If \(t=0\) these polar forms are pairwise distinct. Indeed, then
\(F=P'\), so the values on commutators determine \(p_f\), hence
also \(Q_f\) by \eqref{eq:bin-square}.

\subsection{Tensor relations in a single radical}

Enlarge \(\operatorname{Fun}(V,\F_2)\) by a direct summand with
basis \(\{Q_f:f\in X\}\). In the tensor product of \(V^*\) with
this enlarged space put
\[
 R(S)=\dim\gen{f\otimes Q_f:f\in S}\quad(S\subseteq D),\qquad
 D_+=\{f\in D_0:e_f\ge3\}.
\]
Thus \(D_+\) records those indices for which the chosen cyclic
factor gives a lift of \(\psi_f\) of order at least four.

\begin{lemma}\label{lem:bin-tensors}
We have
\begin{equation}\label{eq:bin-cost}
                 \log\ord N+x\ge R(D)+R(D_+).
\end{equation}
If \(U\le\rad\omega\) for some \(\omega\in\mathcal A\), then any
zero sum of distinct tensors \(f\otimes Q_f\) with
\(f\in U\setminus(\{0\}\cup D_+)\) has even length.
\end{lemma}

\begin{proof}
The elements \([a_1,y^2]\) with \(a_1,y\in P\) generate \(N\).
Their set is invariant under conjugation, and modulo the subgroup
they generate all squares are central. Thus \eqref{eq:bin-square}
identifies the relations among the \(\psi_f\) with those among the
tensors for \(D_0\), by evaluation at all pairs of vectors in \(V\).

Choose a basis of \(\gen{\psi_f:f\in D_+}\) among these characters,
indexed by \(I_+\subseteq D_+\). Extend it to a basis of
\(\gen{\psi_f:f\in D_0}\) indexed by \(I\subseteq D_0\).
Consider the map
\[
        N\longrightarrow C=\prod_{f\in I}\Z/2^{e_f-1}\Z,\qquad
        n\longmapsto(\chi_f(n)/2)_{f\in I}.
\]
Its image \(J\) satisfies \(J+2C=C\) by independence of the
reductions \(\psi_f\). Iteration gives \(J+2^aC=C\) for all
\(a\ge1\), so \(J=C\). Thus
\[
 \log\ord N\ge\sum_{f\in I}(e_f-1)
 \ge\ord I+\ord{I_+}=R(D_0)+R(D_+).
\]
Each external tensor adds one independent dimension to \(R(D_0)\),
giving \eqref{eq:bin-cost}.

An external tensor cannot occur in a relation. For the remaining
indices use \(\omega\in\Lambda^2 U^\perp\). Express it as a sum
of wedges from \(U^\perp\) and lift the entries to \(P\), obtaining
a product \(z_0\) of commutators. Then \(zz_0^{-1}\in N\), and
\(z_0\in H_f'\) simultaneously for all \(0\ne f\in U\).
For each internal index in the relation we have \(e_f=2\) and
\(\chi_f(z)=2\bmod4\), so \(\psi_f(zz_0^{-1})=1\).
Evaluation of the character relation at this one element gives
the parity assertion.
\end{proof}

Apply Lemma~\ref{lem:alt-flag} to \(\mathcal A\) on \(V^*\),
and fix the resulting flag. For \(U\le Y_s\) write
\(U^\times=U\setminus\{0\}\). In the \(i\)-th layer, projection
on the first tensor factor from \(Y_i\) to \(Y_i/Y_{i-1}\)
kills the earlier tensors. The new ones project to \(n_i\)
distinct nonzero vectors, since the quotient has just one
nonzero element. The rank increase is at least \(b_2(n_i)\).
Summing for \(i>s\) gives
\begin{equation}\label{eq:bin-outer}
                      R(D)\ge R(Y_s^\times)+\Delta .
\end{equation}
It remains to count inside \(Y_s\), where Lemma~\ref{lem:bin-tensors}
applies to every subspace.

\subsection{Contractions on internal indices}

For \(U\le Y_s\) set
\[
 H(U,v)=\gen{Q_f:f\in U,\ f(v)=1},\qquad
 \sigma(U)=\max_{v\in V}\dim H(U,v).
\]
Every functional on \(U\) is evaluation at some \(v\in V\).
If \(j=\dim U>0\), each nonzero functional selects \(2^{j-1}\)
indices. The corresponding vectors \(Q_f\) are distinct and
nonzero, so
\begin{equation}\label{eq:bin-basic}
            \dim H(U,v)\ge j\qquad(v\notin U^\perp).
\end{equation}
We analyze equality first when all indices are internal, following
\cite[Proposition~4.2 and Lemmas~6.1 and~6.2]{Ng}.

\begin{lemma}\label{lem:bin-equality}
Suppose \(U\le Y_s\), \(U^\times\subseteq D_0\) and
\(\sigma(U)=\dim U\).
Then \(\sigma(J)=\dim J\) for every nonzero \(J\le U\).
If \(\dim J=3\) and either \(J\cap D_+=\varnothing\) or \(t=0\),
some \(a_0\in J^\times\) satisfies
\begin{equation}\label{eq:bin-factor}
                Q_f=(1+f)a_0
           \qquad(f\in J^\times,\ f\ne a_0).
\end{equation}
\end{lemma}

\begin{proof}
For the first assertion it suffices to pass to a nonzero hyperplane
\(J\) of \(U\), cut out by evaluation at \(b\in V\). Put
\(j=\dim U\). If \(\dim H(J,v)\ge j\) for some \(v\), then
\(H(U,v)\) and \(H(U,v+b)\) both contain \(H(J,v)\), so the three
spaces coincide and have dimension \(j\). Each \(f\in U\setminus J\)
takes value one on exactly one of \(v,v+b\). All \(2^{j-1}\)
corresponding functions therefore belong to the common space
and span it by the count in \eqref{eq:bin-basic}. They vanish at
\(b\) since \(f(b)=1\).

Thus each generator \(Q_f\) of \(H(J,v)\) vanishes at \(b\).
For these indices \(f(b)=0\), hence \(g_f(b)=0\) as well. It follows
that every function in the common space is invariant under translation
by \(b\). Yet for \(f\in U\setminus J\) this translation takes the
nonempty support of \(Q_f\) into its zero set. This contradiction
and \eqref{eq:bin-basic} prove the first assertion.

For the second assertion we first show that
\begin{equation}\label{eq:bin-seven}
                   \sum_{f\in J^\times}f\otimes Q_f\ne0 .
\end{equation}
When \(J\cap D_+=\varnothing\), Lemma~\ref{lem:bin-tensors} gives
this immediately since there are seven terms. When \(t=0\), a
relation on the tensors would force a second relation on the
functions themselves. Indeed, \(y^2\in F=P'\) and \(y^4\in N\)
for all \(y\in P\), since
\(P'/N\) has exponent dividing two. Thus for each \(f\in J^\times\)
\[
 \psi_f(y^4)=\chi_f(y^2)\bmod 2=p_f(y^2)=Q_f(\bar y),
\]
using \(u_f(y^2)=-2\chi_f(y^2)\). If the sum in
\eqref{eq:bin-seven} vanished, evaluating the corresponding
character relation at fourth powers would give
\(\sum_{f\in J^\times}Q_f=0\). For independent \(a,b\in J\)
choose \(v\) such that evaluation at \(v\) on \(J\) has kernel
\(\gen{a,b}\). Contracting the supposed tensor relation by \(v\)
and subtracting from the sum of the functions yields
\(Q_a+Q_b+Q_{a+b}=0\). Hence \(g_a\) vanishes wherever \(a=0\)
and \(b=1\). This set spans \(\ker a\), contrary to the choice of
\(g_a\). This proves \eqref{eq:bin-seven} in both cases.

We use the following test for \eqref{eq:bin-factor}.
If \(f,a_0,u\) are independent and
\(Q_f\) vanishes wherever \(f=a_0=0\) and \(u=1\), then \(g_f\)
also vanishes there. This set spans \(\ker f\cap\ker a_0\), since
its differences fill the kernel of \(u\) on that subspace.
Thus \(g_f\in\gen{f,a_0}\setminus\gen f\), proving
\eqref{eq:bin-factor} for \(f\).

Contracting the first factor of \eqref{eq:bin-seven} by a suitable \(v\)
gives a nonzero sum of four functions. By the first assertion
and \eqref{eq:bin-basic} they span a three-dimensional space.
Distinctness and nonvanishing exclude relations of length one
or two, and the choice of \(v\) excludes length four. Hence
\[
                         Q_a+Q_b+Q_c=0
\]
for three of the selected indices. They are independent because
they are distinct and their sum takes value one at \(v\).
Put \(a_0=a+b+c\). Where \(a=a_0=0\) and \(b=1\) we have \(c=1\),
so \(Q_b=Q_c=0\) and therefore \(Q_a=0\). The test with
\(a,a_0,b\) proves \eqref{eq:bin-factor} for \(a\), and symmetry
gives it for \(b,c\).

Put \(u=a_0+a\), \(u'=a_0+b\) and choose \(v'\) with
\((a(v'),b(v'),c(v'))=(1,1,0)\). The four selected indices
are \(a,b,u,u'\). The functions \(Q_u,Q_{u'}\) both lie outside
\(\gen{Q_a,Q_b}=\{0,Q_a,Q_b,Q_c\}\), so their images in the
one-dimensional quotient of \(H(J,v')\) by this span coincide.
Thus \(Q_u+Q_{u'}\) vanishes on \(\ker a_0\) by the formulas for
\(Q_a,Q_b\). Where \(u=a_0=0\) and \(u'=1\), we get \(Q_u=0\).
The test with the independent forms \(u,a_0,u'\) proves
\eqref{eq:bin-factor} for \(u\). Permuting \(a,b,c\) gives it
for the two remaining indices.
\end{proof}

\subsection{The rank increase inside the radical}

Put \(B(U)=R(U^\times)+R(U\cap D_+)\) for \(U\le Y_s\).
For \(v\notin U^\perp\) let \(U_0=\{f\in U:f(v)=0\}\).
Contraction in the first factor by \(v\) kills the tensors
indexed by \(U_0\) and has image \(H(U,v)\) on those for \(U\).
Applying contraction separately to the two ranks gives
\begin{equation}\label{eq:bin-gain}
 B(U)-B(U_0)\ge \dim H(U,v)+
 \begin{cases}
  1&\text{if some } f\in U\cap D_+\text{ has } f(v)=1,\\
  0&\text{otherwise}.
 \end{cases}
\end{equation}

\begin{lemma}\label{lem:bin-gain}
Let \(U\le Y_s\) have dimension \(j>0\). There is a hyperplane
\(U_0<U\) with \(B(U)-B(U_0)\ge j\). The increase can be taken
to be at least \(j+1\) if \(j\ge4\), or if \(j=3\) and \(t=0\).
When \(U^\times\subseteq D_0\) and \(\ord{U\cap D_+}\le1\),
both bounds hold for \(R(U^\times)-R(U_0^\times)\) alone.
\end{lemma}

\begin{proof}
By \eqref{eq:bin-basic}, contraction at any \(v\notin U^\perp\)
gives an increase of at least \(j\) in the first rank alone.
Assume now that \(j\ge4\), or \(j=3\) and \(t=0\).
If \(U\cap D_+\ne\varnothing\), choosing \(v\) taking value one on
one of these indices gives the increase of \(j+1\) in \(B\) by
\eqref{eq:bin-gain}. Thus it remains to prove \(\sigma(U)>j\)
when \(U\cap D_+=\varnothing\), and also when \(U\) has no
external index and exactly one index in \(D_+\).

\emph{No external index.}
Suppose \(\sigma(U)=j\). If \(t=0\), choose any three-dimensional
subspace \(J\le U\) and take \(a_0\) from
Lemma~\ref{lem:bin-equality}. For \(f\in J\setminus\gen{a_0}\),
the polar forms of \(Q_f\) and \(Q_{f+a_0}\) are both
\(f\wedge a_0\), contrary to their distinctness.

If \(t>0\), then \(j\ge4\). Let \(c\) be the unique index of
\(U\cap D_+\) if it exists, and otherwise take any \(c\in U^\times\).
Choose a three-space \(J\le U\) avoiding \(c\), take \(a_0\)
from Lemma~\ref{lem:bin-equality}, and let \(K\) be a plane
complementary to \(\gen{a_0}\) in \(J\). The three-space
\(J'=K\oplus\gen{c+a_0}\) also avoids \(c\) and meets \(J\)
exactly in \(K\). Let \(a'_0\)
be the index from Lemma~\ref{lem:bin-equality} for \(J'\), and
choose \(0\ne f\in K\) different from \(a'_0\). Comparing
\eqref{eq:bin-factor} in \(J\) and \(J'\) yields
\((1+f)(a_0+a'_0)=0\). Hence \(a_0+a'_0\) vanishes on \(\ker f\),
giving \(a_0\in a'_0+\gen f\subseteq J'\), a contradiction.

\emph{At least two external indices.}
Choose \(v\) taking value one on two such indices, which are
linearly independent. If \(n\ge2\) of the \(M=2^{j-1}\) selected
indices are external, their second factors are independent of
one another and of the internal functions. Hence
\[
 \dim H(U,v)\ge n+b_2(M-n)\ge 2+b_2(M-2)=j+1 .
\]
The middle inequality follows because \(b_2\) increases by at
most one at each step, and the last equality uses \(j\ge3\).

\emph{One external index \(b\).}
Suppose \(\sigma(U)=j\). For any \(v\) with \(b(v)=1\), the
\(2^{j-1}-1\) selected internal functions must be all the nonzero
vectors of a \((j-1)\)-space, since \(Q_b\) is independent of them.
Take \(u\in\ker b\setminus U^\perp\). The evaluations at \(u,v\)
on \(U\) are independent. Exactly \(2^{j-2}\) indices \(a\) satisfy
\(a(u)=a(v)=1\). They are internal and their functions vanish at
\(u\). Since a proper subspace of a \((j-1)\)-space has at most
\(2^{j-2}-1\) nonzero vectors, every selected internal function
vanishes at \(u\).

For any \(a\in U^\times\setminus\{b\}\) we can select \(a,b\)
together. It follows that \(g_a\) vanishes on
\((\ker a\cap\ker b)\setminus U^\perp\). As \(j\ge3\),
\(U^\perp\) is a proper subspace of \(\ker a\cap\ker b\), so
its complement there spans the intersection. Hence
\(g_a\in\gen{a,b}\setminus\gen a\) and
\[
            Q_a=(1+a)b \qquad(a\in U^\times\setminus\{b\}).
\]
For \(t=0\) this contradicts distinctness of the polar forms
at \(a,a+b\). For \(j\ge4\), the presence of the external
index \(b\) leaves only the case \(U\cap D_+=\varnothing\)
to consider. Choose a three-space \(J\le U\) avoiding \(b\). We get
\[
               \sum_{a\in J^\times}a\otimes (1+a)b=0 .
\]
Indeed, fix any point of \(V\) at which to evaluate the second
factor. Each coordinate of the summand is a polynomial of degree
at most two in the three coordinates of \(a\), vanishing at zero.
Its sum over \(\F_2^3\) is zero because every monomial omits a
variable. This relation of length seven contradicts
Lemma~\ref{lem:bin-tensors}.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:binary}]
Descend from \(Y_s\) to zero using Lemma~\ref{lem:bin-gain}.
The basic increases sum to \(\binom{s+1}{2}\). The extra
increases contribute at least \(\max\{0,s-2\}\) if \(t=0\)
and at least \(\max\{0,s-3\}\) if \(t\ge1\). Thus
\[
 B(Y_s)\ge\binom{s+1}{2}+\max\{0,s-2-t\}.
\]
By \eqref{eq:bin-cost} and \eqref{eq:bin-outer},
\[
 \log\ord N+x\ge\Delta+B(Y_s)
 \ge\Delta+\binom{s+1}{2}+\max\{0,s-2-t\}.
\]
Substitution in \eqref{eq:nil-orders} gives
\[
 \log\ord{P'}+x\ge\ell_2^2,\qquad
 \log\ord P+x\ge\ell_2^2+2\ell_2-2,
\]
using \(d=2\ell_2-s\). Both estimates now follow from
Lemma~\ref{lem:nil-external} and \(X_2\ge3^x\).
\end{proof}

\subsection{Equality in a finite 2-group}

The extra assertion of Lemma~\ref{lem:bin-gain} lets us recover
the equality case in the nilpotent theorem. We include the argument
of \cite[Proposition~6.4 and \S6.3]{Ng} to show how equality
forces the nilpotency class.

\begin{corollary}\label{cor:nil-equality}
Let \(h\ge3\). If a finite \(2\)-group \(P\) has order \(T(h)\)
and width at least \(h\), then \(P\) has nilpotency class three.
\end{corollary}

\begin{proof}
Choose \(w\in P'\) of length at least \(h\), and take \(H\le P\)
minimal with \(w\in H'\). Then \(b_H(w)=\cl_H(w)\ge h\).
Applying Proposition~\ref{prop:binary} to \((H,w)\), whose largest
\(2\)-group quotient is \(H\) itself, gives
\[
     T(h)=\ord P\ge\ord H\ge T(b_H(w))\ge T(h).
\]
Thus \(H=P\), \(\ell_2=h\), and there are no external indices.

Put \(j_0=2+\min\{t,1\}\). For \(U\le Y_s\) write
\(\epsilon(U)=1\) if \(U\cap D_+\ne\varnothing\) and zero
otherwise. We claim that for \(j=\dim U\),
\[
 B(U)\ge\binom{j+1}{2}+\max\{0,j-j_0\}+\epsilon(U).
\]
If \(U\) has at most one index in \(D_+\), then so does each
subspace of \(U\). Descending to zero by the last assertion of
Lemma~\ref{lem:bin-gain} gives the first two terms from
\(R(U^\times)\) alone, and \(R(U\cap D_+)\ge\epsilon(U)\).
Otherwise proceed by induction on \(j\). Take two distinct
indices in \(U\cap D_+\) and choose \(v\) taking value one on
the first and zero on the second. Then \(\epsilon(U_0)=\epsilon(U)=1\)
for the kernel \(U_0\) of evaluation at \(v\). The increase of at
least \(j+1\) in \eqref{eq:bin-gain} proves the claim.

Let \(\epsilon=1\) if \(D_+\ne\varnothing\), and zero otherwise.
By \eqref{eq:bin-cost}, \eqref{eq:bin-outer} and the claim,
\[
 \begin{aligned}
 \log\ord N&\ge R(D)+R(D_+)\\
 &\ge\Delta+\binom{s+1}{2}+\max\{0,s-j_0\}+\epsilon .
 \end{aligned}
\]
Indeed, if \(D_+\) is nonempty and misses \(Y_s\), then
\(R(D_+)\ge1\) in addition to \(B(Y_s)=R(Y_s^\times)\).
Substitution in \eqref{eq:nil-orders} gives
\[
 \begin{aligned}
 0=\log\ord P-\log T(h)
 &=\log\ord N-\Delta-\binom{s+1}{2}+2+t-s\\
 &\ge 2+t-\min\{s,j_0\}+\epsilon\ge\epsilon .
 \end{aligned}
\]
Since \(j_0=2+\min\{t,1\}\le2+t\), we obtain \(t\le1\),
\(s\ge2+t\), \(D_+=\varnothing\) and equality throughout.

In particular \(\log\ord N=R(D)\). The surjection onto \(C\)
in the proof of Lemma~\ref{lem:bin-tensors} is an isomorphism,
since every \(e_f=2\) and there are \(R(D)\) cyclic factors.
Conjugation on each coordinate is trivial or inversion before
division by two, and both actions are trivial on the even residues
modulo four. Hence \(N\le Z(P)\). As \([P,P']\le N\), the class is
at most three. Finally \(s\ge2\) ensures that \(D\ne\varnothing\).
For any \(f\in D\), \eqref{eq:nil-internal} gives \(\delta B\ne0\)
on \(B=P'/H_f'\). Thus \(P'\) is not central, proving the assertion.
\end{proof}
\section{The estimate for odd primes}\label{sec:odd}

Let \(p\) be odd and retain the notation of
Section~\ref{sec:binary} for a minimal pair \((G,w)\) and the largest
\(p\)-group quotient \(P\) of \(G\). We now use triple commutators.
The resulting tensors have alternating second factors, and
several lines in a flag layer may give the same projective
second factor. The loss in the count will be at most one
dimension per layer after the first. The factor \(\ord{P/P'}\)
in \(\ord P\) will cover this loss.

\begin{proposition}\label{prop:odd}
If \(m>0\), then
\[
      \ord{P'}X_p\ge p^{\ell_p^2-m+1},\qquad
      \ord P X_p\ge p^{\ell_p^2+1+d-m+t}.
\]
If \(m=0\), then \(X_p=1\) and
\[
      \ord{P'}\ge p^{\ell_p^2},\qquad
      \ord P\ge p^{\ell_p^2+2\ell_p+t}.
\]
In particular \(\ord G\ge p^{\ell_p^2+1}\) whenever \(\ell_p>0\).
\end{proposition}

\subsection{Characters from triple commutators}

Work over \(\F_p\). Choose one nonzero representative \(f\)
for each line \(L\) with \(L\setminus\{0\}\subseteq D\).
For an internal line write
\(B=P'/H_f'\) and take \(\tau,\delta\) as in
\eqref{eq:nil-internal}, with \(f(\bar a)=1\) on the chosen lift.
Thus \(N\) maps onto \(\delta B\ne0\). The endomorphism \(\delta\)
is nilpotent on \(B\), because
\((\tau-1)^pB\subseteq pB\) by \(\tau^p=1\), and \(B\) is a
finite abelian \(p\)-group. Hence \(\delta B/\delta^2B\ne0\).
It is killed by \(p\) since \(pB\le\delta B\) by
\eqref{eq:nil-action}.

Take a nonzero linear functional
\(\theta\colon\delta B/\delta^2B\to\F_p\). Using additive notation
on \(B\), define
\[
 \begin{aligned}
 \psi_f(n)&=\theta(nH_f'+\delta^2B) && (n\in N),\\
 \lambda_f(c)&=\theta(\delta(cH_f')+\delta^2B) && (c\in P').
 \end{aligned}
\]
The second homomorphism is nonzero and kills \(N\). Composing
its induced map on \(P'/N\) with \(\pi\) gives a nonzero
alternating form \(\mu_f\in\Lambda^2 V^*\). It vanishes on
\(\ker f\times\ker f\) because \(\lambda_f\) kills \(H_f'\),
so \(\mu_f=f\wedge g_f\) for some \(g_f\in V^*\).
For \(x\in P\) with \(f(\bar x)=i\), conjugation by \(x\)
acts on \(B\) by \(\tau^i\). Since \(\tau^i-1\) agrees with
\(i\delta\) modulo \(\delta^2B\), we obtain
\begin{equation}\label{eq:odd-triple}
       \psi_f([x,[y,z]])=f(\bar x)\mu_f(\bar y,\bar z)
       \qquad(x,y,z\in P).
\end{equation}

For the external lines \(L=\gen f\), let \(\mu_f=e_L\) be
independent basis vectors in an auxiliary summand. Put
\[
 W=\Lambda^2 V^*\oplus\bigoplus_{L\ \mathrm{external}}\F_p e_L,
 \qquad R=\dim\gen{f\otimes\mu_f}\quad\text{in }V^*\otimes W,
\]
taking all the chosen representatives. By \eqref{eq:odd-triple},
each relation among the \(\psi_f\) gives a relation among the
corresponding tensors. Thus the internal tensors span a space
of dimension at most \(\dim\Hom(N,\F_p)\le\log_p\ord N\).
For the last inequality, independent homomorphisms give a
surjection onto a product of copies of the additive group
\(\F_p\). Each external line adds one dimension to the tensor span
and a factor of at least \(p+1\) to \(X_p\), by
Lemma~\ref{lem:nil-external}. Consequently
\begin{equation}\label{eq:odd-cost}
                    \log_p(\ord N X_p)\ge R .
\end{equation}

\subsection{Counting projective values}

\begin{proof}[Proof of Proposition~\ref{prop:odd}]
Suppose \(m>0\). Take the flag of Lemma~\ref{lem:alt-flag}
for \(\mathcal A\) on \(V^*\). Let \(a_i\) be the dimension of
the span of the \(\mu_f\) with \(f\in Y_i\setminus Y_{i-1}\).
Projection from \(Y_i\) to \(Y_i/Y_{i-1}\) on the first tensor
factor kills all earlier tensors and sends the new ones to nonzero
scalar multiples of their second factors after identifying the
quotient with \(\F_p\). Thus \(R\ge\sum_{i=1}^m a_i\).

There are \(n_i/(p-1)\) lines \(L\le Y_i\) with
\(L\nleq Y_{i-1}\) and \(L\setminus\{0\}\subseteq D\).
For any one projective value \(\gen{\mu_f}\) coming from an
internal line, all possible \(\gen f\) lie in the support plane
\(\gen{f,g_f}\) of \(f\wedge g_f\). This plane is determined by
\(\gen{\mu_f}\), being the image of \(v\mapsto\mu_f(v,-)\).
If the plane lies in \(Y_i\), at least one of its \(p+1\) lines
lies in \(Y_{i-1}\), leaving at most \(p\) to be counted.
Otherwise its intersection with \(Y_i\) has dimension at most one.
Each external projective value occurs just once. It follows that
\[
          \frac{n_i}{p-1}\le p\,\frac{p^{a_i}-1}{p-1},
          \qquad a_i\ge b_p(n_i)-1 .
\]
Here the last inequality uses \(n_i+1\le p^{a_i+1}\).
For the first layer \(a_1=b_p(n_1)=1\), since it meets \(D\)
in the nonzero vectors of one line. This improvement applies
also when \(s=0\). Since \(b_p(n_i)=i\) for \(1\le i\le s\),
\eqref{eq:alt-flag} gives
\[
 R\ge\sum_{i=1}^m b_p(n_i)-m+1
   \ge\binom{s+1}{2}+\Delta-m+1 .
\]
By \eqref{eq:odd-cost} and \eqref{eq:nil-orders} this implies
\(\log_p(\ord{P'}X_p)\ge\ell_p^2-m+1\). Adding \(d+t\)
proves the bound for \(\ord P X_p\).

If \(m=0\), there are no lines, \(s=0\), and \(d=2\ell_p\).
Every member of \(\mathcal A\) is nonsingular, so \(\Delta\le0\)
by Lemma~\ref{lem:alt-rank}. The asserted inequalities follow
directly from \eqref{eq:nil-orders}. In both cases \(m\le d\)
and \(\ord G\ge\ord P X_p\) by Lemma~\ref{lem:nil-external},
giving the final assertion for \(\ell_p>0\).
\end{proof}

\part{Lifting through the solvable quotient}\label{part:solv}
\section{A nilpotent layer and its simple quotients}\label{sec:layers}

Fix one strict step of \eqref{eq:residual-series}, starting with
\(i\ge1\). Put
\begin{equation}\label{eq:layer-groups}
 P=R_i,\qquad H=G/P,\qquad B=G/R_{i+1},\qquad
 N=P/R_{i+1},\qquad T=R_{i-1}/P .
\end{equation}
Both \(N\lhd B\) and \(T\lhd H\) are nilpotent, and \(B\) is
solvable. We are given a generating tuple \(\mathbf h=(h_s)_{s=1}^{2g}\)
in \(H\) with \(W_g(\mathbf h)=b=wP\). Our task is to lift the tuple
to \(B\), prescribing the boundary \(wR_{i+1}\) and retaining
generation. We first identify a quotient in which the contribution
of each simple module can be studied separately.

All modules are left modules. A map \(P\to S\) to an \(H\)-module
will mean a homomorphism to its additive group, equivariant for
conjugation by \(G\). Let \(J\) be the intersection of the kernels
of all such maps to simple modules over prime fields. Then
\(P'\le J\) and \(R_{i+1}=[P,R_{i+1}]\le [G,J]\). Write
\begin{equation}\label{eq:layer-quotients}
 \begin{aligned}
 F&=J/R_{i+1}, & E&=B/[B,F]=G/[G,J],\\
 U&=P/[G,J],   & Z&=J/[G,J],\qquad V=U/Z=P/J .
 \end{aligned}
\end{equation}
Each primary component \(V_{(p)}\) of \(V\) is a semisimple
\(\F_pH\)-module. Group the simple types into orbits under duality,
using the prime-field dual \(S^\vee\). Write \(V=\bigoplus_j V_j\),
where a \emph{block} \(V_j\) is the sum of the isotypic components
in one orbit. One type in an orbit of size two may be absent.

\begin{proposition}\label{prop:layer-structure}
In the notation of \eqref{eq:layer-groups} and
\eqref{eq:layer-quotients} the following statements hold.
\begin{enumerate}
\item The Hall \(p'\)-subgroup \(D_p\) of \(T\) is normal in \(H\)
and has trivial fixed subgroup on every \(H\)-invariant section
of the \(p\)-part of \(N/N'\). We have \(F\le\Phi(B)\),
\(Z=U'\le Z(E)\) and \(E/Z=V\rtimes H\). Each Sylow subgroup of
\(Z\) is elementary abelian.
\item There are pairwise commuting normal subgroups \(U_j\) of
\(E\) with product \(U\), image \(V_j\) and
\(Z_j=U_j\cap Z=U_j'\).
\item Fix a splitting modulo \(Z\), let \(C_0\) be the preimage
of its copy of \(H\) in \(E\), and choose lifts \(\mathbf t_0\)
of \(\mathbf h\) in \(C_0\). Write
\begin{equation}\label{eq:layer-target}
        (w[G,J])W_g(\mathbf t_0)^{-1}=\prod_j u_j,\qquad u_j\in U_j .
\end{equation}
For each \(j\), take a lift \(((v_{js},h_s))_s\) in
\(U_j\rtimes H\) with boundary \((u_j,b)\), where \(H=C_0/Z\)
acts by conjugation. Then left multiplying the \(s\)-th entry of
\(\mathbf t_0\) by \(\prod_j v_{js}\) gives a tuple in \(E\)
with boundary \(w[G,J]\). It generates \(E\) if and only if
for every \(j\), every simple type \(S\) in \(V_j\) and every
nonzero \(f\in\Hom_H(V_j,S)\),
\begin{equation}\label{eq:layer-test}
 \big(f(v_{js}Z_j)\big)_s\notin\mathcal P_S,\qquad
 \mathcal P_S=\{((1-h_s)a)_s:a\in S\}.
\end{equation}
\end{enumerate}
\end{proposition}

\begin{proof}
Since \(D_p\) is characteristic in \(T\), it is normal in \(H\).
Write \(A_p\) for the \(p\)-part of \(N/N'\). We have
\([T,A_p]=A_p\) by \([R_{i-1},P]=P\). Averaging over \(D_p\)
defines an \(H\)-equivariant projection of \(A_p\) onto
\(A_p^{D_p}\). Here division by \(|D_p|\) makes sense even for an
abelian \(p\)-group of higher exponent. If the image were nonzero,
it would have a nonzero trivial quotient for the \(p\)-group
\(T/D_p\). Indeed, reduce modulo \(p\) and take a nonzero fixed
point in the dual. This would give a trivial \(T\)-quotient of
\(A_p\). Thus the averaging operator is zero, and so is the
induced operator on each section.

Since \(R_{i+1}\le P'\), every nonzero map defining \(J\) factors
through \(N\) and is onto. Conversely, each simple \(B\)-module
quotient of \(N\) is an \(H\)-module, since \(N\) acts trivially on
its abelianization. Thus \(F\) is the preimage of the module radical
of \(N/\Phi(N)\), and Lemma~\ref{lem:module-radical} gives
\(F\le\Phi(B)\).

By construction \(U'\le Z\le Z(E)\). The trivial \(H\)-module
\(Z/U'\) is a section of \(N/N'\), so it vanishes by the first
paragraph. For every \(p\) the commutator pairing thus induces
a surjection \(\Lambda^2_{\F_p}V_{(p)}\to Z_{(p)}\), where parentheses
denote the Sylow subgroup. Indeed commutators are central, kill
pairs of coprime orders, and have order dividing \(p\) on the
\(p\)-part since \(p\)-th powers there are central. This proves
the assertion about \(Z\). Lemma~\ref{lem:coprime-splitting}
applies to \(V_{(p)}\) and to every simple constituent, using \(D_p\).
It gives a splitting on each primary projection of \(E/Z\).
Combining the sections in the fiber product over \(H\) gives a
splitting of \(E/Z\).

For the second assertion, the commutator pairing between two
distinct blocks vanishes. Indeed every scalar component is
invariant, so a nonzero pairing would identify a constituent of
one with the dual of a constituent of the other. For \(V_j\le V_{(p)}\)
take its preimage \(U_j^*\) in \(U_{(p)}\), and put
\(Z_j=(U_j^*)'\). We have \([U,U_j^*]=Z_j\). Hence \(E\) acts
through \(H\) on the exact sequence of abelian groups
\[
 0\longrightarrow Z_{(p)}/Z_j\longrightarrow U_j^*/Z_j
                  \longrightarrow V_j\longrightarrow 0 .
\]
The averaging projection for \(D_p\) on the middle term has image
\(Z_{(p)}/Z_j\), by centrality and the vanishing of \(V_j^{D_p}\).
Take \(U_j\) to be the preimage in \(U_j^*\) of its kernel. This
gives \(U_j\lhd E\) and \(U_j\cap Z=Z_j\). Since
\(U_j^*=U_jZ_{(p)}\), we have \(U_j'=Z_j\). The \(Z_j\) generate
\(U'=Z\), so the \(U_j\) together generate \(U\). Their intersections
may be nontrivial, and we need no uniqueness in \eqref{eq:layer-target}.

Finally \(C_0\) acts through \(H\) on each \(U_j\), since its kernel
over \(H\) is central. The homomorphisms
\[
 U_j\rtimes C_0\longrightarrow U_j\rtimes H,\quad
 (v,c)\longmapsto (v,cZ),\qquad
 U_j\rtimes C_0\longrightarrow E,\quad (v,c)\longmapsto vc
\]
show that the first coordinate of the boundary in \(U_j\rtimes H\)
is exactly the change of boundary in \(E\). Applying the same
argument with \(\prod_j U_j\) in place of \(U_j\), using the
multiplication homomorphism from the external product, proves
the boundary assertion.

Since \(Z\) is the image of \(F\le\Phi(B)\), generation can be
tested modulo \(Z\). A subgroup of \(V\rtimes H\) surjecting onto
\(H\) intersects \(V\) in an \(H\)-submodule. If this intersection
is proper, choose a maximal submodule containing it and take the
corresponding quotient \(f\colon V\to S\). The image of the
subgroup in \(S\rtimes H\) is a complement. The map \(f\) is
supported on one block, and every such complement is conjugate by
\(S\) to \(H\), by Lemma~\ref{lem:coprime-splitting}. This is
precisely a failure of \eqref{eq:layer-test}. Conversely, on such
a failure the projected tuple lies in a complement.
\end{proof}

\subsection{Rows and omission}
For \(m\) copies of \(S\), the coordinates of the \(2g\) changes
in these copies give \(m\) rows in \(S^{2g}\). A map
\(f\colon V_j\to S\) takes a linear combination of these rows
over \(K=\End_H(S)\), a finite field by Schur's lemma and the finite
division ring theorem. Thus \eqref{eq:layer-test} asks for independence
modulo the rows of principal crossed homomorphisms. Recall that
a crossed homomorphism satisfies \(c(xy)=c(x)+xc(y)\) and is
principal if \(c(x)=(1-x)a\) for some \(a\in S\).
Our later estimates will use both the difficulty of finding
independent rows at genus \(g\) and the possibility of making a
row principal at some larger genus.

Extend \(f\ne0\) by zero on the remaining blocks. Denote by \(M_f\)
the inverse image of \((\ker f)\rtimes H\) under \(G\to E/Z\).
We use the same symbol \(f\) for the map induced on \(P\).

\begin{corollary}\label{cor:layer-omission}
Suppose a lift over \(\mathbf h\) in \(U_j\rtimes H\) realizes
\((u_j,b)\) with the row for \(f\) principal. For this test we
allow the addition of identity pairs to \(\mathbf h\). Then
a conjugate of \(w\) lies in \(M_f'[G,J]\). If \((G,w)\) is
minimal, one has
\[
 PM_f=G,\qquad P\cap M_f=\ker(f\colon P\to S),\qquad
 [G,J]\not\le M_f' .
\]
\end{corollary}

\begin{proof}
Use identity starting lifts for any extra pairs. Conjugate the
one-block tuple by a lift of a vector in \(V_j\) to make the row
zero. This is possible since \(f\) is onto, and conjugation by a
vector adds its principal row. By the two homomorphisms in the
proof of Proposition~\ref{prop:layer-structure}, the resulting
tuple in \(E\) lies in the image of \(M_f\) and has boundary a
conjugate of \(u_jW_g(\mathbf t_0)\). The conjugating element lies
in \(U_j\) and centralizes every other block. For \(k\ne j\), the
image of \(M_f\) contains \(C_0\) and \(U_k\). Its derived group
contains \(U_k'\) and maps onto \(V_k\) by commutators of \(C_0\)
with \(U_k\), since \([H,V_k]=V_k\). Hence it contains \(U_k\).
Multiplying in the remaining \(u_k\) proves the assertion about
\(w\). The first two relations follow from the definition, and
\eqref{eq:minimal} excludes every conjugate of \(w\) from \(M_f'\).
\end{proof}

It will sometimes be convenient to retain just one prime. Let \(F_p\)
be the intersection of the kernels defining \(J\) in characteristic
\(p\) alone. Then
\begin{equation}\label{eq:layer-prime}
 F_p/[G,J]=Z_{(p)}\times\prod_{\ell\ne p} U_{(\ell)},\qquad
 [G,F_p]/[G,J]=\prod_{\ell\ne p} U_{(\ell)} .
\end{equation}
Indeed \([E,U]=U\) by \([R_{i-1},P]=P\), and the primary
projections are equivariant. The projection \(E\to G/[G,F_p]\)
is therefore injective on the entire Sylow \(p\)-subgroup of \(U\).
Corollary~\ref{cor:layer-omission} also gives
\([G,F_p]\not\le M_f'\) for a row as there in characteristic \(p\).

\subsection{The invariant pairing of a simple module}\label{subsec:types}
Before solving the boundary equations we describe the types of
pairings that can occur in one block. The description will also
apply to nonsolvable actions in Part~\ref{part:perfect}.

Let \(S\) be a nontrivial simple \(\F_pH\)-module and \(K=\End_H(S)\).
Composition with the field trace \(\Tr=\Tr_{K/\F_p}\) identifies
the \(K\)-dual with the prime-field dual \(S^\vee\). Indeed the
trace pairing is perfect, and the dimensions over \(\F_p\) agree.
Suppose \(S\simeq S^\vee\), and choose an invariant nondegenerate
\(\F_p\)-bilinear pairing \(B\) on \(S\). The adjoint of every
\(a\in K\) again belongs to \(K\), since \(H\) acts by isometries.
It defines an automorphism \(a\mapsto\bar a\) of \(K\). The adjoint
for the transpose pairing is the inverse automorphism. It is also
the same automorphism, since the transpose differs from \(B\) by an
element of the commutative field \(K\) on the first argument.
Hence \(\bar{\bar a}=a\).

Define \(\beta\) by
\[
       \Tr(a\beta(x,y))=B(ax,y)\qquad(a\in K).
\]
This is an invariant nondegenerate form, linear in the first
variable and conjugate linear in the second. Its conjugate transpose
is \(c\beta\) for some \(c\in K^\times\), since the comparison
endomorphism belongs to \(\End_H(S)\). Transposing twice gives
\(c\bar c=1\). If the involution is nontrivial then \(c=a/\bar a\)
for some \(a\in K^\times\), by cyclicity of \(K^\times\), so
\(a\beta\) is Hermitian. For the identity involution the form is
symmetric or alternating. In characteristic two the symmetric form
is alternating for every nontrivial simple \(S\), since otherwise
\(x\mapsto\sqrt{\beta(x,x)}\) is a nonzero invariant linear
functional. Thus the symmetric nonalternating case occurs only
in odd characteristic.

For two different dual types the commutator form is specified by
a rectangular matrix. For a self-dual type the form just constructed
determines the symmetry of the matrix on the multiplicity space.
The radical of a matrix can supply many rows to which
Corollary~\ref{cor:layer-omission} applies. We next prove the order
estimate that allows us to count them together.
\section{Characters of supplements and the module radical}
\label{sec:radical}

Omitting a row in a quotient can force a lower bound on the order
of the kernel. We shall count many such rows at once. We work
with an arbitrary normal subgroup \(P\lhd G\) and write \(H=G/P\).
In particular, the argument will apply again when the action of
\(H\) is nonsolvable.

Fix a set of primes, possibly all primes. Let \(F\) be the intersection
of the kernels of all \(G\)-equivariant homomorphisms from \(P\) to
simple \(\F_pH\)-modules for these primes, including the trivial modules.
Put
\[
 V=P/F=\prod_p V_{(p)},\qquad C=[P,F],\qquad D_0=[G,F],
\]
where \(V_{(p)}\) is the \(p\)-primary component. Each \(V_{(p)}\) is semisimple
as a submodule of a direct sum of simple modules. The image of \(F\)
in \(P/P^pP'\) is the module radical for each prime under consideration.
Indeed the kernels for the other primes have intersection of index
prime to \(p\), so imposing them leaves this image unchanged.

For each \(p\) take a collection of pairwise nonisomorphic nontrivial
simple \(\F_pH\)-modules \(S\). Set
\[
 K_S=\End_H(S)=\F_{q_S},\qquad q_S=p^{e_S},\qquad
 r_S=\dim_{\F_p} S.
\]
Here \(K_S\) is a field by Schur's lemma and the finite division
ring theorem.
Take a set \(\mathcal D_S\) of projective points of \(\Hom_H(V_{(p)},S)\)
over \(K_S\). Write \(f\) for a representative of a point and also
for the corresponding map on \(P\), and set \(N_f=\ker(f\colon P\to S)\).
Suppose that for every such point there is a subgroup \(H_f\le G\) with
\begin{equation}\label{eq:rad-supplement}
 PH_f=G,\qquad H_f\cap P=N_f,\qquad D_0\not\le H_f'.
\end{equation}
The supplements may be chosen separately, as in the application of
Corollary~\ref{cor:layer-omission}. We require no global splitting.
Choose any complete flag \(0=Y_0<\dots<Y_m\) in the span of
\(\mathcal D_S\), separately for each \(S\). Let \(n_{S,i}\) count the
points of \(\mathcal D_S\) in \(Y_i\) but outside \(Y_{i-1}\), and put
\begin{equation}\label{eq:rad-weight}
 \beta_p(n)=b_p((p-1)n)
   =\left\lceil\log_p\bigl(1+(p-1)n\bigr)\right\rceil,
 \qquad B_S=\sum_i \beta_p(n_{S,i}).
\end{equation}

\begin{theorem}\label{thm:radical}
Under \eqref{eq:rad-supplement}, for every choice of these flags,
\begin{equation}\label{eq:rad-cost}
                 |D_0|\ \ge\ \prod_{p,S} p^{B_S}.
\end{equation}
For any one binary module \(S\) with \(\mathcal D_S\ne\varnothing\)
we may increase \(B_S\) by one. If also \(r_S=2\) and
\(|\mathcal D_S|\ne3\), we may increase it by two in total.
These improvements hold simultaneously for several binary modules
if a common odd-order subgroup of \(H\) acts nontrivially on each.
\end{theorem}

A row in characteristic \(p\) may contribute to the order at another
prime, so \eqref{eq:rad-cost} makes no divisibility assertion.
To see how the factors combine, we count characters on \(C\) and
maps on \(D_0/C\) separately.

\subsection{Choosing the characters}

We shall use the following elementary observation. Independent
\(H\)-maps to \(S\) over \(K_S\) are jointly onto the corresponding
product of copies of \(S\). A proper image would be killed by a
nonzero map from that product to \(S\), by semisimplicity, giving
a row relation. The same proof allows independent families for
different simple types to be combined, since homomorphisms between
distinct types are zero.

For each prime \(p\) fix a \(p'\)-subgroup \(D_p\le H\), possibly trivial,
and write \(V_{p'}=\prod_{\ell\ne p}V_{(\ell)}\). We first arrange a
common action of \(D_p\) on the characters to be counted. In
\((G/F)/V_{p'}\) choose a complement to \(V_{(p)}\) over \(D_p\).
Existence and conjugacy by the kernel in any such extension by
an elementary abelian \(p\)-group follow by averaging. Indeed, for
a factor set \(c\) of a section, the cocycle identity gives
\[
 c(x,y)=b(x)+x b(y)-b(xy),\qquad
 b(x)=|D_p|^{-1}\sum_{y\in D_p}c(x,y).
\]
The difference of two splittings is a crossed homomorphism \(a\)
and satisfies \(a(x)=v-xv\) for \(v=|D_p|^{-1}\sum_{y\in D_p}a(y)\).
The chosen complement maps to a complement over \(D_p\) in \(G/N_f\)
for every row of characteristic \(p\). Another such complement is
the restriction of \(H_f/N_f\) to \(D_p\). Conjugating each \(H_f\) by a
suitable element of \(P\), we may therefore suppose that it contains
the full inverse image in \(G\) of our chosen complement.
This preserves \eqref{eq:rad-supplement}.

Since \(F\le N_f\le H_f\), we have
\(D_0=C[H_f,F]\le CH_f'\). Thus \(C\le H_f\) and \(C\not\le H_f'\).
Take a homomorphism \(\chi_f\colon H_f\to\Q/\Z\) nonzero on \(C\).
Multiplying by an integer, we may arrange that its restriction
\(\psi_f\) to \(C\) has prime order \(\ell=\ell_f\). Identify the
subgroup of order \(\ell\) in \(\Q/\Z\) with \(\F_\ell\). Then \(\psi_f\)
is an \(H_f\)-fixed vector of
\[
                 X_\ell=\Hom(C/[F,C],\F_\ell),
\]
on which \(P\) acts through \(V\). The function
\begin{equation}\label{eq:rad-function}
 R_f(x,c)=\psi_f([x,c])=A_f(f(x),c)
             \qquad(x\in P,\ c\in F)
\end{equation}
has the indicated factorization. Indeed \([N_f,F]\le N_f'\) and
\(N_f'\lhd P\), so replacing \(x\) by \(xm\) with \(m\in N_f\) leaves
the value unchanged. We have \(A_f(0,c)=0\) and \(R_f\ne0\) since
these commutators generate \(C\). For each \(x\) the function is
additive in \(c\), by \(F\)-invariance of \(\psi_f\).
The identity
\[
             [xx',c]={}^{x}[x',c]\,[x,c]
\]
shows that \(A_f\) is additive in the first variable if and only if
\(\psi_f\) is \(P\)-fixed. For the forward implication, test
invariance on the generators \([x',c]\) of \(C\).

\subsection{Characters in different characteristics}

Suppose \(\ell\ne p\). Then \(\psi_f\) cannot be \(P\)-fixed, since an
additive map from \(S\) to \(\F_\ell\) is zero. It is fixed by \(V_{p'}\)
and by \(J_f=\ker(f|_{V_{(p)}})\). For \(J\le V_{(p)}\) let \(E_J\) be averaging
over \(J\) on \(X_\ell\). The \(G\)-stable space
\[
              Z_f=(E_{J_f}-E_{V_{(p)}})X_\ell^{V_{p'}}
\]
is nonzero, as the difference of projections does not kill \(\psi_f\).
Stability follows from \(H\)-invariance of \(J_f\).

For fixed \(\ell\) the spaces \(Z_f\) form a direct sum as \(p\ne\ell\),
\(S\) and \(f\) vary. Indeed for the same \(p\) distinct points give
kernels summing to \(V_{(p)}\) by joint surjectivity. Thus
\(E_{J_f}E_{J_g}=E_{V_{(p)}}\), so the corresponding differences of
projections have product zero. For different primes each
difference annihilates the other space by the fixed-point condition.
Each difference acts as the identity on its own space and kills
\(X_\ell^{V_{\ell'}}\), which contains the characters with
\(p=\ell_f=\ell\) and their \(G\)-translates.

We claim that \(|Z_f|\ge p^{\mu_S}\), where
\begin{equation}\label{eq:rad-weights}
 \mu_S=
 \begin{cases}
    r_S\log_p(p+1) & p\text{ odd},\\
    (r_S+1)\log_2 3 & p=2 .
 \end{cases}
\end{equation}
On \(Z_f\) the group \(V_{(p)}\) acts through \(S=V_{(p)}/J_f\) without nonzero
fixed vectors. Over an algebraic closure of \(\F_\ell\) this action
is simultaneously diagonalizable. A primitive \(p\)th root of unity
identifies the weights with elements of \(S^\vee\). Their set is
nonempty, excludes zero and is \(H\)-stable, so spans \(S^\vee\) by
irreducibility. It meets at least \(r_S\) prime-field lines, each
containing at least \(u\) weights, where \(u\) is the multiplicative
order of \(\ell\) modulo \(p\). Indeed the weights are closed under
multiplication by \(\ell\) by Frobenius conjugacy. Now
\(\ell^u\ge p+1\). For \(p=2\) a stable basis would have a nonzero
fixed sum, so there are at least \(r_S+1\) distinct weights and
\(\ell\ge3\). This proves the claim.

\subsection{Counting along a flag}

Fix \(p\), order the simple types arbitrarily and consider the rows
with \(\ell_f=p\). In each layer \(Y_i\setminus Y_{i-1}\) normalize
all representatives to have the same nonzero image in
\(Y_i/Y_{i-1}\). Let \(L_i\) be the common kernel in \(P\) of \(Y_{i-1}\)
and of the spans for all preceding types at \(p\). On \(L_i\) the
current representatives agree and are onto \(S\) by joint
surjectivity. Apply to functions on \(P\times F\) the linear map
\begin{equation}\label{eq:rad-difference}
 \Delta_i R=\bigl(R(xz,c)-R(x,c)\bigr)_{x\in P,\ z\in L_i,\ c\in F}.
\end{equation}
It kills the functions of all preceding layers and types. Taking
\(x=1\) recovers \(A_f\) from \(\Delta_i R_f\) for a current row.
In particular these images are nonzero. Write \(t_{S,i}\) for
their number of distinct projective classes over \(\F_p\).
The images of a layer contribute at least their rank to the
increase of the dimension of the span of the \(\psi_f\), since
\(\psi_f\mapsto\Delta_i R_f\) is linear and kills all earlier
characters under consideration. An \(a\)-dimensional space over
\(\F_p\) has \((p^a-1)/(p-1)\) projective points. Hence for the
rows in characteristic \(p\) with \(\ell_f=p\) the rank is at least
\begin{equation}\label{eq:rad-flag-rank}
                         \sum_{S,i} \beta_p(t_{S,i}).
\end{equation}

Suppose two distinct points of the same type in the same flag
layer have proportional images in
\eqref{eq:rad-difference}. After multiplying one \(\chi_f\) by
an integer prime to \(p\), the images agree. Hence \(A_f=A_g=A\) and
\[
           A(u+h,c)-A(u,c)=A(v+h,c)-A(v,c)
                         \qquad(u,v,h\in S).
\]
Here \(x\) prescribes \((f(x),g(x))\) arbitrarily and \(z\) prescribes
\(h\) independently. Taking \(v=0\) gives linearity of \(A\) in the
first variable over \(\F_p\).

For every row with this linearity, \(\psi_f\) is fixed by \(G=PH_f\).
In particular \eqref{eq:rad-function} vanishes when \(c\in C\).
By additivity in \(c\) we have a nonzero \(H\)-equivariant homomorphism
\(\rho_f\colon F/C\to S^\vee\) with
\begin{equation}\label{eq:rad-linear}
           \psi_f([x,c])=\langle f(x),\rho_f(cC)\rangle ,
\end{equation}
where the pairing is evaluation over \(\F_p\). Coincident images
give the same \(\rho_f\) after the scaling just described.
Let \(j_S\) be the dimension of the span of these maps over
\(\End_H(S^\vee)\), a field of order \(q_S\). Independent maps are
jointly onto, by applying the observation above to the elementary
abelian quotients of \(F/C\) at the respective primes. Duality
preserves distinctness of the simple types. The restrictions to
\(D_0/C=[H,F/C]\) are still jointly onto since \([H,S^\vee]=S^\vee\).
Thus
\begin{equation}\label{eq:rad-upper-layer}
                  |D_0/C|\ \ge\ \prod_{p,S}p^{r_S j_S}.
\end{equation}

\subsection{When two rows give the same map}

Write \(P_p\) for the preimage of \(V_{(p)}\) in \(P\), and put
\[
          A=P_p^p P_p',\qquad E=P_p/A,\qquad W=F/A.
\]
Here \(A\le F\), and \(E/W=V_{(p)}\). The \(G\)-module \(E\)
need not split over \(W\), and the action of \(P/P_p\) on \(E\)
need not be trivial.

\begin{lemma}\label{lem:rad-shared}
Suppose two distinct points of \(\mathcal D_S\) have
representatives \(f,g\) and characters giving the same nonzero
map \(\rho\) in \eqref{eq:rad-linear}. Write \(\rho(c)\) for \(\rho(cC)\).
Then \(\rho(A)\ne0\), and
\[
            \beta(xA,yA)=\rho([x,y])\qquad(x,y\in P_p)
\]
is a nonzero alternating bilinear map on \(E\) with radical
\(\ker f\cap\ker g\), taking the kernels on \(E\).
In particular \(\Hom_H(S\otimes_{\F_p} S,S^\vee)\ne0\).
\end{lemma}

\begin{proof}
Every \(G\)-equivariant homomorphism \(\eta\colon P_p\to S^\vee\)
kills \(F\). In fact it is invariant under \(P\) and extends uniquely
to \(P\), since \([P:P_p]\) is prime to \(p\). To see existence, take
coset representatives \(r_i\) and write
\(r_i x=u_i(x)r_{\sigma_x(i)}\) with \(u_i(x)\in P_p\). Then
\[
           x\longmapsto [P:P_p]^{-1}\sum_i\eta(u_i(x))
\]
is a homomorphism by multiplication of the coset equations.
It restricts to \(\eta\) by \(P\)-invariance. A difference of extensions
factors through \(P/P_p\), proving uniqueness and hence equivariance
of the extension. Now use the definition of \(F\).

Suppose \(\rho(A)=0\). Then \(\psi_f\) kills \([P,A]\) by
\eqref{eq:rad-linear}. For \(x\in P_p\) and \(y\in N_f\cap P_p\)
use the character on \(H_f\) itself to define
\[
          \langle f(x),\lambda_f(yA)\rangle=\chi_f([x,y]).
\]
Indeed \([x,y]\in P_p'\le A\le H_f\). The right hand side is
additive in \(x\), since the conjugation error in the commutator
identity lies in \([P,A]\). It kills \(N_f\cap P_p\) in that variable,
so factors through \(S\) and takes values in the subgroup of order
\(p\) in \(\Q/\Z\). It is additive in \(y\) by the same identity for
the second variable and kills \(A\) there by \eqref{eq:rad-linear}.
Thus \(\lambda_f\colon (N_f\cap P_p)/A\to S^\vee\) extends \(\rho\)
on \(W\). It is \(H_f\)-equivariant by conjugation invariance of
\(\chi_f\) on \(H_f\). Since \(P_p\) acts trivially on \(E\) and \(S^\vee\)
and \(G=P_pH_f\) by \(f(P_p)=S\), it is \(G\)-equivariant.
The same holds for \(\lambda_g\).

In \(V_{(p)}\) the two kernels sum to \(V_{(p)}\). By semisimplicity we may
write \(V_{(p)}=U_1\oplus U_2\), with \(U_1=\ker f\) and \(U_2\) a complement
of \(\ker f\cap\ker g\) in \(\ker g\) as an \(H\)-module. The preimages
in \(E\) sum to \(E\) and intersect in \(W\). On these preimages the
restrictions of \(\lambda_f,\lambda_g\) agree on \(W\) and hence
define a single \(G\)-map \(E\to S^\vee\) extending \(\rho\) on \(W\).
The first paragraph forces this restriction to vanish, a
contradiction. We have proved \(\rho(A)\ne0\).

Commutation in \(P_p/C\) has central values of exponent dividing \(p\),
since \(P_p',P_p^p\le F\). Thus \(\beta\) is well defined, bilinear
and alternating. For \(x,y\in N_f\cap P_p\) and \(z\in P\) we have
\([z,[x,y]]\in C\cap N_f'\) by normality of \(N_f'\) in \(P\).
Applying \eqref{eq:rad-linear} and varying \(z\) shows that
\(\beta\) vanishes on \(\ker f\times\ker f\). Likewise it vanishes
on \(\ker g\times\ker g\).

If \(\beta=0\), then \(\rho\) kills \(P_p'\), so \(L(xA)=\rho(x^p)\)
is linear on \(E\). Indeed the power map is additive modulo \(P_p'\)
and \(\rho\) kills \(p\)th powers of elements of \(A\). The identity
\([x,x^p]=1\) gives \(\langle f(v),L(v)\rangle=0\) for every \(v\in E\).
Translating \(v\) by an element of \(\ker f\) shows that \(L\) kills
\(\ker f\), and likewise \(\ker g\). The two kernels sum to \(E\), so
\(L=0\), contradicting \(\rho(A)\ne0\).

The common kernel lies in the radical of \(\beta\) by the two
vanishing restrictions and the sum of the kernels. On the quotient
\(S\oplus S\) given by \((f,g)\) the induced map has the form
\[
       ((u,v),(u',v'))\longmapsto B(u,v')-B(u',v)
\]
for a nonzero \(H\)-equivariant bilinear map \(B\colon S\times S\to S^\vee\).
Its left and right kernels are zero by irreducibility, proving
the assertion on the radical.
\end{proof}

Applying Lemma~\ref{lem:rad-shared} to \(f\) and any further point
with the same \(\rho\) shows that all such rows factor through
\((f,g)\), so lie in \(\gen{f,g}_{K_S}\). If \(f,g\) are normalized
in the same layer, all the normalized representatives in that
layer sharing \(\rho\) have the form \(g+a(f-g)\) for \(a\in K_S\).
Thus there are at most \(q_S\) of them.
Write \(k_S\) for the number of layers with a repeated projective
image in \eqref{eq:rad-difference}. Choose one shared map \(\rho\)
from each such layer. These maps are independent over
\(\End_H(S^\vee)\). Indeed at layer \(i\) all the preceding bilinear
maps have \((L_i\cap P_p)/A\) in their radicals. The current map
does not, since \(f(L_i\cap P_p)=S\) by joint surjectivity on \(V_{(p)}\).
Consequently
\begin{equation}\label{eq:rad-independent}
                              j_S\ge k_S .
\end{equation}

\subsection{Extra dimensions from nonlinear functions}

Let \(Y(p)\le X_p^{V_{p'}}\) be the \(G\)-span of the \(\psi_f\) with
\(p=\ell_f\) for rows in characteristic \(p\). Each of these vectors
is fixed by the chosen copy of \(D_p\). The action on
\(X_p^{V_{p'}}\) factors through \((G/F)/V_{p'}\), so the same
complement supplies the \(D_p\)-action on all the submodules below. Put
\[
 \delta_S =
 \begin{cases}
   r_S-\dim_{\F_p}S^{D_p}
     &\text{if some \(A_f\) with \(\ell_f=p\) is nonlinear in \(f(x)\)},\\
   0 &\text{otherwise}.
 \end{cases}
\]
We show that the codimension of \(Y(p)^{D_p}\) in \(Y(p)\) is at least
\(\sum_S\delta_S\).

For a nonlinear \(A_f\) let \(W_f\) be the \(G\)-span of \(\psi_f\).
This is its \(P\)-span since \(H_f\) fixes it. The \(P\)-action factors
through \(S=P/N_f\) since \(N_f\lhd P\) fixes \(\psi_f\). The augmentation
ideal \(I\) of \(\F_p[S]\) is nilpotent, being generated by commuting
elements \(s-1\) whose \(p\)th powers vanish. By nonlinearity \(\psi_f\)
is not \(P\)-fixed. Hence \(IW_f\ne0\) and \(IW_f/I^2W_f\ne0\). We have
an isomorphism of \(G\)-modules
\[
       S\longrightarrow IW_f/I^2W_f,\qquad
       s\longmapsto (s-1)\psi_f\bmod I^2W_f.
\]
Indeed the map is additive by the product identity modulo \(I^2\)
and onto since \(W_f\) is cyclic over \(\F_p[S]\). It is
\(H_f\)-equivariant and \(P\) acts trivially on both sides, so
irreducibility gives the isomorphism.

Thus \(Y(p)\) has each indicated simple type as a composition factor.
The codimension of the fixed space for \(D_p\) is additive in a
composition series, by averaging. This gives the assertion, and
the dimension in \eqref{eq:rad-flag-rank} is counted entirely
in \(Y(p)^{D_p}\). Write \(x_S\) for the number of points in
\(\mathcal D_S\) with \(\ell_f\ne p\). Combining the direct sums in
\(X_\ell\) with \eqref{eq:rad-weights} gives
\begin{equation}\label{eq:rad-lower-layer}
 |C|\ \ge\ |C/[F,C]|\ \ge\
 \prod_{p,S} p^{\,\sum_i\beta_p(t_{S,i})+\mu_S x_S+\delta_S}.
\end{equation}
Indeed the orders of the \(X_\ell\) multiply to at most
\(|C/[F,C]|\) by taking primary components of this abelian group.

\subsection{Repetitions in characteristic two}

If \(p=2\) and \(r_S=e_S\), we can halve the preceding bound \(q_S\)
on the size of a repeated class in a layer. For \(f,g\) in the
class use the shared map \(\rho\) of Lemma~\ref{lem:rad-shared}.
The function
\[
                   Q(xA)=\rho(x^2)
\]
is quadratic on \(E\) with polar map \(\beta\), by the square identity
modulo \(C\) and \(\rho(a^2)=0\) for \(a\in A\). As \([x,x^2]=1\),
\begin{equation}\label{eq:rad-square}
         \langle f(v),Q(v)\rangle=\langle g(v),Q(v)\rangle=0
                                      \qquad(v\in E).
\end{equation}
It descends to \(S\oplus S\) via \((f,g)\). Indeed translating by a
vector in the common kernel adds a constant to \(Q\) since that
kernel is the radical of \(\beta\). The constant is annihilated
by every value of \(f\), so is zero.

Identify \(S\) with \(K_S\) and its dual with \(K_S\) by the trace.
Every normalized representative \(g+a(f-g)\) in this same class
has, after scaling the character, the same \(\rho\). Subtracting
the identity for \(g\) from the one for this representative gives
\[
    \Tr_{K_S/\F_2}\bigl(a(u-v)Q(u,v)\bigr)=0
                                  \qquad(u,v\in K_S).
\]
These conditions define a proper binary subspace of possible \(a\).
Otherwise \(Q(u,v)=0\) whenever \(u\ne v\), by trace duality. Both
coordinate restrictions would vanish, leaving just the bilinear
function \(B(u,v)\) of Lemma~\ref{lem:rad-shared}. For fixed
\(v\ne0\) a binary linear function of \(u\) vanishing off \(v\) also
vanishes at \(v\), since \(|K_S|\ge4\) by nontriviality of \(S\).
This contradicts \(B\ne0\). Thus at most \(2^{e_S-1}\)
representatives occur in the class.

\subsection{Combining the estimates}

\begin{proof}[Proof of Theorem~\ref{thm:radical}]
Put \(\alpha_S=e_S\), except that \(\alpha_S=e_S-1\) if \(p=2\) and
\(r_S=e_S\). The number of points with \(\ell_f=p\) in a layer is at
most \(p^{\alpha_S}t_{S,i}\), and equals \(t_{S,i}\) if there are no
repetitions. Using
\[
 \beta_p(p^\alpha n)\le\beta_p(n)+\alpha,\qquad
 \beta_p(n+1)\le\beta_p(n)+1
\]
for nonnegative integers \(\alpha,n\), we obtain
\(B_S\le\sum_i\beta_p(t_{S,i})+\alpha_S k_S+x_S\).
Equations \eqref{eq:rad-upper-layer} and \eqref{eq:rad-lower-layer}
now give the more precise estimate
\begin{equation}\label{eq:rad-full}
 |D_0|\ \ge\
 \prod_{p,S}
 p^{\,B_S+r_S j_S-\alpha_S k_S+(\mu_S-1)x_S+\delta_S}.
\end{equation}
As \(r_S\ge e_S\), \(j_S\ge k_S\) and \(\mu_S\ge1\), this proves
\eqref{eq:rad-cost}.

For \(p=2\) we have \(\alpha_S\le r_S-1\) and, since \(r_S\ge2\),
\(\mu_S-1\ge3\log_2 3-1>2\). The image of \(H\) on a
nontrivial simple binary module cannot be a \(2\)-group, since the
orbit count would give a nonzero fixed vector. Thus, for any one
such \(S\), a Sylow subgroup of \(H\) for some odd prime acts
nontrivially on \(S\). Take \(D_2\) acting nontrivially on all the
modules for which an improvement is sought. When
\(\mathcal D_S\ne\varnothing\) we have \(x_S>0\), \(\delta_S>0\) or
\(j_S>0\), according as we have a character in another characteristic,
a nonlinear function in characteristic two, or a linear one. Each
possibility gives an increase of at least one in \eqref{eq:rad-full}.

Suppose \(r_S=2\). The image is cyclic of order three or all of
\(\GL_2(2)\), and \(S^{D_2}=0\). Hence \(x_S>0\) or \(\delta_S>0\)
already yields an increase of at least two. By
\eqref{eq:rad-independent} the only remaining case needing attention
has
\[
             x_S=\delta_S=0,\qquad j_S=k_S=1 .
\]
All rows then have linear functions and the same projective class
of \(\rho\). Rescale the rows so that \eqref{eq:rad-linear} uses
the same \(\rho\) for all of them. This is possible because the
transpose identifies \(K_S\) with \(\End_H(S^\vee)\). More
precisely, replacing \(f\) by \(af\), \(a\in K_S^\times\), replaces
\(\rho_f\) by \((a^{-1})^\vee\rho_f\), leaving \(R_f\) and
\(\psi_f\) unchanged. We use this normalization only to count
the points. By Lemma~\ref{lem:rad-shared} the points lie on one projective line.
For \(K_S=\F_2\) there are at most three points.

For \(K_S=\F_4\) choose two independent representatives \(f,g\) and
use the quadratic map in \eqref{eq:rad-square} on their quotient.
The image of \(H\) acts by cube roots of unity on \(S\) and by their
inverses on \(S^\vee\) in trace coordinates. Thus
\[
                  Q(u,v)=\lambda u^2+\nu uv+\mu v^2 .
\]
Indeed the two coordinate restrictions are binary linear and the
mixed term is bilinear. Binary linear maps of \(\F_4\) are linear
combinations of \(u,u^2\), and products of such monomials span the
bilinear maps. Equivariance leaves precisely the indicated terms.
The identities \(\Tr(uQ)=\Tr(vQ)=0\) on the axes give
\(\lambda,\mu\in\F_2\). Setting \(v=1\) in the first and \(u=1\) in
the second, and using \(\Tr(\nu u^2)=\Tr(\nu^2u)\), gives
\(\mu=\lambda=\nu^2\). As the polar map is nonzero, all three
coefficients are one. On the axes the identity for any further
row \(af+bg\) now forces \(a,b\in\F_2\). Again there are at most
three points.

For at most two points the rank argument in
\eqref{eq:rad-flag-rank} gives the full \(B_S\) if the points lie
in distinct layers or there is only one point. If two lie in
one layer, restrict the original functions \eqref{eq:rad-function}
in the first variable to the common kernel of all earlier types.
There they are nonzero and distinct by joint surjectivity of the
two rows on this kernel, hence independent over \(\F_2\). All
earlier types vanish there. Thus their contribution to the rank
is two, equal to \(\beta_2(2)\), and the difference operators for
later types still kill them. Equation \eqref{eq:rad-upper-layer}
supplies the two additional dimensions in \(D_0/C\). The argument
applies to each indicated type in the chosen order.
\end{proof}

In odd characteristic we shall need to locate one extra factor
in the order estimate for the sign representation.

\begin{corollary}\label{cor:rad-sign}
Take just one odd prime \(p\) and a nontrivial one-dimensional sign
module \(S\) over \(\F_p\) in Theorem~\ref{thm:radical}. Suppose
\(n_{S,1}=1\) and \(n_{S,2}=p\). Then
\[
                    |[G,F]|\ge p^{B_S+1}.
\]
If \(H\) has order two and acts by \(-1\) on \(P/F\), then already
\(|[P,F]|\ge p^{B_S+1}\).
\end{corollary}

\begin{proof}
Choose \(D_p\) to be a Sylow \(2\)-subgroup of \(H\), so \(S^{D_p}=0\).
By Lemma~\ref{lem:rad-shared} there are no repetitions in
\eqref{eq:rad-difference}, since \(S\otimes_{\F_p}S\) is trivial
whereas \(S^\vee\) is nontrivial. If some \(\ell_f=p\), the bounds
\eqref{eq:rad-upper-layer} and \eqref{eq:rad-lower-layer} thus
give an extra factor \(p\), in \(D_0/C\) for a linear function and
in \(C\) for a nonlinear one. If all characters have \(\ell_f\ne p\), each
point contributes at least \(p+1\) to \(|C|\) by \eqref{eq:rad-weights}.
The first two layers contain \(1+p\ge4\) points of total weight
three, and \(\beta_p(n)\le n\) for all subsequent layers. This gives
the extra factor in \(C\) as well.

Now suppose \(|H|=2\) and \(H\) acts by \(-1\) on \(P/F\).
Then \(F=P^pP'\) by semisimplicity in odd characteristic.
Suppose a linear case occurs and take the corresponding map \(\rho\)
of \eqref{eq:rad-linear}. The induced alternating map
\((xF,yF)\mapsto\rho([x,y]C)\) on \(P/F\) is zero, since \(H\) acts
trivially on its tensor square and by sign on \(S^\vee\). Thus
\(\rho\) kills \(P'\) and \(L(xF)=\rho(x^p C)\) is linear, by passing
to \(P/P'\) and using the exponent of \(S^\vee\). The identity
\([x,x^p]=1\) gives \(f(v)L(v)=0\) in scalar coordinates for every
\(v\in P/F\). The complement of \(\ker f\) spans \(P/F\), so \(L=0\).
This contradicts \(F=P^pP'\) and \(\rho\ne0\). The remaining cases
give the asserted bound in \(C=[P,F]\).
\end{proof}
\section{Row pairings and non-self-dual blocks}\label{sec:paired}

The vector coordinates of the boundary impose linear equations on
the rows. The central coordinate couples a row of type \(S\) to
one of type \(S^\vee\). We first compute the resulting pairing,
allowing \(S\) to be self-dual. We then treat two distinct types
by counting the left and right radicals of a single matrix.

\subsection{The pairing on the boundary kernels}

Use the notation of Section~\ref{sec:layers}. Fix a generating
tuple \(\mathbf h\) in \(H\) with \(W_g(\mathbf h)=b\). Let \(S\)
be a simple constituent of \(V\) or the dual of one. Write
\[
 K=\End_H(S)=\F_q,\qquad q=p^e,\qquad d=\dim_K S .
\]
The field trace identifies the \(K\)-dual of \(S\) with \(S^\vee\).
Write \(\langle\, ,\,\rangle\) for evaluation with values in \(K\).
The averaging operator for \(D_p\) on the dual is the transpose
of the one on \(S\), so both vanish even if one type is absent.

Use distinct formal generators \(a\) for the \(2g\) positions of
\(\mathbf h\), writing \(a\) also for the corresponding element of
\(H\) in action formulas. Let \(t_1,\ldots,t_{4g}\) be the letters
of \(W_g\) in order and \(p_i\in H\) the product through letter
\(i\), with \(p_0=1\). For \(x\in S^{2g}\) put
\[
 x_{a^{-1}}=-a^{-1}x_a,\qquad x'_i=p_{i-1}x_{t_i},\qquad
 X_i=\sum_{k=1}^i x'_k,\qquad \partial x=X_{4g}.
\]
Thus \(\partial x\) is the vector coordinate of the word on the
entries \((x_a,a)\) in \(S\rtimes H\). Set
\(\Delta v=((1-a)v)_a\), the principal row of \(v\). Use the same
notation for rows \(y\in(S^\vee)^{2g}\), writing \(Y_i\) for their
partial sums. Define
\begin{equation}\label{eq:paired-pi}
 \Pi(x,y)=
   \sum_{i=1}^{4g}\langle X_{i-1},y'_i\rangle
          +\sum_a\langle x_a,y_a\rangle .
\end{equation}
The second sum runs over the \(2g\) generators. Write \(\Pi^\vee\)
for the same expression with the modules interchanged and the
pairing transposed.

\begin{lemma}\label{lem:paired-rows}
Both boundary maps \(\partial\) are surjective, and
\[
 \partial\Delta v=(1-b)v,\qquad
 \Pi(\Delta v,y)=\langle v,\partial y\rangle,\qquad
 \Pi(x,y)+\Pi^\vee(y,x)=\langle\partial x,\partial y\rangle .
\]
The pairing induced by \(\Pi\) between
\[
 \mathcal M(S)=\ker(\partial\colon S^{2g}\to S)/\Delta(S^b)
 \quad\text{and}\quad \mathcal M(S^\vee)
\]
is perfect. The common dimension over \(K\) is
\begin{equation}\label{eq:paired-dimension}
             \ell=2(g-1)d+\rank_K(1-b|_S).
\end{equation}
\end{lemma}

\begin{proof}
For \(x=\Delta v\) the sum telescopes to \(X_i=(1-p_i)v\).
For general \(x,y\) sum the successive differences of
\(\langle X_i,Y_i\rangle\). The terms
\(\langle x'_i,y'_i\rangle\) contribute twice
\(\sum_a\langle x_a,y_a\rangle\) by invariance, proving the identity
for \(\Pi+\Pi^\vee\).

Suppose \(\Pi(x,-)\) vanishes on the boundary kernel in
\((S^\vee)^{2g}\). Extending a functional from the image of this
boundary map to \(S^\vee\) gives \(v\in S\) such that
\(\Pi(x,y)=\langle v,\partial y\rangle\) for all \(y\).
Put \(v_i=p_i^{-1}(X_i-v)\). If \(a\) occurs positively at \(i\)
and negatively at \(j\), the coefficient of \(y_a\) in the
difference of the two sides is
\[
 p_{i-1}^{-1}(X_{i-1}-v)-p_j^{-1}(X_{j-1}-v)+x_a
          =v_{i-1}-v_j .
\]
Thus \(v_{i-1}=v_j\), and
\[
 v_i=a^{-1}(v_{i-1}+x_a)=a^{-1}(v_j+x_a)=v_{j-1}.
\]
Number the five vertices of one commutator locally from \(0\)
to \(4\). The first generator identifies the pairs \((0,3)\)
and \((1,2)\), the second \((1,4)\) and \((2,3)\). Consequently every
\(v_i\) equals \(v_0=-v\), so \(x=\Delta v\). Conversely, for this
row \(v_i=-v\) by telescoping, and the same coefficient calculation
proves \(\Pi(\Delta v,y)=\langle v,\partial y\rangle\).

Taking \(x=0\) shows that any \(v\) annihilating the image of the
dual boundary map lies in \(S^H=0\). Interchanging the modules
gives surjectivity on the other side. On the two boundary kernels
the left radical is now \(\Delta(S^b)\), and the identity for
\(\Pi+\Pi^\vee\) gives the right radical \(\Delta((S^\vee)^b)\).
Since \(\ker\Delta=S^H=0\), the dimension on the left is
\((2g-1)d-\dim_K S^b\), as asserted.
\end{proof}

\subsection{Minimum rank over an extension field}

The central equations will be affine over the prime field, even
when the ranks of interest are over \(K\). In the next lemma
\(\Alt_n(K)\) denotes the space of alternating \(n\)-by-\(n\)
matrices over \(K\).

\begin{lemma}\label{lem:paired-rank}
Let \(\mathcal A\) be a nonempty \(\F_p\)-affine subspace of
\(\Mat_{m,n}(K)\) or \(\Alt_n(K)\), of \(\F_p\)-codimension \(c\).
Put \(\epsilon=1\) in the rectangular case and \(\epsilon=2\)
in the alternating case. If the minimum \(K\)-rank in \(\mathcal A\)
is \(\epsilon r\), then
\[
 p^c\ \ge\ \prod_{i=0}^{r-1}(1+q^{\epsilon i})
      \ \ge\ 2^{\mathbf 1_{r>0}} q^{\epsilon\binom r2}.
\]
\end{lemma}

\begin{proof}
For \(r=0\) the assertion is immediate. Otherwise change bases
to support a member of minimum rank on a leading
square of size \(\epsilon r\), using congruence in the alternating
case. Intersect the family with the subspace supported on that
square. On the square we obtain a nonempty affine family \(A+L\)
of nonsingular matrices, of codimension at most \(c\), since the
original equations suffice.

Let \(X\cdot Y\) be the dot product on all entries in the
rectangular case and on the strictly upper triangular entries
in the alternating case. Write \(C=L^\perp\) for the annihilator
under \(\Tr_{K/\F_p}(X\cdot Y)\). This pairing is perfect, so
\(|C|\le p^c\). With \(\psi\) the composition of the field trace
and a nontrivial additive character of \(\F_p\), put
\[
 Q(z)=\sum_{Y\in C}\psi(A\cdot Y)z^{\rank_K(Y)/\epsilon}.
\]
For independent uniform columns \(x,y\) of length \(\epsilon r\)
take \(X=xy^{\mathsf T}\) in the first case and
\(X=xy^{\mathsf T}-yx^{\mathsf T}\) in the second. In either case
\(X\cdot Y=x^{\mathsf T}Yy\). Averaging first over \(y\) gives
\(\mathbb E\,\psi(-X\cdot Y)=q^{-\rank_K(Y)}\).
For \(0\le i<r\), a sum of \(i\) independent copies of \(X\)
has rank at most \(\epsilon i\), so cannot belong to \(A+L\).
By character orthogonality the probability of membership is
\(Q(q^{-\epsilon i})/|C|\). As \(Q(0)=1\) and \(\deg Q\le r\),
\[
                Q(z)=\prod_{i=0}^{r-1}(1-q^{\epsilon i}z).
\]
The sum of the absolute values of its coefficients is
\(\prod_{i=0}^{r-1}(1+q^{\epsilon i})\), and by the definition
of \(Q\) this is at most \(|C|\). Keeping the factor \(2\) for
\(i=0\) proves the second inequality.
\end{proof}

\subsection{Omitting several coordinates at once}

We record a criterion for passing from radicals to subgroups.
Fix the splitting, starting tuple \(\mathbf t_0\) and decomposition
\[
            (w[G,J])W_g(\mathbf t_0)^{-1}=\prod_k u_k,
                 \qquad u_k\in U_k ,
\]
as in Proposition~\ref{prop:layer-structure}. Write \(Z_j=U_j'\)
for the block under consideration. In \(U_j\rtimes H\) the target
is \((u_j,b)\).

\begin{lemma}\label{lem:paired-omit}
Suppose \((G,w)\) is minimal. Let \(L\le U_j\) be \(H\)-stable
with \(L\cap Z_j=L'\), and write
\[
 W=(LZ_j/Z_j)\oplus\bigoplus_{k\ne j}V_k\ \le V .
\]
Let \(M\) be the inverse image of \(W\rtimes H\) in \(G\).
If \((u_j,b)\) is conjugate by \(U_j\) to \((u,b)\) with
\(u\in L\), then a conjugate of \(w\) lies in \(M'[G,J]\).
In that case there is one \(z\in[G,J]\) such that \(z\notin M_f'\)
for every nonzero row \(f\) from \(V\) to a simple module with
\(f(W)=0\).
\end{lemma}

\begin{proof}
In \(E\) the image of \(M\) contains the starting entries and
\(L\). The latter lies in the image of \(M'\), since that image
contains \(L'\) and commutators with the preimage of \(H\)
span \(L/L'\). Indeed this quotient is a semisimple submodule
of \(V_j\) without trivial constituents. The same reasoning
applies to each \(U_k\) with \(k\ne j\). The conjugation in the
hypothesis, lifted to \(G\), changes \(u_j W_g(\mathbf t_0)\)
to \(u W_g(\mathbf t_0)\) in \(E\) and fixes all the other
factors. Thus the conjugated element is \(w_0z\) with
\(w_0\in M'\) and \(z\in[G,J]\). For every indicated row,
\(M\le M_f<G\), so minimality gives \(z\notin M_f'\).
If \(W=V\), there are no such rows and one may take \(z=1\).
\end{proof}

\subsection{The rectangular central equation}

\begin{proposition}\label{prop:paired}
In the setting of Proposition~\ref{prop:layer-structure}, let
\((G,w)\) be minimal, \(g\ge2\) and \(|G|<T(g+1)\). Suppose
\[
        V_j=S^\mu\oplus(S^\vee)^\nu,\qquad S\not\simeq S^\vee ,
\]
where either multiplicity may be zero. For any generating expression
of genus \(g\) for \(wP\) in \(H\), any starting lifts \(\mathbf t_0\)
in \(C_0\) and any decomposition \eqref{eq:layer-target}, changes
by \(U_j\) realize the assigned factor \(u_j\) and satisfy the
generation test for both types.
\end{proposition}

In \(U_j\) the preimage of either summand is abelian. Indeed
each scalar component of its commutator restricts on every pair
of copies to an invariant bilinear form, which vanishes by
non-self-duality. On each preimage, averaging over the
normal Hall \(p'\)-subgroup \(D_p\) of \(R_{i-1}/P\) projects
onto \(Z_j\), since \(S^{D_p}=(S^\vee)^{D_p}=0\). Its kernel
therefore splits off the given summand \(H\)-equivariantly.
Denote the two splittings by \(x\mapsto\widehat x\) and
\(y\mapsto\widehat y\). The coordinates
\((x,y,z)\in S^\mu\times(S^\vee)^\nu\times Z_j\) represent the
element \(\widehat y\,\widehat x\,z\), with the dual summand first.
The \(H\)-action is diagonal and the law is
\begin{equation}\label{eq:paired-law}
 \begin{aligned}
 (x,y,z)(x',y',z')&=(x+x',y+y',z+z'+\gamma(C(x,y'))),\\
 C(x,y')&=(\langle x_r,y'_s\rangle)_{r,s}.
 \end{aligned}
\end{equation}
Here \(\gamma\colon\Mat_{\mu,\nu}(K)\to Z_j\) is an \(\F_p\)-linear
surjection. Indeed, by Schur's lemma and trace duality every
invariant \(\F_p\)-bilinear pairing on \(S\times S^\vee\) has
the form \(\Tr_{K/\F_p}(\alpha\langle\, ,\,\rangle)\) for some
\(\alpha\in K\). Applying this to the scalar components of the
cross commutator gives \(\gamma\). The cross commutators generate
\(Z_j\), which is consequently trivial if a summand is absent.

Take changes of the entries on the left, specified by rows
\(x_r\in S^{2g}\), \(y_s\in(S^\vee)^{2g}\). The resulting
boundary change has vector coordinates \(\partial x_r,\partial y_s\)
and central coordinate
\[
                    \gamma\big((\Pi(x_r,y_s))_{r,s}\big).
\]
In fact the prefix sums in \eqref{eq:paired-pi} come from
successive multiplications in \eqref{eq:paired-law}. The inverse
of \((x,y,z)\) has central coordinate \(-z+\gamma(C(x,y))\),
contributing the second sum in \eqref{eq:paired-pi} once for
each generator. All central changes of individual entries cancel.

Write \(u_j=(x^0,y^0,z^0)\). Choose multiplicity coordinates so
the first \(m\) entries of \(x^0\) vanish modulo \((1-b)S\)
and the remaining entries are independent there. Do likewise
for \(y^0\) with \(n\) vanishing entries. Under basis changes \(T_1,T_2\) on the two multiplicity spaces
we have \(C(T_1x,T_2y)=T_1C(x,y)T_2^{\mathsf T}\).
Thus we simply replace \(\gamma\) by the map
\(A\mapsto\gamma(T_1^{-1}A(T_2^{-1})^{\mathsf T})\). Conjugating \((u_j,b)\) by a
block element adds an arbitrary vector in \((1-b)V_j\) to its
vector coordinate. Thus the indicated entries may be made zero
exactly. Keep the notation \(z^0\) for the new central coordinate.
Such conjugations are reversible on solutions and only add
principal rows to the entries.

For \(bv=v,\ bv'=v'\), conjugation by \((v,v',0)\) preserves
the vector coordinates and adds
\[
               \gamma\big(C(v,y^0)-C(x^0,v')\big)
\]
to \(z^0\). The matrices inside \(\gamma\) range over all matrices
vanishing on the first \(m\)-by-\(n\) corner. Indeed \(S^b\)
pairs perfectly with \(S^\vee/(1-b)S^\vee\), since the annihilator
of \((1-b)S^\vee\) is \(\ker(1-b^{-1}|_S)\). Thus we can assign
the columns past \(n\) by choosing \(v\) row by row, and then
the entries in rows past \(m\) of the first \(n\) columns by the
dual argument using just the first \(n\) entries of \(v'\).

Let \(\mathcal A\) be the projection of \(\gamma^{-1}(z^0)\)
onto the first \(m\)-by-\(n\) corner. This is a nonempty affine
family over \(\F_p\), of codimension \(c\le\log_p|Z_j|\).
It suffices to realize any member as the matrix of pairings of
the rows with zero boundary. Indeed the other rows may be chosen
arbitrarily in their prescribed fibers by Lemma~\ref{lem:paired-rows},
and the central difference can then be removed by the conjugations
just described. Conversely, any solution yields a member of this
family.

Applying \(\partial\) modulo \((1-b)S\) to a principal row
combination forces all coefficients past \(m\) to be zero. The
same holds on the dual side past \(n\). The generation test is
therefore independence of the \(m\) classes in \(\mathcal M(S)\)
and of the \(n\) classes in \(\mathcal M(S^\vee)\). By the perfect
pairing, a matrix of rank \(t\) occurs for such families if and
only if
\begin{equation}\label{eq:paired-realize}
                            m+n-t\le \ell .
\end{equation}
Indeed \(n-t\) independent covectors must fit in the annihilator
of the first span. Conversely, put the matrix in the form of an
identity block of size \(t\) with zeros elsewhere. Use the first
\(m\) basis vectors, their first \(t\) dual covectors and \(n-t\)
further basis covectors past the first \(m\). Reversing the basis
changes realizes the original matrix. The criterion includes
\(m=0\) or \(n=0\).

\subsection{Counting both radicals}

\begin{proof}[Proof of Proposition~\ref{prop:paired}]
Suppose the lift fails. Choose \(A\in\mathcal A\) of minimum
rank \(t\), and set
\[
             a=m-t,\qquad a'=n-t,\qquad u=t+a+a'.
\]
Since \eqref{eq:paired-realize} fails for every member,
\begin{equation}\label{eq:paired-defect}
                     u=m+n-t\ge 2(g-1)d+1 .
\end{equation}

The two radicals are the spaces of row coefficients
\[
 \{f\in K^{1\times m}:fA=0\},\qquad
 \{f'\in K^{1\times n}:A(f')^{\mathsf T}=0\}.
\]
Under \(A\mapsto T_1AT_2^{\mathsf T}\) the rows become
\(fT_1^{-1}\) and \(f'T_2^{-1}\). Thus a change of bases on the
rows with zero boundary puts \(A\) in the identity block form
above and both radicals in the final coordinate directions.
Extend \(A\) by zeros to a \(\mu\)-by-\(\nu\) matrix \(\widehat A\). By the
description of the central changes, one conjugation preserving
the vector coordinates makes the central target
\(\gamma(\widehat A)\). Retain all vector coordinates except
\(t+1,\ldots,m\) on the first side and \(t+1,\ldots,n\) on the
second. Let \(L\le U_j\) be generated by the corresponding copies
of \(S\) and \(S^\vee\) in the two equivariant splittings.
By \eqref{eq:paired-law}, \(L\cap Z_j=L'\) is the image under
\(\gamma\) of the matrices supported on the retained rows and
columns. Indeed the pairing gives each elementary entry there as
a cross commutator, and those entries suffice for closure under
multiplication and inversion. Hence \(L\) contains the new block
factor, including its central coordinate.

Apply Lemma~\ref{lem:paired-omit} to \(L\). For every projective
row \(f\) in either radical, extended by zero on the remaining
coordinates, we have \([G,J]\not\le M_f'\). Also \(PM_f=G\)
and \(P\cap M_f=\ker(f\colon P\to S)\), with \(S^\vee\) in place of
\(S\) on the second side. Thus \eqref{eq:rad-supplement} holds
with \(H_f=M_f\) and \(D_0=[G,J]\). We apply
Theorem~\ref{thm:radical} with all primes, taking its intersection
of kernels to be \(J\).
Since \(S\) and \(S^\vee\) are nonisomorphic we may count both
sets of points simultaneously. In a complete flag in a radical
of dimension \(a\), the \(i\)th layer contains \(q^{i-1}\)
projective points, of weight
\(\beta_p(q^{i-1})=1+e(i-1)\) by \eqref{eq:rad-weight}.
A zero radical contributes zero. We obtain
\[
    |[G,J]|\ \ge\
        p^{a+a'}q^{\binom a2+\binom{a'}2}.
\]
The cost of the affine equations lies in a different factor,
since \(|J/[G,J]|\ge |Z_j|\ge p^c\). Lemma~\ref{lem:paired-rank}
gives \(p^c\ge 2^{\mathbf 1_{t>0}}q^{\binom t2}\). Finally
\(|V|\ge q^{d(\mu+\nu)}\) with \(\mu+\nu\ge u+t\). Thus
\begin{align}
 \log|G|&\ge \log|H|+(\log q)D+a+a'+\mathbf 1_{t>0},
                           \label{eq:paired-order}\\
 D&=d(u+t)+\binom t2+\binom a2+\binom{a'}2 . \notag
\end{align}
For \(1\le d_0\le d\), apply Cauchy's inequality to
\(t+d_0,a,a'\) after replacing \(d\) by \(d_0\). This gives
\[
       D\ge \frac{(u+d_0)^2}{6}
                  +(d_0-\tfrac12)u-\frac{d_0^2}{2}.
\]
If \(d\ge2\), take \(d_0=2\) and use \(u\ge4g-3\) in this
increasing function of \(u\). It follows that
\[
       D-(g^2+4g+1)\ge (10g^2+4g-44)/6>0\qquad(g\ge2),
\]
contradicting the order hypothesis.

If \(d=1\), the scalar image of \(H\) has order at least three,
as an action by signs is self-dual. Also \(q\ne4\), since on
\(\F_4^\times\) inversion is Frobenius and hence the two scalar
actions would be isomorphic over \(\F_2\). Thus \(q\ge5\), and
\(u\ge2g-1\) by \eqref{eq:paired-defect}. If \(a+a'\le1\) then
\(t\ge u-1\) gives \(D\ge u(u+1)/2\). Hence \eqref{eq:paired-order}
gives
\[
         \log|G|>1+(2g-1)2g\ \ge\ g^2+4g+1 .
\]
Otherwise \(a+a'+\mathbf 1_{t>0}\ge3\), since \(u\ge3\).
Taking \(d_0=1\) yields
\[
                 D\ge\left\lceil 2g^2/3+g-1\right\rceil .
\]
Use \(\log 3>3/2\) and \(\log 5>9/4\), since \(3^2>2^3\)
and \(5^4>2^9\). At \(g=2\) we have
\(D\ge4\), giving \(\log|G|>3/2+9+3>13\). For \(g\ge3\)
the same estimates give
\[
 \log|G|-(g^2+4g+1)>(g-1)(2g-5)/4>0.
\]
This final contradiction proves the proposition.
\end{proof}
\section{Orthogonal blocks}\label{sec:orthogonal}

A symmetric form on \(S\) gives an alternating form on the
boundary kernel modulo principal rows. For \(\dim_K S\ge2\)
one radical again suffices for the order estimate. For the sign
representation we shall need the union of the radicals and the
location of an extra factor in the character bound.

\begin{proposition}\label{prop:orthogonal}
In the setting of Proposition~\ref{prop:layer-structure}, let
\((G,w)\) be minimal, \(g\ge3\) and \(|G|<T(g+1)\).
Suppose \(V_j=S^m\), where \(S\) admits a nondegenerate
\(H\)-invariant symmetric nonalternating bilinear form \(\beta\)
over \(K=\End_H(S)\). Fix a generating expression of genus \(g\)
for \(wP\) in \(H\), starting lifts \(\mathbf t_0\) in \(C_0\)
and a decomposition \eqref{eq:layer-target}. Then changes by
\(U_j\) realize the assigned factor \(u_j\) and satisfy the
generation test for \(S\).
\end{proposition}

\subsection{The alternating form on rows}

Write \(q=|K|=p^e\) and \(d=\dim_K S\). The prime \(p\) is odd.
Otherwise \(x\mapsto\sqrt{\beta(x,x)}\) is a nonzero invariant
linear functional on \(S\), contrary to simplicity and \(S^H=0\).
The \(p\)th power on \(U_j\) induces an invariant linear map
\(V_j\to Z_j=U_j'\), since commutators are central of exponent
dividing \(p\) and \(p\mid\binom p2\). This map is zero because
\([H,V_j]=V_j\).

Write \(u\oplus v=uv[u,v]^{-1/2}\) in \(U_j\), taking the
exponent in \(\F_p\). This is an elementary abelian group law.
Indeed the central correction makes the product commutative, and
both associations of three factors give their ordered product
times the inverse square roots of the three pairwise commutators.
Powers are unchanged. Averaging over \(D_p\) in this additive
group projects onto \(Z_j\), as \(V_j^{D_p}=0\), and gives an
\(H\)-equivariant splitting. In the resulting coordinates on
\(V_j\times Z_j\) the original multiplication is
\[
         (x,z)(y,z')=(x+y,z+z'+\tfrac12[x,y]),
\]
where \([x,y]\) denotes the commutator of any lifts. There is
an \(\F_p\)-linear surjection \(\pi\colon\Alt_m(K)\to Z_j\) with
\begin{equation}\label{eq:orth-comm}
  [x,y]=\pi\big((\beta(x_i,y_k)-\beta(x_k,y_i))_{i,k}\big).
\end{equation}
In fact all invariant \(\F_p\)-bilinear forms on \(S\) are
\(\Tr_{K/\F_p}(\alpha\beta)\), \(\alpha\in K\), by Schur's
lemma and trace duality. They are symmetric. For each scalar
component of the commutator on \(S^m\), alternation therefore
forces the coefficient matrix to be skew-symmetric with zero
diagonal. This gives \eqref{eq:orth-comm}, and the commutators
span \(Z_j\).

Identify \(S\) with \(S^\vee\) by \(\beta\) and the field trace.
In the notation of \eqref{eq:paired-pi}, put
\[
 \begin{aligned}
 \tau(x,y)&=\tfrac12\big(\Pi(x,y)-\Pi(y,x)\big)\\
          &=\tfrac12\sum_{k<i}
                 \big(\beta(x'_k,y'_i)-\beta(y'_k,x'_i)\big).
 \end{aligned}
\]
For changes of the entries with rows \(x_1,\ldots,x_m\in S^{2g}\),
the boundary change has vector coordinates \(\partial x_i\)
and central coordinate
\(\pi((\tau(x_i,x_k))_{i,k})\). Indeed the inverse in the above
coordinates is \((-x,-z)\), and collecting the terms
\(\tfrac12[x,y]\) from successive letters gives precisely this sum.
On the boundary kernel Lemma~\ref{lem:paired-rows} gives
\(\Pi(x,y)+\Pi(y,x)=0\), so \(\tau\) agrees there with \(\Pi\).
In particular \(\mathcal M(S)\) is symplectic of dimension \(\ell\)
given by \eqref{eq:paired-dimension}.

\subsection{The affine family and its radicals}

Write \(u_j=(x^0,z^0)\). Let \(t\) be the dimension of the span
of the \(x_i^0\) modulo \((1-b)S\), and set \(n=m-t\).
As in the rectangular case, change multiplicity coordinates and
conjugate \((u_j,b)\) by an element of \(U_j\) so that the first
\(t\) images are independent and the last \(n\) entries are zero
in \(S\). The basis change acts on \eqref{eq:orth-comm} by
congruence, with the inverse absorbed into \(\pi\). Use \(z^0\)
for the central coordinate after conjugation.

For \(v\in(S^b)^m\), conjugating by \((v,0)\) preserves \(x^0\)
and adds \([v,x^0]\) to \(z^0\). Since
\(((1-b)S)^\perp=S^b\), the values \(\beta(v_i,x_k^0)\) for
\(k\le t\) may be prescribed independently in each row \(i\).
The matrix of all these pairings thus ranges over matrices
supported on the first \(t\) columns. Subtracting its transpose
gives every alternating matrix whose last \(n\)-by-\(n\) corner
vanishes. To obtain the leading alternating square it suffices
to specify one triangular half and set the other half to zero.

Let \(\mathcal A\subseteq\Alt_n(K)\) be the projection of
\(\pi^{-1}(z^0)\) onto this last corner. It is nonempty and
\(\F_p\)-affine of codimension \(c\le\log_p|Z_j|\).
We may choose the first \(t\) rows arbitrarily in their prescribed
fibers under \(\partial\). The last \(n\) rows must give a Gram
matrix in \(\mathcal A\), and the preceding conjugations can then
correct the central coordinate. As conjugation adds principal rows,
it preserves the generation test. Applying the boundary map
modulo \((1-b)S\) to a principal combination eliminates the first
\(t\) coefficients. Thus generation requires exactly that the
last \(n\) classes in \(\mathcal M(S)\) be independent.

A matrix of rank \(2r\) in \(\mathcal A\) is the Gram matrix
of \(n\) independent vectors in this symplectic space precisely
when \(2(n-r)\le\ell\). Indeed the radical of the span must fit
in its orthogonal complement, so \(n-2r\le\ell-n\). For sufficiency
use \(r\) symplectic planes and one vector from each of \(n-2r\)
additional planes, then change bases. Consequently if the lift
fails, every rank \(2r\) occurring in \(\mathcal A\) satisfies
\begin{equation}\label{eq:orth-defect}
                       k=n-r\ge(g-1)d+1 .
\end{equation}

Let \(\mathcal D\) be the union of the projective radicals of the
members of \(\mathcal A\). A point represents a row \(f\) on
the last \(n\) copies of \(S\), extended by zero elsewhere in
\(V\). We claim
\begin{equation}\label{eq:orth-omit}
                   [G,J]\not\le M_f'\qquad ([f]\in\mathcal D).
\end{equation}
Fix \(A\in\mathcal A\) of rank \(2r\). Change bases among the
last \(n\) coordinates so that the radical consists of the last
\(n-2r\) coordinate directions. Conjugate the target as above to
make its central coordinate \(\pi(\widehat A)\), where \(\widehat A\)
extends \(A\) by zeros. Let \(L\le U_j\) consist of the elements
whose vectors are supported on the first \(t+2r\) coordinates
and whose central coordinates lie in the image under \(\pi\)
of alternating matrices supported on that square. By
\eqref{eq:orth-comm} and the group law this is an \(H\)-stable
subgroup with \(L'=L\cap Z_j\), since the pairings of vectors
in two distinct retained copies give all elementary alternating
matrices there. It contains the conjugated block factor, so
Lemma~\ref{lem:paired-omit} applies to every row in the radical
of \(A\). Varying \(A\) gives \eqref{eq:orth-omit}. The conjugation
may vary with \(A\), while the subgroups \(M_f\) use the fixed
splitting throughout.

\subsection{Two ways to count the kernel}

We apply Theorem~\ref{thm:radical} at the single prime \(p\).
Let \(F_p\) be the intersection of the kernels in \(P\) for this
prime as in Section~\ref{sec:layers}, and put
\[
        F_0=P^pP',\qquad C=[P,F_p],\qquad D_0=[G,F_p].
\]
Then \(P/F_p=V_{(p)}\). The projection \(E\to G/D_0\) is injective
on \(U_j\), since its kernel \(D_0/[G,J]\) is the product of
the Sylow subgroups of \(U\) at primes other than \(p\).
In particular the image of \(P'\) in \(G/D_0\) contains a copy
of \(Z_j\). As \(C\le P'\cap D_0\), both \(|F_p/D_0|\) and
\(|P'/C|\) are at least \(|Z_j|\ge p^c\). Also
\(|P/F_p|\ge p^{edm}\). Counting along the two series through
\(F_p\), one continuing through \(D_0\), the other through
\(F_0,P',C\), gives
\begin{equation}\label{eq:orth-order}
 |G|\ge |H|\,p^{edm+c}\,
      \max\big\{|D_0|,\ |F_p/F_0|\,|F_0/P'|\,|C|\big\}.
\end{equation}

For any subset of \(\mathcal D\), choose a complete flag in its
span, and write \(n_i\) for the projective counts in successive
layers. Each \(M_f\) supplements \(P\) and meets \(P\) in
\(\ker(f\colon P\to S)\). Since \(D_0\ge[G,J]\), \eqref{eq:orth-omit}
gives \eqref{eq:rad-supplement} with \(H_f=M_f\). Thus
Theorem~\ref{thm:radical} gives
\begin{equation}\label{eq:orth-weight}
                \log_p |D_0|\ge B_S=\sum_i \beta_p(n_i).
\end{equation}

Suppose the lift fails and \(d\ge2\). Choose a matrix of
\emph{minimum} rank \(2r\) in \(\mathcal A\) and put
\(s=n-2r\), so \(k=r+s\). Taking only the points of its radical
gives \(n_i=q^{i-1}\) for \(1\le i\le s\), and hence
\(B_S=s+e\binom{s}{2}\). By Lemma~\ref{lem:paired-rank} we have
\(c\ge e r(r-1)\). Since \(m\ge 2r+s\), \eqref{eq:orth-order}
and \eqref{eq:orth-weight} yield
\[
 \begin{aligned}
 \log_p|G|&\ge r^2+3r+\tfrac12s^2+\tfrac52s\\
   &= k^2/3+5k/2+(2r-s)^2/6+r/2 .
 \end{aligned}
\]
By \eqref{eq:orth-defect}, \(k\ge2g-1\). Using \(\log p>3/2\)
we get
\[
       \log|G|-(g^2+4g+1)>g^2+\tfrac32g-\tfrac{17}4>0 .
\]
This proves the proposition for \(d\ge2\).

\subsection{The sign representation}

\begin{proof}[Completion of the proof of Proposition~\ref{prop:orthogonal}]
Let \(d=1\). Invariance of \(\beta\) forces every scalar in the
image of \(H\) to be \(1\) or \(-1\), so every \(\F_p\)-line is
stable and simplicity gives \(e=1\). The sign character is nontrivial
and \(|H|\) is even. This case occurs only at \(i=1\), since for
\(i\ge2\) the group \(D_p\) lies in \(H'\) and would fix \(S\)
pointwise. The sign character kills \(H'\), so \(b\) acts
trivially on \(S\) and \(t\le1\).

Over the prime field we can apply Lemma~\ref{lem:alt-flag} to the
whole affine family. This requires an upper bound on every rank.
Suppose the lift fails. This time let \(2r\) be the \emph{maximum}
rank in \(\mathcal A\), and put \(s=n-2r\), \(k=r+s\).
Then \(k\ge g\) by \eqref{eq:orth-defect}, and \(m=k+r+t\).
Use all the points of \(\mathcal D\). We may apply
Lemma~\ref{lem:alt-flag} over \(K=\F_p\), since the count of
nonzero radical vectors in layer \(i\) is \((p-1)n_i\), with
weight \(b_p((p-1)n_i)=\beta_p(n_i)\). For its flag the first
\(s\) layers lie in one radical and have weights \(1,\ldots,s\).
The remaining weights sum to at least
\(\dim_{\F_p}\mathcal A-r(r-1)\). We conclude that
\[
    c+B_S\ge\binom n2-r(r-1)+\binom{s+1}2=k^2 .
\]
Hence \eqref{eq:orth-order} and \eqref{eq:orth-weight} give
\begin{equation}\label{eq:orth-sign}
                 |G|\ge |H|\,p^{k^2+k+r+t}.
\end{equation}
When \(s\ge2\), the first two projective counts are \(1,p\).
By Corollary~\ref{cor:rad-sign} we then have
\begin{equation}\label{eq:orth-extra}
                   |D_0|\ge p^{B_S+1},
\end{equation}
giving one more factor \(p\) in \eqref{eq:orth-sign}.

To cover the last small case we obtain a second factor whenever
\(|H|=2\), \(s\ge2\) and \(t=0\).
Write \(\sigma\) for the action of the involution on \(P/P'\).
Since \([G,P]=P\), the endomorphism \(\sigma-1\) is onto.
The identity \((\sigma+1)(\sigma-1)=0\) forces \(\sigma=-1\).
In particular multiplication by two is onto, so \(P/P'\) has
odd order. The module \(P/F_0\) is a sum of sign modules, whence
\(F_p=F_0\). Corollary~\ref{cor:rad-sign} now puts the extra
factor in \(C\) itself, giving
\[
                         |C|\ge p^{B_S+1}.
\]
Also \(G'=P\), since \(G/P\) is cyclic and \([G,P]=P\).
Thus \(w\in P\setminus P'\) by minimality. Since \(J\le F_p=F_0\),
the splitting projects to \(G/F_0\), killing the other primary
components. The starting entries there belong to an abelian
complement and the entire vector part is the given sign block.
Here \(b=1\) in \(H\) itself, so \(t=0\) says that the image of
\(w\) in \(P/F_0\) is zero.
Consequently \(wP'\) is a nonzero element of the odd-order group
\(F_0/P'\), so
\begin{equation}\label{eq:orth-second}
                         |F_0/P'|\ge3 .
\end{equation}
The second term in the maximum in \eqref{eq:orth-order} allows
these last two estimates to be used together.

For \(p\ge5\), \eqref{eq:orth-sign} gives the contradiction
\(\log |G|>1+2(g^2+g)>g^2+4g+1\). For \(p=3\) and \(g\ge5\),
use
\[
           \tfrac32(g^2+g)-(g^2+4g)=g(g-5)/2\ge0
\]
and \(\log 3>3/2\). If \(g=3,4\) and \(k>g\), the same comparison
with \((g+1)(g+2)\) in place of \(g^2+g\) is strict.
It remains to consider \(p=3\) and \(k=g\) for \(g=3,4\).

When \(g=4\), either \(r+t\ge1\) or \(s=4\), in which case
\eqref{eq:orth-extra} applies. In both cases
\(|G|\ge2\cdot3^{21}>2^{33}\).
When \(g=3\), if \(r+t\ge2\) we get
\(|G|\ge2\cdot3^{14}>2^{22}\). If \(r+t=1\), then
\(s=3-r\ge2\) and \eqref{eq:orth-extra} gives the same bound.
Finally, if \(r=t=0\), then \(s=3\). For \(|H|\ge4\) this gives
\(|G|\ge4\cdot3^{13}>2^{22}\). For \(|H|=2\) the bound on
\(|C|\) together with \eqref{eq:orth-second} gives
\(|G|\ge2\cdot3^{14}>2^{22}\). Every case contradicts the order
hypothesis.
\end{proof}
\section{Singular radicals of quadratic forms}\label{sec:quadratic}

For a symplectic simple module the central part of the boundary
equation will prescribe an affine family of quadratic forms. We need
to know when a member embeds in a given nonsingular space. We also
need to count the lines \(L\) for which a member descends to the
quotient by \(L\).
In characteristic two the latter question involves the values of
the form on the radical of its polar pairing.

Let \(K=\F_q\), where \(q=p^e\), and let \(Y\) have dimension
\(\ell\) over \(K\). For \(Q\in\operatorname{Quad}_K(Y)\) put
\[
 B_Q(x,y)=Q(x+y)-Q(x)-Q(y),\qquad
 K_Q=\{x\in\rad B_Q:Q(x)=0\}.
\]
We call \(K_Q\) the \emph{singular radical}. A quadratic form descends
to \(Y/L\) precisely when \(L\le K_Q\). In odd characteristic
\(K_Q=\rad B_Q\), since \(B_Q(x,x)=2Q(x)\). In characteristic two
the restriction of \(Q\) to \(\rad B_Q\) is the square of a linear
form, so \(K_Q\) has codimension at most one there. We say that \(Q\)
is nonsingular if \(B_Q\) is nondegenerate. For an alternating
bilinear form \(Q\) we use \(B_Q=Q\) and \(K_Q=\rad Q\).

\subsection{Embedding a single form}

\begin{lemma}\label{lem:quad-embed}
A quadratic form on \(Y\) of polar rank \(r\) embeds isometrically
in every nonsingular quadratic space over \(K\) of dimension at
least \(2\ell-r+2\). For an alternating form of rank \(r\), the
corresponding bound is \(2\ell-r\).
\end{lemma}

\begin{proof}
Every quadratic form \(Q\) in at least three variables vanishes
at some \(u\ne0\). Indeed, sum \(1-Q^{q-1}\) over all vectors. In each monomial
some variable has degree less than \(q-1\), so summing over that
variable gives zero in \(K\). Thus \(p\) divides the number of
zeros. In a nonsingular space such a vector \(u\) splits off a
hyperbolic plane. Take \(v\) with \(B_Q(u,v)=1\) and replace it by
\(v-Q(v)u\).

Split off \(\ell-r\) such planes in the ambient space, leaving at
least \(r+2\) dimensions. Map a basis of the polar radical to these
planes, one vector per plane, using \(u+av\) in a hyperbolic basis
to realize the value \(a\). A complement to the polar radical is
nonsingular. In odd characteristic diagonalize this complement
and embed its lines successively. At each step at least three
dimensions remain, so a hyperbolic plane represents the required
value. Continue in the orthogonal complement of the embedded line.

In characteristic two use a symplectic basis for the nonsingular
summand. To realize a pair of values \(a,b\) with polar pairing
one, take \(u+av,v+z\), where \(u,v\) form a hyperbolic basis and
\(z\) has value \(b\) in the orthogonal complement of the plane.
At each step at least four dimensions remain. The complement of
the plane is therefore nonsingular of dimension at least two, and
represents every scalar by scaling a vector of nonzero value.
Continue in the orthogonal complement of the realized pair.
For alternating forms, \(\ell-r\) symplectic pairs accommodate the
radical, one vector per pair, and \(r/2\) further pairs suffice.
\end{proof}

\subsection{Slicing an affine family}

Let \(\mathcal A\) be a nonempty \(\F_p\)-affine subspace of
\(\operatorname{Quad}_K(Y)\) or \(\Alt(Y)\), of codimension \(c\)
over \(\F_p\). Write
\[
 \mathcal D=\bigcup_{Q\in\mathcal A}\mathbb P(K_Q),\qquad
 t=\dim_K\gen{\mathcal D}.
\]
Take complete \(K\)-flags in \(\gen{\mathcal D}\) with each layer
meeting \(\mathcal D\). If \(N_i\) counts the points in the \(i\)th
layer, use the weight of \eqref{eq:rad-weight},
\[
 \omega=\sum_i\beta_p(N_i),\qquad
 \beta_p(N)=\lceil\log_p(1+(p-1)N)\rceil .
\]
The empty flag has weight zero.

For \([f]\in\mathcal D\) let \(\mathcal A_f\) consist of the
members with \(f\in K_Q\), and let \(a_f\) be its codimension
in \(\mathcal A\) over \(\F_p\). The defining conditions are
linear in the coefficients of \(Q\). Write \(c_f\) for the
codimension of this family in the space of forms on \(Y/Kf\).
The dimensions of the two spaces of forms on \(Y\) over \(K\)
are \(\binom{\ell+1}{2}\) and \(\binom{\ell}{2}\), respectively.
Thus
\begin{equation}\label{eq:quad-slice}
 c-c_f=e(\ell-\varepsilon)-a_f\ge0,\qquad
 \varepsilon=
 \begin{cases}
 0&\text{for quadratic forms},\\
 1&\text{for alternating forms}.
 \end{cases}
\end{equation}
The inequality follows by restricting the \(c\) affine equations
to forms pulled back from \(Y/Kf\).

A flag for the quotient family of weight \(\omega_f\) lifts to
one of weight
\begin{equation}\label{eq:quad-lift}
                       \omega\ge\omega_f+t .
\end{equation}
Start with \(Kf\) and take inverse images. Each quotient point has
all \(q\) of its lifts in the singular radical of a single member
of \(\mathcal A_f\). Thus each old layer gains at least \(e\)
since \(\beta_p(qN)=e+\beta_p(N)\) for \(N>0\). Complete the flag
by adjoining points of \(\mathcal D\) one at a time. The initial
line and each appended layer contribute at least one. Thus if
the quotient flag has length \(t_f\), the gain is at least
\(1+et_f+(t-t_f-1)\ge t\).

If \(\dim_K K_Q\ge u\) for all members and some positive integer
\(u\), take \([f]\) minimizing
\(a_f\). Counting pairs of forms and points in their singular
radicals gives
\[
 \frac{q^u-1}{q-1}\ord{\mathcal A}
 \le\sum_{[x]\in\mathcal D}\ord{\mathcal A_x}
 \le\frac{q^t-1}{q-1}p^{-a_f}\ord{\mathcal A}.
\]
Since \((q^t-1)/(q^u-1)<p q^{t-u}\), we obtain
\begin{equation}\label{eq:quad-incidence}
                         a_f\le e(t-u).
\end{equation}

\subsection{The binary estimate}

Over \(\F_2\) we identify a projective point with its nonzero vector.
Here \(\beta_2=b_2\) in the notation of Section~\ref{sec:alternating}.

\begin{theorem}\label{thm:quad-flag}
Suppose \(K=\F_2\), \(\ell=2r+s\) with integers \(r,s\ge0\), and
\(\mathcal A\) is a family of quadratic forms as above with all
polar ranks at most \(2r\). Some flag for \(\mathcal D\) satisfies
\[
                         c+\omega\ge(r+s)^2.
\]
For \(s=0\) the bound is strict if \(\mathcal D\ne\varnothing\)
or if the translation space of \(\mathcal A\) does not contain
all linear forms on \(Y\).
\end{theorem}

\begin{proof}
First consider an affine family of alternating forms on a space of
dimension \(2r\), with codimension \(c'\). We claim that the union
of their nonzero radical vectors admits a flag of weight \(\omega'\)
satisfying
\begin{equation}\label{eq:quad-alt}
                c'+\omega'\ge r^2,
\end{equation}
with a gain of at least two if the union is nonempty.
The empty case is Lemma~\ref{lem:alt-rank}. Otherwise slice at
any vector in the union and pass to the quotient of dimension
\(2r-1\). If the resulting family \(\mathcal B\) has codimension
\(c''\), Lemma~\ref{lem:alt-flag} with parameters \(r-1,1\) gives
a flag of weight \(\omega''\) satisfying
\[
 c''+\omega''\ge c''+1+\dim\mathcal B-(r-1)(r-2)=r^2 .
\]
The first layer contributes one to \(\omega''\). Now \(c'\ge c''\),
and the original union spans at least two dimensions by evenness
of alternating ranks. Thus \eqref{eq:quad-lift} gives the gain.

For the quadratic family let \(\mathcal P\) denote its image under
polarization. Put
\[
 L=(\mathcal A-\mathcal A)\cap Y^*,\qquad
 T=L^\perp\le Y,\qquad h=\dim T .
\]
Polarization maps the quadratic forms onto the alternating forms
with kernel \(Y^*\), as one sees from their coefficients. Hence
\(\mathcal P\) has codimension \(c-h\).
We argue by induction on \(\ell\), starting with the immediate
case \(\ell=0\).

Suppose \(s=0\). If \(\mathcal D\) is empty then all polars are
nonsingular. Indeed a nonzero polar radical would have dimension
at least two and would meet the kernel of the restricted linear
form nontrivially. Thus \(c\ge r^2+h\) by Lemma~\ref{lem:alt-rank}.
If \(\mathcal D\) is nonempty, slice at any \(f\in\mathcal D\).
The quotient has parameters \(r-1,1\), so induction gives
\(c_f+\omega_f\ge r^2\). By \eqref{eq:quad-slice} and
\eqref{eq:quad-lift} we gain at least \(t>0\).

For \(s\ge2\) each singular radical has dimension at least \(s-1\).
Choose \(f\) by \eqref{eq:quad-incidence} with \(u=s-1\). The
quotient has parameters \(r,s-1\), since the polar ranks are
preserved. By induction and \eqref{eq:quad-slice}--\eqref{eq:quad-lift},
\[
 c+\omega\ge(r+s-1)^2+\ell-a_f+t
       \ge(r+s-1)^2+2(r+s)-1=(r+s)^2 .
\]

It remains to treat \(s=1\). Write \(\mathcal D_B\) for the union
of the nonzero radical vectors of the polars, and put
\(F=\mathcal D_B\setminus\mathcal D\). For \(x\in\mathcal D_B\)
let \(\alpha_x\) denote the codimension in \(\mathcal P\) of the
polars killing \(x\). Every polar in odd dimension has nonzero
radical. For \(x\in\mathcal D\) imposing \(Q(x)=0\) costs at most
one more equation. Consequently
\[
 \sum_{x\in\mathcal D_B}2^{-\alpha_x}\ge1,\qquad
 \alpha_x\le a_x\le\alpha_x+1\quad(x\in\mathcal D).
\]
If \(x\in F\), every \(Q\) whose polar kills \(x\) has \(Q(x)=1\).
Adding any element of \(L\) preserves the polar. Thus \(F\subseteq T\).

When \(F\) is empty, the incidence sum and
\(\ord{\mathcal D}\le 2^t-1\) give some \(f\in\mathcal D\) with
\(\alpha_f\le t-1\), hence \(a_f\le t\). Slicing and applying the
even-dimensional result on the quotient gives
\[
           c+\omega\ge r^2+\ell-a_f+t\ge(r+1)^2.
\]
When \(F\ne\varnothing\), the same argument works if some
\(f\in\mathcal D\) has \(a_f\le t+1\). Indeed each linear
translation of the quotient family pulls back into \(L\), so it
annihilates the image of every \(x\in F\). This image is nonzero
since \(x\ne f\). The strict even-dimensional bound now gives
\(c_f+\omega_f\ge r^2+1\), providing the extra unit.

We are left with \(F\ne\varnothing\) and \(a_x\ge t+2\) for all
\(x\in\mathcal D\). Then
\[
 \sum_{x\in\mathcal D}2^{-\alpha_x}
 \le(2^t-1)2^{-t-1}<\tfrac12,\qquad
 \sum_{x\in F}2^{-\alpha_x}>\tfrac12 .
\]
Since \(\ord{F}\le2^h-1\), some \(f\in F\) has \(\alpha_f\le h\).
If \(\mathcal D\) is empty the second sum is at least one, so in
that case choose \(\alpha_f\le h-1\).

Slice the \emph{polar} family at this \(f\). By \eqref{eq:quad-slice}
its codimension \(c'\) on \(Y/\gen{f}\) satisfies
\[
                    c=c'+h+\ell-1-\alpha_f.
\]
Let \(\mathcal D'\) be the union of the nonzero radical vectors of
this quotient family, and let \(\pi\) be the projection. Then
\(\mathcal D'\subseteq\pi(\mathcal D)\). Indeed if \(\pi(x)\)
belongs to \(\mathcal D'\), choose \(Q\) whose polar kills \(x,f\).
Since \(Q(f)=1\), exactly one of \(x,x+f\) is a zero of \(Q\).

A flag for \(\mathcal D'\) lifts without loss of weight. For each
of its spaces \(Z\) take the span of
\(\mathcal D\cap\pi^{-1}(Z)\). The first span is zero since
\(f\notin\mathcal D\). A lift of a new point downstairs lies
outside the previous inverse image, so the chain is strict.
Choose bases from \(\mathcal D\) successively to refine the chain
and extend it to a complete flag in \(\gen{\mathcal D}\). Splitting layers cannot decrease
the weight, since \(b_2(i+j)\le b_2(i)+b_2(j)\).

If \(\mathcal D\ne\varnothing\), we obtain \(c'+\omega\ge r^2+1\).
For \(\mathcal D'\ne\varnothing\) this follows from the strict
bound in \eqref{eq:quad-alt}, and otherwise from \(c'\ge r^2\)
and \(\omega\ge1\). Hence \(c+\omega\ge r^2+\ell=(r+1)^2\).
If \(\mathcal D\) is empty then \(\mathcal D'\) is empty too,
and \(c'\ge r^2\) together with \(\alpha_f\le h-1\) gives the
same result.
\end{proof}

\subsection{An estimate over extension fields}

The next bound also applies when \(K\) is a prime field. It will
suffice for all \(q>2\). Here the equations defining a family of
\(K\)-forms may be linear only over \(\F_p\).

\begin{lemma}\label{lem:quad-matrix}
An \(\F_p\)-affine subspace of \(\Mat_k(K)\) consisting of
invertible matrices has \(\F_p\)-codimension at least
\(e\binom{k}{2}+k\).
\end{lemma}

\begin{proof}
Let \(D_k\) be the maximum dimension over \(\F_p\) of such a
family, with \(D_0=0\). For \(k>0\) fix a nonzero vector \(y\)
in the target. If \(T\) is the translation space of the family,
put
\[
 J_y=\{u\in(K^k)^*:y\otimes u\in T\},\qquad
 j=\dim_{\F_p}J_y .
\]
For a member \(A\) write \(x=A^{-1}y\). The \(\F_p\)-subspace
\(\{u(x):u\in J_y\}\) excludes \(1\), since otherwise
\(A-y\otimes u\) kills \(x\) for some \(u\in J_y\). By the perfect
trace pairing there is an \(\alpha\in K\) of trace one such that
\(\Tr_{K/\F_p}(\alpha u(x))=0\) for all \(u\in J_y\).
Thus every possible line \(Kx\) has a nonzero representative
\(\alpha x\) in the annihilator of \(J_y\) under the trace pairing.
Its dimension over \(\F_p\) is \(ek-j\), so there are strictly
fewer than \(p^{ek-j}\) possible lines.

Fix one line and slice by the linear condition \(A(Kx)\subseteq Ky\).
The quotient maps \(K^k/Kx\to K^k/Ky\) are invertible. The kernel
on translation spaces consists of maps into \(Ky\) and has
dimension at most \(j\). Hence each slice has at most
\(p^{D_{k-1}+j}\) members. Summing over the lines yields
\(D_k\le ek-1+D_{k-1}\), which gives the stated bound.
\end{proof}

\begin{lemma}\label{lem:quad-general}
For either type of form, suppose every member of \(\mathcal A\)
has singular radical of dimension at least \(s\), where \(s\)
is a nonnegative integer. There is a
flag for \(\mathcal D\) with
\begin{equation}\label{eq:quad-general}
 c+\omega\ge\binom{\ell+1}{2}-\binom{\ell-s+1}{2}+A_e(\ell-s),
\end{equation}
where \(A_e(0)=0\) and for \(j>0\)
\[
 A_e(j)=
 \begin{cases}
 \binom{k+1}{2},\quad k=\lfloor(j-1)/3\rfloor& (e=1),\\
 k^2,\quad k=\lfloor(j+1)/4\rfloor& (e\ge2).
 \end{cases}
\]
\end{lemma}

\begin{proof}
We induct on \(\ell\), starting with \(\ell=0\). If \(s>0\)
choose \([f]\) by \eqref{eq:quad-incidence} with \(u=s\).
The quotient family has singular radicals of dimension at least
\(s-1\). By \eqref{eq:quad-slice} and \eqref{eq:quad-lift} the
gain in codimension plus weight is at least
\[
 e(\ell-\varepsilon)-a_f+t\ge e(\ell-\varepsilon-t+s)+t\ge\ell ,
\]
as required for the inductive step.

Suppose \(s=0\). If \(t>0\) and \(t\ge A_e(\ell)-A_e(\ell-1)\),
slice at any point and use \eqref{eq:quad-slice} and
\eqref{eq:quad-lift} again. In the remaining cases we may assume
the integer \(k\) defining \(A_e(\ell)\) is positive. A complement
\(W\) of \(\gen{\mathcal D}\) has dimension at least \(2k+1\).
For \(t=0\) this follows from \(\ell\ge3k+1\) or \(\ell\ge4k-1\),
respectively. For \(t>0\) we have either \(\ell=3k+1\) and
\(t<k\) when \(e=1\), or \(\ell=4k-1\) and \(t<2k-1\) when
\(e\ge2\), by the successive differences of \(A_e\).

Take \(Q\in\mathcal A\). In \(W\) there is a \(k\)-space \(I\)
with \(Q|_I=0\). For quadratic forms repeatedly take \(v\ne0\)
with \(Q(v)=0\) as in Lemma~\ref{lem:quad-embed}. Pass to
\((W\cap v^\perp)/Kv\) and repeat in this quotient. Each step
loses at most two dimensions.
For alternating forms the same argument starts with any nonzero
vector. Since \(I\) contains no point of \(\mathcal D\), the pairing
of \(I\) with \(Y/I\) induced by \(B_Q\) has rank \(k\).
Choose \(Y=I\oplus A\oplus T\) with \(\dim A=k\) and \(B_Q(I,T)=0\).

Intersect \(\mathcal A\) with the space defined by
\(Q'|_I=0\) and \(B_{Q'}(I,T)=0\). The intersection contains \(Q\).
In this intersection every block \(B_{Q'}(I,A)\) is invertible,
since a nonzero left kernel would give a point of \(\mathcal D\)
in \(I\). In the full space defined by these two conditions the
block is arbitrary, by prescribing the cross coefficients between
\(I\) and \(A\). Thus the family of blocks has \(\F_p\)-codimension
at most \(c\). Lemma~\ref{lem:quad-matrix} gives
\(c\ge e\binom{k}{2}+k\ge A_e(\ell)\), completing the induction.
\end{proof}
\section{Symplectic blocks}\label{sec:symplectic}

We return to Proposition~\ref{prop:layer-structure}. Fix a generating
tuple \(\mathbf h\) of genus \(g\) in \(H\) with boundary \(b=wP\),
starting lifts \(\mathbf t_0\) in \(C_0\), and a decomposition
\eqref{eq:layer-target} into block factors.
Consider a block
\[
 V_j=U_j/C=S^m,\qquad C=U_j',\qquad |C|=p^c
\]
where \(S\) admits a nondegenerate \(H\)-invariant alternating
bilinear form \(\beta\) over \(K=\End_H(S)=\F_q\), \(q=p^e\).
In particular \(d=\dim_K S\) is even and at least two. Let
\(D=D_p\lhd H\) be the \(p'\)-subgroup of Section~\ref{sec:layers}
with \(S^D=0\).

\begin{proposition}\label{prop:symplectic}
Suppose \((G,w)\) is minimal, \(g\ge3\), and \(|G|<T(g+1)\).
In the symplectic block above the tuple \(\mathbf h\) lifts to a
generating tuple in \(U_j\rtimes H\) with boundary \((u_j,b)\).
\end{proposition}

The central equation involves a quadratic form on the space of row
combinations. To pass from rows to their classes modulo principal
rows we must determine which coefficients of the form can be varied.
In characteristic two this will sometimes leave a trace condition
as well as a quadratic form.

\subsection{A central extension with scalar kernel}

By Lemma~\ref{lem:coprime-splitting}, if an \(\F_pH\)-module
\(A\) satisfies \(A^D=0\), then extensions of \(H\) by \(A\)
inducing the given action split and all crossed homomorphisms
\(H\to A\) are principal.

Choose a \(K\)-bilinear form \(B\) with \(B-B^{\mathsf T}=\beta\).
For odd \(p\) take \(B=\beta/2\). For \(p=2\) we require
\(Q_0(x)=B(x,x)\) to be \(H\)-invariant. A quadratic refinement
of \(\beta\) exists by choosing coordinates. Average it over \(D\).
Since refinements differ by squares of linear forms, and
\((S^*)^D=0\) by averaging, the \(D\)-invariant refinement is
unique. It is therefore \(H\)-invariant by normality of \(D\).
Its coefficients give the required \(B\).

Define the group \(X=S\times K\) by
\[
             (x,z)(y,t)=(x+y,z+t+B(x,y)).
\]
There is an action of \(H\) on \(X\) of the form
\[
                 h(x,z)=(hx,z+t_h(x)),
\]
where \(t_h=0\) for odd \(p\), and \(t_h\) is homogeneous quadratic
over \(K\) for \(p=2\). Indeed, in characteristic two the required
polar form of \(t_h\) is
\[
                  B(hx,hy)-B(x,y).
\]
This is alternating by invariance of \(Q_0\), so individual lifts
exist. The pairs \((h,t_h)\) giving such lifts form an extension of
\(H\) under composition, with kernel the additive group of squares
of linear forms. The product of \((h,t_h)\) and \((k,t_k)\)
has second coordinate \(x\mapsto t_h(kx)+t_k(x)\), so \(h\)
acts on the kernel by precomposition with \(h^{-1}\).
The kernel has zero \(D\)-fixed subgroup, so this extension splits.

Let \(Y=\Hom_H(V_j,S)\), so that evaluation identifies
\(V_j=\Hom_K(Y,S)\). Let \(\mathcal I\subset Y\) consist of the
coordinate projections on \(S^m\) and their pairwise sums. In
\(X^{\mathcal I}\) take the subgroup \(U_*\) of elements with
vector coordinates \((f(v))_{f\in\mathcal I}\) for some \(v\in V_j\).
It is an extension of \(V_j\) by the central subgroup
\(K^{\mathcal I}\), with diagonal \(H\)-action.

\begin{lemma}\label{lem:sym-scalar}
There is an \(H\)-equivariant epimorphism \(U_*\to U_j\) inducing
the identity on \(V_j\).
\end{lemma}

\begin{proof}
The invariant \(\F_p\)-valued bilinear forms on two copies of \(S\)
are exactly \(\Tr_{K/\F_p}(\lambda\beta)\) for \(\lambda\in K\).
Indeed the trace pairing gives \(e\) independent forms, and
\(\dim_{\F_p}\Hom_H(S,S^\vee)=e\). The invariant alternating
forms on \(S^m\) therefore correspond to symmetric coefficient
matrices over \(K\), with unrestricted diagonal in every
characteristic. Indeed an off-diagonal block determines its
transpose block by skew symmetry of \(\beta\), and \(\beta\)
itself vanishes on the diagonal. The matrices
\(f^{\mathsf T}f\) for \(f\in\mathcal I\) form a basis of the
symmetric matrices. The corresponding
\(K\)-valued pairings \(\beta(f(v),f(v'))\) are precisely the
commutator coordinates of \(U_*\).

For each \(\F_p\)-linear functional \(\chi\) on \(C\) we therefore
have unique coefficients \(\lambda_{\chi,f}\in K\) with
\[
 \chi([v,v'])=\Tr_{K/\F_p}\!
   \left(\sum_{f\in\mathcal I}\lambda_{\chi,f}\beta(f(v),f(v'))\right),
\]
where the commutator is taken on arbitrary lifts to \(U_j\).
The map \(\chi\mapsto(\lambda_{\chi,f})_f\) is injective since
\(C=U_j'\). Dualizing over \(\F_p\) by the trace pairing gives a
surjection \(\rho\colon K^{\mathcal I}\to C\) matching commutators.
In particular \(C\) need only be a vector space over \(\F_p\).

The extensions \(U_*/\ker\rho\) and \(U_j\) also have the same
power maps \(V_j\to C\). For odd \(p\) the \(p\)th power is
additive because commutators are central of exponent dividing \(p\)
and \(p\mid\binom p2\). For \(p=2\) the difference of the square
maps is additive because the commutators agree. In either case
the additive maps in question are \(H\)-invariant and vanish since
\([D,V_j]=V_j\). Choosing ordered lifts of an \(\F_p\)-basis of
\(V_j\) now identifies the extensions over \(V_j\) and \(C\).
Indeed the power and commutator relations determine products of
the resulting normal forms.

The automorphisms inducing the identity on both \(V_j\) and \(C\)
form the additive group \(\Hom_{\F_p}(V_j,C)\), acting by central
changes to lifts. For the two actions \(\sigma,\tau\) of \(H\)
on the identified group, the map
\(h\mapsto\tau(h)\sigma(h)^{-1}\) is a crossed homomorphism
into this additive group with action by conjugation through
\(\sigma\). This action is \(h\lambda=\lambda\circ h^{-1}\) and
has no nonzero \(D\)-fixed point. Thus the crossed homomorphism
is principal. Adjusting the identification by a central change
of lifts makes it equivariant.
\end{proof}

\subsection{The quadratic function of a row}

Use the row notation \(\partial,\Delta,\Pi\) of
Section~\ref{sec:paired}, identifying \(S\) with its dual by
\(y\mapsto\beta(-,y)\). For a row \(x\in S^{2g}\) define
\(\theta(x)\) by
\[
 W_g\bigl(((x_a,0),a)_a\bigr)=((\partial x,\theta(x)),b)
                     \quad\text{in }X\rtimes H ,
\]
where \(a\) runs over the formal generators with their prescribed
images in \(H\). The product law shows that \(\theta\) is a
homogeneous quadratic form over \(K\). Put
\[
 R=\ker\partial,\qquad M=\mathcal M(S)=R/\Delta(S^b),\qquad
 n=\dim_K M=2(g-1)d+\rank_K(1-b|_S)
\]
by Lemma~\ref{lem:paired-rows}.

\begin{lemma}\label{lem:sym-pairing}
For \(v\in S^b\) and \(x,y\in S^{2g}\) we have
\begin{align}
 \theta(x+\Delta v)-\theta(x)
     &=\beta(v,\partial x)-t_b(v),\label{eq:sym-shift}\\
 B_\theta(x,y)-B(\partial y,\partial x)
     &=\Pi(x,y).\label{eq:sym-mixed}
\end{align}
Thus \(B_\theta|_R\) has radical \(\Delta(S^b)\) and induces a
perfect symmetric pairing on \(M\), alternating in characteristic
two.
\end{lemma}

\begin{proof}
Conjugate all entries by \((v,0)\in X\). This adds \(\Delta v\)
to the row. Central changes to entries have no effect on \(W_g\).
At the boundary the change in the central coordinate is
\[
 B(v,\partial x)+B(v,v)+t_b(-v)+B(v+\partial x,-v)
            =\beta(v,\partial x)-t_b(v),
\]
since \(bv=v\), and \(t_b=0\) in odd characteristic.

For \eqref{eq:sym-mixed} evaluate any prefix on \(x+y,x,y\).
If the last two vector coordinates are \(u,v\), form the
difference of central coordinates (first minus the other two)
and subtract \(B(v,u)\). Call the result \(z\).
Transport of the three evaluations by the same \(h\in H\)
preserves \(z\). In fact the difference changes by
\(B(hu,hv)-B(u,v)\), which equals \(B(hv,hu)-B(v,u)\) by
invariance of \(\beta\). On multiplying by three corresponding
factors, already transported and with data \(u',v',z'\), the
new difference after subtraction is
\[
 z+z'+B(u,v')+B(v,u')-B(v,u')-B(v',u)
                 =z+z'+\beta(u,v').
\]
Inverting a factor thus replaces its \(z\) by
\(-z+\beta(u,v)\). Each generator occurs once with each sign,
so the initial \(z\)'s cancel, leaving the sum
\(\sum_a\beta(x_a,y_a)\) from inversions. The cross terms give
\(\sum_i\beta(X_{i-1},y'_i)\) in the notation of
\eqref{eq:paired-pi}. This proves \eqref{eq:sym-mixed}.
On \(R\) the correction term vanishes, so the assertion on the
radical follows from Lemma~\ref{lem:paired-rows}.
\end{proof}

\subsection{Rows with a prescribed boundary}

Write the image of \((u_j,b)\) in \(V_j\rtimes H\) as \((A,b)\),
regarding \(A\) as a map \(Y\to S\). Set
\[
 \bar A\colon Y\longrightarrow S/(1-b)S,\qquad
 Y_0=\ker\bar A,\qquad \ell=\dim_K Y_0,\qquad u=m-\ell ,
\]
where \(\bar A\) is induced by \(A\). Conjugating the target by
a lift of \(t\in V_j\) adds \((1-b)t\) to \(A\). Choose \(t\)
on a basis of \(Y_0\) and extend it to \(Y\) so that after
conjugation \(A|_{Y_0}=0\). We work with this target and conjugate
the resulting tuple back. The latter operation adds only principal
rows to the vector coordinates.

A choice of vector coordinates for the entries is a \(K\)-linear
map \(x\colon Y\to S^{2g}\). The vector equation is
\(\partial x=A\), solvable by Lemma~\ref{lem:paired-rows}.
The row test in Proposition~\ref{prop:layer-structure} is equivalent
to injectivity of
\begin{equation}\label{eq:sym-row}
 Y_0\longrightarrow M,\qquad y\longmapsto x(y)+\Delta(S^b).
\end{equation}
Indeed \(\partial\Delta=1-b\) implies that a principal row can
occur only on \(Y_0\), and \(R\cap\Delta S=\Delta(S^b)\).
Generation modulo \(C\) suffices here, since a supplement to the
central subgroup \(C\) contains the derived group and hence \(C\).

Lift the first coordinate of the target to \(U_*\), with central
coordinates \(z\in K^{\mathcal I}\). By Lemma~\ref{lem:sym-scalar},
in the fiber over \(A\) the central equation is
\(\rho((\theta(x(f)))_{f\in\mathcal I})=\rho(z)\).
Evaluation on \(\mathcal I\) identifies
\(\operatorname{Quad}_K(Y)\) with \(K^{\mathcal I}\), since values
on a basis and on pairwise sums recover all coefficients. Thus
the remaining condition has the form
\begin{equation}\label{eq:sym-central}
             Q_x=\theta\circ x\in\mathcal B
                    \ \subseteq\operatorname{Quad}_K(Y)
\end{equation}
for a nonempty \(\F_p\)-affine family of codimension \(c\).

Replacing \(x\) by \(x+\Delta v\) for a \(K\)-linear
\(v\colon Y\to S^b\) preserves the vector equation and the map
\eqref{eq:sym-row}. By \eqref{eq:sym-shift} the changes to \(Q_x\)
are exactly the forms
\begin{equation}\label{eq:sym-changes}
             y\longmapsto\beta(v(y),A(y))-t_b(v(y)).
\end{equation}
We describe the quotient of \(\operatorname{Quad}_K(Y)\) by these
changes. Choose a basis \(e_1,\ldots,e_m\) of \(Y\) with the last
\(\ell\) vectors spanning \(Y_0\). As \((1-b)S=(S^b)^\perp\)
by invariance and dimension, \(\beta\) identifies \(S/(1-b)S\)
with \((S^b)^*\). For \(y=\sum_i y_i e_i\) we have
\[
 \beta(v(y),A(y))=\sum_{i=1}^m\sum_{t=1}^u
     \lambda_{it}y_i y_t,\qquad
 \lambda_{it}=\beta(v(e_i),A(e_t)).
\]
Since the \(\bar A(e_t)\) for \(1\le t\le u\) are independent,
we can prescribe all coefficients \(\lambda_{it}\) freely.
In characteristic two \(t_b|_{S^b}\) has zero polar form, so
there is a unique \(\eta\in S/(1-b)S\) with
\[
                 t_b(v)=\beta(v,\eta)^2\qquad (v\in S^b).
\]
In particular \eqref{eq:sym-changes} describes an additive subgroup
in every case.

\emph{Vanishing restriction.}
If \(t_b|_{S^b}=0\), the changes span all terms involving any of
\(y_1,\ldots,y_u\). Thus the quotient map is \(Q\mapsto Q|_{Y_0}\).
By \eqref{eq:sym-shift}, \(\theta|_R\) descends to a nonsingular
quadratic form on \(M\).

\emph{A square independent of the prescribed boundary.}
Suppose \(p=2\) and \(\eta\notin\im\bar A\). We can prescribe
the values \(\beta(v(e_i),\eta)\) independently of the coefficients
\(\lambda_{it}\). Hence all square terms can also be varied
freely, and the quotient map is \(Q\mapsto B_Q|_{Y_0}\) with
values in \(\Alt(Y_0)\). On \(M\) we use the alternating form
induced by \(B_\theta\).

\emph{A square determined by the prescribed boundary.}
Suppose \(p=2\) and \(0\ne\eta\in\im\bar A\). Choose the basis
above with \(\bar A(e_1)=\eta\). The quotient map in this case
is
\begin{equation}\label{eq:sym-trace}
 \begin{aligned}
 \operatorname{Quad}_K(Y)&\longrightarrow
                 \F_2\oplus\operatorname{Quad}_K(Y_0),\\
 Q&\longmapsto
 \left(\Tr_{K/\F_2}Q(e_1),\
       \bigl(y\mapsto Q(y)+B_Q(e_1,y)^2\bigr)\big|_{Y_0}\right).
 \end{aligned}
\end{equation}
This map is \(\F_2\)-linear and onto, by taking a multiple of
\(y_1^2\) and an arbitrary form in the last \(\ell\) variables.
The columns \(2,\ldots,u\) of \((\lambda_{it})\) allow arbitrary
changes to terms involving those indices. Modulo these terms,
\eqref{eq:sym-changes} gives
\[
 (\lambda_{11}+\lambda_{11}^2)y_1^2+
      \sum_{i>u}\bigl(\lambda_{i1}y_i y_1+\lambda_{i1}^2 y_i^2\bigr).
\]
These are exactly the remaining elements of the kernel of
\eqref{eq:sym-trace}. Indeed \(z\mapsto z+z^2\) has image the
trace-zero hyperplane, by its kernel size and invariance of trace
under squaring.

For a prescribed first component in \eqref{eq:sym-trace}, choose
\(x_1=x(e_1)\) with \(\partial x_1=A(e_1)\) and the required trace
of \(\theta(x_1)\). Both traces occur. Otherwise all second
differences of \(\Tr_{K/\F_2}\theta\) along \(R\) on this fiber
would vanish. This contradicts Lemma~\ref{lem:sym-pairing},
since \(n>0\) and \(B_\theta|_R\) therefore takes every value
in \(K\). For this \(x_1\) the quadratic form on \(M\) is
\[
 z+\Delta(S^b)\longmapsto
       \theta(z)+B_\theta(x_1,z)^2\qquad(z\in R).
\]
Indeed, on adding \(\Delta v\) with \(v\in S^b\), each term changes
by \(\beta(v,\eta)^2\). For the second term this follows by
subtracting \(\theta(\Delta v)=-t_b(v)\) in \eqref{eq:sym-shift},
giving \(B_\theta(x_1,\Delta v)=\beta(v,A(e_1))\).
The polar pairing is still induced by \(B_\theta\).

\subsection{Generation and omission}

Let \(\mathcal A\) be the image of \(\mathcal B\) under the applicable
quotient map, retaining only the form in \eqref{eq:sym-trace}.
This is a nonempty affine family on \(Y_0\), of codimension at
most \(c\) over \(\F_p\), by surjectivity. For a chosen member
\(Q\in\mathcal A\), in the case of \eqref{eq:sym-trace} first
select a trace value compatible with \(Q\) in the image of
\(\mathcal B\), then choose \(x_1\) as above. Only the codimension
estimate uses the projection to the form coordinate alone. For
the central equation we retain the chosen pair of trace and form.

Suppose a \(K\)-linear map \(Y_0\to M\) pulls the corresponding
form on \(M\) back to \(Q\). Lift the images of the basis vectors
of \(Y_0\) to \(R\) and complete \(x\) subject to \(\partial x=A\),
keeping \(x_1\) when prescribed. Then \(Q_x\) has the same image
under the full quotient map as some member of \(\mathcal B\).
Adjust \(x\) by a principal row on each basis vector, using
\eqref{eq:sym-changes}, to achieve \eqref{eq:sym-central}.
The adjustment preserves the map \eqref{eq:sym-row}. In the
trace case it may change \(x_1\) itself, but preserves both
components of \eqref{eq:sym-trace}.

Let \(r=\max_{Q\in\mathcal A}\rank_K B_Q\), using the convention
of Section~\ref{sec:quadratic} for alternating forms.
Lemma~\ref{lem:quad-embed} applied to a member of maximum rank
gives a generating solution if
\begin{equation}\label{eq:sym-sufficient}
                            n\ge2\ell-r+2.
\end{equation}
For an alternating family \(n\ge2\ell-r\) suffices. The embedding
bound is uniform in the isometry type of the ambient space,
which may depend on the trace choice.

Let \(\mathcal D=\bigcup_{Q\in\mathcal A}\mathbb P(K_Q)\). For
\([f]\in\mathcal D\) take a corresponding \(Q\) and descend it
to \(Y_0/Kf\). To test membership in a derived group we may append
arbitrarily many pairs of identities to \(\mathbf h\), taking
identity starting lifts. This leaves \(b,A,\mathcal B\) and the
quotient maps defining \(\mathcal A\) unchanged. The dimension
\(n\) increases without bound, so the descended form embeds
by Lemma~\ref{lem:quad-embed}. Composing with \(Y_0\to Y_0/Kf\)
gives a boundary solution with \(x(f)\) principal. This remains
true upon reversing the initial conjugation. Thus every point
of \(\mathcal D\) is omittable, including when \(\ell\) exceeds
the original dimension \(n\).

For clarity, if \(x(f)=\Delta v\), conjugation by a lift of a
vector \(t\in V_j\) with \(f(t)=-v\) kills the projected row.
With \(f\) extended by zero on the other blocks, let \(M_f\)
be the preimage of \((\ker f)\rtimes H\) under
\(G\to V\rtimes H\). Corollary~\ref{cor:layer-omission} gives a
conjugate of \(w\) in \(M_f'[G,J]\). Since \(M_f<G\), minimality
puts this conjugate outside \(M_f'\). We have \(PM_f=G\) and
\(P\cap M_f\) is the kernel of the row on \(P\). Thus
\eqref{eq:rad-supplement} holds, with \(J\) playing the role of
the intersection over all primes and \(M_f\) that of the supplement.
Theorem~\ref{thm:radical} shows that \(|[G,J]|\ge p^\omega\) for
every flag of \(\mathcal D\). The quotient \(E=G/[G,J]\) already
has order at least \(|H|p^{edm+c}\) by counting \(U_j\).
Consequently
\begin{equation}\label{eq:sym-order}
                \log_p|G|\ge\log_p|H|+edm+c+\omega.
\end{equation}

\subsection{The order comparison}

\begin{proof}[Proof of Proposition~\ref{prop:symplectic}]
Set \(k=(g-1)d/2\), so \(k\ge g-1\ge2\) and \(n\ge4k\).
If no generating solution exists, \eqref{eq:sym-sufficient} gives
\[
                  \ell\ge2k,\qquad r\le2\ell-4k+1.
\]
In characteristic two \(r\) is even, so then \(r\le2\ell-4k\).

Suppose first that \(q=2\). For an alternating family take its
full inverse image under polarization. This preserves the maximum
polar rank and the codimension, which is at most \(c\).
It also preserves \(\mathcal D\), since
each refinement can be made to vanish on the polar radical by
adding a linear form. Theorem~\ref{thm:quad-flag}, with parameters
\(r/2,\ell-r\), now yields
\[
                   c+\omega\ge(\ell-r/2)^2\ge4k^2.
\]
Using \eqref{eq:sym-order} and \(m\ge\ell\ge2k\), we obtain
\[
             \log|G|\ge4k+4k^2\ge4g(g-1)>g^2+4g+1 ,
\]
since \(3g^2-8g-1>0\) for \(g\ge3\).

For \(q>2\) all singular radicals have dimension at least
\(s=\max(0,4k-\ell-1)\). Indeed in odd characteristic the form
vanishes on its polar radical, and in characteristic two the
possible loss of one dimension is covered by the stronger bound
on \(r\). Put \(z=\ell-s\). Lemma~\ref{lem:quad-general} and
\eqref{eq:sym-order} give
\begin{equation}\label{eq:sym-estimate}
 \log_p|G|\ge 2e\ell+
       \frac{\ell(\ell+1)-z(z+1)}{2}+A_e(z).
\end{equation}

We use
\[
          A_1(z)\ge z(z-3)/18,\qquad
          A_e(z)\ge z(z-4)/16\quad(e\ge2).
\]
For \(z>0\) and a fixed value \(j\) of the corresponding floor,
the largest \(z\) is \(3j+3\) or \(4j+2\), respectively.
Substitution gives the bounds wherever the right sides are
positive, and the rest is immediate.

Insert these bounds in \eqref{eq:sym-estimate}, using \(4\ell\)
for the first term when \(e\ge2\). On \(2k\le\ell\le4k-1\) we have
\(z=2\ell-4k+1\), giving concave quadratics in \(\ell\) with
leading coefficients \(-23/18\) and \(-5/4\), respectively.
For \(\ell\ge4k-1\) we have \(z=\ell\) and both bounds increase.
Thus it suffices to compare the following endpoint values.
\[
\begin{array}{c@{\qquad}cc}
 \toprule
 & \ell=2k & \ell=4k-1\\
 \midrule
 e=1    &2k^2+5k-10/9     &(8k^2+62k-16)/9\\
 e\ge2  &2k^2+9k-19/16    &k^2+29k/2-59/16\\
 \bottomrule
\end{array}
\]
In the first row \(p\ge3\), so conversion to base two multiplies
the bounds by more than \(3/2\). Multiply that row by \(3/2\),
keep the second row unchanged, and subtract \(k^2+6k+6\) throughout.
The differences are
\[
 \begin{array}{cc}
  2k^2+3k/2-23/3 & k^2/3+13k/3-26/3\\
  k^2+3k-115/16 & 17k/2-155/16 .
 \end{array}
\]
All are at least \(4/3\) at \(k=2\) and increase thereafter. We conclude
that \(\log|G|>k^2+6k+6\ge g^2+4g+1\). Both field cases contradict
\(|G|<T(g+1)\).
\end{proof}
\section{Flags for affine families of Hermitian forms}\label{sec:hermitian}

For a self-dual simple module with nontrivial adjoint on its
endomorphism field, the central equation will prescribe an affine
family of Hermitian matrices. Its equations are linear over the
prime field, whereas its radicals are spaces over the endomorphism
field. We keep both fields in the count. A sharper estimate for
the field of four elements will be needed for the scalar action
of order three.

Put \(t=p^a\), \(q=t^2\), \(K=\F_q\) and \(k=\F_t\), and write
\(\bar z=z^t\) and \(A^*=\bar A^{\mathsf T}\). The space
\[
 \mathcal H_\ell=\{A\in\Mat_\ell(K):A=A^*\}
\]
has dimension \(a\ell^2\) over \(\F_p\). We take all affine
dimensions and codimensions over \(\F_p\), and all ranks and
radical dimensions over \(K\). On \(\mathcal H_\ell\) the pairing
\begin{equation}\label{eq:herm-trace}
 \langle A,Y\rangle=\Tr_{k/\F_p}\tr(AY)
\end{equation}
is perfect. Indeed, \(\tr(AY)\) is fixed by conjugation, and the
diagonal coordinates pair by the trace pairing on \(k\). Each
off-diagonal pair contributes \(\Tr_{K/\F_p}(u\bar v)\) in its
two upper triangular coordinates \(u,v\).

We use diagonalization by congruence in every characteristic.
A nonzero Hermitian form has a vector of nonzero norm. If the
diagonal vanishes, test \(e_i+\lambda e_j\) at a nonzero
off-diagonal entry, using surjectivity of the trace \(K\to k\).
The norm \(K^\times\to k^\times\) is onto by cyclicity, so one can
normalize such a vector and split off its line. Iteration gives
\(\diag(I_j,0)\) for a form of rank \(j\).

\subsection{Minimum rank}

\begin{lemma}\label{lem:herm-min}
Let \(\mathcal B\subseteq\mathcal H_\ell\) be a nonempty affine
space of codimension \(c\) and minimum rank \(j\). Then
\(c\ge a\binom{j}{2}\). For \(q=4\) we have the further bound
\[
 c\ge L(j),\qquad
 L(j)=
 \begin{cases}
 j & 0\le j\le 2,\\
 \binom{j}{2}+2 & j\ge3.
 \end{cases}
\]
\end{lemma}

\begin{proof}
We may suppose \(j>0\). Take the radical of a member of rank \(j\)
and restrict the defining affine equations to the forms killing
this radical. On the quotient they define a nonempty family
\(A+W\subseteq\mathcal H_j\) of codimension at most \(c\). All its
members are nonsingular by minimality of \(j\).

Fix a primitive \(p\)-th root of unity \(\zeta\) and use
\eqref{eq:herm-trace} to form the polynomial
\[
 Q(z)=\sum_{Y\in W^\perp}\zeta^{\langle A,Y\rangle}z^{\rank Y}.
\]
For a uniform column \(x\in K^j\), diagonalization gives
\[
 \mathbb E_x\,\zeta^{-\langle xx^*,Y\rangle}
       =(-1/t)^{\rank Y}.
\]
Indeed, for the nontrivial character
\(\chi(u)=\zeta^{-\Tr_{k/\F_p}(u)}\), each nonsingular coordinate
contributes
\[
 t^{-2}\left(1+(t+1)\sum_{u\in k^\times}\chi(u)\right)=-1/t
\]
by the sizes of the norm fibers.
For \(0\le v<j\), a sum \(X=\sum_{i=1}^v x_i x_i^*\) has rank
less than \(j\). Thus \(A-X\notin W\), and character orthogonality
gives \(\sum_{Y\in W^\perp}\zeta^{\langle A-X,Y\rangle}=0\).
Averaging over independent uniform \(x_i\) gives \(Q((-1/t)^v)=0\).
These \(j\) roots are distinct, \(\deg Q\le j\), and \(Q(0)=1\).
It follows that
\[
 Q(z)=\prod_{v=0}^{j-1}\bigl(1-(-t)^v z\bigr).
\]
The sum of the absolute values of its coefficients is at most
\(\ord{W^\perp}\le p^c\). The leading coefficient alone has
absolute value \(t^{\binom{j}{2}}\), giving the first assertion.

For \(q=4\) the sums of absolute values are \(2\) and \(4\) at
\(j=1\) and \(2\), respectively. For \(j\ge3\) put
\(N=2^{\binom{j}{2}}\). The absolute values of the coefficients
of degrees \(j-1\) and \(j-2\), divided by \(N\), are respectively
\[
 \tau=\sum_{v=0}^{j-1}(-1/2)^v,\qquad
 \frac12\left(\sum_{v=0}^{j-1}4^{-v}-\tau^2\right).
\]
In fact \(5/8\le\tau=\frac23(1-(-1/2)^j)\le3/4\), and the sum of
the squares is at least \(21/16\), so the second ratio is at least
\(3/8\). Counting the constant coefficient in addition to these
three leading terms gives \(2^c\ge2N+1\). Integrality of \(c\)
gives the extra two units.
\end{proof}

\subsection{A rank bound and the union of radicals}

Write \(\mathcal D=\bigcup_{A\in\mathcal B}\mathbf P(\ker A)\),
using column vectors. For a complete flag
\(0=Y_0<\cdots<Y_h=\gen{\mathcal D}\) over \(K\), put
\[
 n_i=\ord{\mathcal D\cap
      \bigl(\mathbf P(Y_i)\setminus\mathbf P(Y_{i-1})\bigr)}.
\]
We use the weights \(\beta_p(x)=\lceil\log_p(1+(p-1)x)\rceil\)
of \eqref{eq:rad-weight}. For \(x>0\) an integer and \(j=\beta_p(x)\)
we have \(p^{j-1}\le(p-1)x\le p^j-1\). In particular,
\(\beta_p(qx)=2a+\beta_p(x)\).

\begin{theorem}\label{thm:herm-flag}
Let \(\mathcal B\subseteq\mathcal H_\ell\) be nonempty and affine
of codimension \(c\). Suppose \(\ell=M+s\) with \(M,s\ge0\) and
all ranks in \(\mathcal B\) at most \(M\). There is a complete flag
as above with all \(n_i>0\) and \(Y_s\) in a single radical, such that
\begin{equation}\label{eq:herm-flag}
 c+\sum_{i>s} \beta_p(n_i)
 \ \ge\ a(\ell^2-M^2)+
 a\left\lceil\frac{(M-1)^2}{3}-\frac38\right\rceil .
\end{equation}
For \(q=4\) the same flag satisfies
\begin{equation}\label{eq:herm-four}
 c+\sum_{i>s} \beta_2(n_i)
 \ \ge\ \ell^2-M^2+\lceil M/2\rceil^2 .
\end{equation}
The first \(s\) layers have \(n_i=q^{i-1}\), with total weight
\(as(s-1)+s\).
\end{theorem}

\begin{proof}
We induct on \(s\). When \(s=0\), choose a member of minimum
rank \(j\) and start the flag with its radical, of dimension
\(u=\ell-j\). Extend by adjoining points of \(\mathcal D\) one at
a time until they span. This also allows the empty flag if
\(\mathcal D=\varnothing\).
In the first \(u\) layers the weights are \(2a(i-1)+1\).
Lemma~\ref{lem:herm-min} gives
\begin{equation}\label{eq:herm-start}
 c+\sum_i \beta_p(n_i)
 \ \ge\ a\left(\binom{j}{2}+u(u-1)\right)+u .
\end{equation}
Since \(j+u=M\), completing the square gives
\[
 \binom{j}{2}+u(u-1)
 =\frac{(M-1)^2}{3}-\frac38
   +\frac32\left(u-\frac{2M+1}{6}\right)^2 .
\]
The left side is integral, proving \eqref{eq:herm-flag} at \(s=0\).

For \(q=4\) our lower bound is \(L(j)+u^2\). When \(j\ge3\),
the difference \(4(L(j)+u^2)-4\lceil M/2\rceil^2\) equals
\[
 \begin{cases}
 (j-u-1)^2+2u^2-2u+7 & M\ \text{even},\\
 (j-u-2)^2+2u^2-6u+3 & M\ \text{odd}.
 \end{cases}
\]
In the odd case the last three terms are negative only for
\(u=1,2\), when they sum to \(-1\) and \(j-u-2\) is odd.
For \(0\le j\le2\), the desired inequality
\(j+u^2\ge\lceil(j+u)/2\rceil^2\) holds for \(u\ge2\) since
\(j\le u\). Checking \(u=0,1\) leaves only \((j,u)=(2,1)\).

Here \(M=3\), and \(c\ge3\) would suffice. Suppose \(c=2\)
and write \(\mathcal B=A+W\). For a point \([x]\notin\mathcal D\)
the subspace \(W_x=\{X\in\mathcal H_3:Xx=0\}\) misses \(A+W\).
Since \(A\notin W+W_x\), there is a \(Y\in W^\perp\cap W_x^\perp\)
with \(\tr(AY)=1\). At most two elements of the binary plane
\(W^\perp\) have this value. Moreover,
\[
 W_x^\perp=\{xy^*+yx^*:y\in K^3\}.
\]
Inclusion follows from the trace pairing. The space \(W_x\)
has binary dimension four, and the displayed map on \(y\) has
kernel \(\F_2 x\), giving equality by dimension. For independent
\(x,y\) the matrix has image \(\gen{x,y}\), and in the dependent
case a nonzero such matrix has image \(Kx\). Thus each possible
\(Y\) accounts for at most five points, all in \(\mathbf P(\im Y)\).
At least \(21-10\) points lie in \(\mathcal D\). In particular
there is a further nonempty layer beyond the chosen radical line,
giving the missing unit in \eqref{eq:herm-four}.

Now let \(s>0\). Choose \([f]\in\mathcal D\) minimizing the
codimension \(e_f\) in \(\mathcal B\) of
\(\mathcal B_f=\{A\in\mathcal B:Af=0\}\).
Put \([v]_q=(q^v-1)/(q-1)\). Counting incidences gives
\[
 [s]_q\ord{\mathcal B}\le
 \sum_{[x]\in\mathcal D}\ord{\mathcal B_x}
 \le\ord{\mathcal D}\,p^{-e_f}\ord{\mathcal B}.
\]
On the quotient by \(Kf\) the family \(\mathcal B_f\) has the
same ranks and dimension, with parameters \(M,s-1\) and codimension
\[
 c'=c+e_f-a(2\ell-1).
\]
Lift the flag given by induction by taking inverse images, starting
at \(Y_1=Kf\). If the quotient flag has length \(h'\), extend the
lifted flag after \(Y_{h'+1}\) by adjoining points of \(\mathcal D\).
Each radical point in the quotient has all \(q\) projective lifts in
the radical of the same member of \(\mathcal B_f\). Thus the lifted
flag lies in \(\gen{\mathcal D}\), its first \(s\) spaces lie in one
radical, and each of the \(h'+1-s\) layers counted by induction
gains at least \(2a\) in weight.

To compare this increase with \(e_f\), observe that
\[
 p^{e_f}[s]_q\le\ord{\mathcal D}
 \le [h'+1]_q+\sum_{i>h'+1}n_i
 \le [h'+1]_q\prod_{i>h'+1}(1+(p-1)n_i).
\]
Since \(h'+1\ge s>0\), we have
\([h'+1]_q/[s]_q<p\,q^{h'+1-s}\), using \(q\ge4\).
Taking logarithms to base \(p\) and using integrality gives
\[
 e_f\le 2a(h'+1-s)+\sum_{i>h'+1}\beta_p(n_i).
\]
Write \(T_s=\sum_{i>s}\beta_p(n_i)\), and let \(T'_{s-1}\) be the
corresponding sum for the quotient. We obtain
\[
 \begin{aligned}
 (c+T_s)-(c'+T'_{s-1})
 &\ge a(2\ell-1)-e_f+2a(h'+1-s)+\sum_{i>h'+1}\beta_p(n_i)\\
 &\ge a(2\ell-1).
 \end{aligned}
\]
This is the change in \(a(\ell^2-M^2)\), proving both inequalities.
The assertion on the initial layers follows from \(Y_s\) lying in
one radical.
\end{proof}
\section{Blocks with nontrivial adjoint}\label{sec:unitary}

We return to the block decomposition of
Proposition~\ref{prop:layer-structure}. Fix a generating tuple
\(\mathbf h\) of genus \(g\) in \(H\) with boundary \(b=wP\),
starting lifts \(\mathbf t_0\) in \(C_0\), and a decomposition
\eqref{eq:layer-target}. Consider a block
\[
 V_j=S^m,\qquad U_j'=C,\qquad U_j/C=V_j
\]
with \(S\) self-dual and with nontrivial adjoint on \(K=\End_H(S)\).
Use the notation of Section~\ref{sec:hermitian}, so \(K=\F_q\),
\(q=p^{2a}\), and the adjoint is \(z\mapsto\bar z\), as explained
in Section~\ref{subsec:types}. Write
\(d=\dim_K S\) and \(D=D_p\lhd H\) for the normal \(p'\)-subgroup
of Section~\ref{sec:layers}, so \(S^D=0\).

\begin{proposition}\label{prop:unitary}
Suppose \((G,w)\) is minimal, \(g\ge3\), and
\(\ord{G}<T(g+1)\). The factor \(u_j\) assigned to this block
can be realized by changes of the entries in \(U_j\) satisfying
the generation test for \(S\).
\end{proposition}

We first describe all possible central coordinates of the boundary.
For this we need neither minimality nor the order bound. As in
Section~\ref{sec:layers}, we can compute the change in \(U_j\rtimes H\),
even when the starting lifts in \(E\) lie in a nonsplit central
extension of \(H\).

\subsection{Coordinates on the central extension}

Multiply the invariant Hermitian form of Section~\ref{subsec:types}
by a nonzero element of trace zero in \(K/k\). This gives a
nondegenerate invariant skew-Hermitian form
\(\kappa\colon S\times S\to K\), linear in the first variable.

For \(v,u\in S^m\) write \(A(v,u)_{rs}=\kappa(v_r,u_s)\). There is
a surjective \(\F_p\)-linear map \(\pi:\mathcal H_m\to C\) such
that the commutator of arbitrary lifts is
\begin{equation}\label{eq:unit-comm}
 [v,u]=\pi\bigl(A(v,u)+A(v,u)^*\bigr).
\end{equation}
To see this, the invariant \(\F_p\)-bilinear forms on \(S\times S\)
are exactly \(\Tr_{K/\F_p}(z\kappa)\) by Schur's lemma. Thus on
\(S^m\times S^m\) the invariant forms are uniquely parametrized by
\(Y\in\Mat_m(K)\) through
\[
 (v,u)\longmapsto \Tr_{K/\F_p}\tr\bigl(YA(v,u)\bigr).
\]
Since \(A(u,v)=-A(v,u)^*\), skew symmetry amounts to \(Y=Y^*\).
For such \(Y\) we have
\[
 \tr\bigl((A+A^*)Y\bigr)=\Tr_{K/k}\tr(YA).
\]
Taking \(\Tr_{k/\F_p}\) shows that the form is
\(\langle A(v,u)+A(v,u)^*,Y\rangle\) by \eqref{eq:herm-trace}.
It is alternating even in characteristic two, since
\(A(v,v)+A(v,v)^*=0\). As the commutators span \(C\), composition
with the commutator embeds the dual of \(C\) in this space of forms.
Dualizing with the perfect trace pairing gives \eqref{eq:unit-comm}.

Choose \(\alpha\in K\) with \(\alpha+\bar\alpha=1\) and put
\(B(v,u)=\alpha A(v,u)+\bar\alpha A(v,u)^*\).
We can choose coordinates \(U_j=S^m\times C\) with multiplication
and \(H\)-action
\begin{equation}\label{eq:unit-law}
 \begin{aligned}
 (v,z)(u,z')&=(v+u,z+z'+\pi B(v,u)),\\
 h(v,z)&=(hv,z).
 \end{aligned}
\end{equation}
Indeed, \(B\) is \(\F_p\)-bilinear and invariant, so the displayed
law gives a group with this action. The identity
\(B(v,u)-B(u,v)=A(v,u)+A(v,u)^*\) gives the correct commutators.
The \(p\)-th powers agree as well. For odd \(p\) they give invariant
linear maps \(S^m\to C\) since \(p\mid\binom{p}{2}\) and \(C\) is
elementary abelian. In characteristic two the two square maps have
the same polar form, so their difference is invariant and linear.
All such linear maps vanish since \([D,S]=S\). Now lift the same
ordered \(\F_p\)-basis of \(S^m\) in both groups. Reordering products
and reducing exponents shows that matching the lifts and fixing
\(C\) gives an isomorphism of the central extensions.

In these coordinates the original action has the form
\((v,z)\mapsto(hv,z+d_h(v))\). Invariance of \(B\) makes \(d_h\)
additive, and \(d_{h'h}(v)=d_{h'}(hv)+d_h(v)\). For the left action
\(h\lambda=\lambda\circ h^{-1}\) on \(\Hom_{\F_p}(S^m,C)\) the maps
\(r_h=d_h\circ h^{-1}\) therefore satisfy \(r_{h'h}=r_{h'}+h'r_h\).
Set \(\xi=\ord{D}^{-1}\sum_{u\in D}r_u\). Then
\(r_u=\xi-u\xi\) on \(D\). Subtracting \(h\mapsto\xi-h\xi\)
leaves a crossed homomorphism vanishing on \(D\). Its values are
\(D\)-fixed by normality, hence zero since \([D,S]=S\).
Thus \(d_h(v)=\xi(hv)-\xi(v)\), and replacing \(z\) by \(z-\xi(v)\)
gives \eqref{eq:unit-law}.

\subsection{The Hermitian form on rows}

The map \(\iota:S\to S^\vee\), given in the \(K\)-dual by
\(\iota(v)=\kappa(-,v)\), is conjugate-linear and \(H\)-equivariant.
Use the rows, boundary map \(\partial\), principal rows \(\Delta v\)
and pairing \(\Pi\) of Section~\ref{sec:paired}. For \(x,y\in S^{2g}\)
define
\[
 \mathcal P(x,y)=\Pi(x,\iota y),\qquad
 \mathcal J(x,y)=\alpha\mathcal P(x,y)
          +\bar\alpha\,\overline{\mathcal P(y,x)},
\]
applying \(\iota\) entrywise. If the \(m\) rows of vector changes
to the starting entries are \(x^{(1)},\ldots,x^{(m)}\), the boundary
change in \(U_j\) is
\begin{equation}\label{eq:unit-boundary}
 \left((\partial x^{(r)})_{r=1}^m,\
 \pi\bigl((\mathcal J(x^{(r)},x^{(s)}))_{r,s=1}^m\bigr)\right).
\end{equation}
Indeed, moving each change to the left contributes the vector of
the corresponding letter transported by the preceding prefix.
In \eqref{eq:unit-law}, the term \(\alpha A\) from these successive
multiplications gives \(\alpha\) times the first sum of
\eqref{eq:paired-pi} with pairing \(\kappa\).
The inverse of \((v,0)\) equals \((-v,\pi B(v,v))\), accounting for
the second sum. The term \(\bar\alpha A^*\) gives the conjugate
transpose of both contributions. We add the two terms in
\(\Mat_m(K)\) before applying \(\pi\) to their Hermitian sum.
Initial central coordinates cancel.

The transpose pairing on \((\iota y,x)\) gives
\(\kappa(x,y)=-\overline{\kappa(y,x)}\) on single vectors, whence
\(\Pi^\vee(\iota y,x)=-\overline{\mathcal P(y,x)}\) on rows.
Thus Lemma~\ref{lem:paired-rows} yields
\begin{equation}\label{eq:unit-row}
 \begin{aligned}
 \mathcal P(x,y)-\overline{\mathcal P(y,x)}
   &=\kappa(\partial x,\partial y),\\
 \mathcal P(\Delta v,y)&=\kappa(v,\partial y),\\
 \mathcal P(x,\Delta v)&=-\kappa(\partial x,bv).
 \end{aligned}
\end{equation}
The last line follows from the first two and
\(\partial\Delta v=(1-b)v\).
Consequently \(\mathcal J=\mathcal P\) when either row is in
\(\ker\partial\). Since \(\iota\) carries boundary kernels and
principal rows to their dual counterparts, the same lemma gives
a nonsingular Hermitian form induced by \(\mathcal J\) on
\begin{equation}\label{eq:unit-space}
 \mathcal M(S)=\ker\partial/\Delta(S^b),\qquad
 n=\dim_K\mathcal M(S)=2(g-1)d+\rank_K(1-b|_S).
\end{equation}

\subsection{Completion of a prescribed Gram matrix}

Write \(u_j=((z_i)_{i=1}^m,z_0)\), with \(z_i\in S\) for
\(i\ge1\) and \(z_0\in C\). In the space of row combinations put
\[
 Y=\ker\left(K^{1\times m}\longrightarrow S/(1-b)S,\quad
             f\longmapsto\sum_i f_i z_i+(1-b)S\right).
\]
Set \(\ell=\dim_K Y\) and \(r=m-\ell\), and take a basis whose
last \(\ell\) rows span \(Y\). A row change
\(T\in\GL_m(K)\) transforms the Gram matrix by \(A\mapsto TAT^*\)
and replaces \(\pi\) by \(A\mapsto\pi(T^{-1}A(T^{-1})^*)\).
This is a change of coordinates throughout \eqref{eq:unit-law}.
We may therefore suppose that \(z_1,\ldots,z_r\) are independent
modulo \((1-b)S\) and all remaining \(z_i\) belong to \((1-b)S\).

Conjugating the target in \(E\) by \(v\in U_j\) replaces \(u_j\)
by \(v u_j\, b(v^{-1})\), leaving the other factors unchanged.
If \(v\) has vector coordinate \(s\in S^m\), the vector target
increases by \((1-b)s\). We can thus arrange
\(z_{r+1}=\cdots=z_m=0\), using the new central coordinate for
\(z_0\). Simultaneous conjugation of the entries reverses this
operation and changes the rows only by principal rows.

Project the affine space \(\pi^{-1}(z_0)\subseteq\mathcal H_m\)
onto its last \(\ell\) rows and columns. The result
\(\mathcal A\subseteq\mathcal H_\ell\) is nonempty since \(\pi\)
is onto, with
\begin{equation}\label{eq:unit-codim}
 c=\codim_{\F_p}\mathcal A\le \log_p\ord{C}.
\end{equation}
Indeed, under a surjective linear projection the codimension of
an affine space cannot increase.

\begin{lemma}\label{lem:unit-realize}
The prescribed change can be made with the generation condition for
\(S\) if and only if some \(A\in\mathcal A\) satisfies
\begin{equation}\label{eq:unit-criterion}
                   2\ell-\rank A\le n .
\end{equation}
Moreover, every projective point in the left radical of any member
of \(\mathcal A\) is omittable, with no assumption on its rank.
Here a row of length \(\ell\) acts through the last \(\ell\)
coordinates in the chosen basis, and is extended by zero on the
other blocks.
\end{lemma}

\begin{proof}
By \eqref{eq:unit-boundary}, the last \(\ell\) rows have zero
boundary and their Gram matrix belongs to \(\mathcal A\). The
boundary of a principal row lies in \((1-b)S\), so a row
combination that is principal can involve only the last \(\ell\)
rows. Such a combination is principal exactly when it vanishes
in \(\mathcal M(S)\). Hence generation in
this block requires independence of the last \(\ell\) classes in
\(\mathcal M(S)\), and this suffices by
Proposition~\ref{prop:layer-structure}.

An \(\ell\times\ell\) Hermitian matrix \(A\) of rank \(k_0\)
is the Gram matrix of independent vectors in this nonsingular
space precisely when \(2\ell-k_0\le n\). Indeed, the radical of
their span has dimension \(\ell-k_0\) and lies in the orthogonal
complement of dimension \(n-\ell\). Conversely, diagonalize \(A\)
as in Section~\ref{sec:hermitian}. Take \(k_0\) orthonormal
vectors, then one isotropic vector from each of \(\ell-k_0\)
mutually orthogonal coordinate planes in their orthogonal
complement. In orthonormal coordinates \((1,\lambda)\) works
for \(\lambda\bar\lambda=-1\). Undoing the congruence gives the
required vectors.

We verify that any realization of \(A\in\mathcal A\) in
\(\mathcal M(S)\), independent or otherwise, can be completed
to the prescribed boundary. Choose a completion of \(A\) in
\(\pi^{-1}(z_0)\). Lift the last \(\ell\) vectors to \(\ker\partial\)
and choose arbitrary first \(r\) rows with the prescribed
\(\partial\)-values, using Lemma~\ref{lem:paired-rows}.
Adding \(\Delta v\), \(v\in S^b\), to a last row preserves
the lower Gram block and, by \eqref{eq:unit-row}, adds to the
corresponding column of cross entries the vector
\[
                    \bigl(-\kappa(z_i,v)\bigr)_{i=1}^r .
\]
This ranges over \(K^r\). Indeed, \((1-b)S\) annihilates \(S^b\)
since the adjoint of \(b\) is \(b^{-1}\), and equality with the
annihilator follows by dimension. Thus \(S/(1-b)S\) pairs perfectly
with \(S^b\), and the first \(r\) targets are independent modulo
\((1-b)S\). This argument allows \(b\) to act nonsemisimply.

After matching every cross entry, add \(\Delta v_j\), with
\(v_j\in S^b\), to the \(j\)th of the first \(r\) rows. The cross
entries stay fixed. Put \(T_{ij}=-\kappa(z_i,v_j)\). The leading
block changes by \(T+T^*\), since
\(\mathcal J(\Delta v_i,\Delta v_j)=0\). The columns of \(T\) can
be prescribed independently by the preceding perfect pairing.
Every Hermitian matrix is of the form \(T+T^*\) by surjectivity
of the trace on the diagonal. This realizes the chosen completion and proves
\eqref{eq:unit-criterion}.

Now suppose \(fA=0\) for \(0\ne f\in K^{1\times\ell}\).
To test omittability we may append identity pairs to \(\mathbf h\)
and to the starting lifts. Each pair increases \(n\) by \(2d\)
in \eqref{eq:unit-space}, with the targets and \(\mathcal A\)
unchanged. Once \(n\ge\rank A\), use orthonormal vectors on the
nonsingular part of \(A\) and zero vectors on its radical, then
undo the congruence. The relations among these classes are exactly
the left radical of \(A\). The completion just proved preserves
all relations in \(\mathcal M(S)\), so the row indexed by \(f\)
is principal. It remains principal on undoing the conjugation of
the target. This proves the assertion on omission.
\end{proof}

\subsection{Consequences for the group order}

We prove Proposition~\ref{prop:unitary}. Let \(\mathcal D\) be
the union of the projective left radicals for \(\mathcal A\).
The conjugate-linear bijection \(f\mapsto f^*\) takes \(fA=0\)
to \(Af^*=0\), preserving flags and their layer sizes. Hence the
estimates of Theorem~\ref{thm:herm-flag} apply to \(\mathcal D\).
For any complete flag in its span set
\(B_S=\sum_i\beta_p(n_i)\) as in \eqref{eq:rad-weight}.

For each point of \(\mathcal D\), Lemma~\ref{lem:unit-realize}
and Corollary~\ref{cor:layer-omission} give a supplement \(H_f\)
satisfying \eqref{eq:rad-supplement} with \(D_0=[G,J]\). Indeed,
if \({}^xw\in M_f'D_0\) as in the corollary, take
\(H_f={}^{x^{-1}}M_f\). Then \(H_f\cap P=\ker f\) since this
kernel is normal in \(G\). We have \(w\in H_f'D_0\), whereas
minimality in \(G\) gives \(w\notin H_f'\).
Theorem~\ref{thm:radical} now implies
\(\log_p\ord{D_0}\ge B_S\).
Since \(\ord{G}=\ord{D_0}\ord{H}\ord{U}\) and
\(\ord{U}\ge\ord{U_j}=p^{2adm}\ord{C}\), \eqref{eq:unit-codim}
gives
\begin{equation}\label{eq:unit-order}
 \log_p\ord{G}\ge \log_p\ord{H}+2adm+c+B_S .
\end{equation}
Among the subgroups \(U_k'\) this counts only \(C\), so their
intersections cause no duplication.

Suppose the assigned factor cannot be realized with generation.
By \eqref{eq:unit-space} and \eqref{eq:unit-criterion} we have
\begin{equation}\label{eq:unit-fail}
 \ell\ge d(g-1)+1,\qquad
 \rank A\le2\ell-2d(g-1)-1\quad(A\in\mathcal A).
\end{equation}
If \(d\ge2\), take the flag of \eqref{eq:herm-start} with
minimum rank \(\rho\) and \(u=\ell-\rho\). Since \(m\ge\ell\)
and \(\log p\ge1\), we find
\[
 \begin{aligned}
 \log\ord{G}
 &\ge 4\ell+\binom{\rho}{2}+u^2
 \ge \frac{\ell^2}{3}+\frac{7\ell}{2}\\
 &\ge \frac{(2g-1)^2}{3}+\frac{7(2g-1)}{2}
 >g^2+4g+1 .
 \end{aligned}
\]
Here \(\rho^2/2+u^2\ge(\rho+u)^2/3\), and the last difference
is \((2g^2+10g-25)/6>0\). This contradicts the order bound.

Thus \(d=1\) and \(\ell\ge g\). The action is scalar, so \(H'\)
acts trivially on \(S\). Since \(S^D=0\), this is possible only
in the first layer. For \(g\le\ell\le2g-1\), put
\begin{equation}\label{eq:unit-param}
 M=2(\ell-g)+1=2R-1,\qquad s=2g-1-\ell,\qquad R+s=g .
\end{equation}
Then \(R\ge1\), \(\ell=M+s\), and all ranks are at most \(M\)
by \eqref{eq:unit-fail}.

First let \(q\ne4\). For any \(R\ge1\), we have
\[
 \frac{(2R-2)^2}{3}-\frac38
   =R^2+\frac{(R-4)^2}{3}-\frac{35}{8}>R^2-5.
\]
Thus for \(\ell\ge2g\), applying \eqref{eq:herm-flag} with
\(M=\ell\), \(s=0\) gives \(c+B_S\ge a(g^2-4)\) by comparison
with \(2g-1\). Hence \(\log_p\ord{G}\ge a(g^2+4g-4)\).
In the range \eqref{eq:unit-param}, apply \eqref{eq:herm-flag}
and include the first \(s\) layers of total weight \(as(s-1)+s\).
With \eqref{eq:unit-order} this gives
\[
 \begin{aligned}
 \log_p\ord{G}
 &\ge a\bigl(2\ell+\ell^2-M^2+R^2-4+s(s-1)\bigr)+s\\
 &=a\bigl(g^2+4g-6+s(g+R-5)\bigr)+s.
 \end{aligned}
\]

If \(a=1\), then \(p\ge3\), and \(g+R\ge4\) gives
\(\log_p\ord{G}\ge g^2+4g-6\) in both ranges. Since
\(\log 3>3/2\) and \(g^2+4g>20\), this yields
\(\log\ord{G}>g^2+4g+1\).
If \(a\ge2\), the only negative value of \(s(g+R-5)\) is \(-2\)
at \(g=3\), \(R=1\), \(s=2\). Thus
\[
 \log\ord{G}\ge 2(g^2+4g-8)>g^2+4g+1 .
\]
Both cases contradict \(\ord{G}<T(g+1)\).

\subsection{The scalar action of order three}

It remains that \(d=1\) and \(q=4\). The image of \(H\) on \(S\)
has order three, so \(\ord{H}\ge3\). Now \(\dim_{\F_2}S=2\),
and the binary refinements in Theorem~\ref{thm:radical} improve
\eqref{eq:unit-order} to
\begin{equation}\label{eq:unit-four}
 \begin{aligned}
 \log\ord{G}&\ge\log 3+2\ell+c+B_S+\eta,\\
 \eta&=
 \begin{cases}
 0 & \mathcal D=\varnothing,\\
 1 & \ord{\mathcal D}=3,\\
 2 & \text{otherwise}.
 \end{cases}
 \end{aligned}
\end{equation}
It suffices to obtain \(2\ell+c+B_S+\eta\ge g^2+4g\).
For \(\ell\ge2g\), \eqref{eq:herm-four} with \(s=0\)
already gives \(c+B_S\ge\lceil\ell/2\rceil^2\ge g^2\).
Otherwise, take the parameters of \eqref{eq:unit-param}.
By \eqref{eq:herm-four} and the weight \(s^2\) of the initial
layers,
\[
 \begin{aligned}
 c+B_S &\ge \ell^2-M^2+R^2+s^2,\\
 2\ell+c+B_S &\ge g^2+4g-2+s(g+R-4).
 \end{aligned}
\]
Since \(g+R\ge4\), this suffices if \(\eta=2\).

If \(\mathcal D\) has three points, every radical has dimension
at most one, since a projective line over \(\F_4\) contains five
points. Thus \(s\le1\). When \(s=1\), the term \(g+R-4=2g-5\)
is at least one, and \(\eta=1\) supplies the remaining unit.

If \(\mathcal D=\varnothing\), then \(s=0\) as well. It remains
to treat \(s=0\) with zero or three projective points, so
\(\ell=2g-1\). In the first case all matrices are nonsingular,
and Lemma~\ref{lem:herm-min} gives
\[
 c\ge\binom{2g-1}{2}+2\ge g^2+2 .
\]
If \(\ord{\mathcal D}=3\), the minimum rank is at least
\(2g-2\ge3\). Also \(B_S\ge2\), since
\(2^{B_S}\ge\prod_i(1+n_i)\ge 1+\sum_i n_i=4\).
Applying the same lemma gives
\[
 c+B_S+\eta\ge\binom{2g-2}{2}+5
             =g^2+2+(g-2)(g-3)\ge g^2+2 .
\]
In either case \eqref{eq:unit-four} gives
\(\log\ord{G}\ge g^2+4g+\log 3>g^2+4g+1\).
This completes the proof of Proposition~\ref{prop:unitary}.
\qed
\section{Completion of the lift to the solvable quotient}\label{sec:assembly}

\begin{proof}[Proof of Theorem~\ref{thm:solvable}]
At a strict step \(i\ge1\) of \eqref{eq:residual-series}, use
Proposition~\ref{prop:layer-structure} and fix any decomposition
\eqref{eq:layer-target} of the required change in the boundary.
For a pair of distinct dual types apply Proposition~\ref{prop:paired}.
For a self-dual type, the classification in Section~\ref{subsec:types} and the absence of
trivial constituents allow us to apply
Proposition~\ref{prop:orthogonal}, \ref{prop:symplectic}
or~\ref{prop:unitary}, according as the form is symmetric
nonalternating, alternating or Hermitian with nontrivial involution.
Each proposition realizes the assigned factor with the prescribed
tuple in \(H\), subject to the row test \eqref{eq:layer-test}.
Combining the changes gives a generating tuple with boundary
\(w[G,J]\) in \(E\).

Project this tuple to \(B/F\). All lifts of the projection to \(B\)
have the required boundary modulo \([B,F]\), since \(F/[B,F]\)
is central in \(E\). By Theorem~\ref{thm:frattini} some such lift
has boundary exactly \(wR_{i+1}\) and generates \(B\). This final
adjustment can change the entries in \(E\). It preserves each
entry in \(H=B/N\), since \(F\le N\). Starting with the given
tuple in \(G/R_1\) and iterating until the series stabilizes gives
the assertion.
\end{proof}

\part{Products of two commutators}\label{part:two}
\section{When the nilpotent residual is nilpotent}\label{sec:residual}

When \(R_2=1\), we can lift directly through the Sylow subgroups
of \(R_1\).  Most of these lifts work for every generating expression
in the quotient.  For the larger Sylow subgroups we shall sometimes
choose a new expression, with one pair equal to \((1,1)\).  This gives
two equations for the same character coefficients if lifting fails.

\begin{theorem}\label{thm:residual}
Let \((G,w)\) be a minimal pair with \(|G|<8192\).  Suppose that
\(R=\gamma_\infty(G)\) is nilpotent and \(b_{G/R}(wR)\le2\).
Then \(\cl_G(w)\le2\).
\end{theorem}

Write \(K=G/R\) and \(\bar w=wR\).  We may assume \(R\ne1\).
For each nontrivial Sylow subgroup \(P\) of \(R\), factor out all
the other Sylow subgroups to obtain an extension
\[
                 1\longrightarrow P\longrightarrow E
                 \longrightarrow K\longrightarrow 1.
\]
We also write \(w\) for its image in \(E\).
The natural map from \(G\) to the fiber product of these extensions
over \(K\) is injective and both groups have order \(|K||R|\).
Thus we can lift independently in the different extensions, provided
we use the same tuple in \(K\) throughout.

Let \(p\) be the prime for \(P\), put \(V=P/\Phi(P)\) and
\(m=\dim_{\F_p}V\), and let \(A=K_{p'}\) be the Hall \(p'\)-subgroup
of \(K\).  Since \([R,G]=R\), we have \([P,E]=P\), so \(V\) has no
trivial \(K\)-quotient.  The averaging projection onto \(C_V(A)\)
commutes with \(K\), and any nonzero image would have a trivial
quotient under the \(p\)-group \(K/A\).  Thus \(C_V(A)=0\).
Lift \(A\) to a complement to \(P\) in its preimage by
Schur--Zassenhaus.  As \([V,A]=V\), the Frattini criterion gives
\begin{equation}\label{eq:res-coprime}
             [P,A]=P,\qquad C_{P/P'}(A)=0 .
\end{equation}
The second equality follows by coprime averaging.  In particular
\(A\ne1\), and the only \(A\)-invariant linear character of \(P\)
is the trivial one.

\subsection{The two character equations}

We shall use Lemma~\ref{lem:relative} both with kernel \(P\) and
with a full Sylow subgroup of \(G\) as kernel.  Let \(S\) be a normal
\(p\)-subgroup of \(X\) and prescribe a generating expression for \(wS\) in
\(X/S\).  Take independent uniform lifts, allowing identity pairs to
be appended in the quotient.  Write \(b_\chi=a_\chi/\chi(1)^2\)
for the normalized coefficients of \eqref{eq:relative-formula}.
For \(g\) pairs we have
\begin{equation}\label{eq:res-prob}
 |S|\Pr(W_g=w)=
 \sum_{\chi\in\Irr(S)^X}\chi(1)^{2-2g} b_\chi,
 \qquad |b_\chi|\le1,\quad b_1=1.
\end{equation}
For an initial single pair with representatives \(a,b\), the
coefficient in \eqref{eq:relative-coefficient} is
\begin{equation}\label{eq:res-trace}
 b_\chi=\frac1{\chi(1)}
  \tr\bigl([U_a,U_b]^{-1}\rho([a,b]w^{-1})\bigr),
\end{equation}
where \(\rho\) affords \(\chi\) and the \(U\)'s implement conjugation.
The representatives serve only to evaluate the coefficient.  All
entries, including those of the first pair, vary in their cosets.

Suppose this pair has no lift with product \(w\) even after an
identity pair has been appended.  It then has no such lift by itself.
Every irreducible complex character of \(S\) has \(p\)-power degree.
Indeed, the central character values
\(|C|\chi(c)/\chi(1)\) on class sums, for \(c\in C\), are algebraic
integers. Multiplying by \(\overline{\chi(c)}\) and summing over
classes gives \(|S|/\chi(1)\) by orthogonality, so this quotient is
an integer. Put \(q=p^2\) and
\[
 t_i=\operatorname{Re}\!
     \sum_{\substack{\chi\in\Irr(S)^X\\ \chi(1)=p^i}} b_\chi,
 \qquad D=\sum_{i\ge0}q^i|t_i|.
\]
The coefficients are unchanged by the extra pair.  Thus
\begin{equation}\label{eq:res-moments}
   \sum_{i\ge0}t_i=0,\qquad
   \sum_{i\ge0}q^{-i}t_i=0,\qquad D\le |S|,
\end{equation}
using the sum of the squares of the character degrees.

\begin{lemma}\label{lem:res-moments}
Under \eqref{eq:res-moments}, if \(t_0=L>0\), then
\begin{align}
 D&\ge (1+p^2)(1+p^4)L,\label{eq:res-first}\\
 D&\ge 1617L+4|t_1|+336t_1\quad\text{if }p=2.
 \label{eq:res-second}
\end{align}
In the second bound \(t_1\ge-4L\) gives \(D\ge289L\), and
\(t_1\ge-3L\) gives \(D\ge621L\).
\end{lemma}

\begin{proof}
Every affine \(f\) satisfies \(\sum_i f(q^{-i})t_i=0\).  Take
\[
  f(X)=\frac{q(q^2+1)-q^3(q+1)X}{q-1}.
\]
Its values at \(q^{-1},q^{-2}\) are \(-q,q^2\), and for \(i\ge3\)
we have \(0<f(q^{-i})\le q(q^2+1)/(q-1)\le q^3\).
Consequently \(D-L\ge-f(1)L=(q+q^2+q^3)L\).
For \(q=4\), take \(f(X)=(272-5120X)/3\).  The values at
\(1,4^{-1},4^{-2},4^{-3}\) are \(-1616,-336,-16,64\).
For \(i\ge4\), \(0<f(4^{-i})<91\), so
\[
 D-L-4|t_1|\ge\sum_{i\ge2} f(4^{-i})t_i=1616L+336t_1 .
\]
The right side of \eqref{eq:res-second} is increasing in \(t_1\).
\end{proof}

\subsection{Invariant characters and their twists}

Let a \(p'\)-group \(A\) act on a \(p\)-group \(S\).  Put
\(B=S/S'\), let \(\widehat B\) be its group of complex linear
characters, and write \(L=|C_B(A)|\).  Coprime averaging gives
\(B=C_B(A)\oplus[B,A]\), and likewise on \(\widehat B\).
In particular \(|C_{\widehat B}(A)|=L\).

Two irreducible characters of \(S\) with a common constituent on
\(S'\) differ by a linear twist.  Indeed, by Frobenius reciprocity
each occurs in the character induced from the restriction of the
other, and
\[
 \operatorname{Ind}_{S'}^S(\chi|_{S'})
      =\sum_{\lambda\in\widehat B}\lambda\chi.
\]
If \(\chi\) is \(A\)-invariant, its stabilizer in \(\widehat B\)
is an \(A\)-subgroup.  Every \(A\)-invariant coset of this stabilizer
contains a fixed representative, by averaging in \(\widehat B\).
Thus at most \(L\) twists of \(\chi\) are \(A\)-invariant, giving
\begin{equation}\label{eq:res-twists}
                  |\Irr(S)^A|\le L|\Irr(S')|\le L|S'|.
\end{equation}
When \(L=1\), distinct invariant characters have disjoint sets of
constituents on \(S'\).

In the extensions \(E\) of the theorem we call a character of \(P\)
\emph{invariant} if it belongs to \(\Irr(P)^E\).  Such a character
is \(A\)-invariant, and here \(L=1\) by \eqref{eq:res-coprime}.
We record a refinement for \(p=3\).  If \(P'\) is abelian and the
image of \(A\) in \(\Aut(P)\) is a \(2\)-group, then
\begin{equation}\label{eq:res-ternary}
                     |\Irr(P)^E|\le |C_{P'}(A)|.
\end{equation}
Indeed, the constituents of the restriction of an invariant character
to \(P'\) form one \(P\)-orbit, since the sum of the isotypic spaces
in each orbit is \(P\)-stable.  This orbit has odd size and is
\(A\)-stable, so it contains an \(A\)-fixed character.  Disjointness
and coprime averaging on \(P'\) give \eqref{eq:res-ternary}.

\subsection{Projective images in degree two}

We return for the moment to an arbitrary \(2\)-group \(S\) with
\(A\) of odd order.  Let \(\rho\) afford an \(A\)-invariant irreducible
character of degree two.  Its projective image \(Y\) is a noncyclic
\(2\)-subgroup of \(\operatorname{PGL}_2(\C)\), since matrices with
cyclic projective image commute.  A central involution of \(Y\) has
two eigenlines, permuted by \(Y\).  The subgroup fixing the lines
individually is cyclic, being a finite subgroup of \(\C^\times\).
An element interchanging them acts by inversion on this cyclic
subgroup and has projective order two.  Thus \(Y\) is dihedral,
including the case \(C_2^2\).

The intertwiners induce an action of \(A\) on \(Y\).  A dihedral
\(2\)-group of order at least eight has characteristic rotation
subgroup, so its automorphism group is a \(2\)-group.  Indeed, an
automorphism takes a rotation generator to an odd power and a
reflection to any reflection.  If \(A\) acts nontrivially on \(Y\),
we must therefore have
\[
          Y=C_2^2,\qquad \im(A\to\Aut(Y))=C_3.
\]
In particular \(Y\) is a simple \(A\)-quotient of \(S/\Phi(S)\).
This case is forced when \([S,A]=S\).

For this image the projective kernel determines \(\rho\) up to a
linear twist.  In fact an ordered pair of independent projective
involutions generating \(C_2^2\) is conjugate to the classes of
\[
        \begin{pmatrix}1&0\\0&-1\end{pmatrix},
        \qquad
        \begin{pmatrix}0&1\\1&0\end{pmatrix}.
\]
Diagonalize the first, then rescale the eigenvectors to obtain the
second, which must interchange the lines.  Thus after conjugation two
representations with the same projective kernel differ pointwise by
scalars, which form a linear character.  The displayed matrices also
show that the trace vanishes precisely off the projective kernel and
that
\[
       \rho([s,t])=(-1)^{\omega(s\Phi(S),t\Phi(S))}I
\]
for the pullback \(\omega\) of the unique nonzero alternating form
on \(Y\).  This form has rank two, and its radical is the projective
kernel modulo \(\Phi(S)\).

The same relation among these forms will enter two different lifts.
Suppose \(A\) acts on \(\F_4^2\) by the full group of nonzero scalars.
The simple quotients have as kernels the five \(\F_4\)-lines.
For each line pull back the nonzero binary alternating form along
the corresponding quotient.  The five forms sum to zero.  Indeed,
on a pair independent over \(\F_4\), precisely six of the fifteen
nonzero linear maps to \(\F_4\) give a pair independent over
\(\F_2\).  This gives two lines, since each kernel occurs three
times.  For a pair dependent over \(\F_4\) but independent over
\(\F_2\), all four kernels different from their \(\F_4\)-span
give value one.
A pair dependent over \(\F_2\) gives zero throughout.  Moreover,
any two distinct forms sum to a rank-four form, since their radicals
are complementary.  This excludes relations on two or three forms,
and a relation on four would make the fifth zero.  Thus the forms
span a space of dimension four.

\subsection{Lifting through a single Sylow subgroup}

\begin{lemma}\label{lem:res-small}
Every generating expression of genus two for \(\bar w\) in \(K\)
lifts to \(w\) in \(E\) if
\[
 |P|\le p^4,\quad\text{or}\quad
 (p=2,\ |P|\le64),\quad\text{or}\quad (p=3,\ |P|\le243).
\]
\end{lemma}

\begin{proof}
By \eqref{eq:res-prob} it suffices to bound the sum of
\(\chi(1)^{-2}\) over nontrivial invariant characters by a number
less than one.  They all have degree at least \(p\).  The sum is
therefore at most \((|P|-1)/p^4\), proving the first assertion.

Suppose \(p=2\) and \(|P|\le64\).  If \(m\le3\), at most one
invariant character of degree two occurs.  Two distinct projective
kernels would give a quotient of \(V\) of dimension four, since
the corresponding simple \(A\)-quotients would be independent.
Each kernel gives at most one invariant character by the twist
argument.  If \(m\ge4\), then \(|P'|\le4\), so there are at most
three nontrivial invariant characters by \eqref{eq:res-twists}.
In either case the degree-two terms contribute at most \(3/4\)
and the terms of degree at least four contribute at most
\((|P|-1)/256<1/4\).

Suppose \(p=3\) and \(|P|\le243\).  Nine invariant characters,
including the trivial one, would give a bound of \(8/9\).
By \eqref{eq:res-twists} we may assume \(|P'|>9\).  A nonabelian
\(p\)-group has noncyclic abelianization, so \(|P|=243\),
\(|P'|=27\) and \(P/P'=V\) has dimension two.  Write
\(\gamma_j=\gamma_j(P)\).  The commutator induces surjections
\[
 \Lambda^2 V\longrightarrow\gamma_2/\gamma_3,\qquad
 V\otimes\Lambda^2 V\longrightarrow\gamma_3/\gamma_4 .
\]
The first target has order three, so the second is nonzero.
The module \(V\otimes\det V\) has no trivial constituent.
If \(V\) is simple over \(A\), so is its determinant twist.  If
\(V\) is reducible, averaging decomposes it into two nontrivial
sign characters, interchanged by the twist.  Thus
\(|C_{P'}(A)|\le |P'|/3=9\).

Now \(\gamma_5=1\), since the lower central series decreases strictly
from \(|\gamma_2|=27\) until it reaches \(1\).
Hence \([P',\gamma_3]\le\gamma_5=1\), and \(P'\) is abelian since
\(P'/\gamma_3\) is cyclic.  The image of \(A\) in \(\Aut(P)\)
embeds in \(\GL_2(3)\).  Indeed the kernel of the action of
\(\Aut(P)\) on \(V\) is a \(3\)-group, as it acts freely on the
lifts of a fixed basis of \(V\), all of which generate \(P\).
Since \(|\GL_2(3)|=48\), this image is a \(2\)-group.
Now \eqref{eq:res-ternary} gives the desired bound.
\end{proof}

\begin{lemma}\label{lem:res-pair}
Suppose \(p=2\) and \(|P|\le256\), with \(K\) cyclic or of odd order
if \(|P|=256\).  If \(\bar w\) is the commutator of a generating
pair of \(K\), that pair followed by \((1,1)\) lifts to a solution
in \(E\).
\end{lemma}

\begin{proof}
Suppose the lift fails.  In \eqref{eq:res-moments} with \(S=P\)
we have \(t_0=1\).  By Lemma~\ref{lem:res-moments}, \(t_1<-4\),
so there are at least five invariant characters of degree two.
Then \(|P'|\ge6\) by \eqref{eq:res-twists}, whence \(m\le5\).
Two distinct projective kernels give a four-dimensional quotient
of \(V\) as above.  A complementary summand of dimension one would
be trivial, so \(m=4\).  The two simple \(A\)-constituents must be
isomorphic, since otherwise there would be only two possible kernels.
Thus \(V=\F_4^2\) with \(A\) acting by scalars of order dividing three.

All five lines occur as radicals, each for just one invariant
character.  Each of the five forms is obtained by evaluating a
scalar character of \(P'\) on commutators.  These scalar characters
take values in \(\{\pm1\}\), since commutators generate \(P'\).
Their span over \(\F_2\) therefore has dimension at least four,
giving \(|P'|\ge16\).  It follows that \(|P|=256\) and \(P'=\Phi(P)\).

We can now choose representatives \(a,b\) of the prescribed pair
so that the intertwiners in \eqref{eq:res-trace} commute for all five
characters.  If \(K\) is cyclic, take powers of a single lift of a
generator and corresponding powers of its intertwiner.  If \(K\)
has odd order, take \(a,b\) in a complement.  For each character the
projective intertwiners of the complement form a group of odd order
normalizing \(Y=C_2^2\).  Its action on \(Y\) is faithful, since
the centralizer of \(Y\) in \(\operatorname{PGL}_2(\C)\) is \(Y\)
itself.  Indeed, a matrix centralizing the two displayed classes
above must be diagonal or antidiagonal, with nonzero entries of
ratio \(\pm1\).  The projective intertwiners thus form a cyclic
subgroup of \(\Aut(Y)\cong S_3\).  Lifts of a cyclic projective
group commute.

Consequently \(b_\chi=\chi(z)/2\) for the same \(z=[a,b]w^{-1}\in P\)
for all five characters.  If \(z\notin P'\), its image in \(V\)
misses at least one radical, so at least one trace is zero.
If \(z\in P'\), the five normalized traces are signs with product one.
Indeed the sum of the forms is zero, so the product of the scalar
characters is trivial on every commutator.  Both alternatives give
\(t_1\ge-4\), a contradiction.
\end{proof}

\subsection{Averaging over maximal subgroups}

We next use minimality in \(G\) to find independent sections of an
abelian \(p\)-group.  Let a nilpotent \(p'\)-group \(A\) act on such
a group \(W\), with \(C_W(A)=0\).  Suppose that \(C_W(J)\ne0\)
for every maximal subgroup \(J<A\).  The averaging idempotents for
two distinct maximal subgroups multiply to the averaging idempotent
for \(A\), since the subgroups are normal and their product is \(A\).
Their images \(C_W(J)\) therefore form a direct sum.  For \(J\) of
index \(q\), the cyclic group \(A/J\) acts without fixed points on
\(C_W(J)/pC_W(J)\), by coprime averaging.  Each simple constituent
has dimension \(\operatorname{ord}_q(p)\), the multiplicative order
of \(p\) modulo \(q\), since this is the orbit length of a primitive
\(q\)-th root under the \(p\)-power map.  Counting kernels of nonzero
homomorphisms \(A\to\F_q\) gives
\begin{equation}\label{eq:res-maximal}
 \log_p |W|\ge
 \sum_{\substack{q\mid |A|\\q\ \mathrm{prime}}}
     \frac{q^{d_q}-1}{q-1}\operatorname{ord}_q(p),
 \qquad d_q=\dim_{\F_q}\Hom(A,\F_q).
\end{equation}

\subsection{A normal Sylow subgroup with abelian complement}

The preceding estimates on \(P\) leave open the possibility that
one Sylow subgroup accounts for most of the order of \(G\).  When
its complement is abelian, we use all the linear twists of the
characters that are nonzero at \(w\).

\begin{proposition}\label{prop:res-normal}
Suppose \((G,w)\) is a minimal pair with \(|G|<8192\) and
\(G=S\rtimes A\), where \(S\) is a Sylow \(p\)-subgroup and
\(A\ne1\) is abelian.  Then \(\cl_G(w)\le2\).
\end{proposition}

\begin{proof}
Suppose \(\cl_G(w)>2\).  Since \(G'=S'[S,A]\), we have \(w\in S\).
Put \(B=S/S'\), \(L=|C_B(A)|\), and let \(W\) be the subgroup of
\(B\) generated by the \(A\)-orbit of \(wS'\).  Then \(W\le[B,A]\),
so \(C_W(A)=0\) and \(W=[W,A]\).  Since \(S<G\),
minimality gives \(w\notin S'\), so \(W\ne0\).
For every maximal \(J<A\), minimality also gives
\(w\notin(SJ)'=S'[S,J]\), so \(wS'\) survives modulo \([B,J]\).
Averaging \(wS'\) over \(J\) therefore gives a nonzero element
of \(C_W(J)\).

It follows from \eqref{eq:res-maximal} that every \(d_q\le2\).
Indeed \(d_2\ge3\) would give \(|G|\ge8\cdot3^7\), and
\(d_q\ge3\) for \(q\ge3\) would give \(|W|\ge2^{13}\).
Choose a generating pair \(a,b\) of \(A\), allowing a trivial
entry.  Its commutator is \(1\).  For any \(\chi\in\Irr(S)^A\),
the commutator of the intertwiners in \eqref{eq:res-trace}
is scalar.  Its order divides \(\chi(1)\) by determinants and
divides \(|a|\) because \(U_a^{|a|}\) is scalar.  These integers
are coprime.  We can therefore apply \eqref{eq:res-moments} with
\[
  t_i=\operatorname{Re}\!
    \sum_{\substack{\chi\in\Irr(S)^A\\\chi(1)=p^i}}
          \frac{\chi(w)}{p^i},
  \qquad t_0=L.
\]
Here we have used \(\chi(w^{-1})=\overline{\chi(w)}\) and the
fact that every \(A\)-invariant linear character kills \(W\).

If \(\chi\in\Irr(S)^A\) has \(\chi(w)\ne0\), every linear twist
stabilizing \(\chi\) is trivial on \(W\), by evaluation on the
\(A\)-orbit of \(w\).  The restriction of \([\widehat B,A]\)
to \(W\) is onto \(\widehat W\).  Indeed, a character of \(W\)
extends to \(B\), and removing its \(A\)-fixed component does not
change its restriction to \(W\).  Thus the orbit of \(\chi\) under
\([\widehat B,A]\) has at least \(|W|\) elements.  Its only
\(A\)-fixed member is \(\chi\), since averaging on
\([\widehat B,A]\) is zero and hence so is averaging on any
\(A\)-quotient of this group.  These orbits for the contributing
characters are disjoint.  Counting their degrees squared in
\(|S|\) and applying \eqref{eq:res-first} gives
\begin{equation}\label{eq:res-orbits}
      \frac{|S|}{|W|}\ge D\ge (1+p^2)(1+p^4)L.
\end{equation}
For \(p=3\), this yields \(|S|\ge820\cdot3>3^7\), whence
\(|G|\ge2\cdot3^8\).  For \(p\ge5\), even
\(5\cdot26\cdot626>8192\).

We are left with \(p=2\).  Then \(|A|\ge3\), \(|S|\le2048\)
and \(|W|\ge4\) by \eqref{eq:res-maximal}.  By \eqref{eq:res-orbits},
\(85L\le512\), hence \(L\le4\) since it is a power of two.
Put \(N=\sum_{t_i<0}|t_i|\).  The weighted equation in
\eqref{eq:res-moments} gives \(N\ge4L\).  Equality would require
\(t_1=-4L\) and \(t_i=0\) for \(i>1\), contradicting the other
equation.  Therefore
\[
      8L<2N=\sum_i |t_i|\le |\Irr(S)^A|\le L|S'|
\]
by \eqref{eq:res-twists}.  Thus \(|S'|\ge16\) and \(|B|\le128\).
The complement \(A\) is cyclic.  Otherwise \(d_q\ge2\) for some
odd prime \(q\), and the corresponding term in \eqref{eq:res-maximal}
is at least \(2(q+1)\ge8\), impossible as \(W\le B\).

We claim that \(t_1\ge-3L\).  We separate the invariant characters
of degree two according to the action of \(A\) on their projective
images.

\smallskip
\noindent\emph{Trivial action.}
Here \(\rho({}^a s)=\lambda_a(s)\rho(s)\) for \(a\in A\), \(s\in S\)
and scalars \(\lambda_a(s)\) of \(2\)-power order.  Conjugation by
the intertwiner fixes scalars, so iteration gives
\(\lambda_a(s)^{|a|}=1\).  Thus \(\rho\) factors through
\(F=S/[S,A]\). Here \([S,A]\) is normal in \(S\) by
\([a,sx]=[a,s]\,{}^s[a,x]\). Conversely every irreducible of \(F\) yields an
invariant irreducible of \(S\) with trivial projective action.
We have \(|F/F'|=L\le4\), so if \(F\) is nonabelian then \(L=4\)
and \(F/F'\cong C_2^2\).

In this case \(F'/\gamma_3(F)\) is a nonzero quotient of
\(\Lambda^2(F/F')\), so \(F/\gamma_3(F)\) is nonabelian of order
eight.  Choose \(x\in F\) with \(x^2\notin\gamma_3(F)\), possible
since groups of exponent two are abelian.  Then \(x^2\in F'\)
normally generates \(F'\) in \(F\).  Indeed, after factoring out its
normal closure the second and third lower central terms agree, so
they vanish by nilpotence.  Since \((F')^2\le\gamma_3(F)\), we have
\(x\notin F'\).  Thus \(M=\gen{x,F'}\) has index two and
\(\Phi(M)\triangleleft F\) contains \(x^2\), hence also \(F'\).
It follows that \(M\) is cyclic.  Each irreducible of \(F\) occurs
in a character induced from a linear character of \(M\), and so every
nonlinear one has degree two.  The image of \(w\) is in \(F'\).
The regular character of \(F\) there has value at least zero, with
linear terms contributing \(L\).  Thus the contribution to \(t_1\)
from the nonlinear terms is at least \(-L/4\), since the regular
character weights them by \(2\) and \(t_1\) weights them by \(1/2\).

\smallskip
\noindent\emph{Nontrivial action.}
In counting projective kernels we now retain only \(A\)-invariant
characters of degree two with \(\chi(w)\ne0\). The projective
quotient is \(C_2^2\) with \(A\)-image \(C_3\).
It kills \(C_B(A)\), and a nonzero trace at \(w\) requires that
it also kill \(W\).  Thus only quotients of
\[
        B_0=B/(C_B(A)+W),\qquad
        |B_0|\le 128/(L|W|)\le32
\]
can contribute.  If any occur, the corresponding simple binary
module is unique up to isomorphism.  Indeed \(A\) is cyclic, and
the two generators of the subgroup of order three in \(\GL_2(2)\)
are conjugate.  Its endomorphism field is \(\F_4\), and it occurs
at most twice in \(B_0/2B_0\) by dimension.  There are consequently
at most five possible kernels, and at most one when \(L=4\), since
then \(|B_0|\le8\).

Each kernel that occurs gives exactly \(L\) invariant characters
with the same value at \(w\).  All are twists of one another, and
invariant twists suffice by averaging as in \eqref{eq:res-twists}.
They have the same value since every invariant linear character
kills \(W\).  A twist stabilizing \(\chi\) is trivial on the
projective kernel, where \(\chi\) is nonzero, and the simple quotient
\(C_2^2\) has no nontrivial \(A\)-fixed linear character.  Hence the
\(L\) invariant linear characters give distinct twists.  When \(L=4\)
the total contribution to \(t_1\) is therefore at least \(-L-L/4\).
For \(L<4\) there is no contribution from the trivial action,
so at most three kernels would also prove the claim.

Suppose at least four kernels occur.  Then \(|B_0|\ge16\), whence
\[
       |S|=|S'|\,|B_0|\,L|W|\ge16\cdot16\cdot4=1024 .
\]
Since \(|A|\) is odd, divisible by three and less than eight, we
have \(A=C_3\).  On the isotypic summand \(\F_4^2\) of \(B_0/2B_0\)
the five possible forms sum to zero, and they all vanish on the
other summands.  Choose one invariant representation for each of
four kernels.  On \(S'\) they act by scalars.  The product \(\psi\)
of these four scalar characters is a linear character of \(S'\)
fixed by both \(S\) and \(A\).  Its values on commutators give the
fifth form \(\omega_5\). Explicitly, for the projection
\(\pi\colon S\to B_0/2B_0\) we have
\[
 \psi([s,t])=(-1)^{\omega_5(\pi s,\pi t)} .
\]
In particular, \(\psi\) has order two.

Every irreducible character \(\chi\) of \(S\) lying over \(\psi\)
has degree two. Indeed, since \(\psi\) is \(S\)-invariant,
\(\chi|_{S'}=\chi(1)\psi\). The representation factors through
\(S/\ker\psi\), whose derived group is central of order two and acts
by the scalars \(\{\pm I\}\). The center of this quotient is
the preimage of the radical of the fifth form on \(B_0/2B_0\),
so it has index four.  Each irreducible over \(\psi\) vanishes off this
center, since a suitable conjugation multiplies its representing
matrix by \(-1\).  On the center the trace has absolute value
equal to the degree, so character orthogonality gives degree two.

Each occurs twice in \(\operatorname{Ind}_{S'}^S\psi\), so there
are \(|B|/4\) of them.  This number is a power of two, hence one
is fixed by \(A=C_3\).  Its projective kernel corresponds to the
fifth radical. It contains \(w\) since \(W\) maps to zero in
\(B_0\). Thus the new character is nonzero at \(w\), and all five
kernels occur.

Choose one invariant representation for each of the five kernels.
On the intersection of their projective kernels the product of
their scalar characters is \(A\)-invariant and trivial on \(S'\),
by the relation on the forms.  It therefore induces a linear
character on a subgroup of \(B\) containing \(W\).  As \(W=[W,A]\),
this character kills \(W\), so the five scalars at \(w\) have
product one.  Their squares are the values of the determinants,
which are invariant linear characters and likewise kill \(W\).
Thus the five scalars are signs and their sum is at least \(-3\).
Each kernel contributes \(L\) copies of its sign, proving
\(t_1\ge-3L\).

Finally Lemma~\ref{lem:res-moments} gives
\[
       621L\le D\le |S|/|W|\le512
\]
by \eqref{eq:res-orbits}, a contradiction.
\end{proof}

\subsection{Choosing a common tuple}

\begin{proof}[Proof of Theorem~\ref{thm:residual}]
Suppose \(\cl_G(w)>2\), and write \(P_p\) for the Sylow
\(p\)-subgroup of \(R\). The complement \(A=K_{p'}\) in
\eqref{eq:res-coprime} is chosen separately for each \(p\).
First suppose that \(R\) has at least two prime divisors.
None of its Sylow subgroups has order two
by \eqref{eq:res-coprime}.  Thus the product of the orders of the
other factors is at least three, and \(|K|\ge2\).  Since
\(6\cdot5^5>8192\) and \(6\cdot3^7>8192\), we have
\[
         |P_p|\le p^4\quad(p\ge5),\qquad |P_3|\le729 .
\]
If \(|P_3|=729\), the other factors have product of order at least
four, forcing \(|K|=2\).  Hence \(P_2=1\) by \eqref{eq:res-coprime}.
A generating pair of \(K\) followed by \((1,1)\) has boundary
\(\bar w=1\).  It lifts through \(P_3\), since failure would give
\(|P_3|\ge(1+3^2)(1+3^4)=820\) by Lemma~\ref{lem:res-moments}
with \(L=1\).  Lemma~\ref{lem:res-small} lifts the same tuple
through every other factor.

Thus we can assume \(|P_3|\le243\).  We have \(|P_2|\le256\).
Indeed, if \(|P_2|\ge512\), then \(|K|<8192/(512\cdot3)\) and
\(K\) has a nontrivial odd part, so \(|K|=3\) or \(5\).  In the
first case another factor can have order only \(3\) or \(5\),
neither of which admits a nontrivial action of \(C_3\).  In the
second case only order \(3\) is possible, and \(C_5\) acts trivially.
Both cases contradict \eqref{eq:res-coprime}.

If \(|P_2|\le64\), Lemma~\ref{lem:res-small} applies to every
factor, using a generating expression for \(\bar w\) of genus at
most two, padded if necessary.  Otherwise \(|K|\le21\) and \(K\)
has nontrivial odd part.  Each Sylow subgroup of this nilpotent
group has order at most the square of its prime, so \(K\) is abelian
and generated by at most two elements. Hence \(\bar w\in K'=1\).
When \(|P_2|=256\), we even have
\(|K|\le10\), so \(K\) is cyclic or has odd order.  Take a generating
pair of \(K\) followed by \((1,1)\), again with boundary
\(\bar w=1\).  This tuple lifts through \(P_2\) by
Lemma~\ref{lem:res-pair} and through the other factors by
Lemma~\ref{lem:res-small}.  In all cases the fiber product gives a
solution in \(G\).

It remains that \(R=P\) is a \(p\)-group.  The preimage of \(K_p\)
is a normal Sylow \(p\)-subgroup of \(G\) with complement
\(A=K_{p'}\ne1\).  Proposition~\ref{prop:res-normal} applies if
\(A\) is abelian.  If \(A\) is nonabelian, then \(|A|\ge8\), so for
\(p\ge5\) we have \(|P|\le p^4\).  For \(p=2\), a nonabelian
nilpotent group of odd order has order at least \(27\), and for
\(p=3\) we have \(8\cdot3^7>8192\).  Thus after
Lemma~\ref{lem:res-small}, the only possibilities are
\[
 (|P|,|K|)\in
 \{(128,27),(128,54),(256,27),(729,8)\}.
\]
Indeed for \(|P|=128\) or \(256\) we have \(|K|<64\) or \(32\),
respectively, and the nonabelian odd Sylow subgroup must have
order \(27\).  For \(|P|=729\), \(|K|\le11\), forcing \(|K|=8\).

In these cases \(A\) is nonabelian of order \(q^3\), with \(q=3\)
or \(2\), and \(K_p\) is cyclic of order at most two.  We have
\(Z(A)=A'=\Phi(A)\) of order \(q\).  Indeed \(A/Z(A)\) is
noncyclic of order \(q^2\), so is elementary abelian, and \(A'\)
is nontrivial and contained in \(Z(A)\).  The commutator induces
an isomorphism \(\Lambda^2(A/\Phi(A))\to A'\).  Thus every
nonidentity element of \(K'\) is a commutator of a generating pair
of \(K\).  Choose a basis giving its prescribed exterior product
and include a generator of \(K_p\) in one entry, using coprimality.
If \(\bar w\ne1\), append \((1,1)\) to this pair.  The tuple lifts
by Lemma~\ref{lem:res-pair} for \(p=2\), and by
Lemma~\ref{lem:res-moments} for \(p=3\) since \(729<820\).

Finally suppose \(\bar w=1\), so \(w\in P\).  Put \(B=P/P'\).
For each maximal subgroup \(J<A\) the preimage \(M\) of \(JK_p\)
is proper in \(G\). Since \(w\notin M'\) and \([P,J]P'\le M'\)
for the chosen lift of \(J\), the image of \(w\) survives in
\(B/[B,J]\). Thus \(C_B(J)\ne0\)
for every \(J\), while \(C_B(A)=0\).  For \(p=2\) the four index-three
subgroups give \(|B|\ge2^8\) by \eqref{eq:res-maximal}.  Then
\(|P|\le256\) forces \(P\) abelian.  In this case
\eqref{eq:res-prob} has just the trivial term, so any generating
expression in \(K\) lifts.

For \(p=3\) the three index-two subgroups give three independent
nonzero summands of \(B\).  If \(|P'|\le9\), then
\eqref{eq:res-twists} gives at most nine invariant characters,
sufficient by \eqref{eq:res-prob}.  Otherwise \(|P|=729\) forces
\(|P'|=27\) and \(|B|=27\).  Each summand then has order three,
with the nontrivial sign action of the corresponding quotient of
\(A\).  Hence \(B=V\) is the sum of the three distinct sign modules.
Their pairwise products are nontrivial, so
\(P'/\gamma_3(P)\), a nonzero quotient of \(\Lambda^2 V\), has
no trivial constituent.  This gives \(|C_{P'}(A)|\le9\).

As \(|P'|=27\), we have \(\gamma_5(P)=1\).  If \(P'/\gamma_3(P)\)
is cyclic, then \([P',\gamma_3(P)]\le\gamma_5(P)=1\) makes \(P'\)
abelian.  Otherwise \(|\gamma_3(P)|\le3\), so
\([P',P']\le\gamma_4(P)=1\).  Now \(A\) is a \(2\)-group, so
\eqref{eq:res-ternary} again bounds the number of invariant
characters by nine.  Thus \eqref{eq:res-prob} gives a lift of a
generating expression of genus two in \(K\).  This last contradiction
proves the theorem.
\end{proof}
\section{Generation modulo the second nilpotent residual}\label{sec:second}

At genus two we shall start with an expression in the quotient by
\(R_2\). Its entries might generate a proper subgroup of that quotient.
We use the action on \(R_2/R_2'\) to bound the number of simple
module quotients of \(R_1/R_2\) on which generation can fail.

\begin{theorem}\label{thm:second}
Let \((G,w)\) be a minimal pair with \(G\) solvable, \(|G|<8192\)
and \(R_2\ne1\). If \(wR_2\) is a value of \(W_2\) in \(G/R_2\),
then it admits a generating expression of genus two there, with
the same projections to \(G/R_1\) as the given expression.
\end{theorem}

Throughout the proof put
\[
 R=R_1,\qquad L=R_2,\qquad B=G/L,\qquad N=R/L,\qquad H=G/R.
\]
Thus \(N,H\) are nilpotent, \([B,N]=N\) and \([R,L]=L\).
Write \(w_B=wL\). Fix an expression for \(w_B\) as a product of
two commutators in \(B\).

\subsection{Supplements and the order of the second residual}

For any proper subgroup \(M<B\) with \(w_B\in M'\), its preimage
\(\widehat M\) in \(G\) satisfies
\begin{equation}\label{eq:second-proper}
 [\widehat M,L]<L.
\end{equation}
Indeed, equality would give \(w\in\widehat M'L=\widehat M'\).
In particular \(M\) cannot contain \(N\), since \([R,L]=L\).
Applying this to the preimage of any proper subgroup of \(H\) shows
that the four entries of our expression project to generators of \(H\).

Let \(\mathcal Y\) consist of the kernels \(Y\) of equivariant
epimorphisms from \(N\) onto simple \(\F_p H\)-modules, over all
primes \(p\), for which there is a subgroup \(M<B\) with
\[
             MN=B,\qquad M\cap N=Y,\qquad w_B\in M'.
\]
Here equivariance is for conjugation by \(B\) on \(N\) and the
action through \(H\) on the target. This action is nontrivial
since \([B,N]=N\). Such a supplement is maximal,
since modulo \(Y\) it complements the simple module \(N/Y\).
Set \(A=L/L'\), a \(B\)-module, and \(A_Y=A/[Y,A]\).

\begin{lemma}\label{lem:second-cost}
The orders of the quotients \(A_Y\) satisfy
\begin{equation}\label{eq:second-cost}
             \prod_{Y\in\mathcal Y}|A_Y|\ \mid\ |L|.
\end{equation}
For \(S=N/Y\) of dimension \(a\) over \(\F_p\), we have
\[
\begin{array}{c|ccccc}
 & \text{all }S & p=2 & p=3,\ a\ge2 & p=5 & p\ge7\\
 \hline
 \text{lower bound for }|A_Y| &4&3^{a+1}&16&16&p+1 .
\end{array}
\]
\end{lemma}

\begin{proof}
Since \(L'\le [\widehat M,L]\) and \(Y\le M\),
\eqref{eq:second-proper} gives \(A_Y\ne0\).
We have \([N/Y,A_Y]=A_Y\) by \([R,L]=L\). In particular \(A_Y\)
is a \(p'\)-group. Otherwise its \(p\)-part modulo \(p\) would have
a nonzero trivial quotient under the \(p\)-group \(N/Y\), by the
fixed point theorem applied to the dual.

Distinct \(Y,Y_1\in\mathcal Y\) satisfy \(YY_1=N\), since their
images in \(N/\Phi(N)\) are distinct maximal \(H\)-submodules.
Hence \([Y_1,A_Y]=A_Y\). Fix \(Y\) and start with the image of
\(A\) in the product of all the \(A_{Y_1}\). For each \(Y_1\ne Y\)
in turn replace the current image by its commutator with \(Y_1\).
This gives a \(B\)-submodule of the previous image, since
\(Y_1\lhd B\). It still projects onto \(A_Y\) and projects trivially
onto \(A_{Y_1}\). Thus the original image contains the whole
\(Y\)-factor for each \(Y\). This proves \eqref{eq:second-cost},
counting a kernel only once regardless of the number of supplements.

Choose a prime \(\ell\mid |A_Y|\) and reduce the \(\ell\)-part of
\(A_Y\) modulo \(\ell\). Over an algebraic closure of \(\F_\ell\)
the elements of \(S\) on this space are simultaneously diagonalizable.
The weights are nontrivial, since the coinvariants vanish. Fixing a
primitive \(p\)-th root of unity identifies them with nonzero vectors
of \(S^\vee\). Conjugation permutes them through \(H\), and Frobenius
acts by multiplication by \(\ell\) modulo \(p\). Each \(H\)-orbit
spans \(S^\vee\) by simplicity and sums to zero since
\((S^\vee)^H=0\). Thus it has at least \(a+1\) elements. Also,
\(a\) independent weights have disjoint Frobenius orbits, each of
length \(\operatorname{ord}_p(\ell)\). Consequently
\[
       |A_Y|\ge \ell^{\max\{a+1,\,a\operatorname{ord}_p(\ell)\}}.
\]
For \(p=2\) we have \(\ell\ge3\). For \(p=3\) use
\(\operatorname{ord}_3(2)=2\), and for \(p=5\) use
\(\operatorname{ord}_5(2)=\operatorname{ord}_5(3)=4\).
The last bound follows from \(\ell^{\operatorname{ord}_p(\ell)}\ge p+1\).
\end{proof}

\subsection{The central quotient and the generation test}

Use Proposition~\ref{prop:layer-structure} at \(i=1\). For clarity,
write \(F\) for the preimage in \(N\) of the module radical of
\(N/\Phi(N)\), and put
\[
 D=[B,F],\qquad E=B/D,\qquad U=N/D,\qquad Z=F/D,\qquad V=N/F.
\]
For a prime \(p\mid |N|\) write \(P=N_{(p)}\) and \(F_{(p)}=F\cap P\).
Then
\begin{equation}\label{eq:second-rad}
 F_{(p)}/\Phi(P)=[H_p,P/\Phi(P)].
\end{equation}
Indeed the normal \(p\)-subgroup \(H_p\) acts trivially on every
simple module in characteristic \(p\), by taking fixed points.
The quotient by the right side is semisimple since \(H/H_p\)
has order prime to \(p\).

We have \(F\le\Phi(B)\), \(Z=U'\le Z(E)\) and \(E/Z=V\rtimes H\)
for a chosen splitting. Each Sylow subgroup of \(Z\) is elementary
abelian.
Let \(C\) be the preimage of this copy of \(H\) in \(E\).
Group the simple types of \(V\) into blocks \(V_j\), putting each
type together with its dual when present. The corresponding pairwise
commuting normal subgroups \(U_j\) of \(E\) have product \(U\) and
satisfy
\[
        Z_j:=U_j\cap Z=U_j',\qquad U_j/Z_j=V_j .
\]
For a block of characteristic \(p\), write
\(\beta\colon V_j\times V_j\to Z_j\) for the invariant alternating
commutator map. Its values span \(Z_j\), which we write additively
in linear calculations. If a type is not self-dual and its dual
is absent, then \(\beta=0\), since every scalar component of the
pairing gives an \(H\)-map \(V_j\to V_j^\vee\).

The action of \(C\) on \(U_j\) factors through \(H=C/Z\) and
indeed through the image of \(H\) on \(V_j\). Automorphisms trivial
on both \(V_j\) and \(Z_j\) act by central changes in the \(p\)-group
\(\Hom_{\F_p}(V_j,Z_j)\). Thus the kernel on \(V_j\) in the Hall
\(p'\)-subgroup \(H_{p'}\) acts trivially on \(U_j\).
The image of \(H_p\) in this Hom space is fixed by \(H_{p'}\) since
\([H_p,H_{p'}]=1\). This fixed space is zero, as \(V_j\) has no
trivial constituents and \(H_p\) acts trivially on \(V_j\).

Let \(w_E\) be the image of \(w_B\) in \(E\). Write the original
tuple projected to \(E\) as \((\prod_j\mathbf u_j)\mathbf p\), with
\(\mathbf u_j\in U_j^4\) and \(\mathbf p\in C^4\), multiplying
entry by entry. Fix these factorizations. Put
\[
 \Omega_j(\mathbf x)=W_2(\mathbf x\mathbf p)W_2(\mathbf p)^{-1}
 \quad(\mathbf x\in U_j^4).
\]
Collecting the \(C\)-letters on the right conjugates the remaining
letters only by elements of \(C\), since different blocks commute.
Normality of each \(U_j\) therefore gives
\begin{equation}\label{eq:second-collect}
 W_2\bigl((\textstyle\prod_j\mathbf x_j)\mathbf p\bigr)
 =\bigl(\textstyle\prod_j\Omega_j(\mathbf x_j)\bigr)W_2(\mathbf p)
 \qquad(\mathbf x_j\in U_j^4).
\end{equation}
If \(w_{\mathrm{rest}}\) is the boundary after deleting just the
\(U_j\)-factors, the contribution to be preserved in this block is
\[
       \omega_j=w_Ew_{\mathrm{rest}}^{-1}=\Omega_j(\mathbf u_j).
\]
Thus we can preserve the contributions separately even when the
central subgroups \(Z_j\) intersect.

Write \(h_1,\dots,h_4\) for the fixed projections to \(H\).
For a type \(S\) occurring with multiplicity \(k\), put
\(K=\End_H(S)\), \(d=\dim_K S\) and \(a=\dim_{\F_p} S\).
The generation test of Proposition~\ref{prop:layer-structure} requires
the \(k\) rows of the \(S^k\)-coordinates to be independent over
\(K\) in \(S^4/\mathcal P_S\), where
\begin{equation}\label{eq:second-principal}
   \mathcal P_S=\{((1-h_i)v)_{i=1}^4:v\in S\}.
\end{equation}
Call a type defective if the original rows fail this test.
Any dependence gives a nonzero \(H\)-map \(f\colon V\to S\)
for which the entries in \(S\rtimes H\) lie in a conjugate of
\(H\). Its preimage in \(B\) is a supplement containing the original
tuple, so the kernel of \(N\to V\xrightarrow{f} S\) belongs to
\(\mathcal Y\). In particular every defective type gives at least
one factor in \eqref{eq:second-cost}. We shall change only blocks
containing such a type.

\subsection{Scalar quotients and the loss of directions}

We shall also need to count supplements using membership in a
derived group in \(E\). For this purpose fix a type \(S=\F_p\)
on which \(H\) acts through a nontrivial character. For each
nonzero functional \(f\) on \(S^k\), extend \(f\) by zero on the
other types and let \(M_{E,f}\) be the preimage in \(E\) of
\((\ker f)\rtimes H\) in \(V\rtimes H\). Write \(M_f\) for its
preimage in \(B\) and \(Y_f=M_f\cap N\). Distinct projective
directions \([f]\) give distinct \(Y_f\). Put
\[
 \mathcal D=\{[f]: w_E\in{}^x(M_{E,f}')\text{ for some }x\in U\},
 \qquad m=|\{[f]:Y_f\in\mathcal Y\}|.
\]
If \([f]\in\mathcal D\) and \(D\le M_f'\), then \(Y_f\in\mathcal Y\).
Indeed, lift \(x\) to \(N\). The corresponding conjugate of \(M_f\)
has derived group containing \(w_B\) and still intersects \(N\)
in \(Y_f\), since \(Y_f\lhd B\).

For the Sylow subgroup \(P=N_{(p)}\) use the parameters
\begin{align*}
 n&=\log_p|P|, & t&=\dim_{\F_p} V_{(p)}, & u&=\log_p|F_{(p)}/P'|,\\
 z&=\dim_{\F_p} Z_{(p)}, & b&=\log_p|D\cap P'|, & n&=t+u+z+b .
\end{align*}
The last equality holds since \(P'\) maps onto \(Z_{(p)}\).

\begin{lemma}\label{lem:second-loss}
Let \(r\) be the dimension of the span in \((S^k)^*\) of the
functionals \(f\) with \(D\not\le M_f'\). Then
\begin{equation}\label{eq:second-loss}
        |\mathcal D|\le m+\frac{p^r-1}{p-1},\qquad r\le b .
\end{equation}
If \(p=3\), \(F_{(p)}=\Phi(P)\) and some element of \(H\) acts
as \(-1\) on \(P/\Phi(P)\), then
\begin{equation}\label{eq:second-improvement}
                       r\le\max\{0,b-1\}.
\end{equation}
\end{lemma}

\begin{proof}
The count in \eqref{eq:second-loss} follows from the preceding
observation. Suppose \(D\not\le M_f'\). Then
\([P,F_{(p)}]\not\le M_f'\). Indeed \(B=PM_f\), \(F\le M_f\)
and \([P,F]=[P,F_{(p)}]\) by nilpotence of \(N\). For
\(x\in P\), \(y\in F\) and \(h\in M_f\), we have
\[
             [xh,y]=[x,[h,y]]\,[h,y]\,[x,y].
\]
Here \([h,y]\in F\cap M_f'\). Thus the opposite inclusion would
give \(D=[B,F]\le M_f'\), without assuming that \(M_f'\) is
normal in \(B\).

Set \(D_0=F_{(p)}\) and \(D_i=[P,D_{i-1}]\) for \(i\ge1\).
Choose the last \(i\ge1\) with \(D_i\not\le M_f'\).
The subgroup \(D_i/D_{i+1}\) is central in \(P/D_{i+1}\), and
the image of \(M_f'\cap D_i\) in it is proper. Choose a nonzero
homomorphism \(\chi\colon D_i/D_{i+1}\to\F_p\) killing that image.
The pairing \((x,y)\mapsto\chi([x,y]D_{i+1})\) is a bilinear form on
\[
                P/\Phi(P)\ \times\ D_{i-1}/(D_iD_{i-1}^p).
\]
Indeed centrality gives additivity in both arguments and the
target has exponent \(p\). The form is nonzero since the commutators
generate the layer. It vanishes for \(x\in M_f\cap P\), as
\(D_{i-1}\le M_f\). Regarding \(f\) also as a functional on
\(P/\Phi(P)\), we therefore obtain a tensor \(f\otimes\lambda_f\)
with \(\lambda_f\ne0\).

Independent first factors give independent tensors. For fixed \(i\)
all these tensors are in the image of the linear map from
\(\Hom(D_i/D_{i+1},\F_p)\) induced by commutation. Hence the
dimension contributed by this \(i\) is at most
\(\log_p|D_i/D_{i+1}|\). Summing gives
\[
                   r\le\log_p|[P,F_{(p)}]|\le b .
\]

Now assume the extra hypotheses for \eqref{eq:second-improvement}.
Write \(Y=M_f\cap P\) and take \(x\in P\setminus Y\).
Modulo \(\gamma_3(P)\) we have
\[
         [P,\Phi(P)]=[P,P^p]=(P')^p\le Y'.
\]
Indeed \(P=\gen{x,Y}\), \(x^p\in Y\), and in this class-two
quotient \([x,y]^p=[x^p,y]\) for \(y\in Y\), while commutators
within \(Y\) already lie in \(Y'\). Thus \(D\not\le M_f'\)
requires \(\gamma_3(P)\not\le M_f'\).

Apply the same tensor argument to the last lower central term
\(\gamma_i(P)\not\le M_f'\), now with \(i\ge3\). The character
of \(\gamma_i(P)/\gamma_{i+1}(P)\) used there is \(M_f\)-invariant,
as \(\gamma_i(P)\le M_f\) and the character kills the intersection
with \(M_f'\). Triple commutation gives a surjection
\[
  (P/\Phi(P))^{\otimes 3}\longrightarrow
     \gamma_3(P)/(\gamma_4(P)\gamma_3(P)^p).
\]
In fact, modulo \(\gamma_4(P)\) triple commutators are multiplicative
in each variable by the commutator identities and
\([P',P']\le\gamma_4(P)\). Reduction modulo powers then gives the
displayed map. A lift in \(M_f\) of the given element of \(H\)
acts by \(-1\) on this target, so there is no nonzero invariant
character to \(\F_3\). Hence \(i\ge4\), giving
\(r\le\log_p|\gamma_4(P)|\). If \(\gamma_3(P)\ne1\), then
\(\gamma_4(P)<\gamma_3(P)\le[P,F_{(p)}]\), saving at least one
dimension. Otherwise \(r=0\).
\end{proof}

\subsection{Blocks of small multiplicity}

For a fixed block \(V_j\) let \(c=\dim_{\F_p}Z_j\) and write
\(\alpha\in V_j\) for the image of its prescribed contribution
\(\omega_j\). We first give two ways to preserve \(\omega_j\)
while meeting the generation test.

If \(c=0\), the block is abelian. On each simple row the boundary
change is a \(K\)-linear surjection \(S^4\to S\), by
Lemma~\ref{lem:variation} and \([H,S]=S\). Its fibers have dimension
\(3d\) over \(K\). Their images modulo \(\mathcal P_S\) have
dimension at least \(2d\), since \(\dim_K\mathcal P_S=d\).
For \(k\le2\) choose the rows successively outside the span of
the preceding ones in this quotient. For \(d=1\) and \(k=3\)
we can also choose independent rows if the prescribed component
in \(S^3\) is nonzero. Indeed \(H'\) acts trivially on \(S\),
so the boundary map kills \(\mathcal P_S\), whose rows arise by
simultaneous conjugation. Change coordinates on the three copies
so that only the first output is nonzero. Choose one row over this
output and two rows giving a basis of the kernel modulo
\(\mathcal P_S\), then undo the coordinate change.

Next suppose the whole block is a single simple module \(S\).
For \(0\ne\lambda\in Z_j^*\) the alternating form \(\lambda\beta\)
is nonzero and \(H\)-invariant, so its radical is zero by simplicity.
Evaluation at a fixed nonzero \(v\in S\) thus embeds \(Z_j^*\) in
the annihilator of \(v\), giving \(c\le a-1\).
Assume the original row is defective, so it belongs to
\(\mathcal P_S\). Its fiber for the \(S\)-coordinate is an affine
space of dimension \(3a\) over \(\F_p\). In its translation space
choose a \(2a\)-dimensional subspace disjoint from \(\mathcal P_S\)
apart from zero. Any nonzero change in this subspace corrects the row.

The central equations on this subspace have degree at most two.
To see this, use ordered basis lifts of \(S\) in \(U_j\) and write
the remaining central coordinate additively. For odd \(p\) the
power map \(S\to Z_j\) given by \(p\)-th powers is linear by the
class-two power formula and is \(H\)-invariant, hence zero. For
\(p=2\) the carry for a basis lift is its square multiplied in
additive notation by the product of the two binary exponents.
Collecting the basis lifts therefore gives a bilinear correction
\(\delta(v,v')\) in the central coordinate of a product. For the
action of \(h\in H\), the central correction \(\eta_h(v)\) has
polarization
\[
 \eta_h(v+v')-\eta_h(v)-\eta_h(v')
      =\delta(hv,hv')-\delta(v,v').
\]
This makes \(\eta_h\) a polynomial of degree at most two, by
expansion on a basis. Inversion has the same degree bound on its
central correction. In collecting the word, vector coordinates
remain linear and central coordinates enter additively, proving
the assertion.

Subtracting the desired central coordinates gives \(c\) polynomials
\(f_i\) in \(2a\) variables vanishing at the origin, since the
original row has the required contribution. The number of common
zeros modulo \(p\) is
\[
          \sum_{v\in\F_p^{2a}}\prod_{i=1}^c(1-f_i(v)^{p-1})=0
                    \quad\text{in }\F_p .
\]
Indeed \(2c<2a\), so in every monomial some exponent is below
\(p-1\) and summation in that variable gives zero. There is
therefore another solution, as required.

\subsection{The remaining blocks below the order bound}

Fix a defective type \(S\) and use a corresponding \(Y\in\mathcal Y\).
We apply Lemma~\ref{lem:second-cost} with
\[
       8192>|G|=|H|\,|N|\,|L|\ge |H|\,p^n\,|A_Y|.
\]
Here \(p^n=|P|\), so \(n\ge\dim_{\F_p}V_j+c\).

In characteristic two, \(a=1\) is impossible and the nontrivial
action of \(H_{2'}\) requires \(|H|\ge3\). For \(a\ge3\) a second
copy of \(S\) or a copy of its dual would give
\[
                 |G|\ge 3\cdot 2^6\cdot 3^4=15552 .
\]
For \(a=2\) the nontrivial odd-order image in \(\GL_2(2)\) is cyclic
of order three. Thus \(S\) is self-dual with \(K=\F_4\), the image
acting by multiplication by a primitive cube root of unity.
We have \(2^n<8192/(3\cdot27)\), hence \(n\le6\). If \(k=2\)
this gives \(c\le2\). If \(k\ge3\), we must have \(k=3\) and
\(P=V_{(p)}\) of order \(64\). Since \(3\mid |H|\) and
\(|H|\,|N:P|<8192/(64\cdot27)\), this forces \(H=C_3\) and \(N=P\).
Now \(B=P\rtimes H\) with \(P=\F_4^3\), and \(w_B\in P\).
At least five projective \(K\)-functionals \(f\) kill \(w_B\).
Each \((\ker f)\rtimes H\) has derived group \(\ker f\), giving
five distinct kernels in \(\mathcal Y\). This would force
\(|L|\ge27^5\).

For odd \(p\) and \(a\ge2\), either three copies of \(S\), or two
constituents in the block and \(c>0\), would require \(n\ge2a+1\).
If \(p=3\), then \(|H|\ge4\), since groups of order at most three
have only one-dimensional simple modules over \(\F_3\).
Thus \(|G|\ge4\cdot3^5\cdot16=15552\). For \(p\ge5\) even the
bound \(2\cdot5^5\cdot4=25000\) suffices.

It remains to consider odd \(p\) with \(a=1\). If two distinct
dual types occur and \(c>0\), their characters have order at least
three, so \(p\ge5\) and \(|H|\ge3\). For \(p\ge7\) this gives
\(|G|\ge3\cdot7^3\cdot8=8232\). For \(p=5\) the action has order
four and \(|G|\ge4\cdot5^3\cdot16=8000\), leaving one copy of each
type and \(c=1\).

For every defective scalar type with \(p\ge5\) we have \(n\le3\), since
\(2\cdot5^4\cdot16\) and \(2\cdot7^4\cdot8\) both exceed \(8192\).
Thus \(k\ge3\) forces \(k=n=3\), \(b=c=0\), and the block consists
just of these three copies. If its contribution were zero,
deleting it would give \(w_E\in M_{E,f}'\) for every \(f\).
By \eqref{eq:second-loss} all \(p^2+p+1\) kernels would belong
to \(\mathcal Y\), contrary to \eqref{eq:second-cost}. The
nonzero contribution was handled in the abelian case.

There remain two copies of the binary plane, the dual pair in
characteristic five, and scalar characters of order two in odd
characteristic.

\subsection{Changes within the two pairs}

In each remaining block the image of \(H\) is cyclic of order
\(2\), \(3\) or \(4\). Within either pair the changes
\[
              x\longmapsto xy^\ell,\qquad y\longmapsto yx^\ell
                    \qquad(\ell\in\Z)
\]
preserve the commutator and the subgroup generated by the pair.
On exponents in the cyclic action they give the elementary operations
of \(\SL_2(\Z)\). By the Euclidean algorithm make the second exponent
of each pair zero. Since the image has prime power order and the
entries generate it, at least one pair then has a unit first
exponent. All units are \(1\) or \(-1\), and simultaneous negation
of both exponents is available in \(\SL_2(\Z)\). We may therefore
normalize each unit first exponent to \(1\). Label a pair with
such an exponent by \(1\), retaining the original order of the
commutators in the product.

Apply the same changes to the original tuple in \(E\) and to the
tuple with its \(U_j\)-factors deleted. They still agree modulo
\(U_j\), by normality. Denote the transformed latter tuple by
\((x_i,y_i)_{i=1,2}\). Its word is still \(w_{\mathrm{rest}}\) and
its \(V_j\)-coordinates vanish. Let \(s_i\) be the action of
\(x_i\) on \(U_j\), with \(s_1=s\) a generator. The factorization
of the action proved above shows that \(y_i\) and \([x_i,y_i]\)
centralize \(U_j\). For \(u_i,v_i\in U_j\) we obtain
\[
 [u_i x_i,v_i y_i]=
          [u_i,{}^{x_i}v_i]\,[x_i,v_i]\,[x_i,y_i].
\]
Use the same letters for the vectors in \(V_j\). The equation for
the image of \(\omega_j\) becomes
\begin{equation}\label{eq:second-vector}
                 (s_1-1)v_1+(s_2-1)v_2=\alpha .
\end{equation}
Once the \(v_i\) are fixed, the product of the \([x_i,v_i]\),
taken in the given order, can be adjusted centrally by
\begin{equation}\label{eq:second-center}
                  \beta(u_1,s_1v_1)+\beta(u_2,s_2v_2).
\end{equation}
If \(s\) acts by a scalar of order two or three over \(K\),
write \(s_2=s^\epsilon\), \(\epsilon\in\{0,1\}\). The generation
test now asks that the three columns
\begin{equation}\label{eq:second-columns}
                      v_1,\quad v_2,\quad u_2-\epsilon u_1
\end{equation}
span \(K^k\). Indeed the principal rows in
\eqref{eq:second-principal} affect only the \(u_i\), in the ratio
\(1:\epsilon\).

The operations may be chosen independently for different blocks.
Let \(\mathbf d_j\) be the tuple with the \(U_j\)-factors deleted,
and let \(\tau_j\) denote the chosen sequence of substitutions.
Given a solution \(\mathbf a_j\in U_j^4\) in the new coordinates, set
\[
 \mathbf r_j=\tau_j^{-1}\bigl(\mathbf a_j\,\tau_j(\mathbf d_j)\bigr),
\]
using entrywise multiplication. Substitutions commute with projection
to \(E/U_j\), so \(\mathbf r_j\mathbf d_j^{-1}\in U_j^4\). Use
these four entries in place of the deleted factors. Indeed,
\eqref{eq:second-collect} gives
\[
 \Omega_j(\mathbf r_j\mathbf d_j^{-1})
 =W_2(\mathbf r_j)W_2(\mathbf d_j)^{-1}=\omega_j .
\]
The inverse substitutions preserve the subgroup generated in every
quotient \(S\rtimes H\). This restores the original tuple in \(H\)
while retaining the generation test for this block.

For the dual pair in characteristic five take \(v_2\) nonzero on
both components and solve \eqref{eq:second-vector} for \(v_1\)
using invertibility of \(s-1\). Both rows pass the test, since
every principal row vanishes at \(y_2\). The nonzero alternating
pairing on the plane \(V_j\) has one-dimensional target. Thus
\(\beta(u_2,s_2v_2)\) takes every required value.

\subsection{Two copies of the binary plane}

Here \(V_j=K^2\), \(K=\F_4\), \(s=\zeta\) has order three and
we may assume \(1\le c\le2\). If \(\alpha\ne0\), take \(v_2\)
independent of \(\alpha\) over \(K\) and solve
\eqref{eq:second-vector}. Then \(v_1,v_2\) form a basis. For each
\(0\ne\lambda\in Z_j^*\) the radical of the nonzero form
\(\lambda\beta\) is \(\zeta\)-stable and hence a \(K\)-subspace.
It cannot contain both \(s_1v_1,s_2v_2\). Thus no such \(\lambda\)
annihilates the image in \eqref{eq:second-center}, proving surjectivity.

Suppose \(\alpha=0\). For \(s_2=1\), take \(v_1=0\), \(v_2=v\).
We need the prescribed central value of \(\beta(u_2,v)\) on two
\(K\)-independent vectors. For \(s_2=\zeta\) take identical lifts
\(v_1=v_2=v\). The two factors \([x_i,v]\) coincide, so their
product is the square of a lift of \((\zeta-1)v\). The squaring
map \(\sigma\colon V_j\to Z_j\) is well defined, is invariant
under \(\zeta\) and has polarization \(\beta\). Since
\(\zeta+1=\zeta^2\), we have
\[
          \sigma((\zeta-1)v)=\sigma(v)=\beta(v,\zeta v).
\]
Adding \eqref{eq:second-center} now gives
\(\beta(u_1+u_2+v,\zeta v)\). Again the two arguments must be
\(K\)-independent, precisely by \eqref{eq:second-columns}.

Every element of \(Z_j\) occurs on such a pair. Indeed, among
the five \(K\)-lines we can choose a nonzero \(v\) outside the
radicals of all nonzero \(\lambda\beta\) and with
\(\beta(v,\zeta v)\ne0\). There are at most three such forms.
If any is degenerate, its radical is a \(K\)-line, and for \(v\)
outside all the radicals the images of \(v,\zeta v\) form a binary
basis modulo this line. Their pairing for that form is nonzero.
If all are nondegenerate, choose \(\sigma(v)\ne0\), possible by
polarization. Now \(u\mapsto\beta(u,v)\) is onto. Its kernel has
binary dimension at least two and cannot lie in \(Kv\), since
\(\beta(v,\zeta v)\ne0\). Thus every fiber meets the complement of
\(Kv\), as required.

\subsection{The sign character}

Let \(V_j=\F_p^k\) with \(p\) odd and \(s=-1\) on \(V_j\).
Each \(v\in V_j\) has a unique lift \(\widetilde v\in U_j\)
inverted by \(s\). Indeed the product of a lift and its image
belongs to \(Z_j\), and multiplying the lift by a central element
changes this product by its square. Squaring is bijective on \(Z_j\).
Write
\[
                 \omega_j=\widetilde\alpha\,z_0,\qquad z_0\in Z_j .
\]
Equation \eqref{eq:second-vector} reads
\(v_1+\epsilon v_2=-\alpha/2\). Take the inverted lifts of the
\(v_i\). Modulo \(\beta(\alpha,V_j)\) the product of the two
\([x_i,\widetilde v_i]\) is \(\widetilde\alpha\). In fact, each
factor is either trivial or \(\widetilde v_i^{-2}\), and the two
commute in this quotient since
\(\beta(v_1,v_2)=-\beta(\alpha,v_2)/2\). Their product is therefore
the unique inverted lift of \(\alpha\) there.
Substituting for \(v_1\) in \eqref{eq:second-center} gives
\[
    \beta(u_1,\alpha/2)+(-1)^\epsilon\beta(u_2-\epsilon u_1,v_2).
\]
Consequently it suffices to find \(b_1,b_2\in V_j\) with
\begin{equation}\label{eq:second-sign}
 \gen{\alpha,b_1,b_2}=V_j,\qquad
 \beta(b_1,b_2)\equiv z_0\pmod{\beta(\alpha,V_j)} .
\end{equation}
Indeed take \(v_2=b_2\), \(u_2-\epsilon u_1=(-1)^\epsilon b_1\)
and adjust \(u_1\) to give the exact central value. The spanning
condition is then \eqref{eq:second-columns}.

The induced alternating map on \(V_j/\gen{\alpha}\) has values
spanning \(Z_j/\beta(\alpha,V_j)\). If the source space has
dimension at most one, \eqref{eq:second-sign} always holds. If
it has dimension two, the only failure occurs when the induced
map is nonzero and \(z_0\in\beta(\alpha,V_j)\), since bases of a
plane realize all nonzero exterior products.

We relate such failures to the set \(\mathcal D\) of
Lemma~\ref{lem:second-loss}. For a functional \(f\) on \(V_j\)
write \(W_f=\ker(f|_{V_j})\). We claim that
\begin{equation}\label{eq:second-directions}
 \left.
 \begin{aligned}
              f(\alpha)&=0,\\
              z_0&\in\beta(\alpha,V_j)+\gen{\beta(W_f,W_f)}
 \end{aligned}
 \ \right\}\quad\Longrightarrow\quad [f]\in\mathcal D .
\end{equation}
Here and below \(f\ne0\). The entries with the \(U_j\)-factors
deleted lie in \(M_{E,f}\), so \(w_{\mathrm{rest}}\in M_{E,f}'\).
Also \(w_{\mathrm{rest}}\) centralizes \(U_j\) because the action on
this block is cyclic. If \(f(\alpha)=0\), then \(\widetilde\alpha\)
lies in \(M_{E,f}\). Commutation with a lift of \(s\) in \(C\)
gives \(\widetilde\alpha^{-2}\), so \(\widetilde\alpha\in M_{E,f}'\)
by odd order. The commutators of lifts of \(W_f\) also belong to
\(M_{E,f}'\). Finally, conjugating by \(U_j\) supplies all additional
central factors in \(\beta(\alpha,V_j)\), proving the claim.

For \(p\ge5\) the bound \(n\le3\) leaves only \(k=2\), \(c=1\),
\(n=3\), so \(b=0\). Failure of \eqref{eq:second-sign} would require
\(\alpha=0\), \(z_0=0\), putting all \(p+1\) directions in
\(\mathcal D\). They would all give kernels in \(\mathcal Y\) by
\eqref{eq:second-loss}, impossible since
\(2\cdot5^3\cdot4^6>8192\).

\subsection{Counting directions in characteristic three}

It remains to consider the sign character for \(p=3\). In the cases
still open \(n\ge3\), and \(n\le6\) since \(2\cdot3^7\cdot4>8192\).
The product bound \eqref{eq:second-cost} gives
\(2\cdot3^n\cdot4^m<8192\), hence
\begin{equation}\label{eq:second-count}
 \begin{array}{c|rrrr}
  n&3&4&5&6\\ \hline
  \text{upper bound for }m&3&2&2&1
 \end{array}
 \qquad
 \begin{gathered}
  |\mathcal D|\le m+(3^r-1)/2,\\
  r\le b\le n-k-c .
 \end{gathered}
\end{equation}
The last bounds use Lemma~\ref{lem:second-loss} and \(t\ge k\),
\(z\ge c\).

When \(n=6\), the even integer \(|H|\,|N:P|\) is less than
\(8192/(4\cdot3^6)<3\). Thus \(H=C_2\), \(N=P\).
By \eqref{eq:second-rad}, \(F=\Phi(P)\), and the involution acts
by \(-1\) on \(P/\Phi(P)\) since there are no trivial constituents.
Hence \eqref{eq:second-improvement} applies. Moreover we cannot
have both \(u=0\) and \(\alpha=0\) in this case. Indeed \(V=V_j\)
and \(H\) is abelian, so \(\alpha=0\) gives \(w_B\in F\).
Then \(u=0\) would yield \(w_B\in P'\), whence
\(w\in R'L=R'\) by \([R,L]=L\), contradicting minimality since
\(R<G\).

\emph{Two copies.}
Only \(c=1\) remains. Failure of \eqref{eq:second-sign} requires
\(\alpha=0\), \(z_0=0\), giving all four directions in
\eqref{eq:second-directions}. For \(n=3,4\) we have respectively
\(r=0\), \(r\le1\). For \(n=5\) we still have \(r\le1\).
Indeed \(b=2\) would force \(t=2\), \(u=0\), \(z=1\), giving
\(F_{(p)}=P'=\Phi(P)\) and \(P/\Phi(P)=V_j\). Thus
\eqref{eq:second-improvement} applies. For \(n=6\) we have \(b\le2\)
since \(b=3\) would force \(u=0\). Again \(r\le1\) by
\eqref{eq:second-improvement}. In each case \eqref{eq:second-count}
gives fewer than four directions.

\emph{Three copies with \(\alpha\ne0\).}
Failure of \eqref{eq:second-sign} requires \(c\ge1\) and
\(z_0\in\beta(\alpha,V_j)\). All four projective directions
killing \(\alpha\) would then belong to \(\mathcal D\). But
\(n\ge4\) and \(b\le n-4\), so \(r\le1\) using
\eqref{eq:second-improvement} for \(n=6\). This contradicts
\eqref{eq:second-count}.

\emph{Three copies with \(\alpha=0\).}
If \(z_0=0\), all thirteen directions satisfy
\eqref{eq:second-directions}. Otherwise the fiber over \(z_0\)
of \(\bigwedge^2 V_j\to Z_j\) has \(3^{3-c}\) elements. Each is
nonzero and decomposable in dimension three. Their supporting planes
are distinct, since bivectors on a given plane are proportional
and proportional elements of this fiber coincide. Each plane is
the kernel of a projective functional satisfying
\eqref{eq:second-directions}.

For \(c=0,1,2\) the resulting lower bounds for \(|\mathcal D|\)
are \(13,9,3\), respectively. For \(c=0\) we have \(r\le2\), using
\eqref{eq:second-improvement} at \(n=6\), so
\eqref{eq:second-count} gives at most seven directions. For \(c=1\)
we have \(r\le2\) and \(m\le2\), giving at most six. For \(c=2\)
either \(n=5\), \(r=0\), \(m\le2\), or \(n=6\), \(r\le1\),
\(m\le1\), giving at most two in either case. Finally \(c=3\)
forces \(n=6\) and \(u=0\), already excluded.

\emph{At least four copies.}
Here \(c\le2\) and at least thirteen projective directions kill
\(\alpha\). For each such \(f\) failing the second condition in
\eqref{eq:second-directions}, some \(\lambda\in Z_j^*\) is nonzero
on \(z_0\) and \(\lambda\beta\) vanishes on \(W_f\times W_f\).
Consequently \(\lambda\beta=f\wedge g\ne0\) for some \(g\in V_j^*\),
as is seen by extending \(f\) to a basis of \(V_j^*\). Thus
\([f]\) belongs to the supporting plane of \(\lambda\beta\).
For \(c\le1\) at most four directions are lost, leaving at least
nine, whereas \(r\le2\) and \(m\le2\) give at most six.

If \(c=2\), we have \(n=6\), \(b=0\), \(m\le1\). At most three
projective \(\lambda\)'s are nonzero on \(z_0\). Their decomposable
forms account for at most ten directions. Indeed, if all three are
decomposable, each is a linear combination of the other two with
both coefficients nonzero. Thus their supporting planes intersect
pairwise in lines, since two planes with zero intersection would
give a combination of rank four. Their union has at most
\(4+3+3=10\) projective points. If fewer than three forms are
decomposable, at most eight directions are lost. In every case at
least three remain in \(\mathcal D\), contradicting
\eqref{eq:second-count}.

\begin{proof}[Conclusion of the proof of Theorem~\ref{thm:second}]
Combining the changes preserves each \(\omega_j\), giving a tuple
with word \(w_E\) that generates \(E/Z\) by the row test.
Project it to \(B/F=E/Z\). All lifts to \(B\) have word \(w_B\)
modulo \(D\) since \(F/D\) is central in \(E\). As \(B\) is solvable
and \(F\le\Phi(B)\), Theorem~\ref{thm:frattini} gives a generating
lift with word exactly \(w_B\), preserving the entries modulo \(F\).
\end{proof}
\section{The natural binary plane in genus two}\label{sec:exceptional}

When the boundary acts trivially on the natural module of
\(\GL_2(2)\), every principal row has vector boundary zero.
The space of rows with vector boundary zero has only four binary
dimensions left after factoring out the principal rows.  We compute
the quadratic form on this quotient that governs one central
coordinate and use its type to prescribe several coordinates at once.

Write \(S=\F_2^2\), \(\Sigma=\GL(S)\cong S_3\), and let \(\beta\)
be the determinant pairing on \(S\).  We identify \(\Sigma\) with
the permutation group on the nonzero vectors of \(S\).

\begin{theorem}\label{thm:exceptional}
Let \(\sigma\colon H\twoheadrightarrow\Sigma\) map a normal subgroup
\(D\) of odd order onto \(A_3\).  Suppose \(U\lhd E\), \(E/U=H\),
and \(C=U'\le Z(E)\) is elementary abelian of order \(2^c\).  Assume
\[
 E/C=V\rtimes H,\qquad V=U/C=S^m,
\]
with diagonal action through \(\sigma\).  Suppose \(m\le 2\), or
\(m=3\) and \(c\le 2\).  Let \(\mathbf h=(h_1,h_2,h_3,h_4)\)
generate \(H\), with \(\sigma(W_2(\mathbf h))=1\).  For every
\(w\in E\) above \(W_2(\mathbf h)\) there is a generating expression
of genus two for \(w\) lifting \(\mathbf h\) entry by entry.
\end{theorem}

\subsection{The generation condition}

Put \(s_i=\sigma(h_i)\).  The principal rows form the binary plane
\[
 \mathcal D=\{d_v:v\in S\}\ \le S^4,\qquad
 d_v=((1-s_i)v)_{i=1}^4,
\]
since the \(s_i\) generate \(\Sigma\).  Write the images of the
four lifts in \(E/C\) as
\[
 ((x_{1i},\ldots,x_{mi}),h_i),\qquad x_j=(x_{ji})_{i=1}^4\in S^4.
\]
They generate precisely when the \(x_j+\mathcal D\) are linearly
independent in \(S^4/\mathcal D\).

Indeed \(S^D=0\) and \(S\) is simple, since \(D\) is transitive
on the nonzero vectors.  Also \(\End_H(S)=\F_2\), as one sees
by commuting with the upper and lower elementary transvections.
The subgroup generated in \(E/C\) surjects onto \(H\).  Its
intersection with \(V\) is therefore an \(H\)-submodule.  If proper,
this intersection is killed by some nonzero \(H\)-map \(V\to S\),
necessarily a binary linear combination of the coordinates.
In \(S\rtimes H\) the resulting subgroup is then the graph of a
crossed homomorphism, necessarily principal by
Lemma~\ref{lem:coprime-splitting}.  Thus the same combination of
the rows belongs to \(\mathcal D\).  Conversely such a combination
puts the image in a proper graph.  Generation modulo \(C\) suffices in \(E\),
since \(E=JC\) for a subgroup \(J\) implies
\(C=U'\le E'=J'\le J\).

\subsection{A common quaternion extension}

Identify \(Q_8/\{\pm1\}\) with \(S\) using the quaternion units
\(\mathbf i,\mathbf j\) as lifts of the standard basis, and write
the central signs as \((-1)^\epsilon\), \(\epsilon\in\F_2\).
The commutator form is \(\beta\).  The action of \(\Sigma\) on the
three nonzero vectors lifts to \(Q_8\) by permuting
\(\mathbf i,\mathbf j,\mathbf k\) and multiplying each by the sign
of the permutation.  Indeed the three squares are \(-1\), and
reversing the cyclic order negates the product of two distinct
units relative to the third.

Let \(\mathcal I\) consist of the projections \(\ell_j\colon V\to S\)
and the sums \(\ell_j+\ell_k\) for \(j<k\).  With bars denoting
images in \(S\), set
\[
 U_*=\{(r_\ell)_\ell\in Q_8^{\mathcal I}:
   \bar r_\ell=\ell(v)\text{ for all }\ell
   \text{ and some }v\in V\},\qquad
 C_*=\{\pm1\}^{\mathcal I}.
\]
Thus \(U_*/C_*=V\).  Give \(U_*\) the diagonal action of \(H\)
through the above lift.  On \(U\) use conjugation by the preimage
\(C_0\) of the chosen copy of \(H\) in \(E/C\).  This action
factors through \(H\) since \(C_0\cap U=C\le Z(E)\).

We show that there is an \(H\)-equivariant map
\begin{equation}\label{eq:exceptional-projection}
 \pi\colon U_*\twoheadrightarrow U
 \qquad\text{inducing the identity on }V.
\end{equation}
Every invariant bilinear pairing of two copies of \(S\) is a
multiple of \(\beta\), by the calculation of \(\End_H(S)\).
Hence invariant alternating forms on \(V\) correspond to symmetric
binary \(m\times m\) matrices, with the entry in position \((j,k)\)
giving the coefficient of \(\beta\) on the corresponding summands.
The scalar commutator forms of \(U_*\) have matrices
\[
 e_je_j^{\mathsf T},\qquad
 (e_j+e_k)(e_j+e_k)^{\mathsf T}\quad(j<k).
\]
These form a basis, as is seen first on the off-diagonal entries
and then on the diagonal.  Thus there is a linear map
\(f\colon C_*\to C\) carrying the commutator pairing of \(U_*\)
to that of \(U\).  It is onto since \(C=U'\).

The square functions on \(V\) are well defined since the two
central kernels have exponent dividing two.  They are quadratic,
with polarizations the commutator pairings.  After applying \(f\)
to the first, their difference is an invariant linear map \(V\to C\),
necessarily zero.  Consequently \(U_*/\ker f\) and \(U\) are
isomorphic over \(V\) and \(C\).  In each group an element has a
unique expression as an ordered product of lifts of basis vectors
of \(V\), with exponents zero or one, followed by a coefficient
in \(C\).  The commutators and squares give identical multiplication
rules in these expressions.

To make the isomorphism equivariant, denote the transported action
by \(\alpha\) and the given one by \(\gamma\).  The automorphisms of
\(U\) inducing the identity on \(V\) and \(C\) form the additive
group \(\Hom(V,C)\), via \(u\mapsto u\,a(uC)\).  Indeed for any
such automorphism \(\tau\), the map \(u\mapsto u^{-1}\tau(u)\)
takes values in \(C\), is multiplicative and kills \(C\).  Thus
\(h\mapsto\alpha_h\gamma_h^{-1}\) is a crossed homomorphism into
\(\Hom(V,C)\), where the action is conjugation by \(\gamma_h\).
This module has zero \(D\)-fixed subspace, since \([D,V]=V\).
By Lemma~\ref{lem:coprime-splitting}, \(\alpha_h=A\gamma_h A^{-1}\)
for a single such automorphism \(A\).  Composing the isomorphism
with \(A^{-1}\) proves \eqref{eq:exceptional-projection}.

\subsection{The sign of a quaternion coordinate}

For \(x=(x_i)_{i=1}^4\in S^4\), take arbitrary lifts \(r_i\in Q_8\)
of \(x_i\) and form
\[
 F(x)=W_2\big((r_1,s_1),\ldots,(r_4,s_4)\big)
 \quad\text{in }Q_8\rtimes\Sigma.
\]
This belongs to \(Q_8\) by the boundary hypothesis and is independent
of the central signs of the \(r_i\).  Its image \(L(x)\in S\)
depends linearly on \(x\).  By Lemma~\ref{lem:variation} applied
in \(S\rtimes\Sigma\), the image of \(L\) is \([\Sigma,S]=S\).
Conjugating the entries by a lift of \(v\in S\) gives
\begin{equation}\label{eq:exceptional-shift}
 F(x+d_v)=(-1)^{\beta(v,L(x))}F(x).
\end{equation}
In particular \(\mathcal D\le\ker L\).

Use the section \(r(a,b)=\mathbf i^a\mathbf j^b\) of \(Q_8\to S\)
and write \(F(x)=(-1)^{\theta(x)}r(L(x))\).  The function
\(\theta\) is quadratic, with \(\theta(0)=0\).  Indeed the sign
exponent in \(r(a,b)r(a',b')\) is \(aa'+bb'+ba'\), and inversion
adds the sign exponent obtained by setting \((a',b')=(a,b)\).
Each fixed automorphism acts linearly on \(S\) and adds a sign
whose exponent is a function of two binary variables, of degree
at most two.  Thus throughout the word the vector coordinates
stay linear and the sign exponents have degree at most two.
By \eqref{eq:exceptional-shift}, \(\theta|_{\ker L}\) descends to
a quadratic form \(q\) on
\[
 M=\ker L/\mathcal D,\qquad \dim M=8-2-2=4.
\]

\begin{lemma}\label{lem:exceptional-sign}
The quadratic space \((M,q)\) is the orthogonal sum of two
hyperbolic planes.  In particular \(q\) has ten zeros and six ones.
\end{lemma}

\begin{proof}
Take the complex representation \(\rho\) of \(Q_8\) given by
\[
 \rho(\mathbf i)=
 \begin{pmatrix}\mathrm i&0\\0&-\mathrm i\end{pmatrix},\qquad
 \rho(\mathbf j)=
 \begin{pmatrix}0&1\\-1&0\end{pmatrix}.
\]
It is irreducible since the second matrix exchanges the two
eigenspaces of the first.  Extend \(\rho\) linearly to the
quaternions and put
\[
 R=-\tfrac12\rho(1+\mathbf i+\mathbf j+\mathbf k),\qquad
 B=\tfrac{\mathrm i}{\sqrt2}\rho(\mathbf i-\mathbf j).
\]
For \(u=\mathbf i+\mathbf j+\mathbf k\) one has \(u^2=-3\), so
\((1+u)^3=-8\).  Also \((\mathbf i-\mathbf j)^2=-2\).
Conjugation by \(1+u\) cycles the units, since
\((1+u)\mathbf i=\mathbf j(1+u)\) and its cyclic analogues hold.
Conjugation by \(\mathbf i-\mathbf j\) sends the ordered triple
to \((-\mathbf j,-\mathbf i,-\mathbf k)\), taking \(u\) to \(-u\).
Thus \(R^3=B^2=I\), \(BRB^{-1}=R^{-1}\), and these matrices
implement the required signed permutations.  They give a unitary
extension of \(\rho\) to \(Q_8\rtimes\Sigma\).

The four linear characters and the character of \(\rho\) exhaust
\(\Irr(Q_8)\) by the sum of the squares of their degrees.
The three nontrivial linear characters are permuted transitively
by \(\Sigma\).  Apply Lemma~\ref{lem:relative} with kernel \(Q_8\),
quotient tuple \((s_i)_i\), and target \(1\).  For \(\rho\) we
can take the extension matrices as intertwiners.  Their multiplication
has no scalar factor, so the coefficient in
\eqref{eq:relative-coefficient} is \(2\tr(I_2)=4\).  Thus for
uniform \(x\) we have
\[
 8\Pr(F(x)=1)=1+4\cdot 2^{-4}=\frac54 .
\]
Indeed independent uniform lifts in the four cosets give uniform
\(x\), and their signs have no effect.  Since \(\Pr(L(x)=0)=1/4\),
the fraction of zeros of \(q\) in \(M\) is \(5/8\).  This gives
the asserted counts and a sign sum of four.

Let \(b_q\) be the polar form.  Averaging first over \(x\) in
\((-1)^{q(x+y)+q(x)}\) yields
\[
 \frac1{16}
   =\big(\mathbb E_{x\in M}(-1)^{q(x)}\big)^2
   =\frac1{16}\sum_{y\in\rad b_q}(-1)^{q(y)}.
\]
On this radical \(q\) is linear, so the sum can be one only when
the radical vanishes.  Choose a nonzero zero \(u_1\) of \(q\)
and a vector \(v_1\) pairing to one with \(u_1\).  Adding \(u_1\)
to \(v_1\) if necessary gives \(q(v_1)=0\).  The sign sum on this
plane is two, so its nondegenerate orthogonal complement has sign
sum \(4/2=2\) by multiplicativity.  It too has a nonzero zero
and hence a hyperbolic basis \(u_2,v_2\).
\end{proof}

\subsection{Simultaneous prescription of the signs}

\begin{proof}[Proof of Theorem~\ref{thm:exceptional}]
Fix lifts \(p_i\in C_0\) of \(h_i\) and choose a preimage in \(U_*\)
of \(wW_2(\mathbf p)^{-1}\) under \eqref{eq:exceptional-projection}.
Write its vector coordinate as \(a=(a_1,\ldots,a_m)\in V\) and
its quaternion coordinates as
\((-1)^{\epsilon_\ell}r(\ell(a))\), \(\ell\in\mathcal I\).
For entries \(u_i p_i\) with \(u_i C=(x_{1i},\ldots,x_{mi})\),
write \(\ell(x)\in S^4\) for the row obtained by applying \(\ell\)
to these four columns.  Then
\[
 W_2(u_1p_1,\ldots,u_4p_4)W_2(\mathbf p)^{-1}
       =\pi\big((F(\ell(x)))_{\ell\in\mathcal I}\big).
\]
Indeed moving the \(p_i\)-factors to the right conjugates the
\(U\)-factors by prefixes acting through \(H\).  The same prefixes
act on \(U_*\) through the \(s_i\), and \(\pi\) intertwines the
actions.  The \(C_0\)-factors multiply to \(W_2(\mathbf p)\),
so no splitting of \(C_0\to H\) is needed.

Let \(Y=\F_2^m\), and define linear maps \(A\colon Y\to S\),
\(X\colon Y\to S^4\) by \(Ae_j=a_j\), \(Xe_j=x_j\).  Identify
\(\mathcal I\) with the vectors \(e_j,e_j+e_k\) in \(Y\).
We need \(LX=A\), injectivity of \(X\) modulo \(\mathcal D\),
and
\begin{equation}\label{eq:exceptional-target}
 f\big((Q_X(t))_{t\in\mathcal I}\big)=f((\epsilon_\ell)_\ell),
 \qquad Q_X(t)=\theta(Xt).
\end{equation}
Here the signs are written additively.  Evaluation on \(\mathcal I\)
identifies the space of binary quadratic forms on \(Y\) with
\(\F_2^{\mathcal I}\), since these values recover the diagonal
coefficients and all polar pairings of the basis vectors.

Suppose first that \(\dim\ker A\le2\).  We will realize any
quadratic form \(Q\) on \(Y\).  Its restriction to \(\ker A\)
embeds in \((M,q)\), even if degenerate.  Indeed in dimension two
we can take the following pairs of independent vectors, written
in the hyperbolic basis of Lemma~\ref{lem:exceptional-sign}.
\[
 \begin{array}{c|cc}
 (q(v),q(z),q(v+z)) & v & z\\ \hline
 (0,0,0)&u_1&u_2\\
 (0,0,1)&u_1&v_1\\
 (0,1,1)&u_1&u_2+v_2\\
 (1,1,1)&u_1+v_1&u_1+u_2+v_2
 \end{array}
\]
Every permutation of the three nonzero vectors of a binary plane
is obtained by changing its basis.  Restriction gives the smaller
dimensions as well.

Lift this embedding linearly to \(\ker L\) and extend it to
\(X\colon Y\to S^4\) with \(LX=A\), using surjectivity of \(L\).
If \(Xt\in\mathcal D\), then \(At=0\) and the embedding gives
\(t=0\).  For a linear map \(Z\colon Y\to S\), replacing \(Xt\)
by \(Xt+d_{Zt}\) preserves both conditions and, by
\eqref{eq:exceptional-shift}, adds \(\beta(Zt,At)\) to \(Q_X(t)\).
These additions give every quadratic form vanishing on \(\ker A\).
In fact choose coordinates in which
\(At=\sum_{i=1}^r t_i b_i\) for independent \(b_i\in S\).
Every such form is a sum \(\sum_{i=1}^r t_i L_i(t)\) with \(L_i\)
linear, since each monomial involves one of the first \(r\)
coordinates.  The map \(v\mapsto(\beta(v,b_i))_{i=1}^r\) is onto,
so a linear section gives \(Z\) with \(\beta(Zt,b_i)=L_i(t)\).
Applying this to \(Q-Q_X\) realizes \(Q\), as required.

It remains that \(m=3\), \(A=0\), \(c\le2\).  We count quadratic
forms realized by injections \(Y\to M\).  There are seven nonzero
alternating forms on \(Y\), each of rank two.  For each one take
a basis \(a',b',d'\) in which \(a',b'\) pair to one and \(d'\)
spans the radical.  Send \(d'\) to \(u_1+v_1\) and \(a',b'\)
to \(u_2,v_2\).  Adding the image of \(d'\) independently to the
latter two images realizes all four pairs of values on \(a',b'\)
with value one on \(d'\).  Next send \(d'\) to \(u_1\), again
using \(u_2,v_2\) for \(a',b'\).  Keeping these images or replacing
either one by \(u_2+v_2\) gives the pairs \((0,0),(1,0),(0,1)\)
with value zero on \(d'\).  Each assignment is injective with
the chosen polarization, and lifts linearly through \(\ker L\to M\).
This realizes at least \(7\cdot7=49\) of the \(64\) sign vectors.
At most \(15\) are missed, whereas the fiber in
\eqref{eq:exceptional-target} has size \(2^{6-c}\ge16\).
Thus some generating choice has the required boundary.
\end{proof}
\section{Lifting above the second nilpotent residual}\label{sec:higher}

The generating tuple furnished by Theorem~\ref{thm:second} can
now be lifted through the remaining nilpotent layers.  At these
steps the preceding layer lies in the derived group of the
quotient, which rules out simple modules of dimension one over
their endomorphism fields.

\begin{proposition}\label{prop:higher}
Let \((G,w)\) be a minimal pair with \(G\) solvable and
\(|G|<8192\).  Every generating expression of genus two for
\(wR_2\) in \(G/R_2\) lifts, entry by entry, to a generating
expression of genus two for \(w\) in \(G\).
\end{proposition}

\subsection{One step and the cost of generation}

Fix \(i\ge2\) with \(R_i\ne1\), and use the notation of
Section~\ref{sec:layers}.  Thus
\[
 H=G/R_i,\qquad B=G/R_{i+1},\qquad N=R_i/R_{i+1},
 \qquad T=R_{i-1}/R_i\lhd H.
\]
Let \(\mathbf h=(h_1,\ldots,h_4)\) generate \(H\) and satisfy
\(W_2(\mathbf h)=b=wR_i\).  Since \(R_i\le G''\) and \(G'<G\)
by solvability, minimality in \(G\) gives \(1\ne b\in H'\).
In particular \(|H|\ge6\).  Moreover \(T\le H'\) since
\(R_{i-1}\le G'\).

Use Proposition~\ref{prop:layer-structure} and fix a decomposition
of the required boundary change in \(E\) among the commuting blocks.
In one block write
\[
 A=U_j,\qquad C=A'=U_j\cap Z,\qquad V_j=A/C,\qquad |C|=p^c.
\]
We may compute in \(A\rtimes H\) with prescribed quotient tuple
\(\mathbf h\) and target \(w_j=(u_j,b)\), where \(u_j\in A\) is
the assigned change.  This records the actual change in \(E\)
even if the block centers intersect.  We must attain \(w_j\)
and pass the generation test in \(V_j\rtimes H\).

Let \(S\) be a simple constituent of \(V_j\) and \(m\) the total
number of copies of \(S\) and \(S^\vee\), counting a self-dual
type just once.  Put
\[
 K=\End_H(S)=\F_q,\qquad q=p^e,\qquad
 d=\dim_K S,\qquad a=ed.
\]
The dual has the same parameters.  The Hall \(p'\)-subgroup
\(D_p\) of \(T\) is normal in \(H\) and has zero fixed space on
\(S\), by Proposition~\ref{prop:layer-structure}.  As \(D_p\le H'\),
we have \(d\ge2\), since a one-dimensional action over \(K\)
kills \(H'\).  We shall use
\begin{equation}\label{eq:higher-order}
 6p^{am+c}\le |H|\,|A|=|H|p^{am+c}\le |G|<8192 .
\end{equation}
In fact \(|H|\,|A|\) divides \(|E|=|H|\,|U|\), which divides
\(|G|\).  Thus whenever \(|H|\,|A|>4096\), we have \(A=U\) and
\(E=G\). In this case \(A\) is the only block, so
Proposition~\ref{prop:layer-structure}(3) carries a solution in
\(A\rtimes H\) to a tuple with boundary \(w\) in \(G\). Its
entries necessarily generate by minimality.

For a general block sample the four lifts of the \(h_i\) in
\(A\rtimes H\) independently and uniformly, then condition on the
boundary having the prescribed image in \(V_j\rtimes H\).
Only the images of the entries modulo
\(C\) affect the word, as \(C\) is central.  For each simple copy
the vector equation is linear on \(S^4\) with image \([H,S]=S\)
by Lemma~\ref{lem:variation}, and likewise for the dual. The
conditioning imposes a separate equation on each row. Thus the
rows remain independent random variables, each uniform on its
own affine fiber of size \(p^{3a}\). The equation is \(K\)-linear,
so each nonzero
combination of rows of one type is uniform on its own fiber.
Indeed one may fix the other rows and vary a row with nonzero
coefficient.

Generation fails precisely when such a combination is a principal
row \(((1-h_i)v)_{i=1}^4\).  Its vector boundary is \((1-b)v\)
by simultaneous conjugation.  Thus there are at most \(p^a\)
principal rows in the fiber, and at most one if \(1-b\) is
invertible on \(S\), equivalently on \(S^\vee\).
Only projective combinations need to be counted.  For distinct
dual types of multiplicities \(s,t\) their total number is
\((q^s+q^t-2)/(q-1)\le(q^m-1)/(q-1)\), since \(s+t=m\).
For a self-dual type the latter count is exact.  The probability
of failure is therefore at most
\begin{equation}\label{eq:higher-failure}
 L=\frac{q^m-1}{q-1}p^{-2a},
 \qquad\text{or}\qquad
 L_0=\frac{q^m-1}{q-1}p^{-3a}
 \quad\text{if }1-b\text{ is invertible}.
\end{equation}

\subsection{The probability of the central coordinate}

For an \(H\)-submodule \(W\le V_j\) let \(A_W\) be its preimage
in \(A\).  We retain all of \(C\) even when \(A_W'<C\).  For
\(\lambda\in C^\vee\) put
\[
 B_\lambda(xC,yC)=\lambda([x,y])\quad(x,y\in A),\qquad
 r_\lambda(W)=\rank_{\F_p}(B_\lambda|_{W\times W}).
\]
These forms are alternating and invariant.  If \(u_j\in A_W\),
denote by \(\pi(W)\) the probability of attaining \(w_j\) for
independent uniform lifts in \(A_W\rtimes H\), conditional on
the correct image of the boundary in \(W\rtimes H\).

\begin{lemma}\label{lem:higher-center}
For \(u_j\in A_W\) we have
\begin{equation}\label{eq:higher-center}
 \big|p^c\pi(W)-1\big|
 \le \sum_{0\ne\lambda\in C^\vee}p^{-\eta r_\lambda(W)}
\end{equation}
with \(\eta=1\).  If \(1-b\) is invertible on \(V_j\), the
estimate also holds with \(\eta=3/2\).
\end{lemma}

\begin{proof}
Identify each \(\lambda\) with the corresponding complex character
using a fixed primitive \(p\)-th root of unity.  We first show that
there is exactly one \(H\)-invariant irreducible character of
\(A_W\) over \(\lambda\), of degree \(n=p^{r_\lambda(W)/2}\).

Write \(R=\rad(B_\lambda|_{W\times W})\).  In
\(M=A_W/\ker\lambda\) the center is exactly the preimage of
\(R\), by definition of the pairing.  Every irreducible
representation over \(\lambda\) factors through \(M\), and
\(Z(M)\) acts by a linear character extending \(\lambda\) on
\(C/\ker\lambda\).  Such extensions exist, by adjoining generators
of the finite abelian center one at a time and taking roots in
\(\C^\times\). They form an affine space over \(R^\vee\), since
two differ by a character of \(R\). Starting from \(\psi_0\), take
\[
 \psi_0+|D_p|^{-1}\sum_{u\in D_p}(u\psi_0-\psi_0),
\]
computing the differences in \(R^\vee\). This gives a \(D_p\)-fixed
extension. It is unique, since the averaging operator of \(D_p\)
is zero on \(V_j\), hence on \(R\) and dually on \(R^\vee\).
Normality of \(D_p\) makes the extension \(H\)-fixed.

For each extension \(\psi\) to \(Z(M)\), an irreducible character
over it exists by inducing \(\psi\) to \(M\) and taking any
constituent.  Such a character vanishes off \(Z(M)\).
Indeed, for \(x\notin Z(M)\) there is a \(y\) with
\(\lambda([y,x])\ne1\) in multiplicative notation, and conjugation
by \(y\) multiplies the character value at \(x\) by this scalar.
On \(Z(M)\) the character is its degree times \(\psi\).
The norm identity gives the degree
\(\sqrt{|M:Z(M)|}=p^{r_\lambda(W)/2}\), and these values determine
the character uniquely.  This proves the assertion, including
the case of rank zero.  In particular for \(\lambda=0\) the
invariant character is trivial.

All simple constituents of \(W\) are nontrivial, so \([H,W]=W\).
The unconditional probability of the prescribed vector boundary in
\(W\rtimes H\) is \(1/|W|\) by Lemma~\ref{lem:variation}.  Thus
the left side of \eqref{eq:relative-formula} for \(A_W\lhd A_W\rtimes H\)
equals \(p^c\pi(W)\).  The trivial character contributes one.
By \eqref{eq:relative-coefficient}, a remaining contribution has
absolute value
\[
 n^{-4} n\,|\tr T_{w_j}|\le n^{-2}=p^{-r_\lambda(W)},
\]
where \(T_{w_j}\) is a unitary intertwiner implementing conjugation
by \(w_j\).  This proves the first estimate.

Suppose \(1-b\) is invertible on \(V_j\), hence also on \(W/R\)
by invariance and finite dimension.  The matrices of the
representation on representatives of \(M/Z(M)\cong W/R\), using
the identity at zero, form a basis of the full matrix algebra.
Indeed there are \(n^2\) of them and they are pairwise orthogonal
for the trace inner product by the vanishing just proved.
Conjugation by \(T_{w_j}\) permutes their lines as \(b\) permutes
\(W/R\).  Only the identity line is fixed, and the action there
is trivial.  Consequently this conjugation has trace one.  Its
trace is also \(|\tr T_{w_j}|^2\), by unitarity, so the bound on
the contribution improves to \(n^{-3}=p^{-3r_\lambda(W)/2}\).
\end{proof}

\subsection{Reduction to the binary plane}

On \(V_j\) the map \(\lambda\mapsto B_\lambda\) is injective
since \(C=A'\).  For \(\lambda\ne0\) the image of
\(V_j\to V_j^\vee\) defined by \(B_\lambda\) is a nonzero
\(H\)-module, hence has dimension at least \(a\) over \(\F_p\).
By \eqref{eq:higher-failure} and \eqref{eq:higher-center} it
therefore suffices to have
\begin{equation}\label{eq:higher-test}
 (p^c-1)p^{-a}+p^c L<1.
\end{equation}
Indeed this gives \(\pi(V_j)>L\), leaving a positive probability
of attaining the boundary and passing the generation test.

For \(m=1\), Schur's lemma bounds the dimension of the space of
invariant bilinear forms by \(e\), so \(c\le e\).  Since \(a\ge2e\),
the left side of \eqref{eq:higher-test} is at most
\(p^{-e}+p^{-3e}<1\).  When \(c=0\) and \(m\le2d\), we have
\(L\le(1-q^{-2d})/(q-1)<1\).  If \(m>2d\), then
\(am\ge d(2d+1)\ge10\), and \eqref{eq:higher-order} forces
\(p=2\), \(a=d=2\), \(m=5\), \(c=0\).  In this last case
\(|H|\,|A|\ge6\cdot2^{10}>4096\), and the vector equation already
gives the whole boundary.

Now take \(m\ge2\), \(c\ge1\).  Suppose first \(a\ge3\).
Then \(am+c\ge7\), so \eqref{eq:higher-order} implies \(p=2\)
and \(am+c\le10\).  If \(a=3\) then \(e=1\), \(m\le3\), and
\(S\) cannot be self-dual.  Otherwise a nonzero invariant bilinear
form would be nondegenerate by simplicity and symmetric by
uniqueness over \(\F_2\).  Its diagonal would be an invariant
linear functional, hence zero.  This would give a nondegenerate
alternating form in odd dimension.  Thus only the pairings between
distinct dual types can contribute.  Each pair of copies of
opposite types contributes at most one parameter by Schur's lemma
and skew-symmetry, so \(c\le\lfloor m^2/4\rfloor\le2\).
If \(a=4\) then \(m=2\), \(c\le2\) and \(e\le2\).
No larger \(a\) is possible.  The projective count in
\eqref{eq:higher-failure} is at most seven in either case,
so the left side of \eqref{eq:higher-test} is at most
\[
 3/8+4\cdot 7/64<1 .
\]

For \(a=2\) we have \(e=1\).  If \(p\) is odd, then \(2m+c\ge5\)
forces \(p=3\) and \(2m+c\le6\), so \(m=2\) and \(c\le2\).
At \(c=1\) the left side of \eqref{eq:higher-test} is
\(2/9+3\cdot4/81<1\).  At \(c=2\) we have
\(|H|\,|A|\ge6\cdot3^6>4096\), so it suffices that
\(3^2\pi(V_j)\ge1-8/9>0\).

\subsection{The two boundary actions on the binary plane}

It remains to treat \(p=a=2\), \(m\ge2\), \(c\ge1\).
Since \(D_2\le H'\) acts nontrivially on \(S\), the image of
\(H\) is nonabelian, hence all of \(\GL_2(2)\cong S_3\).
Write \(\sigma\) for this action.  Then \(\sigma(D_2)=A_3\),
and \(V_j=S^m\) since the determinant pairing identifies \(S\)
with its dual.  By the description of invariant forms in
Section~\ref{sec:exceptional}, the forms \(B_\lambda\) correspond
to a \(c\)-dimensional subspace \(\mathcal A\) of the symmetric
binary \(m\times m\) matrices.  If \(M\) corresponds to \(\lambda\),
then
\[
 r_\lambda(V_j)=2\rank M,\qquad
 c\le m(m+1)/2,\qquad 2m+c\le10.
\]
The rank identity follows by tensoring the form of \(M\) with the
determinant pairing, and the last bound follows from
\eqref{eq:higher-order}.

If \(\sigma(b)=1\), we claim \(|H|\ge18\).  Indeed \(1\ne b\in H'\)
lies in the kernel, so \(|H|\ne6\).  If \(|H|=12\), the kernel
is central of order two.  The preimage of \(A_3\) is then abelian
of order six, since it is cyclic modulo a central subgroup.
Its unique subgroup of order three is normal in \(H\) with
abelian quotient of order four.  Thus \(H'\) has trivial
intersection with the kernel, a contradiction.  Since \(6\mid |H|\)
the claim follows.  Now \(18\cdot 2^9>8192\), so \(2m+c\le8\).
Either \(m=2\), or \(m=3\) and \(c\le2\).  Theorem~\ref{thm:exceptional}
applies to \(A\rtimes H\) with normal subgroup \(A\), target \(w_j\)
and odd-order subgroup \(D_2\), giving the desired lift.

Suppose henceforth that \(\sigma(b)\ne1\).  It is a three-cycle
since \(b\in H'\), so \(1-b\) is invertible on \(V_j\).  Conjugating
\(w_j\) by an element of \(A\) with image \(v\in V_j\) adds
\((1-b)v\) to its vector coordinate.  We can therefore suppose
\(u_j\in C\), since the inverse conjugation on the entries will
recover the original target, preserve their projections to \(H\)
and preserve generation.  Each principal row of vector boundary
zero is now the zero row.  Put
\[
 \Delta=\sum_{0\ne M\in\mathcal A}8^{-\rank M},
 \qquad 2^c\pi(V_j)\ge1-\Delta
\]
by Lemma~\ref{lem:higher-center} with \(\eta=3/2\).

A rank-one symmetric binary matrix is \(xx^{\mathsf T}\) for a
unique nonzero column \(x\).  For \(m=2\) there are only three
such matrices, and \(c\le3\).  Thus
\[
 \Delta+2^c L_0\le3/8+4/64+8\cdot3/64<1,
\]
which suffices.  For \(m=3\) the seven rank-one matrices sum to
zero, since every entry is one an even number of times.  Those
from columns of weight one or two form a basis, as seen on the
off-diagonal and diagonal entries in turn.  Thus the only nonzero
relation uses all seven.  As \(c\le4\), at most \(c\) of them
lie in \(\mathcal A\).  At \(m=3,c=4\) this gives
\(\Delta\le4/8+11/64<1\), and \(|H|\,|A|\ge6\cdot2^{10}>4096\)
makes positivity sufficient.  For \(m=4\) we have \(c\le2\).
Here again at most \(c\) matrices have rank one, since
\(xx^{\mathsf T}+yy^{\mathsf T}\) has rank two for distinct nonzero
\(x,y\).  Indeed the map with rows \(x^{\mathsf T},y^{\mathsf T}\)
is onto \(\F_2^2\) and its transpose is injective.

\subsection{Counting failures on hyperplanes}

Consider \(m=3,c\le3\) or \(m=4,c\le2\).  We now estimate the
probability of a failure of generation \emph{together with} the
prescribed central boundary.  As before we condition on the
vector boundary being zero.  In \(V_j=S\otimes_{\F_2}\F_2^m\)
let \(f\) be a nonzero functional on \(\F_2^m\) and put
\(W_f=S\otimes\ker f\).  The event that the row combination
given by \(f\) vanishes has probability \(1/64\), since a row is
uniform on a kernel of order \(|S|^3=64\).  Conditional on this
event the four vectors are uniform subject to lying in \(W_f\)
and having vector boundary zero.  Indeed any invertible change of
row coordinates with first row \(f\) preserves the product of the
uniform measures on the linear fibers. This change of coordinates
is made only in the vector distribution and need not extend to an
automorphism of \(A\). The preimage \(A_{W_f}\)
still contains \(C\), so the conditional probability of hitting
\(w_j\) is \(\pi(W_f)\).

Write \(P_{\mathrm{bad}}\) for the probability of hitting \(w_j\) and
failing the generation test, still conditional on vector boundary
zero.  Failure is detected by at least one of these vanishing rows.
Since \(r_\lambda(W_f)=2\rank(M|_{\ker f})\), with restriction
in both variables, the upper bound in \eqref{eq:higher-center}
gives
\begin{equation}\label{eq:higher-hyperplanes}
 2^c P_{\mathrm{bad}}\le
 \frac1{64}\bigg(2^m-1+\sum_{0\ne M\in\mathcal A}
                   \sum_{f\ne0}8^{-\rank(M|_{\ker f})}\bigg).
\end{equation}
In particular a restriction of rank zero contributes one.

Let \(k=\rank M\ge1\).  Exactly \(2^k-1\) nonzero functionals
annihilate the radical of \(M\).  For every other \(f\), the
hyperplane \(\ker f\) surjects onto the quotient by the radical,
so the restricted rank is \(k\).  Thus for \(k=1\) the inner sum
in \eqref{eq:higher-hyperplanes} is at most
\(1+(2^m-2)/8\), and for \(k=2\) at most \(3+(2^m-4)/64\).
For \(k\ge3\), deleting a row and column in an adapted basis
lowers rank by at most two.  Hence the sum is at most
\((2^m-1)/8\).  The largest of these bounds for \(m=3,4\) is
\(3+(2^m-4)/64\).

For \(m=3\), using the bounds on the number of rank-one matrices
obtained above, we get
\[
 2^c P_{\mathrm{bad}}\le\frac{7+7(3+4/64)}{64}
 < 1-\frac38-\frac4{64}\le 2^c\pi(V_j).
\]
For \(m=4\) the corresponding comparison is
\[
 2^c P_{\mathrm{bad}}\le\frac{15+3(3+12/64)}{64}
 < 1-\frac28-\frac1{64}\le 2^c\pi(V_j).
\]
The two strict inequalities have differences \(121/1024\) and
\(359/1024\), respectively.  This proves existence in the last
two ranges.

\begin{proof}[Completion of the proof of Proposition~\ref{prop:higher}]
For each step \(i\ge2\) the preceding arguments give the required
changes in all blocks.  By Proposition~\ref{prop:layer-structure}
their entrywise products give a generating solution in \(E\)
with boundary the image of \(w\).  Project this tuple to \(B/F\).
All its lifts to \(B\) have boundary \(wR_{i+1}\) modulo
\([B,F]\), since \(F/[B,F]\) is central in \(E\).
By Theorem~\ref{thm:frattini}, applied to \(F\le\Phi(B)\), some
lift generates \(B\) and has boundary exactly \(wR_{i+1}\).
This last adjustment preserves the given entries in \(H\)
because \(F\le N\).  Iteration reaches \(G\), since
\(R_{i+1}\le R_i'\) and \(G\) is solvable.
\end{proof}
\section{Two commutators and the perfect residual}\label{sec:smallperfect}

For a nonsolvable group in our range, the order of its perfect
residual determines which of two estimates we need.  A small residual
allows us to prescribe all four input cosets.  A large residual
forces the quotient to be abelian, so it suffices to count the values
of a single commutator inside the residual.

\begin{proposition}\label{prop:small-perfect}
Let \(G\) be nonsolvable of order less than \(8192\) and put
\(K=G^{(\infty)}\).  If \(w\in G'\) and \(\cl_{G/K}(wK)\le 2\),
then \(\cl_G(w)\le 2\).
\end{proposition}

Write \(n=|K|\) and put
\[
  \mathcal C(K)=\{[x,y]\mid x,y\in K\},
  \qquad
  \zeta_K(2)=\sum_{\chi\in\Irr(K)}\chi(1)^{-2}.
\]
This sum includes the trivial character, so \(\zeta_K(2)=1+z_2(K)\)
in the notation of Section~\ref{sec:simple}.
We can compute \(|\mathcal C(K)|\) and \(\zeta_K(2)\) in one pass
through the conjugacy classes of \(K\).  Choose a representative
\(y_C\) of each class \(C\).
For each class \(D\) form the integer
\[
  m_D=\sum_C \bigl|\{x\in C\mid xy_C^{-1}\in D\}\bigr|.
\]
For fixed \(y_C\), each \(x\in C\) occurs as \({}^a y_C\) for exactly
\(n/|C|\) choices of \(a\).  Replacing \(y_C\) by any of its \(|C|\)
conjugates gives the same count in \(D\).  Thus \(nm_D\) ordered pairs
have commutator in \(D\), and simultaneous conjugation distributes
them uniformly over \(D\).  For independent uniform entries in \(K\)
we obtain
\[
  \Pr(W_1=t)=\frac{m_D}{n|D|}\quad(t\in D),
  \qquad
  \Pr(W_2=1)=\sum_{t\in K}\Pr(W_1=t)^2,
\]
where the second identity uses \([y,x]=[x,y]^{-1}\).
Lemma~\ref{lem:relative} with trivial quotient and target \(1\)
gives \(n\Pr(W_2=1)=\zeta_K(2)\).  Hence
\begin{equation}\label{eq:sp-class-count}
  |\mathcal C(K)|=\sum_{D:\,m_D>0}|D|,
  \qquad
  \zeta_K(2)=\frac1n\sum_D\frac{m_D^2}{|D|}.
\end{equation}

For the list of nontrivial perfect groups of order below \(8192\)
we use Holt and Plesken~\cite[\S5.3]{HP} and the independent
enumeration of Hulpke~\cite[\S3]{Hulpke}.  The orders left unlisted
in the former work and the additional groups found in the comparison
all lie above our range.  We use the presentations in the perfect
groups library of GAP~\cite{GAP}, indexed by order and isomorphism
type as in \cite[Chapter~1]{PerfGrp}.  Applying
\eqref{eq:sp-class-count} to the \(62\) groups gives
\begin{equation}\label{eq:sp-extrema}
\begin{array}{crrl}
  \toprule
  n&\text{Orders}&\text{Groups}&\text{Extremum}\\
  \midrule
  2\le n\le 1365&13&15&\max \zeta_K(2)=383/200\\
  1366\le n\le 8191&26&47&
     \min |\mathcal C(K)|/n=151/216\\
  \bottomrule
\end{array}
\end{equation}
The extrema occur at library indices \((120,1)\) and \((2160,1)\),
respectively.  The latter group has \(1510\) distinct commutators.

To reproduce the calculation, take one presentation for each index
from \(1\) through the library count at each order in the indicated
ranges.  Enumerate the right cosets of the subgroups specified with
the presentation and let the generators act on the disjoint union of
the coset spaces.  Check the relators and enumerate the image starting
at the identity and closing under multiplication by each generator.
In every case the image has the listed order \(n\), so the action
is faithful.  Partition the image into orbits under conjugation by
the generators and record the class of each element.  Starting with
all counters zero, for each \(C\) and each \(x\in C\) increment the
counter of the class of \(xy_C^{-1}\).  These \(n\) products give the
\(m_D\) in \eqref{eq:sp-class-count}.  All comparisons in
\eqref{eq:sp-extrema} use rational arithmetic.

\begin{proof}[Proof of Proposition~\ref{prop:small-perfect}]
The group \(K\) is nontrivial and perfect.  First suppose \(n\le1365\).
Choose an expression for \(wK\) in \(G/K\) with two pairs, padding with
identity pairs if necessary.  Let \(H\) be the full preimage of the
subgroup generated by its entries.  Then \(w\in H\) and the
prescribed entries generate \(H/K\).  For independent
uniform lifts in their \(K\)-cosets, Lemma~\ref{lem:relative} gives
\[
 \bigl|n\Pr(W_2=w)-1\bigr|
 \le \sum_{\substack{\chi\in\Irr(K)^H\\\chi\ne1}}\chi(1)^{-2}
 \le \zeta_K(2)-1<1
\]
by \eqref{eq:sp-extrema}.  This gives the required lift.

If \(n\ge1366\), then \(|G/K|\le5\), so \(G/K\) is abelian and
\(G'=K\).  By \eqref{eq:sp-extrema}, each of \(\mathcal C(K)\) and
\(w\mathcal C(K)^{-1}\) contains more than half the elements of
\(K\).  An element of their intersection gives \(w\in\mathcal C(K)^2\).
\end{proof}

\part{The perfect residual}\label{part:perfect}
\section{Character estimates for quasisimple groups}\label{sec:simple}

In lifting across a nonabelian chief factor we will reserve the first
pair of entries for a generation condition. The other \(g-1\) pairs
must still give a positive density at each possible boundary. For a
finite group \(X\) write
\[
 z_u(X)=\sum_{1\ne\chi\in\Irr(X)}\chi(1)^{-u}.
\]
After bounding the coefficients in Lemma~\ref{lem:relative} for
\(g-1\) pairs, the error is controlled by the sum with \(u=2g-4\).
We first estimate this sum on a single quasisimple group.

\subsection{Orders below the genus three bound}

We use the classification of the finite simple groups, with orders
and Schur multipliers as in \cite[Tables~1, 5 and~6]{ATLAS}
and \cite[\S6.1]{GLS}. For a quasisimple group \(D\) put
\(S=D/Z(D)\). The universal cover \(\widetilde S\) maps onto \(D\)
and its center, the Schur multiplier \(M(S)\), maps onto \(Z(D)\).
Inflation gives \(z_u(D)\le z_u(\widetilde S)\). We use the notation
\(L_j(q),U_j(q),S_{2j}(q)\) for the projective special linear,
projective special unitary and projective symplectic groups,
respectively.

\begin{lemma}\label{lem:simple-small}
If \(D\) is quasisimple and \(|D|<2^{22}\), then \(z_2(D)<59/60\).
\end{lemma}

\begin{proof}
The index of simple groups by order in \cite{CTblLib} gives \(78\)
nonabelian simple groups below \(2^{22}\). Of these, \(54\) are
\(L_2(q)\) with \(q\ge8\) and \(q\ne9\). The other \(24\) appear
as simple quotients in the table below. In particular \(L_2(4)\)
and \(L_2(5)\) occur as \(A_5\), \(L_2(7)\) as \(L_3(2)\), and
\(L_2(9)\) as \(A_6\). The list includes both \(A_8\) and \(L_3(4)\)
of order \(20160\), and \(S_4(3)\) occurs as \(U_4(2)\).

For the \(54\) groups the universal cover is \(\SL_2(q)\). It has at
most \(q+4\) conjugacy classes. Indeed, a nonscalar matrix of
determinant one is cyclic, so its trace determines its
\(\GL_2(q)\)-class. The number of \(\SL_2(q)\)-classes in such a
class equals the index of the determinant image of its centralizer
in \(\F_q^\times\). For distinct eigenvalues this index is one, by
the split torus or the field norm. Each of the at most two traces
with a repeated eigenvalue gives index at most two, since the
centralizer contains all scalars. There are at most two scalar
classes in addition.

Every nontrivial irreducible representation has a nontrivial weight
for the upper unitriangular subgroup, since the conjugates of this
subgroup generate \(\SL_2(q)\). The diagonal torus acts on the
additive parameter by all nonzero squares. No multiplier other than
one fixes a nontrivial additive character, so the orbit of the
weight has size at least \((q-1)/2\). Hence
\[
 z_2(D)\le\frac{4(q+3)}{(q-1)^2}\le\frac{44}{49}<\frac{59}{60}.
\]

For the remaining groups the table gives the exact maximum of
\(z_2(X)\) in each row, attained by the first entry. The notation
for covers follows \cite{CTblLib}. We take \(X=\widetilde S\)
except for \(L_3(7)\) and \(U_4(3)\), where \(X=S\). Indeed the
least orders of nontrivial perfect covers in these two cases are
\(3\cdot1876896\) and \(2\cdot3265920\), both above the cutoff.
\[
\begin{array}{@{}lr@{}}
 \toprule
 X & \max z_2(X)\\
 \midrule
 2.A_5 & 183/200\\
 2.L_3(2) & 6805/14112\\
 6.A_6 & 10609/10800\\
 6.A_7 & 219847/529200\\
 2.A_8,\ 2.A_9,\ 2.A_{10} & 12133921/203212800\\
 L_3(3),\ L_3(5),\ L_3(7) & 275605/7884864\\
 (4^2\times3).L_3(4) & 5139571/8467200\\
 U_3(3),\ U_3(4),\ 3.U_3(5) & 1952969/18289152\\
 2.U_4(2),\ U_4(3) & 96552737/335923200\\
 2.S_6(2),\ 2^2.\mathrm{Sz}(8),\ S_4(4) & 10637769973/210691031040\\
 2.J_2,\ M_{11},\ 2.M_{12},\ 12.M_{22},\ J_1 & 2422924121/30481920000\\
 \bottomrule
\end{array}
\]
Here and below the degree data are from the ordinary character
tables in version 1.3.11 of \cite{CTblLib}. For clarity, write
\(\nu_X(d)\) for the multiplicity of \(d\) in the identity column.
We sum \(\nu_X(d)/d^2\) over \(d>1\), checking
\(\sum_d\nu_X(d)d^2=|X|\). For cyclic \(Z(X)\), the \(\varphi(j)\)
central characters of order \(j\) give identical multisets of degrees
of irreducibles lying over them, by Galois conjugacy.
For a central Klein four-group \(V\) we may use
\[
 \nu_X(d)=\sum_{1\ne v\in V}\nu_{X/\gen{v}}(d)-2\nu_{X/V}(d).
\]
Indeed every irreducible kills one or all three involutions by
Schur's lemma. This also applies successively to the cover of
\(L_3(4)\). See Appendix~\ref{sec:calculations} for the computations.
The largest sum is for \(6.A_6\), with nontrivial degrees and
multiplicities
\[
 \begin{array}{c|rrrrrrrrr}
 d&3&4&5&6&8&9&10&12&15\\
 \nu_{6.A_6}(d)&4&2&2&6&4&3&3&4&2
 \end{array}
\]
and \(59/60-10609/10800=11/10800>0\).
\end{proof}

\subsection{The uniform estimate}

\begin{lemma}\label{lem:simple-bound}
Let \(g\ge3\). If \(D\) is quasisimple of order less than
\(T(g+1)\), then
\[
 z_{2g-4}(D)<\frac{59}{60}.
\]
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:simple-small} and monotonicity in the exponent,
we may assume \(|D|\ge2^{22}\). Thus \(g\ge4\). We have
\(|S|>2048\), since \(|Z(D)|\le |M(S)|<|S|\)
by \cite[p.~247]{NS}. Write \(k(X)\) for the number of conjugacy
classes of \(X\). Each class of \(S\) lifts to at most \(|Z(D)|\)
classes, as each of them meets the fiber over a fixed representative.
Thus
\begin{equation}\label{eq:simple-classes}
 k(D)\le |M(S)|k(S).
\end{equation}

Every proper normal subgroup \(K\) of \(D\) lies in \(Z(D)\).
Otherwise \(D=KZ(D)\) and \(D=D'=K'\). In particular a nontrivial
irreducible complex representation of \(D\) of degree \(d\) induces
an embedding \(S\hookrightarrow\operatorname{PGL}_d(\C)\).
Indeed its projective kernel contains \(Z(D)\) by Schur's lemma
and is proper by perfectness.

We record that \(d\ge3\). If \(d=2\), let \(S\) act on the complex
projective line. Each nonidentity element fixes two points. Every
point stabilizer is cyclic, since a finite subgroup of the affine
group embeds in the group of slopes. If \(e_i\) are the stabilizer
orders for the orbits with nontrivial stabilizer, counting pairs of
a nonidentity element and a fixed point gives
\[
 \sum_i(1-e_i^{-1})=2-2/|S|.
\]
There are two or three terms, and two would force both stabilizers
to be \(S\). For three, \(\sum_i e_i^{-1}>1\) gives, up to order,
\((2,2,t)\) or \((2,3,t)\) with \(3\le t\le5\) in the latter
case. The first gives a subgroup of index two, the second
\(|S|\le60\). Both are impossible.

\smallskip
\noindent\emph{Groups of Lie type.}
We treat alternating isomorphisms in the alternating case. For
the other simple groups of Lie type we use H\"as\"a's bound
\cite[Theorems~1.3 and~1.4, Table~1 of the preprint]{Hasa}.
In each family, summing over isomorphism classes of quasisimple groups,
there are at most \(3d\) inequivalent faithful absolutely
irreducible representations of degree \(d>1\) in a fixed cross
characteristic. All covers of a given \(S\) can be counted in one
family. Here the exclusions \(L_2(4),L_2(5),L_2(9)\) are alternating,
\(G_2(2)'\cong U_3(3)\) and \({}^2G_2(3)'\cong L_2(8)\) are counted
in the classical families, and the Tits group belongs to the
exceptional family.

To apply the bound to ordinary representations, take a common
number field realizing the irreducible complex representations of
all quotients of \(D\). Choose a prime \(\ell\nmid |D|\), necessarily
different from the defining prime since the latter divides \(|S|\).
Fix one prime of the number field above \(\ell\). The sum of all
translates of a lattice over the corresponding local ring is an
invariant lattice.
Reduction to \(\overline{\F}_\ell\) preserves the dimensions of
the intertwining spaces. Indeed the averaging projector on the
space of linear maps is defined over this local ring, and its
image and kernel are complementary free summands. Thus the
reductions remain irreducible and pairwise inequivalent by
semisimplicity. Their kernels as group representations are
unchanged, since distinct roots of unity of order dividing
\(|D|\) remain distinct on reduction.

We must allow different kernels to yield isomorphic quotients.
A nontrivial irreducible representation with kernel \(K\) is
faithful on \(D/K\). Its center is \(Z(D)/K\) since \(S\) is
centerless, and is cyclic by Schur's lemma. The order \(e\)
of this center is determined by the isomorphism type of
\(D/K\). Pulling \(K\) back to \(M(S)\) gives distinct subgroups
with cyclic quotient of order \(e\) for distinct kernels.

By the multiplier tables \cite[Tables~5 and~6]{ATLAS},
\cite[\S6.1]{GLS}, a noncyclic multiplier has just one
noncyclic primary part. This part is \(C_2^2\) for the groups of
type \(D_{2j}(q)\) with \(q\) odd and for
\(D_4(2),{}^2B_2(8),U_6(2),{}^2E_6(2)\). It is \(C_3^2\) for
\(U_4(3)\). The additional possibility \(C_4^2\) for \(L_3(4)\)
has already been excluded, as its universal cover has order
\(48\cdot20160<2^{22}\).
For each cyclic primary part the subgroup of given index is unique.
For \(C_p^2\) the kernel of a nontrivial cyclic quotient is one of
\(p+1\) lines. Consequently at most four kernels yield any one
isomorphism type. For each such kernel fix an isomorphism from its
quotient to the chosen representative. The representations with
that kernel give pairwise inequivalent faithful representations
of the representative. H\"as\"a's bound thus gives
\(\nu_D(d)\le12d\) for \(d>1\), so
\[
 z_{2g-4}(D)\le z_4(D)
 \le 12\sum_{d\ge3}d^{-3}
 \le12\left(\frac1{27}+\frac1{64}+\frac1{125}
             +\int_5^\infty x^{-3}\,dx\right)<\frac{59}{60},
\]
where the integral is \(1/50\).

\smallskip
\noindent\emph{Alternating groups.}
Suppose \(S=A_n\). All covers for \(n\le10\) have order below
\(2^{22}\), so \(n\ge11\) and \(|M(S)|=2\).
Writing \(p(n)\) for the partition number, we have
\(k(D)\le2k(A_n)\le4p(n)\), since a symmetric group class
splits into at most two alternating group classes.

Put \(a=\lfloor n/3\rfloor\). The subgroup generated by \(a\)
disjoint \(3\)-cycles lifts isomorphically to \(D\) via the unique
Sylow \(3\)-subgroup of its inverse image, of index at most two.
Its normalizer in \(S\) therefore acts on this lift through
representatives in \(D\). A nontrivial irreducible representation
of \(D\) has a nonzero weight on the lift, as its kernel is central.
All weights in the same normalizer orbit occur.

Permutations of the blocks and inversions of cycles act on the
weights by signed permutations. On a support of size \(j<a\) we
obtain all \(\binom aj2^j\ge2a\) choices of support and signs,
since an inversion on an unused block corrects parity. At full
support even numbers of inversions give at least \(2^{a-1}\)
weights. Thus \(d\ge4\) at \(n=11\) and \(d\ge8\) at \(n\ge12\).
For \(n=11\) we get \(z_4(D)\le4p(11)/4^4=224/256\).

For \(n\ge12\) we need only bound \(4p(n)/8^{2g-4}\).
Induction from \(n=5\) and the order bound give
\[
 2^{2n-4}\le n!<2T(g+1),\qquad
 n<\frac{g^2+4g+6}{2}.
\]
For \(g=4,5\) we have \(n\le18,25\), respectively. The partition
numbers \(p(18)=385,\ p(25)=1958\) give ratios at most
\(1540/8^4,\ 7832/8^6\), both less than \(59/60\).
For \(g\ge6\), Euler's product at \(e^{-t}\), \(t>0\), gives
\[
 \ln p(n)\le tn+\sum_{j\ge1}\frac1{j(e^{jt}-1)}
             \le tn+\frac{\pi^2}{6t}.
\]
Minimizing in \(t\) yields
\[
 \log(4p(n))\le 2+\frac{\pi}{\ln 2}
             \sqrt{\frac{g^2+4g+6}{3}}<6g-12-\frac12.
\]
The middle expression is less than \(23.26\) at \(g=6\), and its
derivative is bounded above by \(\pi/(\sqrt3\ln2)<3\).
As \(8^{2g-4}=2^{6g-12}\), the ratio is less than
\(2^{-1/2}<59/60\).

\smallskip
\noindent\emph{Sporadic groups.}
For the \(26\) universal covers the following data from
\cite{CTblLib} give the least nontrivial degree \(d_0\) of the
cover and the class number \(k=k(S)\) of the simple quotient.
The prefix gives the order of the center when it is nontrivial.
\[
\begin{array}{@{}lrr@{\qquad}lrr@{}}
 \toprule
 \widetilde S & d_0 & k & \widetilde S & d_0 & k\\
 \midrule
 M_{11}   &10&10&6.\mathrm{Suz}    &12&43\\
 2.M_{12} &10&15&3.\mathrm{O'N}   &342&30\\
 12.M_{22}&10&12&2.\mathrm{Co}_1  &24&101\\
 M_{23}   &22&17&\mathrm{Co}_2    &23&60\\
 M_{24}   &23&26&\mathrm{Co}_3    &23&42\\
 J_1      &56&15&6.\mathrm{Fi}_{22}&78&65\\
 2.J_2    &6&21 &\mathrm{Fi}_{23} &782&98\\
 3.J_3    &18&21&3.\mathrm{Fi}_{24}'&783&108\\
 J_4      &1333&62&\mathrm{HN}&133&54\\
 2.\mathrm{HS}&22&24&\mathrm{Ly}&2480&53\\
 3.\mathrm{McL}&22&24&\mathrm{Th}&248&48\\
 \mathrm{He}&51&33&2.\mathrm{B}&4371&184\\
 2.\mathrm{Ru}&28&36&\mathrm{M}&196883&194\\
 \bottomrule
\end{array}
\]
In particular \(d_0\ge6\), \(k(S)\le194\), and \(|M(S)|\le6\)
except for \(M_{22}\), where \(|M(S)|=k(S)=12\).
By \eqref{eq:simple-classes},
\(z_4(D)\le1164/6^4<59/60\).
This finishes the proof.
\end{proof}
\section{Generating lifts over a nonabelian chief factor}\label{sec:chief}

We now lift through a perfect central extension of a nonabelian chief
factor. The first pair of lifts will ensure that the stabilizer of
one simple factor induces all inner automorphisms on it. This leaves
only two ways for the tuple to fail to generate, both of which can
be counted while prescribing the boundary.

\begin{theorem}\label{thm:chief}
Let \(g\ge3\) and \(|B|<T(g+1)\). Suppose \(N\lhd B\) is perfect,
\(Z=Z(N)\), and \(L=N/Z\) is a nonabelian minimal normal subgroup of
\(\bar B=B/Z\). Write \(L=S_1\times\cdots\times S_n\), with all
\(S_i\) isomorphic to a simple group \(S\). Let \(\mathbf q\) be a
generating \(2g\)-tuple in \(Q=B/N\). For each \(w\in B\) such that
\(wN=W_g(\mathbf q)\), at least
\[
 \frac{|N|^{2g-1}}{4\cdot60^n}
\]
ordered lifts of \(\mathbf q\) generate \(B\) and have boundary \(w\).
\end{theorem}

\subsection{Boundary probabilities on a central product}

The entries remaining after the first pair may act intransitively
on the factors. We apply Lemma~\ref{lem:relative} separately on
each orbit, before identifying any of the centers.

\begin{lemma}\label{lem:chief-orbits}
Let \(D\lhd E\) be the product of \(b\ge1\) pairwise commuting
quasisimple subgroups \(D_1,\ldots,D_b\) permuted by \(E\), all isomorphic
to \(X\). Suppose \(r\ge2\) and \(z_{2r-2}(X)<59/60\).
Take independent uniform lifts in \(E\) of a fixed \(2r\)-tuple
in \(E/D\). Let \(a\) be the number of orbits of the group generated
by the tuple on the factors. For every \(t\in E\) projecting to
the boundary of the tuple,
\[
 60^{-a}<|D|\Pr(W_r=t)<2^a.
\]
\end{lemma}

\begin{proof}
The action on the set of factors descends to \(E/D\), since
\(D\) normalizes each factor. Choose representatives \(\mathbf h\)
of the prescribed tuple and put \(H=\gen{\mathbf h}\le E\),
\(t_0=W_r(\mathbf h)\). Let \(P\) be the external direct product
of the \(D_j\). Conjugation by \(H\) transports each factor
isomorphically to its image, giving an action on \(P\) for which
the multiplication map \(\pi\colon P\to D\) is equivariant.
Thus we have a homomorphism
\[
 P\rtimes H\longrightarrow E,\qquad (p,h)\longmapsto\pi(p)h.
\]
This construction allows \(H\cap D\ne1\). Independent uniform
lifts of \(\mathbf h\) to \(P\rtimes H\) give the required law
in \(E\), since \(\pi\) is onto.

Write the boundary in \(P\rtimes H\) as \((Y,t_0)\). For an
orbit \(O\), let \(P_O=\prod_{j\in O}D_j\) and let \(Y_O\) be
the corresponding coordinate of \(Y\). Projection to
\(P_O\rtimes H\) uses only the random coordinates in \(O\), so
the \(Y_O\) are independent. The tuple \(\mathbf h\) generates
the quotient \(H\) in each of these semidirect products.
Lemma~\ref{lem:relative}, applied at \((p_O,t_0)\), gives
\[
 \left||P_O|\Pr(Y_O=p_O)-1\right|
 \le \sum_{1\ne\theta\in\Irr(P_O)^H}\theta(1)^{2-2r}
 \le z_{|O|(2r-2)}(X).
\]
Indeed an invariant irreducible is an external tensor product
\(\bigotimes_{j\in O}\theta_j\). A single \(\theta_j\) determines
all the others by transport, so a nontrivial product has degree
\(\theta_j(1)^{|O|}\) with \(\theta_j\ne1\).
The last bound is at most \(z_{2r-2}(X)<59/60\).
Multiplying the orbit bounds gives
\(60^{-a}<|P|\Pr(Y=p)<2^a\) for every \(p\in P\). Now
\[
 |D|\Pr(W_r=t)=\frac1{|\ker\pi|}
       \sum_{\pi(p)=t t_0^{-1}}|P|\Pr(Y=p).
\]
The same bounds hold for this average even when the centers of
factors in distinct orbits intersect.
\end{proof}

\subsection{The action of the first pair}

Return to the notation of Theorem~\ref{thm:chief}. The group \(B\)
permutes the \(S_i\) transitively, since they are the minimal normal
subgroups of \(L\) and the product over an orbit is normal in
\(\bar B\). Let \(E_i\) be the preimage of \(S_i\) in \(N\) and put
\(D_i=E_i'\). Then \(E_i=D_iZ\) and \(D_i=D_i'\), with
\(Z(D_i)=D_i\cap Z\) since \(S_i\) is centerless. For \(i\ne j\)
we have \([E_i,E_j]\le Z\). Commutation with any fixed element
of \(E_j\) is therefore a homomorphism on \(E_i\), giving
\([D_i,E_j]=1\). It follows that \(N=N'=\prod_iD_i\), a central
product of isomorphic quasisimple groups. Set
\(s=|S|\) and \(m=|Z(D_1)|\). We have
\begin{equation}\label{eq:chief-sizes}
 |Z|\le m^n,\qquad m\le s,\qquad |\Aut(S)|\le s^2 .
\end{equation}
For the first bound, each component of a central element must
centralize its own factor. The other two follow from the multiplier
bound and two-generation of \(S\) \cite[p.~247]{NS}.

Take independent uniform lifts \(\mathbf x=(x_1,y_1,\ldots,x_g,y_g)\)
of \(\mathbf q\) to \(B\). Let \(\mathcal A\) be the event that the
stabilizer of \(S_1\) in \(\gen{x_1,y_1}\) induces on \(S_1\) a
group containing \(\Inn(S_1)\).

\begin{lemma}\label{lem:chief-first}
With this choice of lifts,
\[
 |N|\Pr\bigl(\mathcal A,\ W_g(\mathbf x)=w\bigr)
       \ge\frac{53}{90}\,60^{-n}.
\]
\end{lemma}

\begin{proof}
Identify \(S\) with \(\Inn(S)\). Two independent uniform elements
in any two prescribed cosets of \(S\) in \(\Aut(S)\) generate a
subgroup containing \(S\) with probability at least \(53/90\).
To see this, take the inverse image \(A\) of the subgroup of
\(\Out(S)\) generated by these cosets. It is almost simple with
socle \(S\), and \(A/S\) is generated by at most two elements.
Menezes, Quick and Roney-Dougal \cite[Theorem~1.1]{MQR} give this
lower bound for the conditional probability of generating \(A\)
given that the images generate \(A/S\). The probability is the
same for each generating pair in \(A/S\). Indeed for any \(J\le A\)
the number of lifts in \(J^2\) of such a pair is zero if \(JS\ne A\)
and \(|J\cap S|^2\) otherwise. Subtracting the counts for pairs
generating proper subgroups of \(J\), in increasing order of
\(|J|\), proves the constancy for pairs generating \(A\).

Fix identifications of the \(S_i\) with \(S\). Consider the orbit
of \(1\) under the two prescribed permutations induced by the
first pair. On its \(d\) vertices draw one directed edge from
each vertex for each permutation, labeled by the isomorphism of
factors induced by the corresponding lift. These \(2d\) labels
are independent and uniform in fixed cosets of \(S\) in \(\Aut(S)\).
Indeed, multiplying one representative on the left by a uniform
element of \(N\) changes the labels by independent uniform inner
automorphisms at their destinations, since \(N\) maps onto \(S^n\).
For each permutation the destinations are distinct.

Choose a spanning tree of the underlying multigraph using only
the prescribed permutations and condition on its labels. Each
of the \(d+1\) remaining edges yields a loop at
\(1\) by using the tree paths to its source and from its destination,
inverting labels for backwards traversals. Each loop label is the
action of a word in \(x_1,y_1\) stabilizing \(S_1\). It contains
just one new random label, composed on either side with fixed
isomorphisms. Hence the loop labels are still independent and
uniform in fixed cosets. Applying the preceding bound to any two
of them gives \(\Pr(\mathcal A)\ge53/90\).

Fix the entire first pair. The remaining \(g-1\) pairs must give
boundary \([x_1,y_1]^{-1}w\). By Lemma~\ref{lem:simple-bound},
\(z_{2g-4}(D_1)<59/60\). Lemma~\ref{lem:chief-orbits} applies to
\(N\) with at most \(n\) orbits, so the conditional probability of
this boundary exceeds \(60^{-n}/|N|\). Averaging over first pairs
in \(\mathcal A\) proves the assertion.
\end{proof}

\subsection{Counting failures of generation}

\begin{proof}[Proof of Theorem~\ref{thm:chief}]
Put \(Y=\gen{\mathbf x}\) and let \(H=YZ/Z\le\bar B\). If
\(H=\bar B\), then \(N=(Y\cap N)Z\), whence
\(N=N'=(Y\cap N)'\le Y\) and \(Y=B\).

Suppose \(H<\bar B\) and \(\mathcal A\) holds. The group \(H\)
maps onto \(Q\), so it permutes the simple factors of \(L\)
transitively. Since \(U=H\cap L\) is normal in \(H\), the stabilizer
of \(S_1\) in \(H\) normalizes the projection of \(U\) to \(S_1\).
By \(\mathcal A\) this projection is normal in \(S_1\). Thus \(U\)
projects onto every factor or is trivial. In bounding these failures
we use the original independent uniform lifts, whose images in
\(\bar B\) are independent and uniform in the prescribed cosets
of \(L\).

\smallskip
\noindent\emph{Subdirect intersections.}
First suppose that \(U\) projects onto each \(S_i\). Group the
coordinate epimorphisms \(U\to S\) by equality of their kernels.
Coordinates in the same block are related by automorphisms of
\(S\), and \(U\) is a direct product of full diagonals on these
blocks.

Indeed, for any group, epimorphisms to \(S\) with distinct kernels
give a surjection to the full product. Inductively suppose the
first \(j\) maps give a surjection to \(S^j\). Its kernel maps
under the next epimorphism to a normal subgroup of \(S\). If the
image is \(S\), the enlarged map is onto. Otherwise the new map
factors through an epimorphism \(S^j\to S\). Exactly one factor
can have nontrivial image, since the images are normal and commute
pairwise. This would repeat a kernel.

Since \(H\) normalizes \(U\), the partition is invariant under the
prescribed transitive action of \(Q\). Its blocks have equal size,
and their number \(b\) is at most \(n/2\), as \(U=L\) would imply
\(H=\bar B\). The block containing \(1\) determines the partition,
so there are at most \(2^{n-1}\) possibilities. For each there are
at most \(|\Aut(S)|^{n-b}\le s^{2(n-b)}\) choices of \(U\), by
fixing one coordinate in each block.

Fix such a \(U\) and set \(J=N_{\bar B}(U)\). We have \(J\cap L=U\).
Indeed, after transporting the coordinates by the automorphisms
defining each diagonal, an element of \(L\) normalizing the
diagonal induces the same inner
automorphism on every coordinate there. Its coordinates therefore
agree since \(Z(S)=1\). We may assume \(J\) maps onto \(Q\), as
it must contain \(H\). The probability that all projected entries
belong to \(J\) is
\[
 (|U|/|L|)^{2g}=s^{-2g(n-b)}.
\]
For an upper bound we drop \(\mathcal A\), require only membership
in \(J\) and project the boundary condition to \(\bar B\).
Conditioning on membership gives independent uniform lifts of
\(\mathbf q\) in \(J\) modulo \(U\). Their action on the
\(b\) simple factors of \(U\) is transitive because it is the
action of \(Q\) on the blocks. Since
\(z_{2g-2}(S)\le z_{2g-4}(D_1)<59/60\), Lemma~\ref{lem:chief-orbits}
gives conditional probability at most \(2s^{-b}\) for boundary
\(wZ\), with probability zero if \(wZ\notin J\).

For \(n=1\) this case is empty. For \(n\ge2\), summing over
partitions and diagonals and using \(|N|\le s^nm^n\), we bound
the contribution to the left side of Lemma~\ref{lem:chief-first}
by
\[
 \begin{aligned}
 2^{n-1}\max_{1\le b\le n/2}
  \bigl(s^n m^n\,s^{2(n-b)}s^{-2g(n-b)}\,2s^{-b}\bigr)
 &=2^n m^n\max_{1\le b\le n/2}s^{-(2g-3)(n-b)}\\
 &\le\left(\frac{2m}{s^{(2g-3)/2}}\right)^n .
 \end{aligned}
\]
For \(g\ge4\), \eqref{eq:chief-sizes} and \(s\ge60\) give
\(120m/s^{(2g-3)/2}\le120/60^{3/2}<13/25\).
If \(g=3\), then \(s^2\le |B|<2^{22}\), so \(s<2048\).
By the order and multiplier index \cite{CTblLib}, the possible
orders are \(60,168,360,504,660,1092\), with multiplier orders
\(2,2,6,1,2,2\), respectively. Hence
\[
 \frac{120m}{s^{3/2}}
 \le \max\left\{\frac{240}{60^{3/2}},\frac{720}{168^{3/2}}\right\}
 <\frac{13}{25}.
\]
Thus in all cases the subdirect contribution is at most
\((13/25)^2\,60^{-n}\).

\smallskip
\noindent\emph{Complements.}
If \(U=1\), then \(H\) is a complement to \(L\) in \(\bar B\).
We bound the number of such complements compatible with
\(\mathcal A\) by
\begin{equation}\label{eq:chief-complements}
 s^{n-1}|\Aut(S)|\log_s |Q|.
\end{equation}
The complement gives a section \(j\colon Q\to\bar B\), determined
by its conjugation action on \(L\). Indeed two lifts of the same
element inducing the same action differ by an element of
\(Z(L)=1\).

Let \(Q_1\) be the stabilizer of \(1\) in \(Q\). Its outer action
\(\omega\colon Q_1\to\Out(S)\) on \(S_1\) is prescribed, since
changing a lift by an element of \(L\) changes the action only by
an inner automorphism. Put \(C=\ker\omega\). The section induces
\(\varphi\colon Q_1\to\Aut(S)\) lifting \(\omega\), with image
containing \(S=\Inn(S)\) by \(\mathcal A\). Hence
\(\varphi(C)=\varphi(Q_1)\cap S=S\).
This restriction determines \(\varphi\), since two extensions
induce the same conjugation on \(\varphi(C)\) and
\(C_{\Aut(S)}(S)=1\). The latter follows from
\(\alpha c_x\alpha^{-1}=c_{\alpha(x)}\) for the inner
automorphism \(c_x\) and \(Z(S)=1\).
As shown above, \(u\) distinct kernels of
epimorphisms \(C\to S\) give a quotient \(S^u\) of \(C\). Thus
there are at most \(\log_s|C|\) such kernels, each allowing
\(|\Aut(S)|\) maps.

For each \(i\) fix \(t_i\in Q\) taking \(1\) to \(i\), with
\(t_1=1\). The isomorphism \(\tau_i\colon S_1\to S_i\) induced by
\(j(t_i)\) has at most \(s\) choices, since its outer class is
fixed. These choices and \(\varphi\) determine the action of
\(j(q)\) from \(S_i\) to \(S_{q(i)}\) for every \(q\in Q\), by
\[
 \tau_{q(i)}\,\varphi(t_{q(i)}^{-1}q t_i)\,\tau_i^{-1}.
\]
As \(\tau_1\) is fixed, this proves \eqref{eq:chief-complements}.

Each complement contains a unique lift of \(\mathbf q\) in
\(\bar B\). Even dropping the boundary condition, the contribution
of complements to the left side of Lemma~\ref{lem:chief-first}
is therefore at most
\[
 s^n m^n\,s^{n+1}(\log_s|Q|)\,s^{-2gn}
 \le s^{1-(2g-3)n}\log_s|Q|.
\]
Multiplying by \(60^n\) and using \(s\ge60\) and \(|Q|<T(g+1)\)
gives the bound
\[
 60^{1-(2g-4)n}\frac{g^2+4g+1}{\log 60}
 \le 60^{5-2g}\frac{g^2+4g+1}{\log 60}<\frac1{15}.
\]
Indeed at \(g=3\) the last inequality is \(2^{22}<60^4\), and
each increment of \(g\) less than doubles the numerator polynomial
while dividing the exponential factor by \(60^2\).

Subtracting both contributions in Lemma~\ref{lem:chief-first}
leaves
\[
 |N|\Pr\bigl(Y=B,\ W_g(\mathbf x)=w\bigr)
 \ge 60^{-n}\left(\frac{53}{90}-\left(\frac{13}{25}\right)^2
                        -\frac1{15}\right)
 =60^{-n}\left(\frac14+\frac{41}{22500}\right).
\]
There are \(|N|^{2g}\) equiprobable lifts, which proves the theorem.
\end{proof}
\section{First cohomology of the simple constituents}\label{sec:cohomology}

In a nilpotent layer of the solvable quotient, all complements
in the generation test are conjugate. Below a nonabelian chief
factor we must allow other complements. Their contribution will
depend on the dimension of the first cohomology group, the space
of crossed homomorphisms modulo principal ones.

\begin{lemma}\label{lem:cohomology}
Let \(D\lhd H\) act nontrivially on a simple \(\F_pH\)-module
\(S\). Suppose that \(D\) is contained in a perfect subgroup
of \(H\) and that either \(D\) is nilpotent or \(D\) is perfect
with \(D/Z(D)\) a direct product of nonabelian simple groups.
Put \(K=\End_H(S)=\F_q\) and \(d=\dim_K S\). For \(A=S,S^\vee\),
\begin{equation}\label{eq:cohomology}
 \kappa_A=\dim_K H^1(H,A)\le\lfloor d/2\rfloor,\qquad
 \dim_K Z^1(H,A)=d+\kappa_A .
\end{equation}
The image of \(H\) on \(A\) has order at least \(60\).
One has \(d\ge2\), with \(q\ge4\) if \(d=2\). If \(d=3\)
and \(q=2\), then \(S\not\simeq S^\vee\).
\end{lemma}

\begin{proof}
The image contains a nontrivial perfect subgroup. Such a group
has a nonabelian simple quotient, hence order at least \(60\).
It follows that \(d\ge2\). The groups \(\GL_2(2)\) and \(\GL_2(3)\)
are solvable by their projective actions on three and four points
with scalar kernels. For \(d=3,\ q=2\), self-duality would give
a nondegenerate alternating form in odd dimension by
Section~\ref{subsec:types}.

For either \(A\), normality gives \(A^D=0\). If \(D\) is
nilpotent, its characteristic Hall \(p'\)-subgroup \(D_0\)
has zero fixed space as well. Otherwise \(D/D_0\) would have
a nonzero fixed vector on \(A^{D_0}\). Thus
Lemma~\ref{lem:coprime-splitting} gives \(\kappa_A=0\).

We treat the other case by restriction. For \(J\lhd X\) and
\(M^J=0\), restriction embeds \(H^1(X,M)\) into \(H^1(J,M)\).
Indeed, after subtracting a principal map we may suppose that a
cocycle in the kernel vanishes on \(J\). Evaluating it on
\(jx=x(x^{-1}jx)\) shows that all its values are \(J\)-fixed.
Also, a simple \(KX\)-module restricts to a semisimple \(KJ\)-module,
since the sum of its simple \(KJ\)-submodules is nonzero and
\(X\)-invariant.

Apply these facts to \(D\lhd H\) and take a simple summand \(M\)
of \(A|_D\) over \(K\). If some \(z\in Z(D)\) acts nontrivially
on \(M\), then \(1-z\) is invertible by Schur's lemma. Subtracting
a principal map makes any cocycle zero on \(z\), and hence on
\(D\) by centrality. Otherwise a cocycle vanishes on \(Z(D)\)
because its values there lie in \(M^D=0\). It therefore descends
to \(D/Z(D)\).

Choose a simple direct factor \(L\) of this quotient acting
nontrivially on \(M\) in the latter case. Then \(M^L=0\), so
\(H^1(D/Z(D),M)\) embeds into \(H^1(L,M)\). Each irreducible
summand \(W\) of \(M|_L\) is nontrivial and hence faithful.
The theorem of Guralnick and Hoffman \cite[Theorem~1]{GH}
gives \(\dim_K H^1(L,W)\le\frac12\dim_K W\). Summing first
over \(W\) and then over \(M\), and using injectivity of
restriction to \(D\), gives the claimed bound. The principal
maps have dimension \(d\) since \(A^H=0\).
\end{proof}
\section{Generating lifts without a splitting hypothesis}\label{sec:gram}

When the extension by a semisimple module need not split, we can
restrict attention to those simple quotients for which the induced
extension has a complement containing the prescribed boundary.
The resulting multiplicities control both generation and the Fourier
estimates for the central part of the boundary.

Let \(Z\le U\) be normal subgroups of a finite group \(E\), with
\[
 Z\le Z(E),\qquad [E,U]=U,\qquad H=E/U,\qquad V=U/Z.
\]
Assume that \(V\) is a direct sum of nontrivial simple \(H\)-modules,
possibly of different characteristics. Fix \(g\ge2\), a generating
\(2g\)-tuple \(\mathbf h\) of \(H\), and \(w\in E\) with
\(wU=W_g(\mathbf h)=b\). Group the summands of \(V\) into blocks
\(V_i\) by isomorphism type, putting dual types in the same block.
Write \(U_i\) for the preimage of \(V_i\) in \(U\), and put
\[
 A_i=[E,U_i],\qquad C_i=A_i\cap Z.
\]

For a simple constituent \(S\) or its dual, let
\[
 K=\End_H(S)=\F_q,\qquad d=\dim_K S,\qquad
 t=(g-1)d,\qquad \kappa_S=\dim_K H^1(H,S).
\]
Write \(Y_S=\Hom_H(V,S)\). Let \(Y_S^0\) be the subspace of rows
\(f\in Y_S\) admitting a crossed homomorphism \(c\colon E\to S\) with
\begin{equation}\label{eq:gram-row}
 c(u)=f(uZ)\quad(u\in U),\qquad c(w)=0.
\end{equation}
Set \(m_S=\dim_K Y_S^0\). The full multiplicity of \(S\) in \(V\)
is \(\dim_K Y_S\). The extension and boundary conditions in
\eqref{eq:gram-row} can reduce this number, even to zero. In
particular \(m_S=0\) for an absent type. Put \(\epsilon_2=2\)
and \(\epsilon_q=1\) for \(q>2\).

\begin{theorem}\label{thm:gram}
The tuple \(\mathbf h\) has a generating lift \(\mathbf x\) to \(E\)
with \(W_g(\mathbf x)=w\) if each block satisfies the corresponding
condition below.

For a self-dual type \(S\), require \(m_S+\kappa_S\le t\) if \(S\)
is of unitary type (nontrivial adjoint on \(K\), as in
Section~\ref{subsec:types}) or has an invariant nondegenerate symmetric
nonalternating \(K\)-bilinear form. If \(S\) has an invariant
nondegenerate alternating \(K\)-bilinear form, require
\(m_S+\kappa_S\le t-\epsilon_q\).
For any self-dual block one may instead require
\begin{equation}\label{eq:gram-size}
 (|C_i|-1)q^{-t}
   +|C_i|\frac{q^{m_S}-1}{q-1}\,q^{-2t+\kappa_S}<1.
\end{equation}
Here \(|C_i|\) may be replaced by any upper bound, in particular \(|Z|\).

For a block with \(S\not\simeq S^\vee\), put
\(\kappa=\max\{\kappa_S,\kappa_{S^\vee}\}\). It suffices that
\[
 m_S+m_{S^\vee}+2\kappa\le 2t-\epsilon_q.
\]
\end{theorem}

\subsection{The boundary equation and the generation test}

We first separate the blocks. Since \([H,V_i]=V_i\) and \(Z\) is
central, \(U_i=A_iZ\), \([E,A_i]=A_i\), and \(A_i/C_i=V_i\).
Commutation in \(U\) induces an invariant biadditive pairing on \(V\)
with values in \(Z\). Different primary parts pair trivially. Within
one primary part a nonzero pairing of two blocks would, on applying a
suitable linear functional on the elements of \(Z\) killed by \(p\),
give a nonzero map from one block to the dual of the other.
Thus different \(U_i\) commute, and \(U=[E,U]=\prod_i A_i\).
Each \(A_i\) is a \(p\)-group for the characteristic \(p\) of \(V_i\),
since \(U_i\) is nilpotent of class at most two and its other Sylow
subgroups lie in \(Z\). If \(V=0\), then \(U=1\) and there is nothing
to lift.

Choose arbitrary lifts \(\mathbf e\) of \(\mathbf h\) and fix one
factorization
\[
 wW_g(\mathbf e)^{-1}=\prod_i a_i,\qquad
 a_i\in A_i,\qquad w_i=a_iW_g(\mathbf e).
\]
For block \(i\) we vary the entries on the left by elements of \(A_i\)
and seek boundary \(w_i\). In expanding the word, all conjugates
of these variations remain in \(A_i\). Hence the changes in the
boundary multiply when we combine the variations for different blocks,
even if the \(A_i\) intersect. For \(S\) in block \(i\), a crossed
homomorphism restricting on \(U\) to a row \(f\in Y_S\) vanishes
on every \(A_j\) with \(j\ne i\). It takes the same value on \(w_i\)
and \(w\), and variations from the other blocks do not affect its
values on the entries.

Let \(D_*\) be the subgroup generated by a tuple of lifts. If
\(D_*Z=E\), then \(U=(D_*\cap U)Z\), whence
\(U=[E,U]=[D_*,D_*\cap U]\le D_*\) and \(D_*=E\).
Otherwise \((D_*Z/Z)\cap V\) is a proper \(H\)-submodule of \(V\),
since \(D_*\) maps onto \(H\). Choose a nonzero simple quotient row
\(f\in Y_S\) annihilating this submodule. In \((E/Z)/\ker f\) the
image of \(D_*\) is a complement to \(V/\ker f\simeq S\).
The \(S\)-coordinate with respect to that complement gives a crossed
homomorphism on \(E\) extending \(f\) and vanishing on the tuple.
Conversely, the zero set of such a crossed homomorphism is a proper
subgroup. Once the boundary is correct modulo \(Z\), the crossed
homomorphism necessarily vanishes at \(w\). Thus only rows in
\(Y_S^0\) enter the test, and each block can be tested separately.

Fix a block and abbreviate \(A=A_i\), \(C=C_i\). We index the
variations by \(\mathbf y\in V_i^{2g}\), using any representatives
in \(A\) in the entrywise product \(\mathbf y\mathbf e\).
Central factors on the entries do not affect the word. The relative
change in the boundary modulo \(C\) is a linear map
\[
 D\colon V_i^{2g}\longrightarrow V_i,\qquad
 D(\mathbf y)=W_g(\mathbf y\mathbf e)W_g(\mathbf e)^{-1}C.
\]
For every \(H\)-submodule \(W\le V_i\) let \(A_W\) be its preimage
in \(A\). Apply Lemma~\ref{lem:variation} in
\(\gen{A_W,\mathbf e}/C\) with abelian normal subgroup \(A_W/C\).
The entries generate the quotient by this subgroup and induce the
full \(H\)-action on \(W\). Thus
\begin{equation}\label{eq:gram-onto}
 D_W=D|_{W^{2g}},\qquad \im D_W=[H,W]=W,
\end{equation}
since \(W\) is semisimple with no trivial constituents. The formula
for \(D\) uses sums of actions of elements of \(H\), so it respects
module maps. In particular it induces the corresponding map on any
quotient of \(W\).

Use the uniform probability measure on the nonempty affine space
\(\mathcal L=\{\mathbf y:D(\mathbf y)=a_i C\}\). For a projective
point \([f]\) of \(Y_S^0\), let \(\mathcal B_f\) be the event that
some \(c\) as in \eqref{eq:gram-row} vanishes on the varied tuple.
For fixed \(c\) this prescribes the row
\[
 \bigl(f(y_j)\bigr)_{j=1}^{2g}=\bigl(-c(e_j)\bigr)_{j=1}^{2g}.
\]
There are at most \(q^{d+\kappa_S}\) such rows. Indeed, two extensions
differ by a cocycle on \(H\), and the space of principal cocycles has
dimension \(d\) since \(S^H=0\). Choose an \(H\)-module section
of \(f|_{V_i}\). Applying \eqref{eq:gram-onto} on the resulting
two summands makes the row uniform
on a fiber of the induced map \(D_S\colon S^{2g}\to S\). This map
is onto, so the fiber has size \(q^{(2g-1)d}\). Hence
\begin{equation}\label{eq:gram-bad}
 \Pr(\mathcal B_f)\le q^{-2t+\kappa_S}.
\end{equation}
Scaling \(f\) scales every extension and leaves the event unchanged.
There are \((q^{m_S}-1)/(q-1)\) projective points to consider.

\subsection{Characters selected by the boundary}

For \(\mathbf y\in\mathcal L\) the remaining error is central,
\[
 z(\mathbf y)=W_g(\mathbf y\mathbf e)w_i^{-1}\in C.
\]
Orthogonality of the complex characters of \(C\) gives, for any event
\(\mathcal B\subseteq\mathcal L\),
\begin{equation}\label{eq:gram-inversion}
 |C|\Pr(z=1,\mathcal B)=
 \sum_{\lambda\in\widehat C}\mathbb E\bigl[\mathbf 1_{\mathcal B}
                                                    \lambda(z)\bigr].
\end{equation}
If \(x\in A\) and \(xC\in V_i^b\), then \([x,w_i]\in C\), since
\(w_i\) acts on \(V_i\) as \(b\). Call \(\lambda\) admissible if
\begin{equation}\label{eq:gram-admissible}
 \lambda([x,w_i])=1\quad\text{whenever }x\in A,\quad xC\in V_i^b.
\end{equation}
For such \(x\), conjugation by \(x\) permutes \(\mathcal L\) and
multiplies \(\lambda(z)\) by \(\lambda([x,w_i])\). It also preserves
each event \(\mathcal B_f\). Indeed, if \(c\) vanishes on a tuple,
then \(y\mapsto c(y)-(1-y)c(x)\) vanishes on its conjugate and
agrees with \(c\) on \(U\). Its value at \(w_i\) is unchanged since
\(c(x)=f(xZ)\) is fixed by \(b\). Thus only admissible characters
contribute to \eqref{eq:gram-inversion} for \(\mathcal B=\mathcal L\)
or \(\mathcal B=\mathcal B_f\). This cancellation must precede the
subdivision of \(\mathcal B_f\) into individual prescribed rows,
which conjugation can permute.

Fix \(\zeta=\exp(2\pi\mathrm i/p)\). Since \(A'\le C\) and
\([x,y]^p=[x^p,y]=1\) in \(A\), each \(\lambda\) gives an invariant
alternating \(\F_p\)-bilinear form \(B_\lambda\) on \(V_i\) by
\[
 \lambda([x,y])=\zeta^{B_\lambda(xC,yC)}.
\]
The character itself can have order greater than \(p\).

\begin{lemma}\label{lem:gram-pullback}
Let \(T\) be a simple constituent of \(V_i\). Suppose \(v_j\colon
T\to V_i\) are \(H\)-maps and \(\lambda_j\) are admissible characters
such that \(\sum_j v_j^*B_{\lambda_j}=0\) on \(T\). Then the row
\[
 u\longmapsto \biggl(s\longmapsto
                      \sum_j B_{\lambda_j}(u,v_j(s))\biggr)
 \quad (u\in V_i),
\]
extended by zero on the other blocks, belongs to \(Y_{T^\vee}^0\).
\end{lemma}

\begin{proof}
For \(k\) maps form the group
\[
 P=\{(s,u_1,\ldots,u_k)\in T\times A^k:u_jC=v_j(s)\text{ for all }j\}.
\]
It carries the diagonal \(E\)-action by the module action and
conjugation. The product character on \(C^k\) given by the
\(\lambda_j\) kills \(P'\) by the pullback identity. It therefore
extends to a linear character \(\chi\) of \(P\), by extending from
\(C^k/P'\) in the finite abelian group \(P/P'\).
For \(x\in E\) the character
\[
 \xi\longmapsto \chi(x^{-1}\cdot\xi)/\chi(\xi)
\]
is trivial on \(C^k\) and so gives an element of \(T^\vee\) via
\(\zeta\). These elements form a crossed homomorphism on \(E\),
since the ratio for \(xy\) is the product of the ratio for \(x\)
and the translate by \(x\) of the ratio for \(y\). On \(U\) its
value is the negative of the asserted row, by evaluating on the
commutators with \(x^{-1}\).

For \(s\in T^b\) all the \(u_jC\) above \(s\) are fixed by \(b\).
Thus \(w_i^{-1}u_jw_i u_j^{-1}=[u_j,w_i]\in C\), and
\eqref{eq:gram-admissible} shows that the value at \(w_i\)
annihilates \(T^b\). The annihilator of \(T^b\) is
\((b-1)T^\vee\), by duality applied to \(b-1\) on \(T\).
Subtracting a principal cocycle therefore kills the value at \(w_i\)
without changing the restriction to \(U\). The value at \(w\) is
then zero as well. Negating the resulting map proves the assertion.
\end{proof}

\subsection{Support of the coefficient matrices}

Choose coordinates in each isotypic summand of \(V_i\) such that the
first \(m_S\) projections form a basis of \(Y_S^0\). This is possible
by completing to a basis of \(Y_S\) and using the dual basis of
\(\Hom_H(S,V_i)\) under composition. We describe the matrices of the
forms \(B_\lambda\) in these coordinates.

For \(S\not\simeq S^\vee\) the two isotypic summands pair only with
one another. Identify \(S^\vee\) with the \(K\)-dual by the field
trace. By Schur's lemma the mixed pairing is given by a rectangular
matrix \(M\) over \(K\), its \(jk\)-entry being the coefficient of
the evaluation pairing between copy \(j\) of \(S\) and copy \(k\)
of \(S^\vee\) before taking the trace. The reverse pairing is
determined by skew-symmetry. If \(M\) has rank \(r\), then
\(V_i/\rad B_\lambda\) consists of \(r\) copies of each type. Each
individual summand has zero pullback form. Applying
Lemma~\ref{lem:gram-pullback} to each inclusion shows that for
admissible \(\lambda\) the support of \(M\) lies in the first
\(m_S\) rows and \(m_{S^\vee}\) columns.

Now let \(S\) be self-dual. On the nonzero space of invariant
\(\F_p\)-bilinear pairings on \(S\), transposition is an involution
and has an eigenvector, also when \(p=2\). The corresponding pairing
\(B_0\) is nondegenerate by simplicity. Taking adjoints carries
\(\End_H(S)\) to itself and induces an involution \(\sigma\) on \(K\),
possibly the identity. This adjoint on \(K\) is independent of the
pairing since every other nonzero invariant pairing has the form
\(B_0(ax,y)\) for some \(a\in K^\times\) by Schur's lemma.
The trace identity
\[
 \Tr_{K/\F_p}(a\beta(x,y))=B_0(ax,y)\qquad(a\in K)
\]
defines a nondegenerate invariant form \(\beta\) by trace duality.
It is linear in \(x\) and \(\sigma\)-linear in \(y\), and satisfies
\(\beta(y,x)=\pm\beta(x,y)^\sigma\) with the sign of \(B_0\).
For \(\sigma\ne1\), the unitary case, we take \(\beta\) skew-Hermitian,
scaling it if necessary by a nonzero element of trace zero over the
fixed field. For \(\sigma=1\) we obtain a symmetric nonalternating
or an alternating bilinear form. Indeed a symmetric form in
characteristic two is alternating here, since the square root of its
diagonal is an invariant \(K\)-linear functional on the nontrivial
simple module \(S\).

By Schur's lemma every invariant scalar pairing of two copies of \(S\)
is \(\Tr_{K/\F_p}(a\beta)\) for a unique \(a\in K\). Thus
\[
 B_\lambda(x,y)=\Tr_{K/\F_p}\biggl(
              \sum_{j,k} M_{jk}\beta(x_j,y_k)\biggr).
\]
Skew-symmetry gives a Hermitian \(M\) in the unitary case, an
alternating \(M\) for symmetric nonalternating \(\beta\), and a
symmetric \(M\) for alternating \(\beta\). The rank \(r\) of \(M\)
counts the copies of \(S\) in \(V_i/\rad B_\lambda\), since by
nondegeneracy and trace duality the radical is given by
\(\sum_j M_{jk}x_j=0\) for every \(k\).

Represent an \(H\)-map \(S\to V_i\) by its coefficient column \(v\).
Identifying \(S\) with \(S^\vee\) by \(x\mapsto\Tr_{K/\F_p}\beta(x,-)\),
the row of Lemma~\ref{lem:gram-pullback} has coefficient column
\(Mv^\sigma\). The identification can be semilinear, but preserves
the extension condition \eqref{eq:gram-row}. For odd \(p\), apply
the lemma to the two pairs \((\lambda,v)\) and
\((\lambda^{-1},-v)\). Their pullbacks cancel and the rows add to
twice the original row. In characteristic two with \(\sigma\ne1\),
choose \(a=c/c^\sigma\ne1\) in \(K^\times\). Use
\((\lambda^{-1},av)\) as the second pair. Since \(aa^\sigma=1\),
the pullbacks cancel, while the sum of the rows has coefficient
column \((1-a^\sigma)Mv^\sigma\). In both cases all columns of \(M\)
lie in \(Y_S^0\) for admissible \(\lambda\). By the symmetry relations
the support is in the first \(m_S\) rows and columns.

There is one possible exception to this support bound. Suppose \(p=2\)
and \(\beta\) is alternating, and write \(m=m_S\). For a symmetric
coefficient matrix \(M\) put
\[
 d_M(v)=\sqrt{v^{\mathsf T}Mv}.
\]
This is \(K\)-linear. The coefficient of the pullback form is
\(d_M(v)^2\), so \(Mv\in Y_S^0\) if \(d_M(v)=0\). Otherwise
replace \(v\) by \(v/d_M(v)\). Any two such normalized pairs,
even for different admissible characters, have pullback forms
summing to zero. Their rows therefore have the same image in
\(Y_S/Y_S^0\). There is consequently a common class \(u\) such that
\begin{equation}\label{eq:gram-extra}
 Mv\bmod Y_S^0=d_M(v)u
 \qquad\text{for every admissible matrix \(M\) and every \(v\)}.
\end{equation}
If all \(d_M\) vanish take \(u=0\). For \(u=0\) the previous
support bound applies. Otherwise take a representative of \(u\)
as coordinate \(m+1\) of the row space, keeping the first \(m\)
coordinates. All later rows and columns of \(M\) vanish. Applying
\eqref{eq:gram-extra} to the coordinate vectors gives
\(M_{jj}=M_{m+1,j}^2\), in particular \(M_{m+1,m+1}\in\F_2\).
Thus on the first \(m+1\) coordinates the matrix has the form
\begin{equation}\label{eq:gram-family}
 M=\begin{pmatrix}
    B+\diag(z_1^2,\ldots,z_m^2)&z\\
    z^{\mathsf T}&\eta
   \end{pmatrix},
 \qquad B\text{ alternating},\quad z\in K^m,\quad \eta\in\F_2.
\end{equation}
This allows a matrix of rank one even when \(m=0\).

\subsection{Polarization on a fiber}

Let \(\mathcal D\) be either \(\mathcal L\) itself or a nonempty
fiber obtained by prescribing a single row \((f(y_j))_j\) in
\(\mathcal L\). Put \(W=V_i\) in the first case and
\(W=\ker(f|_{V_i})\) in the second. The difference space of
\(\mathcal D\) is \(\ker D_W\). For a character \(\lambda\) put
\[
 R=\rad(B_\lambda|_W),\qquad Q=W/R,
\]
and let \(r\) be the coefficient rank of the restricted form.
Here \(R\) may strictly contain \(W\cap\rad B_\lambda\).

\begin{lemma}\label{lem:gram-rank}
With uniform averaging on \(\mathcal D\),
\[
 \left|\mathbb E_{\mathcal D}\lambda(z)\right|
 \le p^{-(g-1)\dim_{\F_p}Q}
 =\begin{cases}
   q^{-tr} & S\simeq S^\vee,\\
   q^{-2tr} & S\not\simeq S^\vee .
  \end{cases}
\]
\end{lemma}

\begin{proof}
Choose a base tuple \(\mathbf a\) in \(E\) representing a point of
\(\mathcal D\). For \(\mathbf x\in W^{2g}\), using representatives
in \(A_W\), put
\[
 \Delta(\mathbf x)=W_g(\mathbf x\mathbf a)W_g(\mathbf a)^{-1}.
\]
On \(\ker D_W\) this belongs to \(C\), and
\(\phi(\mathbf x)=\lambda(\Delta(\mathbf x))\) is the phase divided
by its value at the base point.

Let \(s_1,\ldots,s_{4g}\) be the letters of \(W_g\) evaluated on
\(\mathbf a\). Write \(P_j=s_1\cdots s_{j-1}\), also viewed as an
operator on \(W\). For an occurrence at position \(j\) of a formal
variable \(\tau\) with variation \(x(\tau)\), put
\[
 x_j=\begin{cases}
       P_jx(\tau)&\text{at a positive occurrence},\\
       -P_{j+1}x(\tau)&\text{at a negative occurrence},
     \end{cases}
 \qquad X_j=\sum_{k<j}x_k.
\]
Indeed, moving the variations to the left expresses \(\Delta\) as
an ordered product of conjugates of the representatives or their
inverses. At a negative occurrence the inverse variation follows
\(s_j\), explaining the prefix \(P_{j+1}\). Thus
\(D_W(\mathbf x)=\sum_j x_j\).

For \(\mathbf x,\mathbf y\in\ker D_W\) represent each coordinate of
their sum by the product of the corresponding representatives in
that order. To put the factors of \(\Delta(\mathbf x)\) first, each
\(y_j\)-factor must pass all later \(x_k\)-factors. At a negative
occurrence it also passes the \(x_j\)-factor, since inversion reverses
the order. All resulting commutators are central. Consequently
\(\phi(\mathbf x+\mathbf y)/(\phi(\mathbf x)\phi(\mathbf y))
=\zeta^{L(\mathbf x,\mathbf y)}\), where
\begin{equation}\label{eq:gram-polar}
 \begin{aligned}
 L(\mathbf x,\mathbf y)
 &=\sum_j B_\lambda\biggl(y_j,\sum_{k>j} x_k+
                         \mathbf 1_{\{j\text{ negative}\}}x_j\biggr)\\
 &=-\sum_j B_\lambda\bigl(y_j,X_j+
                         \mathbf 1_{\{j\text{ positive}\}}x_j\bigr).
 \end{aligned}
\end{equation}
The second equality uses \(\sum_j x_j=0\).

The symmetric bilinear form \(L\) is pulled back from \(\ker D_Q\)
by \eqref{eq:gram-polar}. The projection \(\ker D_W\to\ker D_Q\) is
onto, since any lift of a kernel vector can be corrected using
\(D_R(R^{2g})=R\) from \eqref{eq:gram-onto}. Work now on \(Q\) with
the induced nondegenerate form \(B\). If \(\mathbf x\in\ker D_Q\)
lies in the polar radical, the last sum in \eqref{eq:gram-polar}
without its minus sign, viewed as a functional on \(Q^{2g}\) in
\(\mathbf y\), vanishes on \(\ker D_Q\). It therefore equals
\(B(D_Q(\mathbf y),v)\) for some \(v\in Q\). Comparing the
coefficients of \(y(\tau)\) at its positive position \(j\) and
negative position \(k\) and using invariance of \(B\) gives
\begin{equation}\label{eq:gram-vertices}
 P_j^{-1}(X_{j+1}-v)=P_{k+1}^{-1}(X_k-v).
\end{equation}
Put \(z_j=P_j^{-1}(X_j-v)\) for \(1\le j\le 4g+1\).
Since \(P_{j+1}=P_js_j\) and \(P_k=P_{k+1}s_j\), we get
\(z_{j+1}=z_k\). Subtracting \(x(\tau)\) from both sides of
\eqref{eq:gram-vertices} also gives \(z_j=z_{k+1}\).
Locally numbering the five vertices of a commutator from \(1\) to
\(5\), the two variables identify \(2\) with \(3\) and \(1\) with
\(4\), then \(3\) with \(4\) and \(2\) with \(5\). Consecutive
commutators share a vertex, so all \(z_j\) equal a single \(z_0\).

It follows that \(x(\tau)=(s_j-1)z_0\) at each positive occurrence.
Conversely, these variations give \(X_j=(P_j-1)z_0\) by telescoping.
They lie in the kernel precisely when \(bz_0=z_0\), and then
\(v=-z_0\) satisfies \eqref{eq:gram-vertices} for every variable.
The parametrization is injective because the images of the entries
generate \(H\) and \(Q^H=0\). Writing \(n=\dim_{\F_p}Q\), we conclude
that the rank of \(L\) is
\[
 (2g-1)n-\dim_{\F_p}Q^b\ \ge\ (2g-2)n.
\]
Finally, averaging over independent uniform \(\mathbf x,\mathbf y\)
in \(\ker D_W\) gives
\[
 |\mathbb E\phi|^2
 =\mathbb E_{\mathbf x,\mathbf y}
          \frac{\phi(\mathbf x+\mathbf y)}{\phi(\mathbf x)}
 =\mathbb E_{\mathbf y}\bigl[
    \phi(\mathbf y)\,\mathbb E_{\mathbf x}
                  \zeta^{L(\mathbf x,\mathbf y)}\bigr]
 \le p^{-\rank L}.
\]
Indeed the inner average is the indicator of the polar radical.
This proves the bound without any restriction on the order of the
phase.
\end{proof}

\subsection{The number of characters giving one form}

We keep the same fiber and its submodule \(W\). The next estimate
fixes the form on all of \(V_i\), while its radical \(R\) is still
computed after restriction to \(W\).

\begin{lemma}\label{lem:gram-characters}
For a fixed full form \(B_\lambda\), at most
\[
 \bigl|H^1\bigl(H,(V_i/R)^\vee\bigr)\bigr|
\]
characters giving this form have nonzero average on \(\mathcal D\).
In particular, on \(\mathcal L\) only the trivial character contributes
among those with \(B_\lambda=0\).
\end{lemma}

\begin{proof}
Each \(\mu\in\widehat C\) trivial on \(A'\) extends to a linear
character \(\chi\) of \(A\) by extension in \(A/A'\). The ratios
\((x\chi)/\chi\), where \((x\chi)(a)=\chi(x^{-1}ax)\), are trivial
on \(C\) and form a cocycle with values in \(V_i^\vee\).
Since \([U,A]=A'\), the subgroup \(U\) fixes \(\chi\), so the
cocycle factors through \(H\). Changing the extension alters this
cocycle by a principal one. We obtain an injection
\begin{equation}\label{eq:gram-injection}
 \{\mu\in\widehat C:\mu(A')=1\}
     \longrightarrow H^1(H,V_i^\vee).
\end{equation}
Indeed the map respects products, and a zero class allows us to
multiply \(\chi\) by a character of \(V_i\) to obtain an
\(E\)-invariant extension. This extension is trivial on
\([E,A]=A\).

Suppose \(\lambda,\lambda'\) give the same full form and both have
nonzero average on \(\mathcal D\). Their ratio \(\mu\) kills \(A'\).
For \(\mathbf y\in\ker D_R\), translation by \(\mathbf y\) multiplies
each phase by a constant, since \(\mathbf y\) lies in the polar
radical by \eqref{eq:gram-polar}. Both constants must be one by
the nonzero averages. In the notation of the preceding proof,
\(\mu(\Delta(\mathbf y))=1\) on \(\ker D_R\).

Now let \(\mathbf y\) range over all of \(R^{2g}\). For any linear
extension \(\chi\) of \(\mu\), the function
\(\mathbf y\mapsto\chi(\Delta(\mathbf y))\) is a character of
\(R^{2g}\). Indeed, let \(a_\tau\in A_R\) lift \(y(\tau)\), and
let \(j_\tau,k_\tau\) be the positions of the positive and negative
occurrences of \(\tau\), respectively. Collecting the variations as
above gives
\[
 \chi(\Delta(\mathbf y))=
 \prod_\tau
 \frac{\chi({}^{P_{j_\tau}}a_\tau)}
      {\chi({}^{P_{k_\tau+1}}a_\tau)} .
\]
Each quotient is a character of \(A_R\) trivial on \(C\), since
\(C\) is central. On \(\ker D_R\) this character of \(R^{2g}\)
is trivial,
as there \(\Delta(\mathbf y)\in C\). By \eqref{eq:gram-onto} the
character is \(\rho\circ D_R\) for some character \(\rho\) of \(R\).
Hence
\[
 \psi(a)=\chi(a)/\rho(aC)\quad(a\in A_R)
 \qquad\text{satisfies}\qquad
 \psi(\Delta(\mathbf y))=1\quad(\mathbf y\in R^{2g}).
\]

To see that \(\psi\) is invariant, put \(J=\gen{A_R,\mathbf a}\).
The subgroup \(A_R\) is normal in \(E\) because \(R\) is an
\(H\)-submodule. The base entries generate \(J/A_R\).
By Corollary~\ref{cor:variation} the relative changes
\(\Delta(\mathbf y)A_R'\) fill \([J,A_R]/A_R'\), since every
variation in \(A_R\) is allowed up to a central factor in \(C\).
The character \(\psi\) kills \(A_R'\) and every such change, so
\(J\) fixes \(\psi\). Also \(U\) fixes \(\chi\) and acts trivially
on \(R\), hence fixes \(\psi\). As \(JU=E\), this proves invariance.

Thus the image of \(\mu\) in \eqref{eq:gram-injection} maps to zero
in \(H^1(H,R^\vee)\), since \(\chi|_{A_R}\) differs from \(\psi\)
by a character of \(R\). Semisimplicity splits \(R\) off \(V_i\),
so the kernel of this map on cohomology has order
\(\bigl|H^1(H,(V_i/R)^\vee)\bigr|\). Fixing one contributing
character and counting the possible ratios proves the estimate.
For \(W=V_i\) and \(B_\lambda=0\), the trivial character already
accounts for the entire bound of one.
\end{proof}

For a self-dual block these two lemmas already give
\[
 |C|\Pr(z=1)\ge 1-(|C|-1)q^{-t}
\]
by \eqref{eq:gram-inversion}, since each contributing nontrivial
character has rank at least one. By \eqref{eq:gram-bad} the probability
of any failure of the generation test for this block is at most
\((q^{m_S}-1)q^{-2t+\kappa_S}/(q-1)\). Under \eqref{eq:gram-size}
this is strictly less than \(\Pr(z=1)\), as required.

\subsection{Counting forms before and after fixing a row}

Write \(m=m_S\) and, for distinct dual types, \(\ell=m_{S^\vee}\).
The number of \(r\)-dimensional subspaces of \(K^n\) is at most
\(c_q q^{r(n-r)}\), where
\[
 c_2=4,\qquad c_3=2,\qquad c_q=3/2\quad(q\ge4).
\]
Indeed, counting ordered bases gives a ratio to \(q^{r(n-r)}\)
bounded by \(\prod_{j\ge1}(1-q^{-j})^{-1}\). For \(q\ge3\) the
product before inversion is at least \(1-\sum_{j\ge1}q^{-j}\).
For \(q=2\), keeping the first two factors gives the lower bound
\((1/2)(3/4)(1-1/4)>1/4\).

For \(r>0\) the following are bounds for the number of admissible
coefficient matrices of rank \(r\).
\begin{equation}\label{eq:gram-counts}
 \begin{array}{ll}
 \toprule
 \text{Coefficient matrix}&\text{Upper bound}\\
 \midrule
 \text{Symmetric, including \eqref{eq:gram-family}}
     & c_q q^{mr-\binom r2}\\
 \text{Alternating} & c_q q^{mr-\binom{r+1}2}\quad(r\text{ even})\\
 \text{Hermitian} & c_q q^{mr-r^2/2}\\
 \text{Rectangular} & c_q q^{(m+\ell-r)r}\\
 \bottomrule
 \end{array}
\end{equation}
For the ordinary square families on \(m\) coordinates choose the
radical and count all forms on the quotient. Their numbers there are
\(q^{r(r+1)/2}\), \(q^{r(r-1)/2}\) and \(q^{r^2/2}\), respectively,
since Hermitian diagonal entries lie in the field of order \(\sqrt q\).
Alternating forms have even rank. For rectangular matrices choose
an image of dimension \(r\) in \(K^m\) and then an arbitrary map from
\(K^\ell\) to it. For rank one the ordinary symmetric and Hermitian
families have counts \(q^m-1\) and \((q^m-1)/(\sqrt q+1)\), by
choosing a hyperplane and one of \(q-1\) or \(\sqrt q-1\) nonzero
forms on its quotient. The rectangular family has rank-one count
\((q^m-1)(q^\ell-1)/(q-1)\), by writing each matrix as a column times
a row and allowing for reciprocal scalings.

For the exceptional family \eqref{eq:gram-family} with \(\eta=1\),
the Schur complement
\(B+\diag(z_1^2,\ldots,z_m^2)+zz^{\mathsf T}\) is alternating.
Its rank is \(r-1\), and for each \(z\) and each alternating
complement there is a unique \(B\). Thus the rank is odd and the
count is bounded by
\[
 q^m c_q q^{m(r-1)-\binom r2}=c_q q^{mr-\binom r2},
\]
with exactly \(q^m\) matrices of rank one in this family.
For \(\eta=0\), let \(e\) be the last coordinate vector. The map
\[
 M\longmapsto M+Mee^{\mathsf T}M
\]
is a rank-preserving bijection onto the alternating matrices of size
\(m+1\). Indeed \(Me\) is unchanged and the added term interchanges
the prescribed diagonal and the zero diagonal. The same operation
gives the inverse. Since \(e^{\mathsf T}Me=0\), we have
\((ee^{\mathsf T}M)^2=0\), so right multiplication by
\(I+ee^{\mathsf T}M\) preserves rank. Thus only even ranks occur,
and the alternating
bound on \(m+1\) coordinates gives \(c_q q^{mr-\binom r2}\).
The two cases contribute at disjoint ranks.

For the rest of the proof let \(N_r\) denote the bound in
\eqref{eq:gram-counts}, zero for odd alternating ranks, with the
following refinements at rank one. Take \(N_1=q^m\) in the symmetric
case including \eqref{eq:gram-family}, \(N_1=(q^m-1)/(\sqrt q+1)\)
in the Hermitian case, and \(N_1=(q^m-1)(q^\ell-1)/(q-1)\) in the
rectangular case. Put \(N_0=1\). These bounds apply also at impossible
ranks and are nondecreasing in the size parameters.

Prescribing one row of type \(S\) amounts to restricting the form
to \(\ker(f|_{V_i})\). Take \(f\) as the first coordinate of
\(Y_S^0\), so that we delete this coordinate from the matrix.
For clarity, if \(f_j=1\) after scaling, a basis for the kernel in
the \(m\)-dimensional multiplicity space is \(e_k-f_ke_j\) for \(k\ne j\). In
\eqref{eq:gram-family} keep the extra basis vector. The new entries
in the last column are \(z_k-f_kz_j\), and their squares are the
new diagonal entries of the first block. Hence all restricted counts
obey the same bounds with \(m-1\) in place of \(m\).

For each restricted matrix the number of possible full matrices is
at most \(q^m\), \(q^{m-1}\) or \(q^{m-1/2}\) in the symmetric,
alternating or Hermitian case, respectively. Indeed, one restores
\(m-1\) off-diagonal entries and one diagonal entry, which has
\(q\), \(1\) or \(\sqrt q\) choices. In \eqref{eq:gram-family}
one restores \(m-1\) off-diagonal entries of \(B\) and one entry
of \(z\), again giving at most \(q^m\) choices. In the rectangular
case a deleted row has \(q^\ell\) possible extensions. For a prescribed
row of type \(S^\vee\) interchange \(m,\ell\) and delete a column.

\subsection{Comparison of probabilities}

\begin{proof}[Completion of the proof of Theorem~\ref{thm:gram}]
We have already treated blocks satisfying \eqref{eq:gram-size}.
For each remaining block assume the corresponding multiplicity
bound in Theorem~\ref{thm:gram}.
For a self-dual type put \(\kappa=\kappa_S\), and for distinct dual
types keep the maximum of the two cohomology dimensions as in the
theorem. Define a common upper bound for the positive ranks by
\begin{equation}\label{eq:gram-sum}
 F=\begin{cases}
 \displaystyle\sum_{r\ge1}N_r q^{-(t-\kappa)r}
                  & S\simeq S^\vee,\\[4pt]
 \displaystyle\sum_{r\ge1}N_r q^{-2(t-\kappa)r}
                  & S\not\simeq S^\vee.
 \end{cases}
\end{equation}
On the full fiber \(\mathcal L\), a coefficient matrix of rank \(r\)
accounts for at most \(q^{\kappa r}\) contributing characters in the
self-dual case and at most \(q^{2\kappa r}\) in the other case, by
Lemma~\ref{lem:gram-characters} and additivity of \(H^1\).
At rank zero only the trivial character contributes. By
Lemma~\ref{lem:gram-rank} and \eqref{eq:gram-inversion},
\begin{equation}\label{eq:gram-full}
 |C|\Pr(z=1)\ge 1-F.
\end{equation}

Let \(\mathcal B_*\) be the union of the events \(\mathcal B_f\)
for the block under consideration. To bound
\(|C|\Pr(z=1,\mathcal B_*)\), sum the probabilities for the separate
projective points. For each point apply \eqref{eq:gram-inversion} to
\(\mathcal B_f\), remove the nonadmissible characters by
\eqref{eq:gram-admissible}, and only then subdivide \(\mathcal B_f\)
into disjoint prescribed rows. On each resulting nonempty fiber we
bound the sum of the absolute values of the admissible character
averages.

First suppose \(S\simeq S^\vee\). Put
\[
 x=t-\kappa-m,\qquad
 \delta=\begin{cases}
 0 & \text{symmetric, including \eqref{eq:gram-family}},\\
 1 & \text{alternating},\\
 1/2 & \text{Hermitian}.
 \end{cases}
\]
For restricted rank \(r\), the quotient \(W/R\) has \(r\) copies of
\(S\), while \(V_i/R\) has \(r+1\). Thus every restricted matrix has
at most \(q^{m-\delta}\) full extensions, each accounting for at most
\(q^{\kappa(r+1)}\) characters with nonzero average. The individual
averages are bounded by \(q^{-tr}\). After taking out the factor
\(q^{m-\delta+\kappa}\), the remaining bound at rank zero is one,
and the positive ranks contribute at most \(F\), since the restricted
matrix counts use \(m-1\) in place of \(m\) in each \(N_r\).
Weighting the fibers by their probabilities and using
\eqref{eq:gram-bad} gives
\begin{equation}\label{eq:gram-self}
 \begin{aligned}
 |C|\Pr(z=1,\mathcal B_*)
 &\le \frac{q^m-1}{q-1}\,q^{-2t+\kappa}
                  q^{m-\delta+\kappa}(1+F)\\
 &\le \frac{q^{-2x-\delta}}{q-1}(1+F).
 \end{aligned}
\end{equation}

For \(S\not\simeq S^\vee\) put \(x=2t-2\kappa-m-\ell\).
For a prescribed row of type \(S\), a restricted matrix of rank
\(r\) has at most \(q^\ell\) full extensions. The module \(V_i/R\)
has \(2r+1\) simple summands, so each extension accounts for at most
\(q^{\kappa(2r+1)}\) characters with nonzero average. The individual
bound is now \(q^{-2tr}\). Thus the sum on the fiber is at most
\(q^{\ell+\kappa}(1+F)\). For the other type interchange \(m,\ell\).
Using \eqref{eq:gram-bad} as before gives
\begin{equation}\label{eq:gram-paired}
 \begin{aligned}
 |C|\Pr(z=1,\mathcal B_*)
 &\le\left(\frac{q^m-1}{q-1}q^\ell+
             \frac{q^\ell-1}{q-1}q^m\right)q^{-2t+2\kappa}(1+F)\\
 &\le\frac{2q^{-x}}{q-1}(1+F).
 \end{aligned}
\end{equation}
These bounds include the case when one type is absent. Throughout,
the same \(F\) works by comparison of the bounds rank by rank in
\eqref{eq:gram-sum}. Vanishing of a particular character average
on the full fiber need not persist under restriction.

It remains to compare \eqref{eq:gram-full} with
\eqref{eq:gram-self} and \eqref{eq:gram-paired}. Write \(\alpha\)
for the last multiplier of \(1+F\) in the applicable inequality.
By \eqref{eq:gram-counts}, the general terms bounding the summands
in \eqref{eq:gram-sum} are \(c_q q^{-xr-h(r)}\), where \(h(r)\) is
\[
 \binom r2,\qquad \binom{r+1}2,\qquad r^2/2,\qquad r^2
\]
for symmetric, alternating, Hermitian and rectangular coefficients,
respectively. For alternating coefficients use only even ranks.
The multiplicity bounds give the ranges of \(x\) in the following
table. We give bounds \(F\le F_0\), \(\alpha\le\alpha_0\), displaying
the geometric estimate for \(F\) as well.
\[
 \begin{array}{@{}lccccc@{}}
 \toprule
 \text{Matrix}& q & x & \text{Upper bound for }F & F_0 & \alpha_0\\
 \midrule
 \text{Symmetric} & \ge3 & \ge1 &
   \dfrac{2q^{-1}}{1-q^{-2}} & 3/4 & 1/18\\[6pt]
 \text{Symmetric} & 2 & \ge2 &
   \dfrac14+\dfrac{4\cdot2^{-5}}{1-2^{-4}} & 2/5 & 1/16\\[6pt]
 \text{Alternating} & \ge3 & \ge0 &
   \dfrac{2q^{-3}}{1-q^{-7}} & 1/10 & 1/6\\[6pt]
 \text{Hermitian} & \ge4 & \ge0 &
   \dfrac1{\sqrt q+1}+\dfrac{(3/2)q^{-2}}{1-q^{-5/2}} & 1/2 & 1/6\\[6pt]
 \text{Rectangular} & \ge3 & \ge1 &
   \dfrac{2q^{-2}}{1-q^{-4}} & 1/4 & 1/3\\[6pt]
 \text{Rectangular} & 2 & \ge2 &
   \dfrac14+\dfrac{4\cdot2^{-8}}{1-2^{-7}} & 3/10 & 1/2\\
 \bottomrule
 \end{array}
\]
Indeed, for \(q=2\) and for Hermitian matrices we used the refined
bound at rank one and started the geometric sum at rank two.
In each sum the ratio of consecutive bounds is largest at its first
step, since \(h\) is quadratic with positive leading coefficient.
For instance the first step for alternating matrices is from rank
two to rank four and \(h(4)-h(2)=7\). Evaluating the bounds at the
smallest allowed \(q\) and \(x\) and rounding up gives the last two
columns. In order,
\(F_0+\alpha_0(1+F_0)\) takes the values
\[
 \frac{61}{72},\quad \frac{39}{80},\quad \frac{17}{60},\quad
 \frac34,\quad \frac23,\quad \frac{19}{20}.
\]
All are strictly below one. Thus in every block a positive proportion
of the variations attain the prescribed boundary and pass the generation
test. Combining one such choice from each block proves the theorem.
\end{proof}
\section{Counting rows that extend to crossed homomorphisms}
\label{sec:multiplicity}

We now estimate the multiplicities in Theorem~\ref{thm:gram}.
The crossed homomorphisms in \eqref{eq:gram-row} vanish at the
prescribed boundary. By inflating them to the original group we
can use minimality there. We shall count two contributions to its
order. One comes from rows that can be omitted after centralizing
a module radical. The other comes from the central subgroup itself,
through the characters that obstruct further omissions.

Let \((G,w)\) be a minimal pair and let \(S\) be a nontrivial simple
\(\F_pG\)-module. Put
\[
  C=C_G(S),\qquad A=G/C,\qquad K=\End_G(S)=\F_q,
  \qquad q=p^e,\qquad d=\dim_K S .
\]
Let \(\mathcal R\) be the \(K\)-space of restrictions to \(C\) of crossed
homomorphisms \(G\to S\) vanishing at \(w\).

\begin{theorem}\label{thm:multiplicity}
For every integer \(0\le m\le\dim_K\mathcal R\), there exist
nonnegative integers \(t,s\) with \(t+s=m\) such that
\begin{equation}\label{eq:mult-sharp}
 \log_q\frac{|G|}{|A|}\ \ge\
 dm+\left\lfloor\frac{(t-1)^2}{4}\right\rfloor
             +\binom{s}{2}+\frac{s}{e}.
\end{equation}
For \(S\not\simeq S^\vee\) one may replace the floor by \(\binom t2\).
In particular
\begin{equation}\label{eq:mult-coarse}
 \log_q\frac{|G|}{|A|}\ \ge\
 \bigl(d-\tfrac12\bigr)m+
 \begin{cases}
      m^2/6 & S\simeq S^\vee,\\
      m^2/4 & S\not\simeq S^\vee.
 \end{cases}
\end{equation}
\end{theorem}

\subsection{The two contributions to the order}

Choose \(m\) such crossed homomorphisms with independent restrictions,
and denote their joint map by \(f\colon G\to S^m\). Since \(C\) acts
trivially on \(S\), the restriction to \(C\) is an \(A\)-equivariant
homomorphism, as follows by expanding \(f(gcg^{-1})\). It is onto,
since a proper image would be killed by a nonzero row on \(S^m\).
Let \(F\) be the intersection of the kernels of all \(G\)-equivariant
homomorphisms of \(C\) to simple \(\F_p A\)-modules. Thus \(C/F\) is
semisimple and \(f\) factors through \(E=G/[G,F]\). Put
\[
          T=F/[G,F]\le Z(E),\qquad L=\ker(f\colon E\to S^m).
\]
For the projection \(\pi\colon G\to E\), put \(\bar w=\pi(w)\in L\).

Choose an \(A\)-module section of \(C/F\to S^m\) and denote its image by
\(V=S\otimes_K Y\) with \(Y=K^m\). Let \(P\) be the preimage of \(V\) in
\(E\) under the projection to \(G/F\). Then
\[
               P\lhd E,\qquad E=PL,\qquad P\cap L=T,
               \qquad P'\le T.
\]
Indeed \(f\) induces an isomorphism \(P/T\to S^m\). For each \(x\in E\)
we may choose \(a\in P\) with \(f(a)=f(x)\), giving \(a^{-1}x\in L\)
by the crossed homomorphism identity. Only the module \(C/F\) has
been split. For \(U\le Y\) let \(P_U\) be the preimage in \(P\) of
\(S\otimes_K U\). It is normal in \(E\), and the same argument gives
\begin{equation}\label{eq:mult-preimage}
              M_U=P_U L=f^{-1}(S\otimes_K U).
\end{equation}
Use a subscript \(u\) for the subspace \(Ku\), including \(u=0\).

We have \(E'=L'[L,P]P'\). Indeed \([L,P]P'\) is normal in \(E\),
as is seen on \(P/P'\), and \(P\) becomes central modulo it.
Since \([L,P]P'\le P\), we obtain \(\bar w\in E'\cap L\le L'T\). Define
\[
  D=T/(T\cap L')\simeq TL'/L',\qquad z=\bar wL'\in D,\qquad
  D_U=(T\cap M_U')/(T\cap L')\le D .
\]
Here we take the coset of \(L'\) inside \(TL'\). We have
\(z\in D_U\) exactly when \(\bar w\in M_U'\). The subgroups \(D_U\)
increase with \(U\), and \(z\in D_Y\) since \(M_Y=E\). Fix \(U\) of
least dimension \(t\) with \(z\in D_U\), and put \(s=m-t\).

For every nonzero functional \(a\in Y^*\) killing \(U\), we have
\(\bar w\in M_{\ker a}'\) in \(E\). By \eqref{eq:mult-preimage}, the full
inverse image \(H_a\) of \(M_{\ker a}\) in \(G\) meets \(C\) in the kernel
of the nonzero row \((\id_S\otimes a)f|_C\). It supplements \(C\)
because \(L\le M_{\ker a}\) and \(E=PL\) with \(P\le C/[G,F]\). Thus
\(H_a<G\). Since \(\pi(H_a')=M_{\ker a}'\) contains \(\bar w\),
we have \(w\in H_a'[G,F]\). By minimality in \(G\), we have
\(w\notin H_a'\). Consequently \([G,F]\not\le H_a'\).
This verifies \eqref{eq:rad-supplement} for the normal subgroup
\(C\) and the single prime \(p\). Independence on \(C\) identifies the
projective points of the annihilator of \(U\) with distinct points
of \(\Hom_A(C/F,S)\). Their flag layers have sizes \(q^{i-1}\), so
Theorem~\ref{thm:radical} gives
\begin{equation}\label{eq:mult-radical}
 \log_p|[G,F]|
   \ \ge\ \sum_{i=1}^s\beta_p(q^{i-1})
   =\sum_{i=1}^s\bigl(e(i-1)+1\bigr)
   =e\binom{s}{2}+s .
\end{equation}
For \(s=0\) the sum is empty. Since
\(|G|=|A|\,|C/F|\,|T|\,|[G,F]|\) with \(|C/F|\ge q^{dm}\) and
\(|T|\ge |D|\), it remains to estimate \(|D|\) in terms of \(t\).

To do so we construct a random element of \(D\) whose every value
lies in some \(D_W\) with \(\dim_K W\le2\). If \(2j<t\), a sum of
\(j\) independent copies cannot equal \(z\), by the definition of
\(t\). We choose the distribution so that Fourier inversion turns
these missing values into roots of one polynomial over \(\Z\).

\subsection{Characters of the central subgroup}

Write \(D\) additively and let \(\widehat D\) be its complex character
group. Use \(\psi(a)=\exp(2\pi i a/p)\) on \(\F_p\) and
\(\Psi=\psi\circ\Tr_{K/\F_p}\) on \(K\). Pull each
\(\lambda\in\widehat D\) back to \(T\). As \(P'\le T\le Z(E)\) and
\(P/T\) is elementary abelian, \([a,b]^p=[a^p,b]=1\) for \(a,b\in P\).
Thus we have an \(A\)-invariant alternating \(\F_p\)-bilinear form
\(\beta_\lambda\) on \(V=P/T\) defined by
\[
    \lambda([a,b])=\psi\bigl(\beta_\lambda(\bar a,\bar b)\bigr)
                                     \qquad(a,b\in P).
\]
Here and below the exponent of \(T\) itself is unrestricted.

For a subgroup \(D_U\) write \(D_U^\perp\le\widehat D\) for its
annihilator. A character \(\lambda\) lies in \(D_U^\perp\) if and
only if it extends to a linear character of \(M_U\). Indeed, it
must kill \(T\cap M_U'\), and every character of a subgroup of a
finite abelian group extends, by adjoining one generator at a time
and taking roots. Equivalently, \(\lambda\) must admit an
\(L\)-invariant character extension to \(P_U\). One direction follows
by restriction. For the converse, \(\lambda\) always extends to
\(L\) since it kills \(T\cap L'\). Multiplying this extension by
the invariant one on \(P_U\) gives a well-defined character on
\(P_U L\) because the two agree on \(T=P_U\cap L\).

Suppose \(\beta_\lambda\) vanishes on \(S\otimes_K U\). Then \(\lambda\)
kills \(P_U'\) and has a character extension \(\chi\) to \(P_U\). The ratios
\[
   \frac{(h\chi)(a)}{\chi(a)}
      =\frac{\chi(h^{-1}ah)}{\chi(a)}
             \qquad(h\in L,\ a\in P_U)
\]
define a crossed homomorphism on \(L\) to the additive characters
of \(S\otimes_K U\). Replacing \(\chi\) by another extension changes
this crossed homomorphism by a principal one. Identify \(S^\vee\)
with the \(K\)-dual by the trace, and write
\(\mathcal H=H^1(L,S^\vee)\). Pullback along \(x\mapsto x\otimes u\)
gives a \(K\)-linear map \(u\mapsto c_\lambda(u)\) from \(U\) to
\(\mathcal H\). Indeed a basis of \(U\) identifies
\[
  H^1\bigl(L,(S\otimes_K U)^\vee\bigr)
           \simeq \Hom_K(U,\mathcal H)
\]
by taking the class in each coordinate. Thus \(\chi\) can be made
invariant exactly when the map is zero. In particular the class
\(c_\lambda(u)\) can be defined using \(Ku\) alone whenever
\(\beta_\lambda\) vanishes on \(S\otimes_K Ku\). On that line it is
homogeneous of degree one. For fixed \(u\) it is additive in the
subgroup of characters for which it is defined, by multiplication
of extensions. We have proved
\begin{equation}\label{eq:mult-annihilator}
 \lambda\in D_U^\perp\quad\Longleftrightarrow\quad
 \beta_\lambda|_{S\otimes_K U}=0
          \ \text{ and }\ c_\lambda(u)=0\ \text{for all }u\in U .
\end{equation}

If \(S\not\simeq S^\vee\), then all \(\beta_\lambda\) are zero by
Schur's lemma. Otherwise, as in Section~\ref{sec:gram}, fix a
nondegenerate invariant \(K\)-valued pairing \(\eta\) on \(S\), linear
in the first variable. It is alternating bilinear, symmetric
nonalternating bilinear in odd characteristic, or skew-Hermitian
for the nonidentity involution of \(K\). Self-duality here is over
\(\F_p\). For every \(u,v\in Y\), Schur's lemma and trace duality
give a unique scalar \(B_\lambda(u,v)\) such that
\begin{equation}\label{eq:mult-form}
 \beta_\lambda(x\otimes u,y\otimes v)=
       \Tr_{K/\F_p}\bigl(\eta(x,y)B_\lambda(u,v)\bigr).
\end{equation}
Moving a scalar across the tensor product shows that \(B_\lambda\)
has the same linearity in each variable as \(\eta\). Interchanging
the arguments and using the skew-symmetry of \(\beta_\lambda\) shows
that \(B_\lambda\) is respectively symmetric bilinear, alternating
bilinear, or Hermitian. It depends additively on \(\lambda\).
Since \(\eta\) takes all values in \(K\), the first vanishing condition
in \eqref{eq:mult-annihilator} is precisely \(B_\lambda|_U=0\).

\subsection{Variation of the extension class}

We need to control \(c_\lambda(u)\) as \(u\) varies, including sums
of vectors that need not span a totally isotropic subspace.
First suppose that \(S\) is non-self-dual, that \(p\) is odd, or that
\(\eta\) is skew-Hermitian. In these cases there is an \(A\)-invariant
\(\F_p\)-bilinear map \(b_\lambda\) on \(V\), additive in \(\lambda\), with
\[
             b_\lambda-b_\lambda^{\mathsf T}=\beta_\lambda .
\]
Take zero for a non-self-dual module and \(\beta_\lambda/2\) in odd
characteristic. In the skew-Hermitian case one may insert a fixed
factor \(\delta\) inside the trace in \eqref{eq:mult-form} with
\(\delta+\bar\delta=1\). Indeed transposition replaces the product
\(\eta B_\lambda\) by the negative of its conjugate, so this works
also in characteristic two. In each case the correction vanishes
on \(S\otimes_K U\) whenever \(\beta_\lambda\) does.

We claim that \(c_\lambda\) extends to a \(K\)-linear map
\(Y\to\mathcal H\), additive in \(\lambda\). For this, choose a
function \(\chi\colon P\to\C^\times\) extending \(\lambda\) with
\begin{equation}\label{eq:mult-correction}
 \chi(ab)=\chi(a)\chi(b)\,\psi\bigl(b_\lambda(\bar a,\bar b)\bigr).
\end{equation}
To construct it, let \(n=\operatorname{lcm}(p,\exp T)\) and write
\(\mu_n=\{\zeta\in\C^\times:\zeta^n=1\}\). Both \(\lambda(T)\) and
\(\psi(\F_p)\) lie in \(\mu_n\). Form
\[
 \widetilde P=(P\times\mu_n)/
           \{(t,\lambda(t)^{-1}):t\in T\}.
\]
In this central extension of \(V\) by \(\mu_n\), with projection
\(a\mapsto\bar a\) to \(V\), change the multiplication to
\[
              a*b=ab\,\psi\bigl(-b_\lambda(\bar a,\bar b)\bigr).
\]
Biadditivity gives associativity and the skew part of \(b_\lambda\)
cancels the commutator, so the new group is abelian. The character
\(\zeta\mapsto\zeta\) of its subgroup \(\mu_n\) extends to a complex
character of this finite abelian group. Pulling it back as a function
on \(P\) gives \eqref{eq:mult-correction}.

By invariance of \(b_\lambda\) the ratios \(h\chi/\chi\) are ordinary
characters of \(V\) for \(h\in L\). They define the claimed linear
map on all of \(Y\), independent of choices since two such functions
differ by a character of \(V\). Multiplication of functions proves
additivity in \(\lambda\). On every totally isotropic \(U\) the
correction vanishes, so we recover the original classes there.

\subsection{Alternating pairings in characteristic two}

Suppose now that \(p=2\) and \(\eta\) is alternating. Then \(B_\lambda\)
is symmetric, and the square root of its diagonal is a \(K\)-linear
functional. The classes on individual lines are defined on the
subspace
\[
                     Y_\lambda=\{u\in Y:B_\lambda(u,u)=0\}.
\]
Choose a \(K\)-quadratic form \(Q\) on \(S\) with polar form \(\eta\),
for instance by using the strictly upper triangular part of its
matrix in a basis. Let \(\kappa\in\mathcal H\) be the class of
\[
       h\longmapsto \bigl(x\longmapsto
                \sqrt{Q(h^{-1}x)-Q(x)}\bigr).
\]
The square root is linear in \(x\) because the difference has zero
polar form. The crossed homomorphism identity follows by telescoping
the differences, and changing the refinement adds a principal map.
We claim that
\begin{equation}\label{eq:mult-polar}
 c_\lambda(u+v)-c_\lambda(u)-c_\lambda(v)
      =\sqrt{B_\lambda(u,v)}\,\kappa\qquad (u,v\in Y_\lambda).
\end{equation}

For dependent vectors this follows from homogeneity. Otherwise
choose extensions \(\chi_u,\chi_v\) on the two lines. If \(a_x,b_x\)
lift \(x\otimes u,x\otimes v\), respectively, define
\[
 \chi_{u+v}(a_xb_x)=
   \chi_u(a_x)\chi_v(b_x)\,\Psi\bigl(B_\lambda(u,v)Q(x)\bigr).
\]
Every element over \(x\otimes(u+v)\) has such a factorization and
the two characters agree on \(T\), so this is well defined.
When multiplying two such products we interchange \(b_x\) and
\(a_y\), introducing the factor
\(\lambda([b_x,a_y])=\Psi(B_\lambda(u,v)\eta(x,y))\) by
\eqref{eq:mult-form}. It cancels the polar term from \(Q(x+y)\),
proving multiplicativity. On taking ratios under \(h\in L\),
the extra factor is
\[
 \Psi\bigl(B_\lambda(u,v)(Q(h^{-1}x)-Q(x))\bigr)
   =\Psi\bigl(\sqrt{B_\lambda(u,v)}\sqrt{Q(h^{-1}x)-Q(x)}\bigr),
\]
since the absolute trace is unchanged by squaring. This proves
\eqref{eq:mult-polar}.

If \(\kappa=0\), then \(c_\lambda\) is linear on \(Y_\lambda\).
Otherwise fix a decomposition
\(\mathcal H=\mathcal H_0\oplus K\kappa\) once for all \(\lambda\).
On \(Y_\lambda\) write
\[
             c_\lambda(u)=R_\lambda(u)+\sqrt{Q_\lambda(u)}\,\kappa .
\]
By \eqref{eq:mult-polar} and homogeneity, \(R_\lambda\) is linear
with values in \(\mathcal H_0\), and the square \(Q_\lambda\) of the
second coordinate is a \(K\)-quadratic form with polar form
\(B_\lambda|_{Y_\lambda}\). For fixed \(u\), both \(R_\lambda(u)\)
and \(Q_\lambda(u)\) are additive on the subgroup of characters
with \(u\in Y_\lambda\), since \(c_\lambda(u)\) is additive there.

\subsection{Distributions supported on one or two lines}

An element in \(D_U\) with \(\dim_K U\le j\) will be said to be
supported on at most \(j\) lines. Sums have support in the
combined span by monotonicity of the subgroups \(D_U\). Our aim
is to choose a distribution whose Fourier coefficients are
powers of a single rational number, apart from possible zeros.

\begin{lemma}\label{lem:mult-distribution}
There is a random element \(X\) of \(D\) with rational probabilities,
supported on at most \(j_0\) lines for each outcome, such that
every nonzero \(\mathbb E\lambda(X)\) is \(\rho^{a_\lambda}\) for an
integer \(a_\lambda\ge0\). The expectation is one exactly when
\(\lambda\in D_Y^\perp\). The parameters are
\[
\begin{array}{lcc}
 \toprule
       & j_0 & \rho\\
 \midrule
 S\not\simeq S^\vee&1&1/q\\
 \text{Unitary type}&1&-1/\sqrt q\\
 \text{Other self-dual types}&2&1/q^2\\
 \bottomrule
\end{array}
\]
\end{lemma}

\begin{proof}
We first describe a distribution in \(D_u\) for fixed \(u\).
Let \(\mathcal X\le\widehat D\) contain \(D_u^\perp\) and let
\(\theta\) be a character of \(\mathcal X\) trivial on \(D_u^\perp\).
By finite abelian duality there is an element \(a\in D_u\)
representing \(\theta\). Indeed \(\theta\) extends to \(\widehat D\),
and triviality on \(D_u^\perp\) puts the representing element in
\((D_u^\perp)^\perp=D_u\). Uniform choice in
\(a+\mathcal X^\perp\subseteq D_u\) has expectation \(\theta(\lambda)\)
for \(\lambda\in\mathcal X\) and zero outside \(\mathcal X\).
If \(J\) is a homomorphism on \(\mathcal X\) to a finite abelian group
and vanishes on \(D_u^\perp\), we can multiply this expectation on
\(\mathcal X\) by \(\mathbf1_{\{J(\lambda)=0\}}\). Apply the same
construction to \(\ker J\) and \(\theta|_{\ker J}\), since
\(D_u^\perp\le\ker J\). This gives one distribution for all
\(\lambda\).

Unless specified otherwise, we choose vectors independently and
uniformly from all of \(Y\), including zero. All probabilities are
rational since every choice is uniform on a finite set.

\smallskip
\noindent\emph{The non-self-dual case.}
Given \(u\), take \(X\) uniform on \(D_u\). Since \(\beta_\lambda=0\),
\eqref{eq:mult-annihilator} gives
\[
             \mathbb E\lambda(X)=\Pr(c_\lambda(u)=0)
                            =q^{-\rank c_\lambda}.
\]
This is one precisely for \(\lambda\in D_Y^\perp\).

\smallskip
\noindent\emph{Symmetric nonalternating \(\eta\), or alternating
\(\eta\) in characteristic two with \(\kappa=0\).}
Choose \(u,v\) and take independent uniform elements of \(D_u,D_v\).
To their sum add the image in \(D\) of the commutator of lifts of
\(x\otimes u,y\otimes v\) with fixed \(\eta(x,y)=1\). This gives
\(X\in D_{Ku+Kv}\) since the commutator lies in \(T\cap M_{Ku+Kv}'\).
Let \(W=\ker c_\lambda\), using domain \(Y\) in odd characteristic
and \(Y_\lambda\) in characteristic two.
Put \(b=\codim_Y W\) and \(r=\rank(B_\lambda|_W)\).
By \eqref{eq:mult-annihilator} the two uniform choices impose
\(u,v\in W\), giving
\[
      \mathbb E\lambda(X)=
      q^{-2b}\mathbb E_{u,v\in W}\Psi(B_\lambda(u,v))
      =q^{-2b-r}.
\]
Indeed averaging in \(v\) tests whether \(u\) lies in the radical.
In both cases \(B_\lambda|_W\) is alternating, so \(r\) is even.
The expectation is one precisely for \(W=Y\) and \(B_\lambda=0\),
as desired.

\smallskip
\noindent\emph{Alternating \(\eta\) in odd characteristic.}
Choose \(u\) and an independent uniform \(a\in K^\times\). Conditional
on \(u,a\), take a sample in \(D_u\) with expectation
\[
          \mathbf1_{\{c_\lambda(u)=0\}}\,\Psi(a B_\lambda(u,u)).
\]
The construction above applies with \(\mathcal X=\widehat D\).
The phase is a character and \(\lambda\mapsto c_\lambda(u)\) is
additive, both trivial on \(D_u^\perp\) by
\eqref{eq:mult-annihilator}. Here we use the extension of
\(c_\lambda\) to all of \(Y\) from \eqref{eq:mult-correction}.
Write \(W=\ker c_\lambda\), \(b=\codim_Y W\) and
\(r=\rank(B_\lambda|_W)\). After averaging, the expectation is
\[
                q^{-b}\mathbb E_{a\ne0,\ u\in W}
                           \Psi(a B_\lambda(u,u)).
\]
Diagonalize the restriction to \(W\). Each nonzero diagonal
coefficient contributes a one-variable sum. For the quadratic
character \(\epsilon\) of \(K^\times\) and
\(\mathcal G=\sum_{x\in K}\Psi(x^2)\) we have
\[
 \sum_{x\in K}\Psi(c x^2)=\epsilon(c)\mathcal G\quad(c\ne0),
 \qquad |\mathcal G|^2=q,\qquad
 \overline{\mathcal G}=\epsilon(-1)\mathcal G .
\]
Counting roots of squares gives the first identity. In the
squared modulus use the invertible substitution
\((x,y)\mapsto(x+y,x-y)\) and character orthogonality. The last
identity follows by conjugation. Thus the average over \(a\) is
zero for odd \(r\), while the full expectation for even \(r\) is
\(\pm q^{-b-r/2}\). For \(X\) take the sum of two independent
samples, with fresh choices of \(u,a\). Its expectation is zero
or \(q^{-2b-r}\) with \(r\) even, and equals one exactly when
\(b=r=0\), equivalently \(\lambda\in D_Y^\perp\).

\smallskip
\noindent\emph{Alternating \(\eta\) in characteristic two with
\(\kappa\ne0\).}
For fixed \(u\) take \(\mathcal X=\{\lambda:B_\lambda(u,u)=0\}\).
It contains \(D_u^\perp\), and \(R_\lambda(u),Q_\lambda(u)\) are
additive on \(\mathcal X\) and vanish on \(D_u^\perp\). Sample in
\(D_u\) with expectation zero outside \(\mathcal X\) and
\[
             \mathbf1_{\{R_\lambda(u)=0\}}\Psi(Q_\lambda(u))
                             \qquad(\lambda\in\mathcal X).
\]
Now put \(W=\ker R_\lambda\le Y_\lambda\), \(b=\codim_Y W\) and
\(r=\rank(B_\lambda|_W)\). The average over \(u\) gives
\(q^{-b}\mathbb E_{u\in W}\Psi(Q_\lambda(u))\).
The inner average is real. Squaring it and writing the two
arguments as \(u,u+v\) gives
\begin{align*}
 \bigl(\mathbb E_{u\in W}\Psi(Q_\lambda(u))\bigr)^2
   &=\mathbb E_{u,v\in W}
                   \Psi\bigl(Q_\lambda(v)+B_\lambda(u,v)\bigr)\\
   &=q^{-r}\mathbb E_{v\in\rad(B_\lambda|_W)}\Psi(Q_\lambda(v)).
\end{align*}
The last average is zero or one by additivity on the radical.
It is one precisely when \(Q_\lambda\) vanishes there, since any
nonzero value can be scaled to all of \(K\) by squares. Again take
\(X\) to be the sum of two independent samples. The expectation
is zero or \(q^{-2b-r}\) with \(r\) even. For it to be one we must
have \(b=r=0\) and \(Q_\lambda=0\) on all of \(Y\). This is exactly
\(\lambda\in D_Y^\perp\) by \eqref{eq:mult-annihilator}.

\smallskip
\noindent\emph{Skew-Hermitian \(\eta\).}
Let \(K_0\) be the fixed field of order \(q_0=\sqrt q\) and take
\(\Psi_0=\psi\circ\Tr_{K_0/\F_p}\). Use this nontrivial character
of \(K_0\) even in characteristic two, where \(\Psi|_{K_0}\) is trivial.
As for symmetric \(B_\lambda\) in odd characteristic, given \(u\)
we may choose \(X\) in
\(D_u\) with expectation
\[
           \mathbf1_{\{c_\lambda(u)=0\}}\,\Psi_0(B_\lambda(u,u)).
\]
With \(W=\ker c_\lambda\), \(b=\codim_Y W\) and
\(r=\rank(B_\lambda|_W)\), this gives
\[
 \mathbb E\lambda(X)
   =q^{-b}\mathbb E_{u\in W}\Psi_0(B_\lambda(u,u))
   =q^{-b}(-1/q_0)^r=(-1/q_0)^{2b+r}.
\]
Indeed any nonzero Hermitian form has a vector of nonzero norm,
by evaluating it on \(x+a y\) as \(a\) varies and using trace duality.
Splitting off such lines diagonalizes the form. Each nonzero norm
in \(K_0\) has \(q_0+1\) preimages in \(K\), so a nonsingular line gives
the factor \((1-(q_0+1))/q=-1/q_0\). Again the expectation is one
exactly when \(b=r=0\), as required.
\end{proof}

\subsection{A polynomial from the convolution powers}

\begin{proof}[Proof of Theorem~\ref{thm:multiplicity}]
Take \(X,j_0,\rho\) from Lemma~\ref{lem:mult-distribution} and form
\[
             R(x)=\sum_{\mathbb E\lambda(X)\ne0}
                             \lambda(-z)x^{a_\lambda}.
\]
Since \(z\in D_Y\), its constant term is \(|D_Y^\perp|>0\).
For every positive integer \(j\), Fourier inversion on \(D\) gives,
with \(X_1,\dots,X_j\) independent copies of \(X\),
\begin{equation}\label{eq:mult-convolution}
 \begin{aligned}
 |D|\Pr(X_1+\dots+X_j=z)
   &=\sum_{\lambda\in\widehat D}\lambda(-z)
                    \bigl(\mathbb E\lambda(X)\bigr)^j\\
   &=R(\rho^j).
 \end{aligned}
\end{equation}
The probabilities in \eqref{eq:mult-convolution} are rational.
Thus \(R\) takes rational values at infinitely many distinct rational
points and has rational coefficients by interpolation. Each
coefficient is a sum of roots of unity, hence an algebraic integer.
It follows that \(R\in\Z[x]\).

Suppose \(t>0\) and set \(b=\lfloor(t-1)/j_0\rfloor\). For
\(1\le j\le b\) the sum of the samples is supported on fewer than
\(t\) lines, so cannot equal \(z\) by the choice of \(t\). Hence
\(\rho,\dots,\rho^b\) are roots of \(R\). Each \(a_j=\rho^{-j}\) is
a possibly signed integer. The distinct primitive factors
\(1-a_jx\) can be divided out successively in \(\Z[x]\). Indeed,
in division of \(\sum_i c_i x^i\) by \(1-a_jx\) the quotient
coefficients satisfy \(v_0=c_0\), \(v_i=c_i+a_jv_{i-1}\), and the
root condition ensures exact division. The absolute leading
coefficient of \(R\) is therefore at least
\(\prod_{j=1}^b|a_j|=|\rho|^{-b(b+1)/2}\), and at most \(|D|\) by
its definition.

Substituting the parameters of the lemma gives
\[
 \log_q |D|\ \ge\
 \begin{cases}
    t(t-1)/2 & S\not\simeq S^\vee,\\
    t(t-1)/4 & \text{unitary type},\\
    \lfloor(t-1)/2\rfloor\lceil t/2\rceil
                         & \text{other self-dual types}.
 \end{cases}
\]
These bounds hold trivially at \(t=0\). The last expression equals
\(t(t-2)/4\) for even \(t\) and \((t^2-1)/4\) for odd \(t\). Both
self-dual bounds are at least \(\lfloor(t-1)^2/4\rfloor\).
Adding the contributions of \(C/F\) and \eqref{eq:mult-radical}
proves \eqref{eq:mult-sharp}. Finally,
\(\lfloor(t-1)^2/4\rfloor\ge t^2/4-t/2\), and
\[
 \frac{t^2}{4}+\frac{s^2}{2}-\frac{m^2}{6}
     =\frac{(t-2s)^2}{12},\qquad
 \frac{t^2+s^2}{2}-\frac{m^2}{4}
     =\frac{(t-s)^2}{4}.
\]
These inequalities give \eqref{eq:mult-coarse}.
\end{proof}
\section{Completion of the lift through the perfect residual}\label{sec:perfect}

We now prove Theorem~\ref{thm:general}. In descending from
\(G^{(\infty)}\) to \(1\) we shall keep track of the action of
one section on the next. This will allow us to use
Lemma~\ref{lem:cohomology} at every step with a nilpotent kernel.

\subsection{Choice of kernels}
Let \(P\lhd G\) be the current kernel, initially \(G^{(\infty)}\),
and let \(\mathbf h\) be a generating tuple of genus \(g\) in
\(H=G/P\) with boundary \(wP\). Suppose \(P\ne1\). We seek a
strictly smaller normal subgroup \(L<P\) and a generating lift
to \(G/L\) with boundary \(wL\).

If \(P\) is perfect, choose \(A\) maximal among the proper
\(G\)-normal subgroups of \(P\), so that \(P/A\) is a nonabelian
chief factor. Put \(L=[P,A]\). Then
\begin{equation}\label{eq:perfect-kernel}
                            [P,L]=L .
\end{equation}
Indeed, modulo \([P,L]\), for fixed \(a\in A\) the map
\(x\mapsto[x,a]\) on \(P\) takes values in a central subgroup
of the image of \(P\) and is a homomorphism. It is trivial by
perfectness. Now \(P/L\) is perfect with center \(A/L\), since
\(P/A\) is centerless. Theorem~\ref{thm:chief} in \(G/L\) supplies
the required lift.

Suppose \(P\) is not perfect. Put \(L=\gamma_\infty(P)\le P'<P\).
There is a preceding kernel \(N\), since we began with a perfect
group. By \eqref{eq:perfect-kernel} or the definition of the
nilpotent residual,
\begin{equation}\label{eq:perfect-action}
 [N,P]=P,\qquad D=N/P\lhd H,\qquad D\le G^{(\infty)}/P .
\end{equation}
Thus \(D\) is contained in a perfect group and is either nilpotent
or a perfect central extension of a nonabelian chief factor.

Let \(B=G/L\), \(R=P/L\). As in Section~\ref{sec:layers}, take
the intersection \(J\) of the kernels of the equivariant maps of
\(P\) to simple \(H\)-modules over prime fields. Since
\(L\le P'\le J\), all these maps factor through \(R\).
Conversely, \(R\) acts trivially on every simple \(B\)-module
quotient of \(R\), as the map to it kills \(R'\). Thus \(F=J/L\)
is precisely the subgroup of Lemma~\ref{lem:module-radical}.
We have \(L=[P,L]\le[G,J]\). Put
\[
 E=G/[G,J]=B/[B,F],\qquad U=P/[G,J],\qquad Z=J/[G,J],
 \qquad V=U/Z .
\]
To lift \(\mathbf h\) to \(B\) it suffices to find a generating
lift in \(E\) with boundary \(\bar w=w[G,J]\). Choose any lift
\(\mathbf t\) of this tuple to \(B\). It generates modulo \(F\),
and \(W_g(\mathbf t)\in[B,F](wL)\).
Lemma~\ref{lem:module-radical} gives a generating tuple congruent
to \(\mathbf t\) modulo \(F\) with boundary \(wL\). This preserves
\(\mathbf h\) because \(F\le R\). The intermediate tuple in \(E\)
may change.

\subsection{The available rows}
We have \(Z\le Z(E)\), \([E,U]=U\) and \(V=P/J\) semisimple.
Every simple constituent \(S\) of \(V\) is a quotient, so
\eqref{eq:perfect-action} gives \([D,S]=S\). With
\(K=\End_H(S)=\F_q\) and \(d=\dim_K S\), Lemma~\ref{lem:cohomology}
gives \(d\ge2\), \(\kappa_S,\kappa_{S^\vee}\le\lfloor d/2\rfloor\)
and an action group of order at least \(60\).

Use the multiplicities \(m_S\) of \eqref{eq:gram-row} for \(E\)
and \(\bar w\). Choose crossed homomorphisms realizing a basis
of the corresponding rows on \(U\). Inflated to \(G\), they
vanish at \(w\), and their restrictions to \(C_G(S)\) remain
independent since \(P\le C_G(S)\) maps onto \(U\). Thus we may
apply Theorem~\ref{thm:multiplicity} with \(m=m_S\) in the
original minimal pair. By \eqref{eq:mult-coarse},
\begin{equation}\label{eq:perfect-cost}
 \log |G|\ge\log 60+(\log q)\big((d-\tfrac12)m+m^2/b_0\big),
 \qquad b_0=\begin{cases}
       6&S\simeq S^\vee,\\
       4&S\not\simeq S^\vee.
     \end{cases}
\end{equation}
In particular no minimality assumption on the image of \(w\)
in \(E\) has entered the estimate.

\subsection{Verification of the lifting criteria}
Fix a block and return to the notation \(t=(g-1)d\) of
Theorem~\ref{thm:gram}. Use the larger of \(m_S\)
and \(m_{S^\vee}\) for \(m\), counting an absent type with
multiplicity zero. If the multiplicity condition of
Theorem~\ref{thm:gram} fails for this block, then
\begin{equation}\label{eq:perfect-failure}
 m\ge t-\lfloor d/2\rfloor-\delta,\qquad
 \delta=\begin{cases}
 1&q=2,\ S\simeq S^\vee,\\
 0&\text{otherwise}.
 \end{cases}
\end{equation}
Indeed for a self-dual type this uses the weakest lower bound
implied by failure, which occurs for an alternating form. For
distinct types their sum is at least \(2t-2\lfloor d/2\rfloor-1\),
so integrality gives \eqref{eq:perfect-failure}.

In the following table \(a\) is a lower bound for \(m\) from
\eqref{eq:perfect-failure}. For the first row,
\((g-1)d-\lfloor d/2\rfloor-1\) increases by at least \(g-2\)
at each step in \(d\). The column headed \(B_0\) gives a strict
lower bound for \(\log |G|\) from \eqref{eq:perfect-cost}.
In the last column put \(u=g-3,\ v=g-7\).
\[
\begin{array}{@{}lclc@{}}
 \toprule
 &a&B_0&B_0-(g^2+4g+1)\\
 \midrule
 d\ge4 &4g-7 &5+7a/2+a^2/6 &(5u^2+32u+14)/3\\
 d=3,\ q\ge3 &3g-4&5+(3/2)(5a/2+a^2/6)&(5u^2+35u+32)/4\\
 d=3,\ q=2 &3g-4&5+5a/2+a^2/4 &(5u^2+20u+7)/4\\
 d=2 &2g-3&5+3a+a^2/3 &(v^2+8v+1)/3\\
 \bottomrule
\end{array}
\]
Here \(\log 60>5,\ \log 3>3/2\). In the third row the types are
distinct, and in the last \(q\ge4\), by Lemma~\ref{lem:cohomology}.
Since \(|G|<T(g+1)\), only \(d=2,\ 3\le g\le6\) remains.

For distinct types in this range, \(q>2\), so failure gives
\(m_S+m_{S^\vee}\ge 2t-2=4g-6\). Counting the corresponding
copies in \(V\) and the action group in \(H\) gives
\[
       \log |G|\ge\log 60+4(4g-6)>g^2+4g+1
                  \qquad (3\le g\le6).
\]
For a self-dual type, \(m\ge t-1=2g-3\). The order bound
\(|G|\ge |E|=|H||V||Z|\ge60q^{2m}|Z|\) gives
\(|Z|\le |G|/(60q^{2m})\). The left side of the alternative
condition \eqref{eq:gram-size} is therefore less than
\[
 \frac{2^{g^2+4g+1}}{60}
    \left(q^{-2m-t}+\frac{q^{-m-2t+1}}{q-1}\right)
 \le\frac{4}{3}\frac{2^{g^2-8g+17}}{60}
 \le\frac{32}{45}<1 .
\]
Indeed, both powers of \(q\) have exponent at most
\(-3t+2=-6g+8\) since \(m\ge t-1\). Now use \(q\ge4\) and
\(g^2-8g+17=(g-4)^2+1\le5\).

It follows that each block satisfies at least one of the sufficient
conditions of Theorem~\ref{thm:gram}. This gives the generating
lift to \(E\), and hence to \(G/L\) as above. In both the perfect
and the nonperfect step the order of the kernel strictly decreases.
The process ends at \(1\), proving Theorem~\ref{thm:general} and
completing the proof of Theorem~\ref{thm:main}.
\qed\par

\clearpage
\appendix
\section{Finite calculations}\label{sec:calculations}

Run \mbox{\texttt{python run.py}} in the supplementary directory
\texttt{checks} to reproduce all three calculations using exact arithmetic.
The command \mbox{\texttt{python run.py -h}} lists the data sources
and gives instructions for offline use.

\subsection{The example of order 8192}
In Example~\ref{ex:8192} write the two vectors as
\((p,q,x,y)\) and \((P,Q,X,Y)\) in the indicated basis. For each
of the \(16^2\) ordered pairs enter in a set \(\mathcal C\) all
six-tuples with first three coordinates
\[
 (pQ+qP,\ qX+xQ,\ xY+yX)\in\F_2^3
\]
and last three coordinates chosen independently from
\[
  \{A(b+2i)-a(B+2j)\bmod 4:i,j\in\{0,1\}\},
\]
where \((a,b,A,B)\) runs in order through
\[
 (x,p,X,P),\qquad (y,q,Y,Q),\qquad (x+y,p,X+Y,P).
\]
In the last quadruple the sums are taken in \(\F_2\) before
passing to integer representatives. Formula~\eqref{eq:ex-rotation}
shows that \(\mathcal C\) is the commutator image. Starting with
\(\mathcal C_0=\{0\}\), form \(\mathcal C_{i+1}=\{c+t:c\in\mathcal C_i,\ t\in\mathcal C\}\)
in \(C_2^3\times C_4^3\). For \(i=1,2,3\) this gives sizes \(208,511,512\)
and \(\mathcal C_3\setminus\mathcal C_2=\{(1,0,0,2,2,2)\}\). This calculation
identifies the full image for two pairs. The proof of
Proposition~\ref{prop:construction} is independent of it.

\subsection{Perfect groups of order less than 8192}\label{app:perfect}
The enumeration in Section~\ref{sec:smallperfect} uses the
presentations in the files \texttt{perf1.grp} and \texttt{perf2.grp}
of \cite{PerfGrp}, with the list of indices in \texttt{perf0.grp}.
For an additional check on the ranges in \eqref{eq:sp-extrema},
the following are the orders with multiplicity greater than one.
\[
\begin{array}{@{}c|rrrrrrrrr@{}}
 n&960&1344&1920&2688&3840&4860&7200&7500&7680\\
 \#\text{ groups}&2&2&7&3&7&2&2&2&5
\end{array}
\]
There is one group at each of the other \(30\) orders.
In the class calculation one can check that
\(\sum_D m_D=n\) and that \(nm_D/|D|\) is integral for every \(D\).
As a short check on the second extremum in \eqref{eq:sp-extrema},
the only groups of order \(n\ge1366\) in this list with fewer
than three quarters of their elements commutators have
\[
 (n,\text{index},|\mathcal C(K)|)=(2160,1,1510),\quad(7680,5,5565).
\]

\subsection{The ordinary character tables}
For Lemma~\ref{lem:simple-small} select the entries of the index
in \cite{CTblLib} with simple group order strictly below
\(4194304\), retaining distinct groups of equal order. For the
\(24\) entries left after the \(L_2(q)\) estimate use the covering
groups specified in that lemma. For Lemma~\ref{lem:simple-bound}
use also the \(26\) sporadic simple groups and their universal
covers. The library name for \(\mathrm{Fi}_{24}'\) is
\texttt{F3+}. The optional program \texttt{index\_check.py} compares
the saved list of simple groups below \(4194304\) with the online index.

For a table \(X\), the input is the multiset of character degrees,
with each Galois conjugate counted separately. For tables stored
by construction, apply the cyclic and Klein four formulas of
Section~\ref{sec:simple}. In the latter formula the successive
quotients by the whole central Klein four-group have library names
\[
\begin{array}{@{}ll@{}}
 \toprule
 X & X/V\\
 \midrule
 \texttt{2\^{}2.Sz(8)} & \texttt{Sz(8)}\\
 \texttt{(4\^{}2x3).L3(4)} & \texttt{(2\^{}2x3).L3(4)}\\
 \texttt{(2x12).L3(4)} & \texttt{6.L3(4)}\\
 \texttt{(2\^{}2x3).L3(4)} & \texttt{3.L3(4)}\\
 \bottomrule
\end{array}
\]
Check that the degrees have the required sum of squares, that
their number is the class number and that precisely one degree
is \(1\). This gives the row maxima of \(z_2\) and the least
nontrivial degrees in the two tables of Section~\ref{sec:simple}.

\end{document}